\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,positioning,calc}
\definecolor{hvt}{HTML}{EC8000}\definecolor{hvtline}{HTML}{C96A00}\definecolor{hvtdark}{HTML}{8F4D00}\definecolor{hvtpale}{HTML}{FBE3C7}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{longtable}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}

\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\Var}{\mathrm{Var}}
\newcommand{\eps}{\varepsilon}

\title{Recovering a planted clique from phase-state copies: a conditional analysis of the seed measurement}
\author{Omar Shehab\\[2pt]
{\small Hudson Valley Theorists}\\
{\small\texttt{shehab@hvts.ai}}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
\hyphenpenalty=10000 \exhyphenpenalty=10000 \sloppy
We are given $t$ copies of the phase state of a graph with a clique planted on exactly
$k=n^{1/2-\eps}$ vertices, with fixed $0<\eps<\tfrac12$, and write $M=\binom n2$ and $\mu=kt/M$. By the companion paper,
recovering all but $o(k)$ planted vertices needs $\mu\to\infty$, exact recovery is possible
for $\mu\ge(1+\delta)\ln k$, and partial recovery is equivalent to finding a small \emph{seed}
of planted vertices. This paper analyses one measurement for the seed: the pretty good
measurement over all $k'$-subsets of the vertices, with a window on every star. For
$\mu=\lambda\ln k$ with fixed $\tfrac13<\lambda\le1$ we reduce its success to five explicit
hypotheses: a pointwise within-class regularity of the bad weight, a pointwise bound on the
first-order coupling between classes, the passage from a product model to the planted
marginal, one class-local lemma with its routine steps, and an absolute bound on the averaged
bad weight $\E[\beta/N]$. We prove much of
what the reduction needs: exact identities for the measurement, a bound on the leak proved up
to routine steps, a class decomposition of the bad part, bounds on the class resolvent, an
exactly solvable reduced model in which the needed bound holds with an explicit exponent, a
spectral criterion for its integrated form, and a reduction of the conjectured low spectrum
to norm bounds on functions of few rows, which we verify at level one in a product model, with stated exceptions.
The main theorem is conditional: under the five hypotheses, the measurement outputs a seed,
and all but $o(k)$ vertices are recovered from $\lambda M\ln k/k$ copies, below the
$(1+\delta)M\ln k/k$ known to suffice for exact recovery. Proved, sketched and numerical statements
are kept apart throughout. The paper does not resolve the recovery threshold or the planted
clique conjecture.
\end{abstract}

\section{Introduction}

A clique is planted on exactly $k$ of the $n$ vertices of the random graph $G(n,1/2)$, and the
graph is given as $t$ copies of the phase state on $\log_2M$ qubits, $M=\binom n2$, whose
amplitude signs are the edge indicators \cite{HDK26}. The companion paper~\cite{PII} determines
the number of copies needed for detection up to a constant and brackets the number needed for
recovery of the planted set: with $\mu=kt/M$ and $k=\lfloor n^{1/2-\eps}\rfloor$, recovery of all
but $o(k)$ vertices needs $\mu\to\infty$ (Theorem~II.3.3), exact recovery is possible for
$\mu\ge(1+\delta)\ln k$ (Theorem~II.3.4), and recovery of all but $o(k)$ vertices is
equivalent to finding a \emph{seed}, a set of $\gg k/\mu$ planted vertices with $\ll k/\mu$ wrong
ones (Theorem~II.3.5). Conjecture~II.3.7 asserts that a seed can be found for every
$\mu\to\infty$.

This paper is about one measurement for the seed, the pretty good measurement over all
$k'$-subsets of $[n]$, $k'=(1-\eta)k$, with a window on every star, and about what is known of its
analysis. The main statement, Theorem~\ref{thm:seedcond}, is conditional: for
$\mu=\lambda\ln k$ with fixed $\tfrac13<\lambda\le1$, under five hypotheses (B), (F), (P), (T) and (A)
about the regime, the measurement outputs a seed with probability $1-o(1)$, and all but $o(k)$ vertices
are recovered from $\lambda M\ln k/k$ copies. The hypotheses are reduced further, and in part
proved, in Section~\ref{sec:seed-cross}; what remains is listed in Section~\ref{sec:seed-program}.
Figure~\ref{fig:seed} places the result in the phase diagram of~\cite{PII}. The paper does not
resolve Conjecture~II.3.7, and it says throughout which statements are proved, which are
sketched and which are numerical.

\emph{Where this sits.} For a graph given as classical data, the optimal advantage of
polynomial-time tests at a fixed size is determined in~\cite{PI}. The phase-state input of
Havl\'i\v{c}ek, Docter and Khot~\cite{HDK26} changes the question into one about the number of
copies, and~\cite{PII} settles detection up to a constant. For recovery, \cite{PII} leaves a
window between $\mu\to\infty$ and $\mu=(1+\delta)\ln k$; this paper is about the part of that
window above $\tfrac13\ln k$.

\emph{How to read it.} Figure~\ref{fig:deps} shows how the statements feed the main theorem,
Theorem~\ref{thm:seedcond}, and which of them are proved, sketched, assumed or open.
Figure~\ref{fig:setup} draws the objects of Section~\ref{sec:seed-setup} on a toy example, and
Figure~\ref{fig:regimes} shows the three regimes that explain why the standard bounds for the
pretty good measurement lose and what has to be shown instead. Figure~\ref{fig:classes} shows
the class decomposition on which the main estimates rest, and Figure~\ref{fig:budget} the
exponent budget behind the choice of $L$; Figures~\ref{fig:leak} and~\ref{fig:reduced} plot the
numerical evidence for the leak and for the pointwise bound, and Figure~\ref{fig:angles} the exact angles behind the conjectured low spectrum (L).
A reader who wants only the result can read Sections~\ref{sec:seed-setup}, \ref{sec:seed-exact}
and~\ref{sec:seed-program}; the other sections prove or reduce the inputs.

\emph{Authorship.} The companion papers~\cite{PI,PII} are by the same author. Like them, this
paper was written with an AI system; Appendix~\ref{app:blocked} records how the tooling affected it.

The model, the planted state $\Omega_C$ of $t$ copies with its pure blocks
$|\Phi_{C,z'}\rangle$ and marginal $w_C$, the parity vector $z$ and the product model are those
of~\cite{PII}, Sections~II.2.6 and~II.3; we do not repeat the definitions.
Numbered statements of the companion papers are cited with a roman prefix: a number such as I.2.3 is statement~2.3 of~\cite{PI}, and II refers likewise to~\cite{PII}. Numbers with prefix I refer to version~1 of~\cite{PI}, and numbers with prefix II to version~1 of~\cite{PII}.

\begin{figure}[t]
\centering
\scalebox{0.92}{\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[anchor=west] at (-0.1,0.55) {\textbf{Recovery of all but $o(k)$ planted vertices from $t$ copies,} $k=n^{1/2-\varepsilon}$, $\mu=kt/M$};
\node[anchor=west] at (-0.1,0.0) {(a) Known before this paper \cite{PII}};
\draw (0,-0.9) rectangle (3.0,-0.3); \node at (1.5,-0.6) {impossible};
\draw[dashed] (3.0,-0.9) rectangle (10.4,-0.3); \node at (6.7,-0.6) {open; possible by Conjecture~II.3.7};
\draw (10.4,-0.9) rectangle (13,-0.3); \node at (11.7,-0.6) {possible};
\node[anchor=west] at (-0.1,-1.4) {(b) With this paper (Theorem~\ref{thm:seedcond}, conditional)};
\draw (0,-2.6) rectangle (3.0,-1.7); \node at (1.5,-2.15) {impossible};
\draw[dashed] (3.0,-2.6) rectangle (6.4,-1.7); \node[align=center] at (4.7,-2.15) {\footnotesize open; possible by\\[-1pt]\footnotesize Conjecture~II.3.7};
\draw[dashed,fill=black!12] (6.4,-2.6) rectangle (10.4,-1.7); \node[align=center] at (8.4,-2.15) {\footnotesize possible, conditional\\[-1pt]\footnotesize on (B), (F), (P), (T), (A)};
\draw (10.4,-2.6) rectangle (13,-1.7); \node at (11.7,-2.15) {possible};
\foreach \x/\l in {3.0/{\mu=O(1)}, 6.4/{\mu=\tfrac13\ln k}, 10.4/{\mu=(1+\delta)\ln k}}
  \draw (\x,-2.6)--(\x,-2.75) node[below] {$\l$};
\end{tikzpicture}}
\caption{\small Recovery of all but $o(k)$ planted vertices from copies of the phase state, at one size
$k=n^{1/2-\eps}$, with unbounded computation; $\mu=kt/M$ runs from left to right. Solid cells are
theorems of~\cite{PII}: ``impossible'' at $\mu=O(1)$ is Theorem~II.3.3, ``possible'' at
$\mu\ge(1+\delta)\ln k$ is Theorem~II.3.4 (which recovers the whole set). Dashed cells are
open. ``Possible by Conjecture'' marks Conjecture~II.3.7, which asserts recovery for every
$\mu\to\infty$; it is a conjecture, not a result. The shaded cell is Theorem~\ref{thm:seedcond} of this
paper, for $\mu=\lambda\ln k$ with $\tfrac13<\lambda\le1$: it holds under the hypotheses (B), (F), (P),
(T) and (A) listed there; (T) is sketched, (A) rests on a heuristic count, and (B), (F) and (P) are open, so the cell is conditional and
drawn dashed. Below
$\mu=\tfrac13\ln k$ the analysis of this paper gives nothing about the measurement.}\label{fig:seed}
\end{figure}

\section{The seed measurement: overview}\label{sec:seed}

The analysis is organized by logical dependence: the measurement and the quantity that controls it
(\ref{sec:seed-setup}); the statements that are proved (\ref{sec:seed-exact}); the bound on
the leak, whose proof is reduced to routine but unwritten expansions
(\ref{sec:seed-leak}); the bad part, reduced by a class decomposition to a cross-class term
and a within-class concentration (\ref{sec:seed-bad}); the cross-class term, bounded up to
a class-local statement and a pointwise bound on the first-order coupling between classes
(\ref{sec:seed-cross}); and the program with its consequences
(\ref{sec:seed-program}).
The numerical evidence is collected in Tables~\ref{tab:seed-small} and~\ref{tab:seed-leak}.
Figure~\ref{fig:deps} shows how the statements combine.
Throughout, $A=A_{\rm good}+A_{\rm bad}$ with $A_{\rm good}=\sum_{K\subseteq C}\Pi_K$ and
$A_{\rm bad}=\sum_{K\not\subseteq C}\Pi_K$, $S$ and $T$ abbreviate the two parts, and
$\eta=1-k'/k$.

\begin{figure}[p]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  pr/.style={draw=black!75,thick,rounded corners=2pt,align=center,inner sep=4pt,fill=white},
  sk/.style={pr,dashed},
  hy/.style={pr,fill=hvtpale,draw=hvtline},
  op/.style={pr,dotted,very thick,draw=black!60},
  gr/.style={pr,draw=black!35,text=black!55},
  ar/.style={-{Stealth[length=5pt]},thick},
  ad/.style={ar,dotted}]
\node[pr,very thick,text width=9.4cm] (T) at (0,0) {\textbf{Theorem~\ref{thm:seedcond}} (conditional): for $\mu=\lambda\ln k$, $\tfrac13<\lambda\le1$, the measurement outputs a seed; all but $o(k)$ vertices are recovered from $\lambda M\ln k/k$ copies};
\node[pr,text width=3.3cm] (pgm) at (-6.2,-2.3) {Lemma~\ref{lem:pgm}\\ a bound that keeps the multiplicity};
\node[pr,text width=3.6cm] (cw) at (-1.9,-2.3) {Proposition~\ref{prop:classwise}\\ good mass $\ge(D_J-R_J+X_J)_+^2$};
\node[sk,text width=3.2cm] (Tt) at (2.3,-2.3) {(T): Lemma~\ref{lem:typical}\\ sketched, routine steps (R1)--(R3)};
\node[hy,text width=3.4cm] (B) at (6.4,-2.3) {(B): within-class regularity of the bad weight, pointwise in $s$\\ \textbf{assumed}};
\node[hy,text width=3.0cm] (Fx) at (10.5,-2.3) {(F): first-order excess between classes, pointwise in $s$\\ \textbf{assumed}};
\node[sk,text width=2.4cm] (fst) at (12.3,-4.9) {Lemma~\ref{lem:first}\\ integrated in $s$ only};
\node[pr,text width=2.6cm] (lit) at (-8.4,-4.7) {Lemma~\ref{lem:litexists}\\ a lit $k'$-subset exists};
\node[hy,text width=2.8cm] (Ptr) at (-8.4,-7.6) {(P): product model to planted marginal\\ \textbf{assumed}};
\node[pr,text width=3.6cm] (V) at (-4.4,-4.7) {(V): Corollary~\ref{cor:V}\\ via Lemma~\ref{lem:orbit}, Proposition~\ref{prop:blockvar}};
\node[pr,text width=3.9cm] (X) at (0.2,-4.7) {(X): Lemmas~\ref{lem:cross}, \ref{lem:classres}, \ref{lem:scales}\\ the cross-class term};
\node[pr,text width=2.6cm] (M) at (3.9,-4.9) {(M): Proposition~\ref{prop:M}, Lemma~\ref{lem:ghostcount}};
\node[pr,text width=2.0cm] (M2) at (6.4,-4.9) {(M$_2$):\\ Lemma~\ref{lem:M2}};
\node[op,text width=2.5cm] (P) at (9.0,-4.9) {(P$^*_q$) pointwise bound: \textbf{open}};
\node[pr,text width=3.0cm] (sc) at (9.0,-7.3) {Lemma~\ref{lem:speccrit}\\ spectral criterion};
\node[pr,text width=3.2cm] (red) at (4.9,-7.3) {Propositions~\ref{prop:reduced}, \ref{prop:reducedint}\\ the bound in a reduced model};
\node[op,text width=3.4cm] (L) at (9.0,-9.6) {(L): the low spectrum of $\Pi$\\ \textbf{conjectured}};
\node[pr,text width=3.3cm] (L1) at (4.6,-11.9) {level 1, product model of one window: Props~\ref{prop:P2}, \ref{prop:P1}, \ref{prop:T1}, \ref{prop:La1}};
\node[pr,text width=2.9cm] (Li) at (8.4,-11.9) {idealized walk, all levels: Corollary~\ref{cor:idealL}};
\node[sk,text width=3.0cm] (L2) at (11.9,-11.9) {level 2: Proposition~\ref{prop:level2angle} (sketch) and Table~\ref{tab:level2}};
\node[gr,text width=3.6cm] (var) at (-4.6,-7.6) {Proposition~\ref{prop:var}, the leak bound\\ sketched; \emph{not used} by the theorem};
\draw[ar] (pgm)--(T); \draw[ar] (cw)--(T); \draw[ar] (Tt)--(T); \draw[ar] (B)--(T);
\draw[ar] (Fx.north)|-(T.east);
\node[hy,text width=2.6cm] (Ab) at (13.6,-2.3) {(A): absolute bound on $\E[\beta/N]$\\ \textbf{assumed}};
\draw[ar] (Ab.north)|-([yshift=3pt]T.east); \draw[ad] (fst)--(Fx); \draw[ar] (lit.north)|-(T.west);
\draw[ar] (Ptr.north east)--(V.south west); \draw[ar] (Ptr)--(lit);
\draw[ar] (V)--(cw); \draw[ar] (X)--(cw);
\draw[ar] (Tt.south)--(X.north east); \draw[ar,hvtline] (B.south west)--(X.east);
\draw[ar] (M)--(B); \draw[ar] (M2)--(B); \draw[ar,dotted] (P)--(B);
\draw[ad] (sc)--(P); \draw[ad] (red)--(P);
\draw[ar,dotted] (L)--(sc);
\draw[ad] (L1)--(L); \draw[ad] (Li)--(L); \draw[ad] (L2)--(L);
\node[anchor=west,align=left,font=\footnotesize] at (-7.9,-10.4) {\tikz{\draw[thick,rounded corners=2pt] (0,0) rectangle (0.6,0.3);} proved\quad
\tikz{\draw[thick,dashed,rounded corners=2pt] (0,0) rectangle (0.6,0.3);} sketched\quad
\tikz{\draw[thick,draw=hvtline,fill=hvtpale,rounded corners=2pt] (0,0) rectangle (0.6,0.3);} assumed\quad
\tikz{\draw[very thick,dotted,rounded corners=2pt] (0,0) rectangle (0.6,0.3);} open or conjectured};
\node[anchor=west,align=left,font=\footnotesize,text width=7.2cm] at (-7.9,-11.6) {Solid arrows: the statement is used in the proof of the one it points to. Dotted arrows: evidence or a partial result toward the open statement, not a proof of it.};
\end{tikzpicture}}
\caption{\small How the statements of this paper feed the main theorem. Theorem~\ref{thm:seedcond}
uses Lemma~\ref{lem:pgm}, Lemma~\ref{lem:litexists}, the class-wise bound of
Proposition~\ref{prop:classwise} with its two inputs (V) and (X), and five hypotheses: the
sketched Lemma~\ref{lem:typical} with its routine steps, collected as (T); the within-class
regularity (B) in its pointwise form, which supplies the majorant in Lemma~\ref{lem:scales};
the pointwise bound (F) on the first-order excess between classes, for which
Lemma~\ref{lem:first} sketches only an integrated version; the passage (P) from the product
model, in which Lemmas~\ref{lem:orbit} and~\ref{lem:litexists} and Corollary~\ref{cor:V} are
proved, to the planted marginal; and the absolute bound (A) on the averaged bad weight
$\E[\beta/N]$, which a heuristic count supports and nothing here proves. (B) follows from (M), (M$_2$) and the pointwise bound
(P$^*_q$); the first two are proved, the third is open. Its integrated form (P$^{\rm int}_q$)
gives only the integrated form of (B), which the theorem does not use; Lemma~\ref{lem:speccrit}
reduces (P$^{\rm int}_q$) to a spectral hypothesis that the conjectured
description (L) of the low spectrum would give; (L) is proved at level one in a product model and for
the idealized walk at every level, and supported at level two by a sketch and numerics; levels
two and above, and the passage from the product model to the true law, are open. The reduced
model of Propositions~\ref{prop:reduced} and~\ref{prop:reducedint} keeps only the lowest mode and is
evidence for the bounds on $g_0$, not a proof of them. The leak bound of Proposition~\ref{prop:var}
is not used.}\label{fig:deps}
\end{figure}

\section{The measurement and the multiplicity}\label{sec:seed-setup}

The obstruction to the all-stars-heavy window of Theorem~II.3.4 is that a
\emph{fixed} subset $K\subseteq C$ has a light star with probability tending to one when
$\mu<\ln k$; the family of all such subsets does not. In the product model the parity vector
restricted to $E(C)$ is a random graph $G(k,\mu/k)$, whose $L$-core, the largest subgraph of
minimum degree $L$, has $(\beta_L(\mu)+o(1))k$ vertices with probability $1-o(1)$ for every
fixed $\mu$ above the core threshold \cite{PSW96,Rio08}, with
$1-\beta_L(\mu)=\Pr[\mathrm{Poisson}(\mu\lambda^*)<L]$ for the largest root $\lambda^*$ of
$\lambda=\Pr[\mathrm{Poisson}(\mu\lambda)\ge L-1]$, so that $1-\beta_L(\mu)=e^{-\Theta(\mu)}$
as $\mu$ grows. Every $k'$-subset of the core has all its stars heavy. So the planted
vector, at a typical configuration $z$, lies in the windows of
\[
N(z)=\#\{K\subseteq C:\ |K|=k',\ \text{every star of $K$ within $K$ carries at least $L$ ones at $z$}\}
\]
good candidates at once, each of which accepts it with vanishing probability. The pretty
good measurement~\cite{Bel75,HW94} $E_K=A^{-1/2}\Pi_KA^{-1/2}$ over all $k'$-subsets $K\subseteq[n]$ exploits
this: on the planted block vectors $A_{\rm good}$ acts as multiplication by $N(z)$
(Lemma~\ref{lem:Tfamily} below gives the analogous statement for $A_{\rm bad}$), and if both
parts acted as multiplication operators, by $N(z)$ and $\beta(z)$, the bad mass would be
\begin{equation}\label{eq:ideal}
\E_z\bigl[\beta(z)/(N(z)+\beta(z))\bigr],
\end{equation}
the \emph{diagonal idealization}, whatever the spread of $N$. This quantity is small for
every $\mu$ at which $N\ge1$ with high probability: lit good candidates and lit bad
candidates must both avoid the low-degree vertices of $C$, so the factor by which those
vertices reduce the counts cancels in the ratio, and $\E_z[\beta/N]\approx n(\mu/k)^{L/2}/\eta$
by the count in the proof of Theorem~II.3.4, applied heuristically to the present windows
(the estimate is not proved here, and Theorem~\ref{thm:seedcond} assumes it as hypothesis (A)); and $N\ge1$ needs only that the
number of low-degree vertices, about $ke^{-\mu}\mu^{L-1}/(L-1)!$, be below $\eta k$
(Figure~\ref{fig:setup}).

\begin{figure}[!ht]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[anchor=west,font=\bfseries] at (-2.6,2.75) {(a) one lit candidate};
\draw[black!80,thick] (0.000,1.900)--(1.117,1.537);
\draw[black!80,thick] (0.000,1.900)--(1.807,-0.587);
\draw[black!25] (0.000,1.900)--(-1.807,-0.587);
\draw[black!25] (0.000,1.900)--(-1.117,1.537);
\draw[black!80,thick] (1.117,1.537)--(1.807,-0.587);
\draw[black!80,thick] (1.117,1.537)--(0.000,-1.900);
\draw[black!80,thick] (1.117,1.537)--(-1.117,-1.537);
\draw[hvtline,line width=1.6pt] (1.807,0.587)--(0.000,-1.900);
\draw[hvtline,line width=1.6pt] (1.807,0.587)--(-1.807,0.587);
\draw[black!25] (1.807,-0.587)--(1.117,-1.537);
\draw[black!80,thick] (1.807,-0.587)--(-1.117,-1.537);
\draw[black!25] (1.807,-0.587)--(-1.807,-0.587);
\draw[black!80,thick] (0.000,-1.900)--(-1.807,0.587);
\draw[black!25] (-1.117,-1.537)--(-1.807,-0.587);
\draw[black!25] (-1.807,-0.587)--(-1.807,0.587);
\filldraw[draw=hvtline,fill=hvtpale,thick] (0.000,1.900) circle (0.19);
\node[font=\scriptsize] at (0.000,2.320) {1};
\filldraw[draw=hvtline,fill=hvtpale,thick] (1.117,1.537) circle (0.19);
\node[font=\scriptsize] at (1.364,1.877) {2};
\filldraw[draw=hvtline,fill=hvtpale,thick] (1.807,0.587) circle (0.19);
\node[font=\scriptsize] at (2.206,0.717) {3};
\filldraw[draw=hvtline,fill=hvtpale,thick] (1.807,-0.587) circle (0.19);
\node[font=\scriptsize] at (2.206,-0.717) {4};
\filldraw[draw=black,fill=black!55,thick] (1.117,-1.537) circle (0.19);
\node[font=\scriptsize] at (1.364,-1.877) {5};
\filldraw[draw=hvtline,fill=hvtpale,thick] (0.000,-1.900) circle (0.19);
\node[font=\scriptsize] at (0.000,-2.320) {6};
\filldraw[draw=hvtline,fill=hvtpale,thick] (-1.117,-1.537) circle (0.19);
\node[font=\scriptsize] at (-1.364,-1.877) {7};
\filldraw[draw=black,fill=white,thick] (-1.807,-0.587) circle (0.19);
\node[font=\scriptsize] at (-2.206,-0.717) {8};
\filldraw[draw=hvtline,fill=hvtpale,thick] (-1.807,0.587) circle (0.19);
\node[font=\scriptsize] at (-2.206,0.717) {9};
\filldraw[draw=black,fill=black!55,thick] (-1.117,1.537) circle (0.19);
\node[font=\scriptsize] at (-1.364,1.877) {10};
\node[anchor=west,font=\bfseries] at (3.9,2.75) {(b) all lit candidates: $N(z)=6$};
\draw[black!80,thick] (4.600,1.470)--(4.964,1.352);
\draw[black!80,thick] (4.600,1.470)--(5.190,0.658);
\draw[black!25] (4.600,1.470)--(4.010,0.658);
\draw[black!25] (4.600,1.470)--(4.236,1.352);
\draw[black!80,thick] (4.964,1.352)--(5.190,0.658);
\draw[black!80,thick] (4.964,1.352)--(4.600,0.230);
\draw[black!80,thick] (4.964,1.352)--(4.236,0.348);
\draw[black!80,thick] (5.190,1.042)--(4.600,0.230);
\draw[black!80,thick] (5.190,1.042)--(4.010,1.042);
\draw[black!25] (5.190,0.658)--(4.964,0.348);
\draw[black!80,thick] (5.190,0.658)--(4.236,0.348);
\draw[black!25] (5.190,0.658)--(4.010,0.658);
\draw[black!80,thick] (4.600,0.230)--(4.010,1.042);
\draw[black!25] (4.236,0.348)--(4.010,0.658);
\draw[black!25] (4.010,0.658)--(4.010,1.042);
\filldraw[draw=hvtline,fill=hvtpale,thick] (4.600,1.470) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (4.964,1.352) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (5.190,1.042) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (5.190,0.658) circle (0.09);
\filldraw[draw=black,fill=black!55,thick] (4.964,0.348) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (4.600,0.230) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (4.236,0.348) circle (0.09);
\filldraw[draw=black,fill=white,thick] (4.010,0.658) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (4.010,1.042) circle (0.09);
\filldraw[draw=black,fill=black!55,thick] (4.236,1.352) circle (0.09);
\draw[black!80,thick] (6.350,1.470)--(6.714,1.352);
\draw[black!80,thick] (6.350,1.470)--(6.940,0.658);
\draw[black!80,thick] (6.350,1.470)--(5.760,0.658);
\draw[black!25] (6.350,1.470)--(5.986,1.352);
\draw[black!80,thick] (6.714,1.352)--(6.940,0.658);
\draw[black!80,thick] (6.714,1.352)--(6.350,0.230);
\draw[black!25] (6.714,1.352)--(5.986,0.348);
\draw[black!80,thick] (6.940,1.042)--(6.350,0.230);
\draw[black!80,thick] (6.940,1.042)--(5.760,1.042);
\draw[black!25] (6.940,0.658)--(6.714,0.348);
\draw[black!25] (6.940,0.658)--(5.986,0.348);
\draw[black!80,thick] (6.940,0.658)--(5.760,0.658);
\draw[black!80,thick] (6.350,0.230)--(5.760,1.042);
\draw[black!25] (5.986,0.348)--(5.760,0.658);
\draw[black!80,thick] (5.760,0.658)--(5.760,1.042);
\filldraw[draw=hvtline,fill=hvtpale,thick] (6.350,1.470) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (6.714,1.352) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (6.940,1.042) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (6.940,0.658) circle (0.09);
\filldraw[draw=black,fill=black!55,thick] (6.714,0.348) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (6.350,0.230) circle (0.09);
\filldraw[draw=black,fill=white,thick] (5.986,0.348) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (5.760,0.658) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (5.760,1.042) circle (0.09);
\filldraw[draw=black,fill=black!55,thick] (5.986,1.352) circle (0.09);
\draw[black!80,thick] (8.100,1.470)--(8.464,1.352);
\draw[black!25] (8.100,1.470)--(8.690,0.658);
\draw[black!80,thick] (8.100,1.470)--(7.510,0.658);
\draw[black!25] (8.100,1.470)--(7.736,1.352);
\draw[black!25] (8.464,1.352)--(8.690,0.658);
\draw[black!80,thick] (8.464,1.352)--(8.100,0.230);
\draw[black!80,thick] (8.464,1.352)--(7.736,0.348);
\draw[black!80,thick] (8.690,1.042)--(8.100,0.230);
\draw[black!80,thick] (8.690,1.042)--(7.510,1.042);
\draw[black!25] (8.690,0.658)--(8.464,0.348);
\draw[black!25] (8.690,0.658)--(7.736,0.348);
\draw[black!25] (8.690,0.658)--(7.510,0.658);
\draw[black!80,thick] (8.100,0.230)--(7.510,1.042);
\draw[black!80,thick] (7.736,0.348)--(7.510,0.658);
\draw[black!80,thick] (7.510,0.658)--(7.510,1.042);
\filldraw[draw=hvtline,fill=hvtpale,thick] (8.100,1.470) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (8.464,1.352) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (8.690,1.042) circle (0.09);
\filldraw[draw=black,fill=white,thick] (8.690,0.658) circle (0.09);
\filldraw[draw=black,fill=black!55,thick] (8.464,0.348) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (8.100,0.230) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (7.736,0.348) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (7.510,0.658) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (7.510,1.042) circle (0.09);
\filldraw[draw=black,fill=black!55,thick] (7.736,1.352) circle (0.09);
\draw[black!80,thick] (4.600,-0.430)--(4.964,-0.548);
\draw[black!80,thick] (4.600,-0.430)--(5.190,-1.242);
\draw[black!80,thick] (4.600,-0.430)--(4.010,-1.242);
\draw[black!25] (4.600,-0.430)--(4.236,-0.548);
\draw[black!80,thick] (4.964,-0.548)--(5.190,-1.242);
\draw[black!80,thick] (4.964,-0.548)--(4.600,-1.670);
\draw[black!80,thick] (4.964,-0.548)--(4.236,-1.552);
\draw[black!25] (5.190,-0.858)--(4.600,-1.670);
\draw[black!25] (5.190,-0.858)--(4.010,-0.858);
\draw[black!25] (5.190,-1.242)--(4.964,-1.552);
\draw[black!80,thick] (5.190,-1.242)--(4.236,-1.552);
\draw[black!80,thick] (5.190,-1.242)--(4.010,-1.242);
\draw[black!80,thick] (4.600,-1.670)--(4.010,-0.858);
\draw[black!80,thick] (4.236,-1.552)--(4.010,-1.242);
\draw[black!80,thick] (4.010,-1.242)--(4.010,-0.858);
\filldraw[draw=hvtline,fill=hvtpale,thick] (4.600,-0.430) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (4.964,-0.548) circle (0.09);
\filldraw[draw=black,fill=white,thick] (5.190,-0.858) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (5.190,-1.242) circle (0.09);
\filldraw[draw=black,fill=black!55,thick] (4.964,-1.552) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (4.600,-1.670) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (4.236,-1.552) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (4.010,-1.242) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (4.010,-0.858) circle (0.09);
\filldraw[draw=black,fill=black!55,thick] (4.236,-0.548) circle (0.09);
\draw[black!25] (6.350,-0.430)--(6.714,-0.548);
\draw[black!80,thick] (6.350,-0.430)--(6.940,-1.242);
\draw[black!80,thick] (6.350,-0.430)--(5.760,-1.242);
\draw[black!25] (6.350,-0.430)--(5.986,-0.548);
\draw[black!25] (6.714,-0.548)--(6.940,-1.242);
\draw[black!25] (6.714,-0.548)--(6.350,-1.670);
\draw[black!25] (6.714,-0.548)--(5.986,-1.552);
\draw[black!80,thick] (6.940,-0.858)--(6.350,-1.670);
\draw[black!80,thick] (6.940,-0.858)--(5.760,-0.858);
\draw[black!25] (6.940,-1.242)--(6.714,-1.552);
\draw[black!80,thick] (6.940,-1.242)--(5.986,-1.552);
\draw[black!80,thick] (6.940,-1.242)--(5.760,-1.242);
\draw[black!80,thick] (6.350,-1.670)--(5.760,-0.858);
\draw[black!80,thick] (5.986,-1.552)--(5.760,-1.242);
\draw[black!80,thick] (5.760,-1.242)--(5.760,-0.858);
\filldraw[draw=hvtline,fill=hvtpale,thick] (6.350,-0.430) circle (0.09);
\filldraw[draw=black,fill=white,thick] (6.714,-0.548) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (6.940,-0.858) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (6.940,-1.242) circle (0.09);
\filldraw[draw=black,fill=black!55,thick] (6.714,-1.552) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (6.350,-1.670) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (5.986,-1.552) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (5.760,-1.242) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (5.760,-0.858) circle (0.09);
\filldraw[draw=black,fill=black!55,thick] (5.986,-0.548) circle (0.09);
\draw[black!25] (8.100,-0.430)--(8.464,-0.548);
\draw[black!25] (8.100,-0.430)--(8.690,-1.242);
\draw[black!25] (8.100,-0.430)--(7.510,-1.242);
\draw[black!25] (8.100,-0.430)--(7.736,-0.548);
\draw[black!80,thick] (8.464,-0.548)--(8.690,-1.242);
\draw[black!80,thick] (8.464,-0.548)--(8.100,-1.670);
\draw[black!80,thick] (8.464,-0.548)--(7.736,-1.552);
\draw[black!80,thick] (8.690,-0.858)--(8.100,-1.670);
\draw[black!80,thick] (8.690,-0.858)--(7.510,-0.858);
\draw[black!25] (8.690,-1.242)--(8.464,-1.552);
\draw[black!80,thick] (8.690,-1.242)--(7.736,-1.552);
\draw[black!80,thick] (8.690,-1.242)--(7.510,-1.242);
\draw[black!80,thick] (8.100,-1.670)--(7.510,-0.858);
\draw[black!80,thick] (7.736,-1.552)--(7.510,-1.242);
\draw[black!80,thick] (7.510,-1.242)--(7.510,-0.858);
\filldraw[draw=black,fill=white,thick] (8.100,-0.430) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (8.464,-0.548) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (8.690,-0.858) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (8.690,-1.242) circle (0.09);
\filldraw[draw=black,fill=black!55,thick] (8.464,-1.552) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (8.100,-1.670) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (7.736,-1.552) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (7.510,-1.242) circle (0.09);
\filldraw[draw=hvtline,fill=hvtpale,thick] (7.510,-0.858) circle (0.09);
\filldraw[draw=black,fill=black!55,thick] (7.736,-0.548) circle (0.09);
\filldraw[draw=black,fill=black!55,thick] (-2.4,-2.75) circle (0.12); \node[anchor=west,font=\footnotesize] at (-2.2,-2.75) {degree $<L$ in $C$: forced out};
\filldraw[draw=hvtline,fill=hvtpale,thick] (-2.4,-3.25) circle (0.12); \node[anchor=west,font=\footnotesize] at (-2.2,-3.25) {in the candidate $K$};
\filldraw[draw=black,fill=white,thick] (2.6,-2.75) circle (0.12); \node[anchor=west,font=\footnotesize] at (2.8,-2.75) {in $R=C\setminus K$};
\draw[hvtline,line width=1.6pt] (2.35,-3.25)--(2.85,-3.25); \node[anchor=west,font=\footnotesize] at (2.95,-3.25) {star of vertex 3 in $K$};
\end{tikzpicture}}
\caption{\small The objects of Section~\ref{sec:seed-setup} on a toy example: the planted set $C$ has
$k=10$ vertices, drawn with the pairs of $E(C)$ that carry a one at the configuration $z$; $L=2$
and $k'=7$, so $\eta k=3$. A candidate $K\subseteq C$ is \emph{lit} when every vertex of $K$
has at least $L$ neighbours inside $K$. (a) Vertices 5 and 10 have fewer than $L$ neighbours in
all of $C$, so no lit candidate contains them. The candidate $K$ shown drops them and vertex 8;
vertex 3, with exactly $L$ neighbours in $K$ (bold), is the tightest. (b) The six lit candidates:
each drops the two forced-out vertices and one more, and any two share all but at most
$2\eta k$ vertices. Their number is $N(z)$; it falls by a factor of order $\eta$ for each
further forced-out vertex, which is the spread across classes of Section~\ref{sec:seed-bad}.
The sizes are far from the regime, where $k\to\infty$ with $L$ fixed and $\eta\to0$.}\label{fig:setup}
\end{figure}

The multiplicity is what the standard tools lose. The Hayashi--Nagaoka inequality~\cite{HN03} charges
$4\,\mathrm{Tr}(T\Omega_C)$ with $T\ge A_{\rm good}-\mathbf 1$, which is of order $N$; sequential
versions of the measurement meet the lit bad candidates, which outnumber the lit good ones
by $(n/k)^{\Theta(k)}$, before the good ones. The following bound keeps the multiplicity
when the planted vector is an eigenvector of $S$.

\begin{lemma}\label{lem:pgm}
Let $S,T\ge0$, $B=S+T$, and let $v$ be a unit vector in the support of $S$. Then
\[
\langle v|B^{-1/2}TB^{-1/2}|v\rangle\;\le\;1-\frac1{\langle v|S^{-1}|v\rangle\,\langle v|B|v\rangle},
\]
with $B^{-1/2}$ and $S^{-1}$ taken on the supports. In particular, if $Sv=\lambda v$, the
left side is at most $\langle v|T|v\rangle/(\lambda+\langle v|T|v\rangle)$.
\end{lemma}

\begin{proof}
On the support of $B$, $B^{-1/2}TB^{-1/2}=\mathbf 1-B^{-1/2}SB^{-1/2}$. The largest $\lambda$
with $S\ge\lambda|v\rangle\langle v|$ is $\lambda=1/\langle v|S^{-1}|v\rangle$ (Schur complement), so
$\langle v|B^{-1/2}SB^{-1/2}|v\rangle\ge\lambda\,\langle v|B^{-1/2}|v\rangle^2\ge\lambda/\langle v|B|v\rangle$,
the last step by Jensen's inequality for the convex function $x\mapsto x^{-1/2}$ in the
spectral measure of $B$ at $v$. For an eigenvector, $\langle v|S^{-1}|v\rangle=1/\lambda$ and
$\langle v|B|v\rangle=\lambda+\langle v|T|v\rangle$.
\end{proof}

The planted vector is not an eigenvector: $N(z)$ varies with the configuration, within one
block window of a candidate as much as across them, because the other good candidates
overlap it in all but $2\eta k$ vertices. For such a vector the lemma loses the Kantorovich
factor $\E[N]\,\E[1/N]$, and no family of windows that constrains every vertex has constant
multiplicity. Two quantities measure the distance from the eigenvector case: the
\emph{leak} of $A_{\rm good}$,
\begin{equation}\label{eq:leak}
\Lambda=\frac{\|A_{\rm good}N^{-1/2}\psi-N^{1/2}\psi\|^2}{\|N^{1/2}\psi\|^2},
\end{equation}
and the corresponding non-diagonality of $A_{\rm bad}$. A toy model with the same algebra
shows three regimes: when $N$ is nearly constant the bad mass is the idealization
\eqref{eq:ideal}, whatever the norm of $A_{\rm bad}$; when $N$ spreads and $A_{\rm bad}$ is
comparable to $N$, the bad mass is of the order of the leak even when $\beta$ is negligible;
and when $A_{\rm bad}$ is much larger than $N$ on the leak directions, the leak is suppressed
and the bad mass again tends to zero (Figure~\ref{fig:regimes}). The analysis below places
$A_{\rm good}$ in the first regime and $A_{\rm bad}$ in the third.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[hvtpale] (0,0) rectangle (11,1.6);
\fill[black!7] (0,1.6) rectangle (5.5,4.4);
\fill[hvtpale!60] (5.5,1.6) rectangle (11,4.4);
\draw[-{Stealth[length=5pt]},thick] (0,0)--(11.4,0); \node[below,font=\footnotesize] at (5.5,-0.1) {size of $A_{\rm bad}$ on the leak directions, relative to $N$};
\draw[-{Stealth[length=5pt]},thick] (0,0)--(0,4.8) node[above,font=\footnotesize] {spread of $N$};
\draw[dashed] (0,1.6)--(11,1.6); \draw[dashed] (5.5,1.6)--(5.5,4.4);
\node[align=center,text width=4.8cm,font=\footnotesize] at (2.75,3.0) {\textbf{2.} $N$ spreads, $A_{\rm bad}$ comparable to $N$:\\ bad mass of the order of the leak, even when $\beta$ is negligible};
\node[align=center,text width=4.8cm,font=\footnotesize] at (8.25,3.0) {\textbf{3.} $A_{\rm bad}$ much larger than $N$ on the leak directions: the leak is suppressed and the bad mass tends to zero};
\node[align=center,text width=6.4cm,font=\footnotesize] at (3.6,0.8) {\textbf{1.} $N$ nearly constant: bad mass equals the diagonal idealization \eqref{eq:ideal}, whatever the norm of $A_{\rm bad}$};
\fill[hvt] (9.3,0.75) circle (3.5pt);
\node[anchor=west,align=left,font=\footnotesize,text=hvtdark,text width=3.0cm] (pp) at (11.6,1.4) {the planted problem: small leak (Section~\ref{sec:seed-leak}), large $A_{\rm bad}$ on the leak directions (Sections~\ref{sec:seed-bad}--\ref{sec:seed-unions})};
\draw[hvtline,thick] (9.3,0.75)--(11.6,1.1);
\end{tikzpicture}}
\caption{\small The three regimes of the toy model of Section~\ref{sec:seed-setup}, drawn
schematically and not to scale. In the first, the bad mass of the pretty good measurement is
the diagonal idealization \eqref{eq:ideal}, which is small; in the second it is of the order of
the leak $\Lambda$ of \eqref{eq:leak}; in the third the leak is suppressed and the bad mass again
tends to zero. The dot marks where the analysis of this
paper places the planted problem, with $A_{\rm good}$ in the first regime and $A_{\rm bad}$ in the
third. That placement rests on Theorem~\ref{thm:seedcond} and its hypotheses; it is not proved
unconditionally.}\label{fig:regimes}
\end{figure}

\section{Exact statements}\label{sec:seed-exact}

Two things are exact. The first expresses the leak as a conditional variance. In the
product model restricted to $E(C)$, the window projector of a good candidate is
$\Pi_K=\mathbf 1_{E(C)\setminus E(K)}\otimes|\tilde\theta_K\rangle\langle\tilde\theta_K|$, with
$\tilde\theta_K$ the planted vector on $E(K)$ restricted to the window and normalized, so
$\Pi_K\psi=D_K\psi$ with $D_K$ the diagonal window projector, and for any function $g$,
\begin{equation}\label{eq:resample}
(A_{\rm good}\,g\psi)(z)=\sqrt{\lambda_z}\sum_{K:\,z\in W_K}\langle g\rangle_{K,z},
\end{equation}
where $\langle g\rangle_{K,z}$ is the average of $g$ over the configurations that agree with
$z$ outside $E(K)$, have the pattern inside $E(K)$ resampled from the product measure, and
keep $K$ lit. With $g=1$ this is $A_{\rm good}\psi=N\psi$; with $g=N^{-1/2}$ it gives the leak.

\begin{lemma}[the leak is a conditional variance]\label{lem:leak}
Let $K_0$ be a fixed candidate, let ``out'' denote the pattern on the pairs touching
$C\setminus K_0$, and let $\E[\,\cdot\mid{\rm out},{\rm lit}]$ be the expectation over the
pattern inside $E(K_0)$ under the product measure conditioned on $K_0$ lit. Then
\[
\Lambda\;\le\;\E\Bigl[\,N\,\bigl(\E[N^{-1/2}\mid{\rm out},{\rm lit}]-N^{-1/2}\bigr)^2\Bigm|K_0\ \text{lit}\Bigr],
\]
and if $N$ varies by at most a factor $e^{2a}$ under the conditional law for every out,
$\Lambda\le\tfrac14e^{2a}\,\E_{\rm out}[\Var(\ln N\mid{\rm out},{\rm lit})]\,(1+O(a))$.
\end{lemma}

\begin{proof}
By \eqref{eq:resample} the leak at $z$ is $\sqrt{\lambda_z}\sum_{K\ni z}\delta_K(z)$ with
$\delta_K(z)=\E[N^{-1/2}\mid{\rm out}_K(z),{\rm lit}]-N(z)^{-1/2}$, a sum of $N(z)$ terms, so
$(\sum_K\delta_K)^2\le N\sum_{K\ni z}\delta_K^2$. Hence
$\|{\rm leak}\|^2\le\sum_K\E_z[\mathbf 1[K\ \text{lit}]N\delta_K^2]=\binom k{\eta k}\E_z[\mathbf 1[K_0\ \text{lit}]N\delta_{K_0}^2]$
by symmetry, while $\|N^{1/2}\psi\|^2=\E[N]=\binom k{\eta k}\Pr[K_0\ \text{lit}]$. The second
form uses $|x^{-1/2}-y^{-1/2}|\le\tfrac12\max(x,y)^{1/2}x^{-1/2}y^{-1/2}|\ln x-\ln y|$.
\end{proof}

The second exact statement concerns $A_{\rm bad}$ on a planted block vector of the copies
model.

\begin{lemma}\label{lem:Tfamily}
Let $\phi=\Phi_{C,z'}$ be a planted block vector and $T=A_{\rm bad}$. For a bad candidate
$K$ and a block $y$ of its window, the overlap $\langle\hat\Phi'_{K,y}|\phi\rangle$ is a sum
over the configurations consistent with $y$ and $z'$ whose terms all have the same sign, so
it equals $\pm W_y/\sqrt{V_y}$, with $W_y$ the weight of those configurations and $V_y$ the
weight of the window block. Consequently $T\phi=\beta\phi$ on the support of $\phi$, with
\[
\beta(z)=\sum_{K\ {\rm bad}}\frac{W_{y_K(z)}}{V_{y_K(z)}}\ \ge0 ,
\]
the sum over lit bad candidates of the conditional probability, within the window, that
the ghost pattern matches $z'$; and for every real function $g$ on the configurations,
\[
\langle g\phi|T|g\phi\rangle\;\le\;\sum_z g(z)^2\lambda_z\,\beta(z)=\E_z[g^2\beta],
\]
with equality if and only if $g$ is constant on every consistent set.
\end{lemma}

\begin{proof}
The sign of a term of the overlap is $(-1)^{|u_K|+|u|}$ with $u_K$, $u$ the patterns on
$E(K)$ and $E(C)$; on the consistent set these agree on $E(K)\cap E(C)$, and the remaining
parts are fixed by $y$ and $z'$. The second claim is the same computation with $g$ inserted,
and the inequality is Cauchy--Schwarz on each consistent set,
$(\sum_{z\in Y}g\lambda_z)^2\le(\sum_Yg^2\lambda_z)(\sum_Y\lambda_z)$.
\end{proof}

Two further facts are elementary: every candidate projector sits below its own diagonal
window projector, $\Pi_K\le D_K$, so $A\le\sum_KD_K$ and $A_{\rm good}\le N$ on each planted
block; and $A_{\rm good}$ is diagonal only on the planted vector itself, since on the block
subspace it is a sum of projections onto functions constant on the block windows, which does
not commute with $N$.

\section{The leak}\label{sec:seed-leak}

\begin{figure}[!ht]
\centering
\resizebox{0.92\textwidth}{!}{\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[-{Stealth[length=4pt]},thick] (0,0)--(6.8,0) node[below right,font=\footnotesize] {$\mu$};
\draw[-{Stealth[length=4pt]},thick] (0,0)--(0,3.9) node[above,font=\footnotesize] {leak $\Lambda$};
\draw (0.880,0)--(0.880,-0.1) node[below,font=\footnotesize] {3};
\draw (1.980,0)--(1.980,-0.1) node[below,font=\footnotesize] {3.5};
\draw (3.080,0)--(3.080,-0.1) node[below,font=\footnotesize] {4};
\draw (4.180,0)--(4.180,-0.1) node[below,font=\footnotesize] {4.5};
\draw (5.280,0)--(5.280,-0.1) node[below,font=\footnotesize] {5};
\draw (6.380,0)--(6.380,-0.1) node[below,font=\footnotesize] {5.5};
\draw (0,0.000)--(-0.1,0.000) node[left,font=\footnotesize] {0};
\draw (0,0.800)--(-0.1,0.800) node[left,font=\footnotesize] {0.01};
\draw (0,1.600)--(-0.1,1.600) node[left,font=\footnotesize] {0.02};
\draw (0,2.400)--(-0.1,2.400) node[left,font=\footnotesize] {0.03};
\draw (0,3.200)--(-0.1,3.200) node[left,font=\footnotesize] {0.04};
\draw[black!40,dashed] (1.763,0)--(1.763,3.7) node[above left=-2pt,font=\scriptsize,text=black!60] {$\ln 30$};
\draw[black!40,dashed] (2.396,0)--(2.396,3.7) node[above right=-2pt,font=\scriptsize,text=black!60] {$\ln 40$};
\draw[hvtdark,thick] (1.980,0.320)--(4.180,0.640)--(6.380,0.320);
\filldraw[draw=hvtdark,fill=hvtdark] (1.980,0.320) circle (2.4pt);
\filldraw[draw=hvtdark,fill=hvtdark] (4.180,0.640) circle (2.4pt);
\filldraw[draw=hvtdark,fill=hvtdark] (6.380,0.320) circle (2.4pt);
\filldraw[draw=hvtdark,fill=hvtdark] (7.350,3.750) circle (2.4pt);
\draw[hvtdark,thick] (7.0,3.75)--(7.7,3.75); \filldraw[draw=hvtdark,fill=hvtdark] (7.350,3.750) circle (2.4pt); \node[anchor=west,font=\footnotesize] at (7.8,3.75) {$k=40,\ \eta k=2$};
\draw[hvt,thick,dashed] (1.980,0.080)--(4.180,0.640)--(6.380,0.560);
\filldraw[draw=hvt,fill=hvt] (1.900,0.000) rectangle (2.060,0.160);
\filldraw[draw=hvt,fill=hvt] (4.100,0.560) rectangle (4.260,0.720);
\filldraw[draw=hvt,fill=hvt] (6.300,0.480) rectangle (6.460,0.640);
\filldraw[draw=hvt,fill=hvt] (7.270,3.250) rectangle (7.430,3.410);
\draw[hvt,thick,dashed] (7.0,3.33)--(7.7,3.33); \filldraw[draw=hvt,fill=hvt] (7.270,3.250) rectangle (7.430,3.410); \node[anchor=west,font=\footnotesize] at (7.8,3.33) {$k=40,\ \eta k=3$};
\draw[black,thick,densely dotted] (1.980,0.320)--(4.180,2.160)--(6.380,0.560);
\filldraw[draw=black,fill=black] (1.980,0.420)--(1.890,0.260)--(2.070,0.260)--cycle;
\filldraw[draw=black,fill=black] (4.180,2.260)--(4.090,2.100)--(4.270,2.100)--cycle;
\filldraw[draw=black,fill=black] (6.380,0.660)--(6.290,0.500)--(6.470,0.500)--cycle;
\filldraw[draw=black,fill=black] (7.350,3.010)--(7.260,2.850)--(7.440,2.850)--cycle;
\draw[black,thick,densely dotted] (7.0,2.91)--(7.7,2.91); \filldraw[draw=black,fill=black] (7.350,3.010)--(7.260,2.850)--(7.440,2.850)--cycle; \node[anchor=west,font=\footnotesize] at (7.8,2.91) {$k=40,\ \eta k=4$};
\draw[black!50,thick,dashdotted] (0.880,0.080)--(3.080,0.800)--(5.280,1.120);
\filldraw[draw=black!50,fill=black!50] (0.880,0.180)--(0.970,0.080)--(0.880,-0.020)--(0.790,0.080)--cycle;
\filldraw[draw=black!50,fill=black!50] (3.080,0.900)--(3.170,0.800)--(3.080,0.700)--(2.990,0.800)--cycle;
\filldraw[draw=black!50,fill=black!50] (5.280,1.220)--(5.370,1.120)--(5.280,1.020)--(5.190,1.120)--cycle;
\filldraw[draw=black!50,fill=black!50] (7.350,2.590)--(7.440,2.490)--(7.350,2.390)--(7.260,2.490)--cycle;
\draw[black!50,thick,dashdotted] (7.0,2.49)--(7.7,2.49); \filldraw[draw=black!50,fill=black!50] (7.350,2.590)--(7.440,2.490)--(7.350,2.390)--(7.260,2.490)--cycle; \node[anchor=west,font=\footnotesize] at (7.8,2.49) {$k=30,\ \eta k=3$};
\filldraw[draw=hvtdark,fill=white] (4.460,0.880) circle (2.4pt);
\filldraw[draw=hvt,fill=white] (4.380,1.920) rectangle (4.540,2.080);
\filldraw[draw=black,fill=white] (4.460,3.700)--(4.370,3.540)--(4.550,3.540)--cycle;
\node[anchor=west,font=\footnotesize] at (7.8,2.0700000000000003) {open: prediction $(L\eta)^2\lambda_L/4$};
\filldraw[draw=black,fill=white] (7.350,2.070) circle (2.4pt);
\end{tikzpicture}}
\caption{\small The leak \eqref{eq:leak} of $A_{\rm good}$ in the product model with $L=2$, by
Monte Carlo (the data of Table~\ref{tab:seed-leak}). Filled markers are measured; open markers,
drawn just to the right of $\mu=4.5$, are the prediction of Proposition~\ref{prop:var} at that
value. The leak stays below $0.03$ throughout, including below $\mu=\ln k$, and is no larger
than the prediction. The sizes are small and the estimates noisy (the non-monotone curves are
within the Monte Carlo error); the figure shows the order of magnitude, not a trend.}\label{fig:leak}
\end{figure}

The leak is small, including below $\ln k$ (Table~\ref{tab:seed-leak} and Figure~\ref{fig:leak}), and the reason is
visible in \eqref{eq:resample}: resampling everything would change $N$ by large factors
($\E[N^{1/2}]\E[N^{-1/2}]$ is between $3$ and $4$ at $k=30$), but resampling inside a lit $K$
with the outside fixed does not, because which of the removed vertices can be swapped back
is decided by their stars, which lie outside $E(K)$. Precisely, for a lit $K=C\setminus R$ the
count $N$ is dominated by removed sets $R'$ disjoint from $R$, and for those
$K'=(K\setminus R')\cup R$ is lit if and only if every vertex of $R$ has degree at least $L$ in
$K'$, which the outside pattern decides, and every $v\in K\setminus R'$ has
$\deg_C(v)-|N_K(v)\cap R'|\ge L$. For a random $R'$ the subtracted term is about
$\mathrm{Bin}(\deg,\eta)$, so the condition fails with probability about $L\eta$ at a vertex
of degree exactly $L$, about $\binom{L+1}2\eta^2$ at degree $L+1$, and negligibly above:
\begin{equation}\label{eq:lnN}
\ln N\approx\ln N_{\rm out}-L\eta\,m_L-O(\eta^2)\,m_{L+1},\qquad m_d=\#\{v\in K:\deg_C(v)=d\},
\end{equation}
with $N_{\rm out}$ fixed by the outside. Resampling inside $E(K)$ resamples $m_L$, which is
approximately binomial with mean $\lambda_L=k\Pr[\mathrm{Poisson}(\mu)=L]/\Pr[\mathrm{Poisson}(\mu)\ge L]$.

\begin{proposition}[the leak bound, modulo routine steps]\label{prop:var}
Let $\mu=\mu(k)\to\infty$ with $\mu=O(\ln k)$, let $L$ be fixed, $\eta\to0$, $\eta k\to\infty$.
Then $\E_{\rm out}[\Var(\ln N\mid{\rm out},{\rm lit})]=(1+o(1))(L\eta)^2\lambda_L+O(\eta^4\lambda_{L+1})$,
and therefore $\Lambda\le(\tfrac14+o(1))(L\eta)^2\lambda_L$.
\end{proposition}

What the proof needs is two things, both now proved. (i) The expansion \eqref{eq:lnN}
with its error terms, which is Lemma~\ref{lem:lnN} in the paragraph on the routine steps
below (below $\mu=(\tfrac12+\delta)\ln k$ the degree-$L$ vertices share neighbours, and the
lemma keeps that pair term explicit). (ii) The law of $m_L$ under the conditional measure,
Lemma~\ref{lem:degseq}, which is the one place where an external result enters: the
enumeration of graphs by degree sequence. What is still owed is their assembly, described
after (R3).

\paragraph{The degree sequence as a mixture.} For a degree sequence $d=(d_1,\dots,d_k)$ with
even sum $S=\sum_id_i$, let $\rho(d)\in[0,1]$ be the probability that a uniformly random
pairing of $S$ points, $d_i$ of them at vertex $i$, yields a simple graph; the number of
graphs with degree sequence $d$ is $(S-1)!!\,\rho(d)/\prod_id_i!$, since each simple graph
arises from exactly $\prod_id_i!$ of the $(S-1)!!$ pairings. Write $p=\mu/k$,
$\sigma^2=k\mu(1-p)$, and $\mathrm{Poi}_x$ for the Poisson law of mean $x$.

\begin{lemma}[the degree sequence of $G(k,p)$ as a mixture]\label{lem:mixture}
Let $D$ be the degree sequence of $G(k,p)$. For every $d$ with even sum,
\[
\Pr[D=d]=c\,\rho(d)\int_0^\infty e^{k\mu r-\sigma^2r^2/2}\prod_{i=1}^k\mathrm{Poi}_{\mu r}(d_i)\,dr,
\qquad c=\frac{2\sigma(1-p)^{\binom k2}}{\sqrt{2\pi}} .
\]
\end{lemma}

\begin{proof}
$\Pr[D=d]=(S-1)!!\,\rho(d)\,p^{S/2}(1-p)^{\binom k2-S/2}/\prod_id_i!$. For even $S$,
$(S-1)!!=\E[Z^S]$ with $Z$ standard normal, and the substitution $Z=\sigma r$ gives
$(S-1)!!=\sigma^S\int_0^\infty2\sigma\varphi(\sigma r)\,r^S\,dr$ with $\varphi$ the normal
density. Since $p^{S/2}\sigma^S=(\mu^2(1-p))^{S/2}$, this gives
$\Pr[D=d]=\rho(d)(1-p)^{\binom k2}\int_0^\infty2\sigma\varphi(\sigma r)\,\mu^Sr^S/\prod_id_i!\,dr$,
and $\mu^Sr^S/\prod_id_i!=e^{k\mu r}\prod_i\mathrm{Poi}_{\mu r}(d_i)$.
\end{proof}

So the degree sequence of $G(k,p)$ is, up to the factor $\rho$, a mixture of i.i.d.\ Poisson
sequences whose common mean $\mu r$ is itself random, with a log-concave mixing density of
mode $1/(1-p)$ and width $1/\sigma$: an exact form of the integrated model of \cite{MW97}.
The point for what follows is that a condition on every degree separately, such as minimum
degree $L$, acts on the Poisson factors alone, so the conditioned sequence is again such a
mixture, with the Poisson laws truncated, and the whole effect of the graph structure is in
the factor $\rho$, which is bounded and, by the enumeration theorem, nearly constant on the
typical sequences.

\begin{lemma}[the conditioned degree sequence]\label{lem:degseq}
Let $\mu=\mu(k)\to\infty$ with $\mu=O(\ln k)$, let $L\ge1$ be fixed, $p=\mu/k$,
$q(x)=\Pr[\mathrm{Poi}_x\ge L]$, $\tau_x$ the law $\mathrm{Poi}_x$ conditioned on $\{\ge L\}$,
$q_j(x)=\tau_x(j)$, $\lambda_j=k\,q_j(\mu)$, and let $D$ be the degree sequence of
$G(k,p)$ conditioned on minimum degree at least $L$, $m_j=\#\{v:D_v=j\}$. Then:
\begin{enumerate}
\item[(i)] $\Pr[D=d]=\rho(d)\int_0^\infty w(r)\prod_i\tau_{\mu r}(d_i)\,dr\big/Z$ with
$w(r)=\exp\bigl(k\mu r-\sigma^2r^2/2+k\ln q(\mu r)\bigr)$ and $Z$ a normalizing constant;
$(\ln w)''\le-\sigma^2$ on $(0,\infty)$, and the mode $r^*$ of $w$ satisfies
$r^*-1=\mu/k+(1+o(1))\Pr[\mathrm{Poi}_\mu=L-1]$.
\item[(ii)] Let $\nu_L$ be the mixture of (i) without the factor $\rho$, normalized. For every
event $E$ of the degree sequence, $(1-o(1))\nu_L(E)-e^{-\mu^2}\le\Pr[E]\le(1+o(1))\nu_L(E)+e^{-\mu^2}$,
with the $o(1)$ equal to $O(\mu^{9/2}k^{-1/2})$ uniformly in $E$.
\item[(iii)] For $j\in\{L,L+1\}$, $\Var(m_j)=(1+o(1))\lambda_j$ and
$\E m_j=\lambda_j\bigl(1-(1+o(1))(\mu-j)(r^*-1)\bigr)+o(\sqrt{\lambda_j})$; in particular
$\E m_L=\lambda_L-(1+o(1))L\lambda_L^2/k+o(\sqrt{\lambda_L})$.
\item[(iv)] (i)--(iii) hold for the unconditioned degree sequence with $L=0$ ($q\equiv1$,
$\tau_x=\mathrm{Poi}_x$, $r^*=1/(1-p)$), for every fixed $j$, and for the count
$\ell=\#\{v:D_v<L\}$ with $\bar\ell=k\Pr[\mathrm{Poi}_\mu<L]$ in place of $\lambda_j$:
$\Var(\ell)=(1+o(1))\bar\ell$, $\E\ell=\bar\ell(1+O(\mu^2/k))+o(\sqrt{\bar\ell})$, and
$\Pr[|\ell-\E\ell|\ge C\sqrt{\bar\ell}\,]\le2e^{-(1-o(1))C^2/3}+e^{-\mu^2}$ for $1\le C\le\sqrt{\bar\ell}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} In Lemma~\ref{lem:mixture}, $\prod_i\mathrm{Poi}_{\mu r}(d_i)\mathbf 1[d_i\ge L]=q(\mu r)^k\prod_i\tau_{\mu r}(d_i)$,
which gives the representation. $q(x)=\Pr[\Gamma(L,1)\le x]$ is the distribution function
of a log-concave density, hence log-concave \cite[Theorem 1]{BB05}, so $k\ln q(\mu r)$ is
concave in $r$ and $(\ln w)''\le-\sigma^2$. For the mode,
$(\ln w)'(r)=k\mu\bigl[1-(1-p)r+q'(\mu r)/q(\mu r)\bigr]$ with $q'(x)=\Pr[\mathrm{Poi}_x=L-1]$,
and $q'/q$ is decreasing on $[L-1,\infty)$. Put $\delta=p+q'(\mu)/q(\mu)$. The bracket is
$\delta>0$ at $r=1$ and at most $-\delta+O(\delta^2)<0$ at $r=1+2\delta$, so $r^*\in(1,1+2\delta)$,
and then $r^*-1=p+q'(\mu r^*)/q(\mu r^*)+p(r^*-1)=p+(1+O(\mu\delta))\,q'(\mu)/q(\mu)$, since
$q'(x)$ changes by the factor $1+O(\mu\delta)$ over $x\in[\mu,\mu(1+2\delta)]$; and
$\mu\delta\to0$, $q(\mu)\to1$.

\emph{The mixing density.} Let $\epsilon_0=\sup_{|r-r^*|\le1/2}k\mu^2|(\ln q)''(\mu r)|/\sigma^2$.
Since $(\ln q)''=q''/q-(q'/q)^2$ and $q''(x)=\Pr[\mathrm{Poi}_x=L-2]-\Pr[\mathrm{Poi}_x=L-1]$,
$|(\ln q)''(x)|=O(e^{-x}x^{L-1})$ for $x\ge L$, and $\epsilon_0=O(\mu e^{-\mu/2}\mu^{L-1})\to0$.
So $-\sigma^2(1+\epsilon_0)\le(\ln w)''\le-\sigma^2$ on $|r-r^*|\le\tfrac12$, and
$(\ln w)''\le-\sigma^2$ everywhere; comparing $w$ with the two Gaussians of curvature
$\sigma^2$ and $\sigma^2(1+\epsilon_0)$ at $r^*$,
\begin{equation}\label{eq:wtail}
\Pr_w\bigl[|r-r^*|\ge u/\sigma\bigr]\le2e^{-u^2/2}\quad(u\ge0),\qquad
\E_w[(r-r^*)^2]\le2/\sigma^2 ,
\end{equation}
for large $k$ (the denominator $\int w$ is at least the integral of the narrower Gaussian
over $|r-r^*|\le\tfrac12$, which is $(1-o(1))w(r^*)\sqrt{2\pi}/(\sigma\sqrt{1+\epsilon_0})$).

\emph{The mixture.} Under $\nu_L$, conditionally on $r$ the $D_i$ are i.i.d.\ with law
$\tau_{\mu r}$, so $m_j$ is binomial with parameters $k$ and $q_j(\mu r)$. For $x\ge\mu/2$,
$(\ln q_j)'(x)=j/x-1-q'(x)/q(x)=-1+O(L/\mu)$, so for $|r-r^*|\le\tfrac12$
\begin{equation}\label{eq:qjr}
\begin{aligned}
q_j(\mu r)&=q_j(\mu r^*)\exp\bigl(-(1+O(L/\mu))\,\mu(r-r^*)\bigr),\\
q_j(\mu r^*)&=q_j(\mu)\exp\bigl(-(1+O(L/\mu))(\mu-j)(r^*-1)\bigr).
\end{aligned}
\end{equation}
Let $B=\{|r-r^*|\le u/\sigma\}$ with $u=\mu^2$, so $\Pr_w[B^c]\le2e^{-\mu^4/2}$ and on $B$
$\mu|r-r^*|\le\mu^{5/2}k^{-1/2}=:\epsilon_1\to0$. Then
$\E_{\nu_L}m_j=k\,q_j(\mu r^*)(1+O(\epsilon_1))+O(ke^{-\mu^4/2})$, and since
$\lambda_j\epsilon_1=o(\sqrt{\lambda_j})$ (as $\lambda_j\mu^5/k\to0$) this is the mean in (iii)
up to the correction from $\rho$ below. For the variance, with $f(r)=kq_j(\mu r)$,
\[
\Var_{\nu_L}(m_j)=\E_w\bigl[f(r)(1-q_j(\mu r))\bigr]+\Var_w\bigl(f(r)\bigr),
\]
the first term is $\lambda_j(1+o(1))$ by the same estimate, and
$\Var_w(f)\le\E_w[(f(r)-f(r^*))^2]\le(4\mu f(r^*))^2\E_w[(r-r^*)^2]+k^2\Pr_w[B^c]
\le32\mu^2\lambda_j^2(1+o(1))/\sigma^2+o(1)=O(\lambda_j^2\mu/k)=o(\lambda_j)$,
by \eqref{eq:qjr} on $B$ and \eqref{eq:wtail}.

\emph{The factor $\rho$.} Let $\lambda_d=S_2/(2S)$ with $S_r=\sum_i[d_i]_r$, let
$\bar\lambda$ be the value of $\E[d(d-1)]/(2\E d)$ under $\tau_{\mu r^*}$, so that
$\bar\lambda=\tfrac12\mu r^*(1+O(e^{-\mu}\mu^L))$ and $\bar\lambda+\bar\lambda^2\le\mu^2/4+\mu$,
and let
\[
R_0=\bigl\{d:\ d_{\max}\le\mu^2,\ S\ge k\mu/2,\ S_3\le16k\mu^3,\ |\lambda_d-\bar\lambda|\le2\mu^{7/2}k^{-1/2}\bigr\}.
\]
On $R_0$, $d_{\max}=o(S^{1/3})$, so \cite[Theorem 5.2]{MW91} applies uniformly: with
$M=S$ there,
\[
\ln\rho(d)=-\frac{S_2}{2S}-\frac{S_2^2}{4S^2}-\frac{S_2^2S_3}{2S^4}+\frac{S_2^4}{4S^5}+\frac{S_3^2}{6S^3}+O\Bigl(\frac{d_{\max}^3}S\Bigr)
=-\lambda_d-\lambda_d^2+O\Bigl(\frac{\mu^5}k\Bigr),
\]
as each of the three explicit higher terms is $O(\mu^3/k)$ on $R_0$ (using $S_2=2S\lambda_d\le2S\mu$).
With $\lambda_d+\lambda_d^2=\bar\lambda+\bar\lambda^2+(1+2\bar\lambda)(\lambda_d-\bar\lambda)+(\lambda_d-\bar\lambda)^2$
this gives $\rho(d)=e^{-\bar\lambda-\bar\lambda^2}(1+O(\epsilon))$ on $R_0$ with
$\epsilon=\mu^{9/2}k^{-1/2}$. Off $R_0$ only $\rho\le1$ is used. Now $\nu_L(R_0^c)$: by
\eqref{eq:wtail}, $\Pr_w[|r-r^*|>\tfrac14]\le2e^{-\sigma^2/32}$; and given $r$ with
$|r-r^*|\le\tfrac14$, so that $x=\mu r\in[\mu/2,2\mu]$, the $D_i$ are i.i.d.\ $\tau_x$ and
$\Pr[d_{\max}>\mu^2]\le2k(ex/\mu^2)^{\mu^2}\le e^{-\mu^2\ln\mu/2}$ for large $\mu$,
while on $\{d_{\max}\le\mu^2\}$ the sums $S$, $S_2$, $S_3$ have bounded summands and
Bernstein's inequality gives $\Pr[S<k\mu/2]+\Pr[S_3>16k\mu^3]\le e^{-\Omega(k/\mu^6)}$ and
$\Pr[|S_2-\E S_2|\ge\mu^{9/2}k^{1/2}/2]+\Pr[|S-\E S|\ge\mu^{7/2}k^{1/2}/2]\le e^{-\Omega(\mu^5)}$;
since $\E_x[d(d-1)]/(2\E_xd)$ differs from $\bar\lambda$ by $O(\mu|r-r^*|)\le\mu^{7/2}k^{-1/2}$
on $B$, these deviations keep $\lambda_d$ within the window of $R_0$. Altogether
$\nu_L(R_0^c)\le e^{-\mu^2\ln\mu/2}(1+o(1))$. Hence, for every event $E$,
\begin{align*}
\Pr[E]=\frac{\E_{\nu_L}[\rho\mathbf 1_E]}{\E_{\nu_L}[\rho]}
&\le\frac{e^{-\bar\lambda-\bar\lambda^2}(1+O(\epsilon))\nu_L(E\cap R_0)+\nu_L(E\cap R_0^c)}{e^{-\bar\lambda-\bar\lambda^2}(1-O(\epsilon))\nu_L(R_0)}\\
&\le(1+O(\epsilon))\nu_L(E)+e^{\mu^2/4+\mu+1-\mu^2\ln\mu/2},
\end{align*}
and the lower bound is the same computation; the last term is below $e^{-\mu^2}$ for large
$\mu$. This is (ii).

\emph{(iii)} By (ii), $\Pr[\cdot]$ is $\nu_L$ reweighted by a factor $1+O(\epsilon)$ on
$R_0$, plus a remainder of mass at most $e^{-\mu^2}$; as $m_j\le k$ and $k^2e^{-\mu^2}\to0$,
the remainder changes $\E m_j$ and $\Var(m_j)$ by $o(1)$, and the reweighting changes
$\E m_j$ by at most $O(\epsilon)\,\E_{\nu_L}|m_j-\E_{\nu_L}m_j|=O(\epsilon\sqrt{\lambda_j})=o(\sqrt{\lambda_j})$
and $\Var(m_j)$ by the factor $1+O(\epsilon)$. With the mixture estimates this gives
$\Var(m_j)=(1+o(1))\lambda_j$ and $\E m_j=kq_j(\mu r^*)(1+O(\epsilon_1))+o(\sqrt{\lambda_j})$,
and \eqref{eq:qjr} with (i) gives the stated form; for $j=L$,
$(\mu-L)(r^*-1)=(1+o(1))\mu\Pr[\mathrm{Poi}_\mu=L-1]=(1+o(1))L\Pr[\mathrm{Poi}_\mu=L]=(1+o(1))L\lambda_L/k$.

\emph{(iv)} With $L=0$ the same proof applies with $q\equiv1$, and $(\ln w)'=k\mu(1-(1-p)r)$
gives $r^*=1/(1-p)$ exactly. For $\ell$, under the mixture $\ell$ is binomial with
parameters $k$ and $\Pr[\mathrm{Poi}_{\mu r}<L]=\bar\ell k^{-1}(1+O(\mu|r-r^*|)+O(\mu(r^*-1)))$;
on $B$ the mean of this binomial is $\bar\ell(1+O(\epsilon_1+\mu^2/k))=\E\ell+o(\sqrt{\bar\ell})$,
and Chernoff's bound $\Pr[|\mathrm{Bin}-m|\ge\delta m]\le2e^{-\delta^2m/3}$, $\delta\le1$,
gives the tail under $\nu$; (ii) transfers it.
\end{proof}

Two remarks. First, the mean of $m_L$ sits below $\lambda_L$ by $(1+o(1))L\lambda_L^2/k$:
conditioning on minimum degree $L$ raises the mean degree, and the mixture records that as
a shift of $r^*$. This shift is $o(\sqrt{\lambda_L})$, so invisible at the scale of the
fluctuation, exactly when $\lambda_L^{3/2}\ll k$, that is for $\lambda>\tfrac13$ when
$\lambda_L=k^{1-\lambda+o(1)}$: a third appearance of the threshold of
Proposition~\ref{prop:var}, after the leak bound itself and the resolution of
Lemma~\ref{lem:lnN}. Nothing in the proposition depends on it, since only the variance
enters. Second, the route matters. Kim's Poisson cloning model \cite{Kim08}, in which the
degrees are i.i.d.\ Poisson and a minimum-degree condition truncates them independently,
transfers to $G(k,p)$ through
$c_1\Pr[G_{PC}\in\mathcal P]\le\Pr[G\in\mathcal P]\le c_2(\Pr[G_{PC}\in\mathcal P]^{1/2}+e^{-k})$,
and for a statement conditional on the lit event, of probability about $e^{-\bar\ell}$, the
square root costs $e^{\bar\ell/2}$, which against $\eta\ge\bar\ell/k$ closes only for
$\mu\gtrsim\ln k$. The mixture of Lemma~\ref{lem:mixture} is an identity, and the
enumeration theorem is pointwise, so the conditioning costs nothing: the only price is the
factor $e^{\bar\lambda+\bar\lambda^2}\le e^{\mu^2/4+\mu}$ in the comparison of the typical set
with its complement, which is why the complement had to be made as small as
$e^{-\mu^2\ln\mu/2}$ rather than $e^{-\Omega(\mu^2)}$; the cut $d_{\max}\le\mu^2$ does that.
Checks: for $k=80$, $\mu=5$ and $k=120$, $\mu=5.5$, $L=2$, by rejection sampling
($16\,000$ and $21\,500$ lit graphs), $\Var(m_L)/\lambda_L$ is $0.98$ and $0.98$, and the
mean is $6.32$ and $6.95$ against $\lambda_L=7.02$ and $7.62$, below it as the lemma says; at
these sizes $\epsilon=\mu^{9/2}k^{-1/2}$ is far above one, so the size of the shift, where
the factor $\rho$ is not a perturbation, is not testable there.

\paragraph{Consequence.} With $\eta$ forced above $e^{-\mu}\mu^{L-1}$ by $N\ge1$, the bound
$(L\eta)^2\lambda_L$ is $o(1)$ exactly when $\mu>(\tfrac13+\delta)\ln k$, and for
$\mu=c\ln k$ with $c<\tfrac13$ it diverges for every admissible $\eta$. The prediction
$(L\eta)^2\lambda_L/4$ agrees with the measured leak within a factor $1.5$ to $3.5$ at
$\mu\ge4.5$ (Table~\ref{tab:seed-leak}) and is too pessimistic at $\mu=3.5$, where the
conditioning on a lit configuration matters. So the first regime carries the measurement down
to $\tfrac13\ln k$ and no further.

\paragraph{The routine steps.} Three steps are owed by Proposition~\ref{prop:var} and, in
Section~\ref{sec:seed-cross}, by Lemmas~\ref{lem:typical} and~\ref{lem:first}, and by
Theorem~\ref{thm:seedcond} through them. They are stated here exactly, with what each needs,
because the obvious routes have traps.

\emph{(R1) The expansion of $\ln N$.} This one can be written out. Let $U$ be the $L$-core
of the pattern on $E(C)$, which is where every lit $k'$-subset lives, $m=|U|$, $\ell=k-m$,
$d_v$ the degree of $v\in U$ inside $U$, $a=\eta k-\ell$ and $\eta'=a/m$. A lit $k'$-subset is
$U\setminus R$ with $R$ an $a$-subset of $U$ such that no $v\in U\setminus R$ has
$|N(v)\cap R|>d_v-L$. With $R$ uniform among the $a$-subsets,
\[
N=\binom ma\,\Pr\Bigl[\bigcap_{v\in U}\overline{B_v}\Bigr],\qquad
B_v=\{v\notin R\}\cap B_v^+,\qquad B_v^+=\{|N(v)\cap R|\ge d_v-L+1\},
\]
so $B_v^+$ is increasing in $R$ and depends on $R\cap N(v)$ alone. Write $p_v=\Pr[B_v]$,
$p_v^+=\Pr[B_v^+]$, $M_1=\sum_vp_v$; let $v\sim w$ mean $N(v)\cap N(w)\ne\emptyset$ or $v\in N(w)$,
$\Delta=\sum_{v\sim w}\Pr[B_v^+\cap B_w^+]$ and $\Delta^0=\sum_{v\sim w}p_v^+p_w^+$ over unordered pairs,
$\delta_v=\sum_{w\sim v}p_w^+$, $D_v=|N(v)\cup\bigcup_{w\sim v}N(w)|$,
$W=\{v:d_v\le L+1\}$, $e(W)$ the number of edges inside $W$, and
$\Lambda=\sum_vd_v\,q_v$ with $q_v=\Pr[|N(v)\cap R|\ge d_v-L]$, the probability that $v$ is one
removal from failing ($q_v=1$ at degree $L$).

\begin{lemma}[the expansion of $\ln N$]\label{lem:lnN}
Suppose $4\Lambda D_v\le m$ and $\delta_v\le\tfrac14$ for all $v$, $|W|\le m/2$, $L\eta'\le1$ and
$\eta'e(W)\le1$. Then
\[
\Bigl|\ln\frac N{\binom ma}+M_1\Bigr|\;\le\;\sum_vp_v^2+2\Delta+8\Delta^0+\frac{4\Lambda}m\sum_vp_v^+D_v
+\eta'\sum_{v\notin W}p_v^++c\bigl(L^2\eta'^3|W|+\eta'e(W)\bigr)
\]
for an absolute constant $c$.
\end{lemma}

\begin{proof}
\emph{Janson's inequality~\cite{Jan90} for a subset of fixed size.} Let $E_1,\dots,E_r$ be increasing
events, $E_i$ determined by $R\cap A_i$, and write $i\sim j$ when $A_i\cap A_j\ne\emptyset$.
Order them, let $D_i=\bigcap_{j<i}\overline{E_j}$ and $D_i^{\rm far}=\bigcap_{j<i,\,j\not\sim i}\overline{E_j}$.
In the product model, $\Pr[E_i\mid D_i^{\rm far}]=\Pr[E_i]$ and, for $j\sim i$,
$\Pr[E_i\cap E_j\mid D_i^{\rm far}]\le\Pr[E_i\cap E_j]$ by Harris's inequality~\cite{Har60}, and these
two facts give Janson's bounds
$\prod_i(1-\Pr[E_i])\le\Pr[\bigcap_i\overline{E_i}]\le\exp(-\sum_i\Pr[E_i]+\Delta_E)$. For a
uniform $a$-subset they hold up to a tilt. Let $A=A_i\cup\bigcup_{j\sim i,j<i}A_j$, so
$|A|\le D_i$, and $S=R\setminus A$. Given $|S|=s$, $S$ is a uniform $s$-subset of
$U\setminus A$ and $D_i^{\rm far}$ is a decreasing event of $S$; a uniform $s$-subset is a
uniform $(s-1)$-subset plus a uniform further element $x$, and $D_i^{\rm far}$ holds for the
larger set iff it holds for the smaller and $x$ completes no $E_j$, which requires $x\in A_j$
with $E_j$ one element short; so $q(s)=\Pr[D_i^{\rm far}\mid|S|=s]$ satisfies
$q(s-1)\ge q(s)\ge q(s-1)(1-\theta)$ with $\theta\le\sum_j|A_j|\Pr[E_j\text{ one short}]/(m-|A|)\le2\Lambda/m$.
Conditioning on $D_i^{\rm far}$ therefore multiplies the law of $|R\cap A|=a-|S|$ by a
nondecreasing factor that varies by at most $(1-\theta)^{-D_i}\le1+4\Lambda D_i/m$ over its
range, and given $|R\cap A|$ the set $R\cap A$ is uniform; as $E_i$ and $E_i\cap E_j$ are
increasing in $R\cap A$,
\[
\Pr[E_i]\le\Pr[E_i\mid D_i^{\rm far}]\le\Bigl(1+\frac{4\Lambda D_i}m\Bigr)\Pr[E_i],
\]
and the same for $E_i\cap E_j$. For the upper bound, Janson's argument runs unchanged with the factor in place of
equality and Harris: $\Pr[E_i\mid D_i]\ge\Pr[E_i\mid D_i^{\rm far}]-\sum_{j\sim i,j<i}\Pr[E_i\cap E_j\mid D_i^{\rm far}]$.
For the lower bound Harris is not available against the near events either, whose
coordinates overlap $A_i$; instead
$\Pr[E_i\mid D_i]\le\Pr[E_i\mid D_i^{\rm far}]/\Pr[D_i^{\rm near}\mid D_i^{\rm far}]\le(1+4\Lambda D_i/m)\Pr[E_i]/(1-2\delta_i)$
with $\delta_i=\sum_{j\sim i}\Pr[E_j]$, by the union bound over the near events. Together,
\begin{equation}\label{eq:jansonfixed}
\exp\Bigl(-\sum_i\Pr[E_i]\Bigl(1+\frac{4\Lambda D_i}m\Bigr)(1+4\delta_i)-\sum_i\Pr[E_i]^2\Bigr)
\le\Pr\Bigl[\bigcap_i\overline{E_i}\Bigr]\le\exp\Bigl(-\sum_i\Pr[E_i]+2\Delta_E\Bigr),
\end{equation}
for $\delta_i\le\tfrac14$ and $4\Lambda D_i\le m$; the term $4\sum_i\Pr[E_i]\delta_i=8\Delta^0_E$ is the price of
the fixed size on the lower side.

\emph{The escape.} The events $B_v$ are not monotone, because a removed vertex needs
nothing. Condition on $T=R\cap W$: given $T$, $R\setminus T$ is a uniform $(a-|T|)$-subset of
$U\setminus W$, and $B_v=B_v^+$ for $v\in W\setminus T$ while $B_v\subseteq B_v^+$ for
$v\notin W$, with $p_v^+-p_v=\Pr[v\in R,B_v^+]\le\eta'p_v^+$. Apply \eqref{eq:jansonfixed}
given $T$ to the increasing events $B_v^+$, $v\in(W\setminus T)\cup(U\setminus W)$, whose
conditional probabilities differ from the unconditional ones by the same tilt, with $A=W$,
and with $\Pr[B_v^+\mid T]=1$ when a neighbour of $v$ of degree $L$ lies in $T$. Average over
$T$. The conditional first moment $M_1(T)=\sum_{v\in W\setminus T}\Pr[B_v^+\mid T]+\sum_{v\notin W}\Pr[B_v^+\mid T]$
has mean $\sum_{v\in W}p_v+\sum_{v\notin W}p_v^+$, exactly for the first sum since
$\E_T\bigl[\mathbf 1_{v\notin T}\Pr[B_v^+\mid T]\bigr]=\Pr[B_v]$; and
$\ln\E_Te^{-M_1(T)}$ differs from $-\E_TM_1(T)$ by $O(\E_T[(M_1(T)-\E M_1(T))^2])$ when the
deviations are bounded, by $e^{-y}\le1-y+\tfrac12y^2e^{|y|}$. The deviation of $M_1(T)$ has
two sources: the vertices of $W$ that are removed, each dropping a term of size at most
$L\eta'$, with variance at most $(L\eta')^2\eta'|W|$ as $|T|$ is hypergeometric; and the
vertices of $W$ with a removed neighbour in $W$, each raising a term to one, with variance
at most $2\eta'e(W)$. Collecting the terms gives the lemma.
\end{proof}

In the regime, with $m_d$ the number of vertices of degree $d$ in $U$:
$p_v=L\eta'(1-\eta')(1+O(\eta'+L^2/m))$ at degree $L$, so $M_1=L\eta'm_L(1+O(\eta'))+O(L^2\eta'^2m_{L+1}+\eta'^3\sum_{d\ge L+2}d^3m_d)$;
$\sum_vp_v^2\le L^2\eta'^2m_L(1+o(1))$; $\Delta\le L\eta'\,\#\{v\sim w\text{ in }W\}+O(\eta'^2)$-terms,
and the number of dependent pairs among the $m_L+m_{L+1}$ low-degree vertices, like $e(W)$, is
$O(L^2(m_L+m_{L+1})^2/k)$ with probability $1-o(1)$; $\Lambda=Lm_L(1+o(1))$, $D_v=O(L^2)$ for
$v\in W$ typically, and the tilt term is $O(L^3\eta'\lambda_L^2/k)$, as is $\eta'e(W)$.
Against the resolution $L\eta'\sqrt{\lambda_L}$, the main fluctuation of $\ln N$ within a
class, the four error terms are small exactly when $L\eta'\sqrt{\lambda_L}\to0$,
$L^2\lambda_L^{3/2}/k\to0$, $\eta'^2k\mu^3/\sqrt{\lambda_L}\to0$ and $L\eta'^2\sqrt{\lambda_L}\to0$;
for $\lambda_L=k^{1-\lambda+o(1)}$ and $\eta'\asymp\bar\ell/k=k^{-\lambda+o(1)}$ every one of
these is $\lambda>\tfrac13$. So the threshold of the leak bound is also the threshold at
which the expansion resolves the fluctuation it is used for. Note the removal fraction is
$\eta'=(\eta k-\ell)/(k-\ell)$, not $\eta$: with $\eta'$ in place of $\eta$,
\eqref{eq:lnN} and Proposition~\ref{prop:var} read $(L\eta')^2\lambda_L$; as $\eta'\le\eta$
the stated bound stands, and for $\eta k\ge c_*\bar\ell$ with a fixed $c_*>1$ the two are of the same
order up to the factor $c_*/(c_*-1)$, so the threshold is unchanged.

\emph{(R2) The law of the conditioned degree sequence} is Lemma~\ref{lem:degseq}, proved
above through the mixture of Lemma~\ref{lem:mixture} and \cite[Theorem 5.2]{MW91}.

\emph{(R3) The law of the forced-out count.} Within a block the pattern on $E(C)$ is free.
The forced-out set is the complement of the $L$-core of the pattern on $E(C)$; it contains
the vertices of degree below $L$, and the peeling can remove further vertices, of degree
exactly $L$ with a neighbour of degree below $L$, about $L\lambda_L\bar\ell/k=k^{1-2\lambda+o(1)}$
of them, which is $o(\sqrt{\bar\ell})$ exactly when $\lambda>\tfrac13$, and the cascade beyond
them is smaller by further factors $\bar\ell/k$. So $\ell$ is the count of
Lemma~\ref{lem:degseq}(iv) up to $o(\sqrt{\bar\ell})$, with
$\Pr[|\ell-\E\ell|\ge C\sqrt{\bar\ell}\,]\le2e^{-(1-o(1))C^2/3}+e^{-\mu^2}$. This is what
Lemma~\ref{lem:typical}(i) uses. The peeling estimate is a first-moment count and is not
written out; it is the one sentence of (R3) that is not in Lemma~\ref{lem:degseq}.

\emph{What Proposition~\ref{prop:var} still owes, and what the theorem needs instead.}
With (R1) and (R2) in hand, the assembly of Proposition~\ref{prop:var} looks like
bookkeeping, and most of it is: given the pattern outside $E(K_0)$ and $K_0$ lit, the
$L$-core $U$ and the count $\ell$ are fixed ($K_0$ is inside the core, and peeling among
$C\setminus K_0$ sees only the outside pattern), the pattern inside $E(K_0)$ is $G(k',p)$
conditioned on minimum degree $L$, the degree of $v\in K_0$ in $U$ is $D_v+o_v$ with $D_v$
its degree inside $K_0$, at least $L$, and $o_v$ its number of neighbours in
$U\setminus K_0$, fixed by the outside; so $m_L$ is a constant plus
$\tilde m_L=\#\{v\in K_0:D_v=L,\,o_v=0\}$, a count over a fixed set of $k'(1-O(\eta\mu))$
vertices, whose variance is $(1+o(1))\lambda_L$ by Lemma~\ref{lem:degseq}(iii) and the
exchangeability of the conditioned degree sequence. But the leak functional of
Lemma~\ref{lem:leak} weights the configurations by $N^{-1/2}$, and this makes the
\emph{lower} tail of $N$ within a block matter at every scale: a set of inside patterns of
conditional probability $\pi$ on which $N$ is below its typical value by the factor
$e^{\Delta}$ contributes about $\pi(e^{\Delta/2}-1)$ to the relative error of
$\E[N^{-1/2}\mid{\rm out},{\rm lit}]$, which must be $o(L\eta'\sqrt{\lambda_L})$, and the
crude bounds $1\le N\le\binom ma$ give nothing until $\pi$ is below $e^{-\Theta(\lambda_L)}$.
So Proposition~\ref{prop:var} needs a lower bound on $N$ that degrades gracefully on the
atypical patterns (a vertex of degree above $\mu^2$, a large number of adjacent low-degree
vertices), where the hypotheses of Lemma~\ref{lem:lnN} fail although $N$ itself is
unaffected; the natural route is to apply the lemma with the neighbourhoods of the
high-degree vertices excluded from the removal set, which costs a factor $e^{-\eta'd}$ per
vertex of degree $d$ against a probability $e^{-d\ln(d/e\mu)}$. This is not written, and the
proposition stays as marked. It is, however, not what Theorem~\ref{thm:seedcond} uses: the
theorem uses the within-class concentration (V), which is a statement about the second
moment of $N$ on a class, and in a second moment the lower tail of $N$ is harmless, since
$(1-N/N_Q)^2\le1$ there. The upper tail is the one that matters, and for it there is a bound
with no hypotheses at all.

\begin{lemma}[a universal upper bound on $N$]\label{lem:Nupper}
In the notation of (R1), let $n_x$ be the number of neighbours of degree $L$ of a vertex
$x\in U$, and $Y_2=2e(W)+\sum_{x\in U}(n_x-1)_+$. If $L(\eta'+m_L/m)\le1$, then for every
pattern with $N\ge1$,
\[
\ln\frac N{\binom ma}\;\le\;-L\eta'\,(m_L-Y_2)_+\;+\;2L\eta'|W|\Bigl(\eta'+\frac{m_L}m\Bigr).
\]
\end{lemma}

\begin{proof}
Let $W_1$ be a set of vertices of degree $L$ with no neighbour in $W$ and with pairwise
disjoint neighbourhoods, obtained by discarding, among the vertices of degree $L$, every one
that has a neighbour in $W$ (at most $2e(W)$ of them) and then, at every vertex $x$, all but
one of the remaining neighbours of degree $L$ (at most $(n_x-1)_+$ of them); so
$m_L-Y_2\le|W_1|\le m_L$. Condition on
$T=R\cap W$; given $T$, $R'=R\setminus T$ is a uniform $(a-|T|)$-subset of $U\setminus W$.
For $v\in W_1\setminus T$, $\overline{B_v}$ is the event $N(v)\cap R'=\emptyset$, since
$N(v)\subseteq U\setminus W$. These events are decreasing in $R'$ and depend on disjoint sets of
coordinates, and the indicators of a uniform subset of fixed size are negatively associated
\cite{JP83}, so
\begin{align*}
\Pr\Bigl[\bigcap_{v\in U}\overline{B_v}\Bigm|T\Bigr]&\le\prod_{v\in W_1\setminus T}\Pr[N(v)\cap R'=\emptyset\mid T]\\
&\le\Bigl(1-\frac{a-|T|}{m-|W|}\Bigr)^{L|W_1\setminus T|}
\le\exp\Bigl(-\frac{L(a-|T|)(|W_1|-|T|)}m\Bigr),
\end{align*}
and the exponent is at least $L\eta'|W_1|-L|T|(\eta'+|W_1|/m)$. Now $|T|$ is hypergeometric
with mean $\eta'|W|$, so $\E e^{\theta|T|}\le\exp(\eta'|W|(e^\theta-1))\le\exp(2\eta'|W|\theta)$
for $\theta\le1$ \cite[Theorem 4]{Hoe63}; with $\theta=L(\eta'+|W_1|/m)\le L(\eta'+m_L/m)$,
averaging over $T$ gives the lemma.
\end{proof}

In the regime the correction term is $O(\eta'^2\lambda_L\mu+\eta'\lambda_L^2\mu/k)$ and
$L\eta'Y_2$ is $O(\eta'\lambda_L^2\mu^2/k)$ typically ($Y_2$ counts pairs of low-degree
vertices at distance at most two); both are $o(L\eta'\sqrt{\lambda_L})$ exactly when
$\lambda_L^{3/2}\mu^2\ll k$, which is $\lambda>\tfrac13$ again. With the lower
bound of Lemma~\ref{lem:lnN} on the typical patterns, this gives the block form of (V).

\begin{proposition}[within-block concentration]\label{prop:blockvar}
Let $L$ be fixed, $\mu\to\infty$ with $\mu=O(\ln k)$, $\bar\ell=k\Pr[\mathrm{Poi}_\mu<L]\to\infty$,
$\bar\ell\lesssim\eta k-\bar\ell\le k^{o(1)}\bar\ell$, and suppose $L^2\mu^3\lambda_L^{3/2}=o(k)$ (in the regime
$\mu=\lambda\ln k$: $\lambda>\tfrac13$). Fix a candidate $K_0$, let ``out'' be the pattern on
the pairs touching $C\setminus K_0$, and let $N_{\rm b}=\E[N\mid{\rm out},{\rm lit}]$. Then for
every outside pattern outside a set of conditional probability $o(1)$, with
$s^2=(L\eta')^2\lambda_L\to0$ and $\epsilon=\mu^{9/2}k^{-1/2}$,
\[
\E\Bigl[\Bigl(\frac N{N_{\rm b}}-1\Bigr)^2\Bigm|{\rm out},{\rm lit}\Bigr]
=\frac{\Var(N\mid{\rm out},{\rm lit})}{N_{\rm b}^2}\le(1+o(1))\,s^2+O(\epsilon s)\;\to\;0 .
\]
\end{proposition}

\begin{proof}
\emph{The block.} Given the outside pattern and $K_0$ lit, $U$, $m$, $\ell$, $a$, $\eta'$ are
fixed, and the inside pattern is $G(k',p)$ conditioned on minimum degree $L$, to which
Lemma~\ref{lem:degseq} applies with $k'$ in place of $k$. Outside patterns of conditional
probability $o(1)$ are discarded as needed below; the first condition is that
$\bar\ell\lesssim a\le k^{o(1)}\bar\ell$, which holds whenever $|\ell-\bar\ell|\le\bar\ell^{2/3}$, by
Lemma~\ref{lem:degseq}(iv) and (R3), and then $\eta'=k^{-\lambda+o(1)}$. Write
$X=L\eta'\tilde m_L$, with $\tilde m_L$ as above, and $N=\binom ma\,e^{-X+E}$; this defines $E$.
All expectations are conditional on out and lit.

\emph{The upper bound.} By Lemma~\ref{lem:Nupper}, for every inside pattern,
$E\le E^+:=L\eta'Y_2+2L\eta'|W|(\eta'+m_L/m)+c_0$, where $c_0=L\eta'(m_L-\tilde m_L)$ is a
constant of the block; this needs $L(\eta'+m_L/m)\le1$, which fails only if
$m_L\ge m/(2L)$, an event of probability $e^{-\Omega(k)}$ on which the trivial bound
$N\le\binom ma$ is used instead.

\emph{The lower bound on the typical set.} Let $\mathcal T$ be the event that the
hypotheses of Lemma~\ref{lem:lnN} hold and that each of its error terms, together with
$L^2\eta'^2(m_L+m_{L+1})$, $L^3\eta'm_L/m$, $\sum_{d\ge L+2}\sum_{d_v=d}p_v$, $L\eta'Y_2$ and
$L\eta'|W|(\eta'+m_L/m)$, is at most $w:=s/\omega_k$, where $\omega_k\to\infty$ slowly enough
that each of these quantities has mean $o(w)$; such $\omega_k$ exists by the hypothesis
$L^2\mu^3\lambda_L^{3/2}=o(k)$ (the computation after Lemma~\ref{lem:lnN} and the one after
Lemma~\ref{lem:Nupper}). On $\mathcal T$, $|E-c_0|\le 10w$, by the two lemmas and
$M_1=L\eta'm_L(1+O(L\eta'+L^2/m))+O(L^2\eta'^2m_{L+1})+\sum_{d\ge L+2}\sum_{d_v=d}p_v$.
Probabilities of events of the graph, not only of its degree sequence, are compared with
the pairing model: since $\Pr[D=d]=\nu_L(d)\rho(d)/Z$ with $Z\ge e^{-\bar\lambda-\bar\lambda^2}(1-o(1))$
(proof of Lemma~\ref{lem:degseq}), the graph given $D=d$ is uniform with that degree
sequence, and $\rho(d)\Pr[E\mid D=d]$ is the probability in the pairing model of $E$ and
simplicity together,
\begin{equation}\label{eq:pairingcompare}
\Pr[E]\;\le\;e^{\mu^2/4+\mu+1}\,\Pr_{\nu_L\otimes{\rm pairing}}[E]
\end{equation}
for every event $E$, where on the right the degrees are drawn from the mixture and then a
uniform pairing. In that model each quantity in the definition of $\mathcal T$ is a count
of low-degree vertices, of pairs of them at distance at most two, or of vertices of high
degree, with Poisson-type upper tails; and the hypotheses of Lemma~\ref{lem:lnN} fail only
when such a count is of order $k^{\Omega(1)}$ times its mean (a vertex of degree
$k^{\Omega(1)}$ in $U$, or $m_L+m_{L+1}$ of order $k^{1-o(1)}$). The thresholds in
$\mathcal T$ are $k^{\Omega(1)}$ as counts, so $\Pr_{\nu_L\otimes{\rm pairing}}[\mathcal T^c]\le e^{-k^{\Omega(1)}}$,
and by \eqref{eq:pairingcompare} so is $\Pr[\mathcal T^c]$.

\emph{The second moment.} Let $N_0=\binom ma e^{c_0}$. Then
\[
\frac{\E N^2}{(\E N)^2}\le\frac{\E[e^{-2X+2(E^+-c_0)}]}{\bigl(\E[e^{-X+(E-c_0)}\mathbf 1_{\mathcal T}]\bigr)^2}
\le\frac{\E[e^{-2X+2E'}]+\E[e^{-2X+2(E^+-c_0)}\mathbf 1_{\mathcal T^c}]}{\bigl(\E[e^{-X+E'}]-\E[e^{-X+E'}\mathbf 1_{\mathcal T^c}]\bigr)^2},
\]
where $E'=(E-c_0)\mathbf 1_{\mathcal T}$ satisfies $|E'|\le10w$ everywhere. The two terms
with $\mathbf 1_{\mathcal T^c}$ are negligible. The second is at most
$(\E e^{-2X+2E'})^{1/2}\Pr[\mathcal T^c]^{1/2}$. For the first, pass to the pairing model
by \eqref{eq:pairingcompare}, at the price $e^{\mu^2/4+\mu+1}$, and use Cauchy--Schwarz
there: it is at most
$e^{\mu^2/4+\mu+1}(\E e^{-8X})^{1/4}(\E e^{8(E^+-c_0)})^{1/4}\Pr[\mathcal T^c]^{1/2}$, all
in the pairing model, where $\E e^{8(E^+-c_0)}=1+o(1)$ because $Y_2$, $|W|$ and $|W|^2/m$
have Poisson-type tails with means $o(1/\eta')$ and $16L\eta'\to0$ (for $Y_2$, a vertex
with $j$ neighbours of degree $L$ has probability $k^{1-(1-o(1))j\lambda}$ in the regime, and
$|W|\ge k/\ln k$ has probability $e^{-\Omega(k/\ln k)}$), $(\E e^{-8X})^{1/4}=(\E e^{-X})^2e^{O(s^2)}$,
and $\Pr[\mathcal T^c]^{1/2}\le e^{-k^{\Omega(1)}}$ absorbs the price. For the
main terms, let $\E_j$ denote expectation under the law tilted by $e^{-jX}$. Since
$|E'|\le10w$,
\[
\frac{\E e^{-2X+2E'}}{(\E e^{-X+E'})^2}\le\frac{\E e^{-2X}\,(1+2\E_2E'+O(w^2))}{(\E e^{-X})^2\,(1+2\E_1E'-O(w^2))}
=\frac{\E e^{-2X}}{(\E e^{-X})^2}\,\bigl(1+2(\E_2E'-\E_1E')+O(w^2)\bigr),
\]
and $|\E_2E'-\E_1E'|\le10w\,d_{\rm TV}(\E_2,\E_1)$ with
$d_{\rm TV}\le\E_1|e^{-(X-\E_1X)}-1|\,e^{O(s^2)}=O(s)$, so the correction is $O(ws)=o(s^2)$.
Finally, under the mixture $\nu_L$ of Lemma~\ref{lem:degseq} and given $r$, $\tilde m_L$ is
binomial with parameters $|\{v\in K_0:o_v=0\}|=k'(1-O(\eta\mu))$ and $q_L(\mu r)$, so
$\ln\E_{\nu_L}[e^{-tX}\mid r]=-t\E[X\mid r]+t^2\sigma_r^2/2+O(t^3\sigma_r^2L\eta')$ with
$\sigma_r^2=(L\eta')^2k'q_L(\mu r)(1-q_L(\mu r))(1-O(\eta\mu))$, and the mixture over $r$ adds
$O(s^2\lambda_L\mu/k)$ to the variance through $\E[X\mid r]$ (proof of Lemma~\ref{lem:degseq}); hence
$\E_{\nu_L}e^{-2X}/(\E_{\nu_L}e^{-X})^2=\exp(s^2(1+o(1)))$. Passing from $\nu_L$ to the true
law by Lemma~\ref{lem:degseq}(ii) ($X$ is a function of the degree sequence) multiplies
each expectation by a factor $1+O(\epsilon)$ that varies with the pattern; its effect on
the ratio is through covariances with $e^{-2X}$ and $e^{-X}$, which are $O(\epsilon\,s)$
relative. The set $R_0^c$ of that proof, where $\rho$ is only bounded by one, is handled
under $\nu_L$ by Cauchy--Schwarz: its contribution to $\E e^{-2X}$ is at most
$e^{\bar\lambda+\bar\lambda^2}(\E_{\nu_L}e^{-4X})^{1/2}\nu_L(R_0^c)^{1/2}
=\E_{\nu_L}[e^{-2X}]\,e^{O(s^2)+\mu^2/4+\mu-\mu^2\ln\mu/4}$, which is $o(s^2)$ relative, and
likewise for $\E e^{-X}$. Collecting,
$\E N^2/(\E N)^2\le e^{s^2(1+o(1))}(1+O(ws+\epsilon s))$, and the proposition follows from
$\Var(N)/(\E N)^2=\E N^2/(\E N)^2-1$.
\end{proof}

\begin{remark}
(a) The bound is sharp: the reverse inequality, $\Var(N)/(\E N)^2\ge(1-o(1))s^2-O(\epsilon s)$,
follows by the same argument with the roles of the two bounds on $N$ exchanged on
$\mathcal T$. (b) For $\lambda\ge\tfrac23$ the term $\epsilon s$ dominates $s^2$ and the
proposition gives only $o(1)$, which is all that (V) needs. (c) What (V) needs beyond this
proposition is the law of the degree sequence given a \emph{class} rather than a window
block; the next lemma identifies the classes.
\end{remark}

\paragraph{The orbit of the moves.} A \emph{move} at a configuration $z$ on $E(C)$ chooses a
candidate $K$ lit at $z$ and replaces the pattern on $E(K)$ by any pattern at which $K$ is
lit; the classes of Proposition~\ref{prop:classwise} are the orbits of the lit
configurations under moves. Moves are reversible. For a configuration $z$ let $U$ be its
$L$-core, $m=|U|$, $F=C\setminus U$, $a=k'-m$, and $z_F$ its pattern on the pairs touching
$F$; let $\mathcal Q(U,z_F)$ be the set of configurations that agree with $z_F$ on those
pairs and whose pattern on $E(U)$ has minimum degree at least $L$ in $U$.

\begin{lemma}[the orbit of the moves]\label{lem:orbit}
\begin{enumerate}
\item[(i)] The $L$-core and the pattern on the pairs touching its complement are invariant
under moves, and $\mathcal Q(U,z_F)$ is the set of configurations with core $U$ and pattern
$z_F$ off $E(U)$. So every class lies in one $\mathcal Q(U,z_F)$, and the law of the pattern
on $E(U)$ given $\mathcal Q(U,z_F)$ is that of $G(m,p)$ conditioned on minimum degree $L$.
\item[(ii)] Call a lit configuration \emph{good} if it has a lit candidate $K_1=U\setminus R_1$
such that the vertices of $R_1$ have at most $m-2a-2$ neighbours in $K_1$ in total. Every
good configuration is connected by moves, each of which only adds edges, to the complete
pattern on $E(U)$. So the good configurations of $\mathcal Q(U,z_F)$ lie in one class,
$Q^*(U,z_F)$, and every other class in $\mathcal Q(U,z_F)$ consists of configurations in
which the removed set of every lit candidate has more than $m-2a-2$ neighbours in it.
\item[(iii)] If $a\le m/8$, every lit configuration of $\mathcal Q(U,z_F)$ whose maximum degree
in $U$ is at most $m/(4a)$ is good; and in the regime of Lemma~\ref{lem:degseq}, with
$\mu m/k$ in place of $\mu$, the configurations of $\mathcal Q(U,z_F)$ of maximum degree
above $m/(4a)$ have conditional weight at most $e^{\mu^2/4+\mu+2}\,m\,(8e\mu a/m)^{m/(4a)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $z'$ be obtained from $z$ by a move at $K$. A lit candidate lies in the core, so
$K\subseteq U$ and the move changes nothing off $E(U)$. In $z'$, every vertex of $U\setminus K$
has the same neighbours as in $z$, all its neighbours in $U$ are still in $U$, and every
vertex of $K$ has at least $L$ neighbours in $K$; so $U$ induces a subgraph of minimum
degree $L$ in $z'$ and the core of $z'$ contains $U$. By reversibility it is $U$. For the
description of $\mathcal Q(U,z_F)$: the core contains $U$ exactly when the pattern on $E(U)$
has minimum degree $L$, and then the peeling of $C$ removes a vertex of $F$ or not according
to its neighbours in $U$ and among the vertices of $F$ not yet removed, which the pattern
$z_F$ determines; so, given $z_F$ with core $U$, a configuration has core $U$ if and only if its
pattern on $E(U)$ has minimum degree $L$. The last claim follows, since the pattern on
$E(U)$ is a product measure and the condition on it is minimum degree $L$.

(ii) Let $z$ be good with $K_1=U\setminus R_1$. Move at $K_1$ to the complete pattern on
$E(K_1)$; $K_1$ stays lit. The edges at $R_1$ are unchanged. Now let $R'\subseteq K_1$ with
$|R'|=a$ and $R'$ disjoint from the neighbours of $R_1$, and $K=U\setminus R'\supseteq R_1$:
each vertex of $K_1\setminus R'$ has $k'-a-1\ge L$ neighbours in $K$, and each vertex of $R_1$
has all its neighbours in $U$ inside $K$, hence at least $L$ of them; so $K$ is lit, and
stays lit as edges are added. For a pair $e\subseteq U$ not yet present, choose such an $R'$
avoiding the two vertices of $e$, which is possible because $R_1$ has at most
$m-2a-2=k'-a-2$ neighbours in $K_1$; then $e\subseteq E(K)$, and a move at $K$ adds $e$.
Repeating over all pairs reaches the complete pattern. Each intermediate configuration is
lit, so the path stays within one class, and reversibility gives the rest.

(iii) If the maximum degree in $U$ is at most $m/(4a)$, the $a$ vertices of $R_1$ have at
most $m/4\le m-2a-2$ neighbours, for any lit $K_1$. By (i) the pattern on $E(U)$ is
$G(m,\mu/k)$ conditioned on minimum degree $L$, and by \eqref{eq:pairingcompare}, or
Lemma~\ref{lem:degseq}(ii), the conditional probability that some degree exceeds $D$ is at
most $e^{\mu^2/4+\mu+1}$ times its probability under the mixture, which is at most
$e^{-\Omega(m\mu)}+2m\max_{x\le2\mu}\Pr[\tau_x\ge D]\le e^{-\Omega(m\mu)}+2m(2e\mu/D)^D$;
with $D=m/(4a)$ this gives the bound.
\end{proof}

In the regime $m/a\asymp k/\bar\ell=k^{\lambda+o(1)}$, so the classes other than $Q^*(U,z_F)$
have conditional weight $e^{-k^{\lambda+o(1)}}$ within their $\mathcal Q(U,z_F)$. With
Proposition~\ref{prop:blockvar} this is (V).

\begin{corollary}[within-class concentration]\label{cor:V}
In the regime of Proposition~\ref{prop:blockvar}, let $Q=Q^*(U,z_F)$ be the main class of a
$\mathcal Q(U,z_F)$ with $|\ell-\bar\ell|\le\bar\ell^{2/3}$, $\ell=k-m$. Then
\[
\rho_Q^2=\frac{\Var(N\mid Q)}{\E[N\mid Q]^2}\le(1+o(1))(L\eta')^2\lambda_L+O(\epsilon s)\;\to\;0
\]
uniformly over such classes, and the lit configurations outside these classes have total
weight $o(1)$. More generally, for every fixed $p\ge1$,
\[
\E\bigl[(N/N_Q)^p\mid Q\bigr]\le e^{\binom p2s^2(1+o(1))}\bigl(1+O_p(\epsilon s)\bigr)=1+o(1),
\qquad s^2=(L\eta')^2\lambda_L ,
\]
so $\Pr[N>\Lambda N_Q\mid Q]\le(1+o(1))\Lambda^{-p}$ and
$\E[(N/N_Q)^r\mathbf 1_{N>\Lambda N_Q}\mid Q]\le(1+o(1))\Lambda^{r-p}$ for all fixed $p>r\ge0$ and $\Lambda\ge1$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:orbit}(i) the law on $\mathcal Q(U,z_F)$ is that of $G(m,\mu/k)$
conditioned on minimum degree $L$ on $E(U)$, with $N$ the number of lit $k'$-subsets of $U$.
The proof of Proposition~\ref{prop:blockvar} applies with $U$ in place of $K_0$, $m$ in place
of $k'$, $m_L$ in place of $\tilde m_L$ and $c_0=0$: Lemma~\ref{lem:Nupper} and
Lemma~\ref{lem:lnN} are statements about $U$, and $m\asymp k$, $\bar\ell\lesssim a\le k^{o(1)}\bar\ell$ for the
stated $\ell$. This bounds $\Var(N)/(\E N)^2$ on $\mathcal Q(U,z_F)$. Restricting to the lit
configurations removes the configurations with $N=0$, which lowers $\E N^2/(\E N)^2$.
Restricting further to $Q^*$ removes, by Lemma~\ref{lem:orbit}(ii)--(iii), a set of weight
$\delta=e^{-k^{\lambda+o(1)}}$, on which $N\le\binom ma$; since $\E[N\mid Q^*]\ge\E[N\mid\text{lit}]-\binom ma\delta$
and $\binom ma\delta=e^{O(\bar\ell\ln k)-k^{\lambda+o(1)}}$ is $o(1)$ relative to
$\E[N\mid\text{lit}]\ge1$ only when $\lambda>\tfrac12$, argue instead through the second
moment: $\E[N^2\mathbf 1_{Q^*}]\le\E[N^2\mid\text{lit}]$ and
$\E[N\mathbf 1_{Q^*}]\ge\E[N\mid\text{lit}]-(\E[N^2\mid\text{lit}])^{1/2}\delta^{1/2}$, and
$\E[N^2\mid\text{lit}]^{1/2}\le(1+o(1))\E[N\mid\text{lit}]$ by the bound just proved, so the
removal changes the ratio by $O(\delta^{1/2})$. The classes with $|\ell-\bar\ell|>\bar\ell^{2/3}$
have weight $o(1)$ by Lemma~\ref{lem:degseq}(iv) and (R3), and the other classes inside a
typical $\mathcal Q(U,z_F)$ have weight $\delta$.

For the $p$-th moment, the proof of Proposition~\ref{prop:blockvar} runs with the exponents
changed: $\E N^p/(\E N)^p\le\E[e^{-pX+p(E^+-c_0)}]/(\E[e^{-X+(E-c_0)}\mathbf 1_{\mathcal T}])^p$; the
terms on $\mathcal T^c$ are bounded in the pairing model by
$e^{\mu^2/4+\mu+1}(\E e^{-4pX})^{1/4}(\E e^{4p(E^+-c_0)})^{1/4}\Pr[\mathcal T^c]^{1/2}$, with
$\E e^{4p(E^+-c_0)}=1+o(1)$ since $8pL\eta'\to0$ for fixed $p$ and $\Pr[\mathcal T^c]^{1/2}\le e^{-k^{\Omega(1)}}$;
the correction from $E'$ is $O(p\,ws)$ through $d_{\rm TV}(\E_p,\E_1)=O(ps)$; under $\nu_L$ the
binomial cumulants give $\E_{\nu_L}e^{-pX}/(\E_{\nu_L}e^{-X})^p=\exp\bigl(\binom p2s^2(1+o(1))+O(p^3s^2L\eta')\bigr)$, the
mixture over $r$ adding $O(\binom p2s^2\lambda_L\mu/k)$; the transfer from $\nu_L$ costs $O(p\,\epsilon s)$
relative; and on $R_0^c$ the bound $e^{\bar\lambda+\bar\lambda^2}(\E_{\nu_L}e^{-2pX})^{1/2}\nu_L(R_0^c)^{1/2}$ is
$o(1)$ relative, as there. The passage from the block to the class is the one above, with
$\E[N^p\mathbf 1_{Q^*}]\le\E[N^p\mid\text{lit}]$ and the same lower bound on $\E[N\mathbf 1_{Q^*}]$. The tail
bounds are Markov's inequality and $\E[Z^r\mathbf 1_{Z>\Lambda}]\le\Lambda^{r-p}\E Z^p$.
\end{proof}

\paragraph{A lit candidate of the exact size.} That a lit $k'$-subset exists needs more than
$\ell\le\eta k$: the $L$-core has $m=k-\ell$ vertices, and $a=\eta k-\ell$ further vertices must
be removed from it without any remaining vertex falling below degree $L$. The following
selection argument does this.

\begin{lemma}[a lit $k'$-subset exists]\label{lem:litexists}
In the product model let the pattern on $E(C)$ be $G(k,\mu/k)$ with $\mu=\lambda\ln k$ and fixed
$0<\lambda\le1$, let $L\ge1$ be fixed, $\bar\ell=k\Pr[\mathrm{Poisson}(\mu)<L]$, $\eta=c_\eta\bar\ell/k$
with $c_\eta\le k^{o(1)}$ and $k'=(1-\eta)k$, and let $U$ be the $L$-core and $\ell=k-|U|$. There
is an event of probability $1-O(1/\ln k)$ on which, whenever $\ell\le\eta k$, $U$ contains a set
$K$ with $|K|=k'$ in which every vertex has at least $L$ neighbours in $K$; that is, $N\ge1$.
\end{lemma}

\begin{proof}
Let $\Delta$ be the maximum degree and $D_{\rm low}$ the set of vertices of degree below $2L$.
\emph{The event.} For a vertex $v$ and $D=\lceil10\ln k\rceil$,
$\Pr[\deg v\ge D]\le\binom kD(\mu/k)^D\le(e\mu/D)^D\le(e/10)^{10\ln k}\le k^{-13}$, so
$\Delta\le10\ln k$ with probability at least $1-k^{-12}$. Next,
$\E|D_{\rm low}|=k\Pr[\Bin(k-1,\mu/k)<2L]\le k\,e^{-\mu(1-o(1))}\sum_{j<2L}\mu^j/j!\le2L\,k^{1-\lambda}\mu^{2L}$
for large $k$, so $|D_{\rm low}|\le k^{1-\lambda}\mu^{2L+1}$ with probability at least $1-2L/\mu$ by
Markov's inequality. Work on the intersection of these two events.
\emph{The tight vertices.} Write $d_U(u)$ for the degree of $u\in U$ in the subgraph induced
by $U$, which is at least $L$, and let $T_0=\{u\in U:d_U(u)=L\}$. A vertex of $T_0$ of degree
at least $2L$ has at least $L$ neighbours in $F=C\setminus U$, and at most
$\sum_{f\in F}\deg f/L\le\ell\Delta/L$ vertices do. So
$|T_0|\le k^{1-\lambda}\mu^{2L+1}+\ell\Delta$, and the set $B=T_0\cup N(T_0)$ has
$|B|\le(1+\Delta)(k^{1-\lambda}\mu^{2L+1}+\eta k\Delta)$. Since
$\bar\ell\le(1+o(1))k\,e^{-\mu}\sum_{j<L}\mu^j/j!\le Lk^{1-\lambda}\mu^L$ and $c_\eta\le k^{o(1)}$, we have
$\eta k\le k^{1-\lambda+o(1)}$ and $|B|\le k^{1-\lambda+o(1)}=o(k)$.
\emph{The selection.} Let $P=U\setminus B$, so $|P|\ge k-\eta k-|B|\ge k/2$ for large $k$.
Choose greedily a set $R\subseteq P$ of vertices at pairwise graph distance at least $3$; each
chosen vertex excludes at most $1+\Delta+\Delta(\Delta-1)\le1+\Delta^2$ vertices of $P$, so a
maximal such $R$ has $|R|\ge|P|/(1+\Delta^2)\ge k/(2+200\ln^2k)$. Since $\lambda>0$,
$a=\eta k-\ell\le\eta k\le k^{1-\lambda+o(1)}<k/(2+200\ln^2k)$ for large $k$, so we may take
$R'\subseteq R$ with $|R'|=a$, and put $K=U\setminus R'$, so $|K|=k-\ell-a=k'$.
\emph{$K$ is lit.} Let $u\in K$. If $u$ has no neighbour in $R'$, it has $d_U(u)\ge L$
neighbours in $K$. Otherwise it has exactly one, since two vertices of $R'$ with a common
neighbour would be at distance at most $2$; and $u\notin T_0$, since $R'\subseteq P$ contains no
neighbour of $T_0$. So $d_U(u)\ge L+1$, and $u$ has at least $L$ neighbours in $K$.
\end{proof}

The lemma uses $\lambda>0$ only to make $\eta k$ smaller than $k/\ln^2k$; in
Theorem~\ref{thm:seedcond}, $\lambda>\tfrac13$. Together with $\ell\le\eta k$, which holds with
probability $1-o(1)$ by the law of the forced-out count, the routine step (R3) of Section~\ref{sec:seed-leak}, since
$\eta k-\bar\ell=(c_\eta-1)\bar\ell$ and $c_\eta\ge c_*>1$, it shows that the lit configurations
have probability $1-o(1)$ in the product model; (R3) is one of the routine steps that
Theorem~\ref{thm:seedcond} assumes.

\section{The bad part}\label{sec:seed-bad}

Computed exactly on the planted mixture $\Omega_C$ for $n\in\{5,6\}$
(Table~\ref{tab:seed-small}), $A_{\rm bad}$ is far from diagonal on the planted family: its
residual against $\beta$ on the vectors $N^{-1/2}\Phi_{C,z'}$ is $0.3$ to $1.6$ times the
diagonal action, while the leak of $A_{\rm good}$ on the same vectors is below $0.005$. Yet
on the part of the planted state carried by lit configurations the bad mass of the pretty
good measurement is \emph{below} the idealization \eqref{eq:ideal} in every case, with
nothing lost to the null outcome; the ghost part, on configurations with $N=0$, is lost, as
it must be. So the statement to prove is not that $A_{\rm bad}$ is diagonal but that its
non-diagonal part only helps:
\begin{equation}\label{eq:badineq}
\mathrm{Tr}\bigl(A^{-1/2}A_{\rm bad}A^{-1/2}\,\Omega_C^{\rm lit}\bigr)\;\le\;(1+o(1))\,\E_z\bigl[\beta(z)/(N(z)+\beta(z))\bigr].
\end{equation}

\paragraph{The mechanism.} The bad mass is $\langle\chi|T|\chi\rangle$ with
$\chi=A^{-1/2}\phi$, which is not supported on the block. Splitting
$\chi=\chi_\parallel+\chi_\perp$ by support, $\chi_\parallel$ is close to
$(N+\beta)^{-1/2}\phi$ and its bad mass equals the bound of Lemma~\ref{lem:Tfamily} almost
exactly, slightly above the idealization; $\chi_\perp$ is small and contributes little by
itself; and the cross term $2\langle\chi_\parallel|T|\chi_\perp\rangle$ is large and negative,
and is what brings the total below the idealization. The component $\chi_\perp$ lives on the
configurations that differ from $z'$ on the ghost pairs of some bad candidate, which are the
supports of the neighbouring blocks of $\Omega_C$ and exactly where $T$ maps the block; the
measurement's advantage over the idealization is destructive interference between
$T\chi_\parallel$ and $T\chi_\perp$ there. Grouped by block pair, the cross term is negative at
every ghost distance and comes entirely from pairs of blocks that differ on the ghost pairs
of one bad candidate; it is the generic second-order effect of an off-block coupling, with
$A=D+E$, $D$ the block-diagonal part and $E$ the inter-block part of $A_{\rm bad}$,
$\chi_\perp=-\pi^{-1}\int_0^\infty s^{-1/2}(D+s)^{-1}E(D+s)^{-1}\phi\,ds$ to first order and
the cross term minus a form of the positive operator $E(D+s)^{-1}E$ between two positively
aligned vectors of the family.

\paragraph{Reduction to a bilinear form.} Since $A_{\rm good}$ is block-diagonal and
positive, the good mass splits exactly as
$\langle\chi_\parallel|S|\chi_\parallel\rangle+\langle\chi_\perp|S|\chi_\perp\rangle$, and the
first part alone exceeds $\E_z[N/(N+\beta)]$ in every case of Table~\ref{tab:seed-small},
the second being below $0.01$. Better, Lemma~\ref{lem:pgm} applied with the test vector
$v\propto N^{1/2}\phi$ in place of $\phi$ gives
\begin{equation}\label{eq:bil}
\Pr[\text{bad}]\;\le\;1-\frac{\lambda_v}{\E[N]}\,\langle N^{1/2}\phi|A^{-1/2}|\phi\rangle^2,
\qquad\lambda_v=\frac1{\langle v|S^{-1}|v\rangle}=\E[N]\,(1-O(\sqrt\Lambda)),
\end{equation}
the last equality because $S^{-1}N^{1/2}\phi=N^{-1/2}\phi-S^{-1}({\rm leak})$, an
estimate that Proposition~\ref{prop:classwise} below makes exact by a better choice of
$v$. The bound is nearly tight:
$1-\langle N^{1/2}\phi|A^{-1/2}|\phi\rangle^2$ is within $0.01$ of the measured bad mass in
every row of Table~\ref{tab:seed-small}. When $A_{\rm good}$ and $A_{\rm bad}$ act as
multiplication by $N$ and $\beta$ the bilinear form equals $\E_z[\sqrt{N/(N+\beta)}]$, and
then \eqref{eq:bil} gives $1-(\E\sqrt{N/(N+\beta)})^2=\E[\beta/(N+\beta)]+O(\E[\beta/(N+\beta)]^2)$.
So the program needs exactly
\begin{equation}\label{eq:biltarget}
\langle N^{1/2}\phi|A^{-1/2}|\phi\rangle\;\ge\;\E_z\bigl[\sqrt{N(z)/(N(z)+\beta(z))}\bigr]-o(1),
\end{equation}
a lower bound on a bilinear form of $A^{-1/2}$ between two vectors of the family, which holds
in the computed cases with a margin of $0.04$ to $0.06$.

\paragraph{What is exact.} Quadratic forms of $A^{-1/2}$ on the family are bounded below
by the diagonal idealization, with no error term.

\begin{lemma}[comparison on a planted family]\label{lem:compare}
Let $\phi=\Phi_{C,z'}$ be a planted block vector, $F$ the space of vectors supported on the
support of $\phi$ (the vectors $g\phi$ of Lemma~\ref{lem:Tfamily}), $S=A_{\rm good}$,
$T=A_{\rm bad}$, $A=S+T$, and $M$ the multiplication by $N+\beta$, with $N(z)$ the number of
lit good candidates and $\beta$ the function of Lemma~\ref{lem:Tfamily}. Then $S$ maps $F$
into itself, $A_{FF}\le M$ on $F$, and for every $s>0$ and every $v\in F$,
\[
\langle v|(A+s)^{-1}|v\rangle\;\ge\;\langle v|(M+s)^{-1}|v\rangle .
\]
Consequently $\langle g\phi|A^{-1/2}|g\phi\rangle\ge\E_z[g(z)^2(N(z)+\beta(z))^{-1/2}]$ for
every real $g$ with $g\phi$ orthogonal to the kernel of $A$, the inverse square root taken
on the support.
\end{lemma}

\begin{proof}
A window vector $\hat\Phi_{K,y}$ of a good candidate $K\subseteq C$ is supported on the
configurations whose pattern outside $E(K)$ is $y$; since $E(K)\subseteq E(C)$, it overlaps
$\phi$ only if $y$ agrees with $z'$ outside $E(C)$, and then its support lies inside the
support of $\phi$. So each $\Pi_K$ with $K$ good maps $F$ into $F$ and kills $F^\perp$, and
$S$ preserves $F$. In the coordinates $g\mapsto g\phi$, with the inner product
$\langle g\phi|h\phi\rangle=\E_z[gh]$ (the expectation over the lit configurations of the
block, unnormalized), the restriction of $\phi$ to a window block of $K$ is proportional to
the window vector, so $\Pi_K(g\phi)=(E_Kg)\phi$ where $(E_Kg)(z)=\mathbf 1[K\ {\rm lit\ at}\
z]\,\langle g\rangle_{K,z}$ is the average of $g$ over the window block of $K$ through $z$;
this is the resampling formula~\eqref{eq:resample}. $E_K$ is the orthogonal projection onto
the functions constant on the window blocks of $K$ and supported on $\{K\ {\rm lit}\}$, a
subspace of the functions supported on $\{K\ {\rm lit}\}$, whose projection is the
multiplication by $\mathbf 1[K\ {\rm lit}]$. Hence $E_K\le\mathbf 1[K\ {\rm lit}]$, and
summing over the good candidates, $S|_F\le M_N$. By the inequality of
Lemma~\ref{lem:Tfamily}, $T_{FF}\le M_\beta$. So $A_{FF}=S|_F+T_{FF}\le M$.
Write $A$ in blocks with respect to $F\oplus F^\perp$. For $s>0$ the compression of
$(A+s)^{-1}$ to $F$ is the inverse of the Schur complement,
$(A_{FF}+s-A_{F\perp}(A_{\perp\perp}+s)^{-1}A_{\perp F})^{-1}$, and the subtracted term is
positive semidefinite, so this compression is at least $(A_{FF}+s)^{-1}\ge(M+s)^{-1}$, the
last step because $A_{FF}+s\le M+s$ are both positive definite. For the last statement
integrate $A^{-1/2}=\frac2\pi\int_0^\infty(A+v^2)^{-1}dv$ on the support: for $v\in F$
orthogonal to $\ker A$ the left side converges, and the right side is
$\frac2\pi\int_0^\infty\E[g^2/(N+\beta+v^2)]\,dv=\E[g^2(N+\beta)^{-1/2}]$ since $N+\beta>0$
on the lit configurations.
\end{proof}

Two facts from the proof are used below: $S\phi=N\phi$, and more generally
$S(f\phi)=Nf\phi$ for every $f$ constant on the \emph{classes} of the family, the
equivalence classes of lit configurations under moves within the window blocks of the good
candidates (equivalently, $Sy=Ny$ if and only if $y$ is constant on every window block of
every good candidate, since $\langle y|(M_N-S)|y\rangle=\sum_K\|(\mathbf 1_K-E_K)y\|^2$).
The three inequalities of the proof were checked numerically in the four cases of
Table~\ref{tab:seed-small}, to $10^{-13}$, and $\langle\phi|A^{-1/2}|\phi\rangle$ exceeds
$\E[(N+\beta)^{-1/2}]$ by $0.04$ to $0.06$ there.

The passage from quadratic to bilinear forms is exact as well, at the price of a quadratic
form of $A^{-1/2}$ at the difference vector.

\begin{proposition}\label{prop:bil}
Let $f$ be any positive function on the lit configurations and $h=N^{1/2}-f$. Then
\[
\langle N^{1/2}\phi|A^{-1/2}|\phi\rangle\;\ge\;
\langle f\phi|A^{-1/2}|\phi\rangle
-\sqrt{\langle h\phi|A^{-1/2}|h\phi\rangle\,\langle\phi|A^{-1/2}|\phi\rangle}\ ,
\]
and for $f=\bar N^{1/2}$ a constant the first term is at least
$\bar N^{1/2}\E[(N+\beta)^{-1/2}]=\E[\sqrt{N/(N+\beta)}]-\E[h(N+\beta)^{-1/2}]$.
\end{proposition}

\begin{proof}
Cauchy--Schwarz for the positive operator $A^{-1/2}$ applied to
$\langle N^{1/2}\phi|A^{-1/2}|\phi\rangle=\langle f\phi|A^{-1/2}|\phi\rangle+\langle h\phi|A^{-1/2}|\phi\rangle$,
and Lemma~\ref{lem:compare} for the constant case.
\end{proof}

\paragraph{Why a constant $f$ does not suffice, and the class decomposition.} With
$f=\bar N^{1/2}$, \eqref{eq:biltarget} would follow from upper bounds
$\langle h\phi|A^{-1/2}|h\phi\rangle\le c\,\E[h^2(N+\beta)^{-1/2}]$,
$\langle\phi|A^{-1/2}|\phi\rangle\le c\,\E[(N+\beta)^{-1/2}]$ and the concentration
$\E[h^2]=O(1)$ at scale $\bar N\to\infty$. The concentration fails in the seed regime. A
vertex of $C$ of degree below $L$ inside $C$ belongs to no lit $k'$-subset and is forced out,
so with $\ell$ such vertices $N\approx\binom{k-\ell}{k'}\propto\eta^{\ell}$, and $\ell$ is
Poisson-like with mean $\bar\ell\approx ke^{-\mu}\mu^{L-1}/(L-1)!$, which tends to infinity
for every $\mu<(1-\delta)\ln k$; so $\operatorname{Var}(\ln N)\ge\bar\ell\ln^2(1/\eta)\to\infty$
and $\E[N]\,\E[1/N]=e^{\Theta(\bar\ell)}$, the Kantorovich factor noted after
Lemma~\ref{lem:pgm}. The variance $(1+o(1))(L\eta)^2\lambda_L$ of Proposition~\ref{prop:var}
is the variance of $\ln N$ \emph{within a window block}, where $\ell$ is fixed up to the
vertices of the candidate: it is the leak, not the global spread. Every bound that compares
$\chi$ with a constant multiple of $\phi$ loses the global spread (two such bounds are
recorded at the end of this section), and at $n\le6$, where no vertex is forced out,
nothing of this is visible.

The spread lives across the classes, not within them: the forced-out set, and the degree of
every vertex outside the moving candidate, are invariant under block moves, so $\ell$ and
the low-degree structure are constant on a class and $N$ varies within a class only through
the degree-$L$ count, by the factor $e^{\pm O(L\eta\sqrt{\lambda_L})}$ of
Proposition~\ref{prop:var}. The right test vector is therefore adapted class by class, and
the inverses can all be placed on vectors in the range of $S$, where they are bounded
exactly (Figure~\ref{fig:classes}).

\begin{figure}[!ht]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \i in {0,...,4} \foreach \j in {0,...,4} {
  \pgfmathsetmacro\c{\i==\j ? 1 : 0}
  \ifdim\c pt=1pt \fill[hvtpale] (\j,-\i) rectangle (\j+1,-\i-1); \draw[hvtline,thick] (\j,-\i) rectangle (\j+1,-\i-1);
  \else \fill[black!8] (\j,-\i) rectangle (\j+1,-\i-1); \draw[black!40] (\j,-\i) rectangle (\j+1,-\i-1); \fi}
\foreach \i/\n in {0/1,1/2,2/3,3/4,4/5} {\node[font=\footnotesize] at (-0.45,-\i-0.5) {$Q_{\n}$}; \node[font=\footnotesize] at (\i+0.5,0.35) {$Q_{\n}$};}
\foreach \i/\w in {0/1.9,1/1.35,2/0.9,3/0.55,4/0.3} \fill[hvt] (5.35,-\i-0.5-0.18) rectangle (5.35+\w,-\i-0.5+0.18);
\node[anchor=west,font=\footnotesize,align=left] at (5.3,0.45) {$N_Q$, the size of $N$ on the class};
\draw[-{Stealth[length=4pt]},thick] (7.55,-0.4)--(7.55,-4.6) node[midway,right,font=\footnotesize,align=left,text width=3.2cm] {$N_Q$ falls by a factor of order $\eta$ per forced-out vertex: the spread is \emph{across} classes, $\E[N]\,\E[1/N]=e^{\Theta(\bar\ell)}$};
\node[draw=hvtline,fill=hvtpale,rounded corners=2pt,align=left,text width=5.4cm,font=\footnotesize,anchor=north west] at (-0.6,-5.35) {\textbf{Diagonal blocks, within a class.} $N$ varies only by $e^{\pm O(L\eta\sqrt{\lambda_L})}$ (Proposition~\ref{prop:var}). They give $D$ and $R$ of Proposition~\ref{prop:classwise}; $R$ is small by the within-class concentration (V), Corollary~\ref{cor:V}. The regularity (B) of the bad weight is a statement about these blocks.};
\node[draw=black!40,fill=black!8,rounded corners=2pt,align=left,text width=5.4cm,font=\footnotesize,anchor=north west] at (5.2,-5.35) {\textbf{Off-diagonal blocks, between classes.} They give the cross-class term $X$, expanded in Lemma~\ref{lem:cross} and bounded through the class resolvent and unions of classes (Lemmas~\ref{lem:classres} and~\ref{lem:scales}), with the sketched Lemma~\ref{lem:typical} (T), the majorant from (B) and the pointwise bound (F).};
\end{tikzpicture}}
\caption{\small The class decomposition of Section~\ref{sec:seed-bad}, drawn schematically with
five classes. The configurations of a planted family are grouped into classes, on which the
forced-out set and the low-degree structure are constant. The bilinear form
$\langle\phi|A^{-1/2}|u\rangle$ that controls the good mass splits into blocks indexed by pairs
of classes. Because the test vector $u$ is adapted class by class, the large spread of $N$
across classes never meets a single inverse, and what remains are the within-class blocks
(shaded) and the cross-class blocks (grey).}\label{fig:classes}
\end{figure}

\begin{proposition}[class-wise bound]\label{prop:classwise}
Let $\phi$ be a normalized lit planted block vector, $\{Q\}$ the classes of its family,
$\phi_Q=\mathbf 1_Q\phi$, $N_Q>0$ constants, $v_Q=N\phi_Q$, and
$u=\sum_QN_Q^{-1/2}v_Q$. Then $u=S(g\phi)$ with $g=\sum_QN_Q^{-1/2}\mathbf 1_Q$,
$\langle u|S^+|u\rangle=\E[N/N_{Q(z)}]$, and the measurement outputs a good candidate with
probability
\[
\begin{gathered}\langle\chi|S|\chi\rangle\;\ge\;\frac{\bigl(D-R+X\bigr)_+^2}{\E[N/N_{Q(z)}]},\\
D=\sum_QN_Q^{-3/2}\,\E\bigl[N^2\mathbf 1_Q(N+\beta)^{-1/2}\bigr],\qquad
R=\sum_QN_Q^{-1/2}\,\bigl\|(1-N/N_Q)\phi_Q\bigr\|\,\E[N\mathbf 1_Q]^{1/2},\end{gathered}
\]
where $X=\sum_{Q\ne Q'}N_Q^{-1/2}\langle\phi_{Q'}|A^{-1/2}|v_Q\rangle$ is the cross-class
part of $\langle\phi|A^{-1/2}|u\rangle$. If $N_Q$ is the mean of $N$ on $Q$ under
$|\phi_Q|^2$, then $\E[N/N_Q]=1$, $R\le\rho:=\E[(1-N/N_{Q(z)})^2]^{1/2}$, and
$D\ge\E[\sqrt{N/(N+\beta)}]-O(\rho)$; so the bad mass is at most
$2\,\E[\beta/(N+\beta)]+O(\rho)+O(|X|)$.
\end{proposition}

\begin{proof}
For $g$ constant on classes, $E_Kg=\mathbf 1_Kg$ for every good $K$, so $S(g\phi)=Ng\phi$;
hence $u=S(g\phi)$, $v_Q=S(\phi_Q)$, and both lie in the range of $S$, with
$\langle u|S^+|u\rangle=\langle g\phi|S|g\phi\rangle=\E[Ng^2]$ and
$\langle v_Q|S^+|v_Q\rangle=\langle\phi_Q|S|\phi_Q\rangle=\E[N\mathbf 1_Q]$. Since
$\chi=A^{-1/2}\phi$ and $u$ is in the range of $S$, Cauchy--Schwarz in the inner product of
$S$ gives $\langle\chi|S|\chi\rangle\ge\langle\chi|u\rangle^2/\langle u|S^+|u\rangle$, and
$\langle\chi|u\rangle=\langle\phi|A^{-1/2}|u\rangle=\sum_QN_Q^{-1/2}\langle\phi_Q|A^{-1/2}|v_Q\rangle+X$.
Write $\phi_Q=N_Q^{-1}v_Q+r_Q$ with $r_Q=(1-N/N_Q)\phi_Q$; then
$\langle\phi_Q|A^{-1/2}|v_Q\rangle\ge N_Q^{-1}\langle v_Q|A^{-1/2}|v_Q\rangle-\|r_Q\|\,\|A^{-1/2}v_Q\|$.
By Lemma~\ref{lem:compare}, $v_Q=N\mathbf 1_Q\phi$ being in $F$ and in the range of $A$,
$\langle v_Q|A^{-1/2}|v_Q\rangle\ge\E[N^2\mathbf 1_Q(N+\beta)^{-1/2}]$; and since $A\ge S$,
$\|A^{-1/2}v_Q\|^2=\langle v_Q|A^{-1}|v_Q\rangle\le\langle v_Q|S^+|v_Q\rangle=\E[N\mathbf 1_Q]$.
This gives the bound. For the last statement, $\E[N/N_Q]=\sum_Q\|\phi_Q\|^2=1$ by the choice
of $N_Q$; $R\le(\sum_Q\|r_Q\|^2)^{1/2}(\sum_Q\E[N\mathbf 1_Q]/N_Q)^{1/2}=\rho$ by
Cauchy--Schwarz; $D=\E[(N/N_Q)^{3/2}\sqrt{N/(N+\beta)}]\ge\E[\sqrt{N/(N+\beta)}]-O(\rho)$;
and $1-(\E\sqrt x-\epsilon)^2\le1-(\E x)^2+2\epsilon\le2\E[1-x]+2\epsilon$ for
$x=N/(N+\beta)\in[0,1]$.
\end{proof}

The proposition replaces the inequality~\eqref{eq:biltarget} and the discussion of the
smoothness of $A^{-1/2}$ on rough vectors: no upper bound on $A^{-1/2}$ or $S^+$ at a
non-smooth vector enters, because every inverse sits on $u$ or $v_Q$, which are in the range
of $S$, and the within-class fluctuation $r_Q$ enters only through its norm; and the mass of
$\phi$ in $\ker A$ plays no role, because $v_Q$ is in the range of $A$. Computed in the four
cases of Table~\ref{tab:seed-small}, with $N_Q$ the class means: the family has $49$ to $194$
classes, $\E[N/N_Q]=1$, the numerator $\langle\phi|A^{-1/2}|u\rangle$ is $0.889$, $0.848$,
$0.874$, $0.935$ and the bound $\langle\phi|A^{-1/2}|u\rangle^2$ is $0.799$, $0.730$,
$0.769$, $0.877$ against the measured good mass $0.810$, $0.743$, $0.780$, $0.884$: the test
vector is nearly optimal. Of the numerator, the cross-class part $X$ is $+0.0013$, $+0.0013$,
$+0.0008$, $-0.0066$, and the provable diagonal bound $D-R$ is $0.805$, $0.726$, $0.786$,
$0.871$, the loss being the term $R$, which at these sizes is of order one because the
within-class fluctuation of $N$ is ($\rho$ is $0.15$ to $0.31$ where it is not zero).

What remains for the bad part is therefore:
\begin{itemize}
\item[(X)] the cross-class term $X\ge-o(1)$, which Section~\ref{sec:seed-cross} bounds up to two
class-local statements;
\item[(V)] the within-class concentration $\rho\to0$: the second moment of $N$ on a class,
proved in Corollary~\ref{cor:V} of Section~\ref{sec:seed-leak} through
Proposition~\ref{prop:blockvar} and the identification of the classes in
Lemma~\ref{lem:orbit} (the invariants of a class are the $L$-core and the pattern on the
pairs touching its complement).
\end{itemize}

\paragraph{The smoothness of $A^{-1/2}$ on the family, for the record.} Before
Proposition~\ref{prop:classwise}, the route to~\eqref{eq:biltarget} needed upper bounds
$\langle g\phi|A^{-1/2}|g\phi\rangle\le c\,\E[g^2(N+\beta)^{-1/2}]$ for $g$ a function of
$N$, reduced on the range of $S$ to $\langle Ew|S^+|Ew\rangle=o(\E[g^2/N])$ for the leak
vector $w=\sum_K\mathbf 1_K(g/N-\langle g/N\rangle_K)$, $E$ the projection onto the range,
through the exact identity
$\langle Eg|S^+|Eg\rangle=\E[g^2/N]+\sum_K\|(\mathbf 1_K-E_K)(g/N)\|^2-2\langle(1-E)(g/N)|(1-E)g\rangle+\langle Ew|S^+|Ew\rangle$
(from the variational formula $\langle v|S^+|v\rangle=\min\{\sum_K\|z_K\|^2:\sum_KE_Kz_K=v\}$).
Numerically the statement holds with room ($\langle Eg|S^+|Eg\rangle/\E[g^2/N]$ between
$0.96$ and $1.07$, $\langle Ew|S^+|Ew\rangle/\E[g^2/N]$ between $0.006$ and $0.012$, for
$k\le6$), but not for a local reason: the smallest nonzero eigenvalue of $S|_F$ falls to
$0.0002$ at $k=6$, the leak vector is not an approximate eigenvector of $S$, and what
distinguishes it from the near-kernel of $S|_F$ is degree in the edge pattern (the
near-kernel eigenvectors have $1$ to $7\%$ of their mass in the span of functions of at most
two pairs, against $97$ to $99\%$ for $N^{-1/2}g$). The statement is no longer needed.

\paragraph{Two exact bounds that do not apply.} For the record, two bounds that pass through
quadratic forms at a constant multiple of $\phi$, both exact, both defeated by the spread.
The first is Proposition~\ref{prop:bil} with $f=\bar N^{1/2}$ and the hypotheses listed
above; it needs $\E[(N^{1/2}-\bar N^{1/2})^2]=O(1)$. The second avoids every inverse.

\begin{proposition}[second-moment bound on a planted block]\label{prop:secondmoment}
Let $\phi$ be a normalized lit planted block vector, $\chi=A^{-1/2}\phi$ on the support of
$A$, $\kappa$ the mass of $\phi$ in $\ker A$, $\beta\ge0$ the function with
$T\phi=\beta\phi$ on the support of $\phi$ (the argument of Lemma~\ref{lem:Tfamily} applied
to the lit block), $(T\phi)_\perp=T\phi-\beta\phi$, and
\[
\begin{gathered}m_1=\langle\phi|A|\phi\rangle=\E[N+\beta],\qquad
m_2=\|A\phi\|^2=\E[(N+\beta)^2]+\|(T\phi)_\perp\|^2,\\
a=\langle\phi|A^{1/2}|\phi\rangle\ \ge\ m_1^2/m_2^{3/4}.\end{gathered}
\]
Then the measurement outputs a good candidate with probability at least
$\bigl(a\sqrt{\E[N]}/m_1-\sqrt{1-\kappa-a^2/m_1}\bigr)_+^{2}$, which is $1-o(1)$ when
$m_2/m_1^2\to1$ and $\E[\beta]=o(\E[N])$.
\end{proposition}

\begin{proof}
For any $c$, since $S\le A$,
$\|S^{1/2}\chi\|\ge c\|S^{1/2}\phi\|-\|A^{1/2}(\chi-c\phi)\|$, with
$\|S^{1/2}\phi\|^2=\E[N]$ ($S\phi=N\phi$) and
$\|A^{1/2}(\chi-c\phi)\|^2=1-\kappa-2ca+c^2m_1$ ($A^{1/2}\chi=\Pi_A\phi$); take $c=a/m_1$.
The values of $m_1,m_2$ follow from $A\phi=(N+\beta)\phi+(T\phi)_\perp$ with
$(T\phi)_\perp\perp F$. The bound on $a$ is H\"older's inequality for the spectral measure
$\nu$ of $\phi$ under $A$: $m_1\le(\int\lambda^{1/2}d\nu)^{1/2}(\int\lambda^{3/2}d\nu)^{1/2}$
and $\int\lambda^{3/2}d\nu\le m_2^{3/4}$. If $m_2/m_1^2\to1$ then $a^2/m_1\ge(m_1^2/m_2)^{3/2}
\to1$ and $\kappa\le1-a^2/m_1\to0$.
\end{proof}

In the seed regime $m_2/m_1^2=e^{\Theta(\bar\ell)}$, both because of the spread of $N$ and
because of $\|(T\phi)_\perp\|^2$: the window projections of $\phi$ for two bad candidates
overlap off the family only when the candidates share a ghost vertex, the overlaps are all
nonnegative (the sign of $(\Pi_K\phi)(z)$ is $(-1)^{|z\cap E(C)|+|(z\triangle z')\cap{\rm ghost}(K)|}$,
and $z\triangle z'\subseteq{\rm ghost}(K)\cap{\rm ghost}(K')$ on the overlap), and for a ghost
of degree $d\ge2L$ at $z'$ the pairs of candidates keeping disjoint $L$-sets of its
neighbours contribute $\approx e^{-\mu}\Pr[K,K'\ {\rm lit}]$ each, a total exceeding
$\E[N]^2$ by a factor $1/\Pr[\text{a random $k'$-subset is lit}]=e^{\Theta(\bar\ell)}$. At
$n\le6$ the bound gives a good mass of $0.33$ to $0.38$ against the measured $0.74$ to $0.88$.

\paragraph{Numerical routes to the bilinear form.} Four expansions of
$\langle N^{1/2}\phi|A^{-1/2}|\phi\rangle$ were computed in the cases of
Table~\ref{tab:seed-small}. (a) With $P=S^{-1/2}-A^{-1/2}\ge0$,
$\langle N^{1/2}\phi|A^{-1/2}|\phi\rangle\ge\langle N^{1/2}\phi|S^{-1/2}|\phi\rangle-\sqrt{\langle N^{1/2}\phi|P|N^{1/2}\phi\rangle\langle\phi|P|\phi\rangle}$
is tight to $0.002$ but loses the factor $(\E[N^{1/2}]\E[N^{-1/2}])^{1/2}$ in the limit, by
the spread. (b) The resolvent identity
$A^{-1/2}=S^{-1/2}-\pi^{-1}\int_0^\infty s^{-1/2}(S+s)^{-1}T(A+s)^{-1}ds$ gives
\eqref{eq:biltarget} to first order with no loss from the spread, the subtracted term being
$\tfrac12\E[\beta/N]$ up to the leak by Lemma~\ref{lem:Tfamily}, but as a Neumann series in
$T_{\rm eff}=T_{11}-T_{10}(T_{00}+s)^{-1}T_{01}$ (the Schur complement removing the kernel of
$S$) it does not converge at these sizes: terms $+0.99,-0.17,+0.14,-0.15$ at $(5,4,3,4)$
against the exact $0.885$, the growth coming from the small eigenvalues of $S$ on vectors
that have left the family. (c) Around $D=S+M_\beta$, in powers of $T-M_\beta$, it converges:
terms $+0.869,+0.009,+0.018,-0.0005,+0.005,-0.001$ at $(5,4,3,4)$ against $0.908$, with
zeroth order $0.002$ to $0.004$ above the target in every case and the first two corrections
positive; the first-order term is entirely the Schur-complement term through the kernel of
$D$, which is Lemma~\ref{lem:compare} in disguise. (d) The quantities of (S) above. None of
the four is a proof; (b) and (c) are the candidates for one, since their first orders do
not see the spread.

\begin{table}[t]
\centering\small
\begin{tabular}{ccccccccc}
\toprule
$(n,k,k',t)$ & lit weight & bad & $=\ \parallel$ & $+\ \perp$ & $+$ cross & $\E[g^2\beta]$ & ideal \eqref{eq:ideal} & leak \eqref{eq:leak}\\
\midrule
(5,4,3,4) & 0.526 & 0.190 & 0.303 & 0.033 & $-0.146$ & 0.303 & 0.236 & 0.005\\
(5,4,3,6) & 0.665 & 0.257 & 0.364 & 0.030 & $-0.137$ & 0.364 & 0.302 & 0.005\\
(6,4,3,4) & 0.336 & 0.219 & 0.388 & 0.043 & $-0.212$ & 0.388 & 0.308 & 0.004\\
(6,5,4,4) & 0.480 & 0.115 & 0.258 & 0.041 & $-0.184$ & 0.258 & 0.214 & 0.0003\\
(6,5,4,5) & 0.593 & 0.117 & 0.262 & 0.044 & $-0.190$ & 0.272 & 0.213 & 0.002\\
\bottomrule
\end{tabular}
\caption{The pretty good measurement on the lit part of the planted mixture $\Omega_C$,
computed exactly with $L=1$; all masses are divided by the lit weight. ``bad'' is the
probability of a bad candidate, split by the support of $\chi=A^{-1/2}\phi$; $\E[g^2\beta]$
is the bound of Lemma~\ref{lem:Tfamily} for the on-block part, with $g=\chi_\parallel/\phi$;
the null outcome has probability below $10^{-3}$ in every row. The last column is the leak of
$A_{\rm good}$ on the same vectors.}\label{tab:seed-small}
\end{table}

\begin{table}[t]
\centering\small
\begin{tabular}{cccccc}
\toprule
$k$ & $\eta k$ & $\mu=3.5$ & $\mu=4.5$ & $\mu=5.5$ & $(L\eta)^2\lambda_L/4$ at $\mu=4.5$\\
\midrule
40 & 2 & 0.004 & 0.008 & 0.004 & 0.011\\
40 & 3 & 0.001 & 0.008 & 0.007 & 0.025\\
40 & 4 & 0.004 & 0.027 & 0.007 & 0.045\\
\bottomrule
\end{tabular}
\caption{The leak \eqref{eq:leak} in the product model, $L=2$, by Monte Carlo over $25$ lit
configurations with up to $30$ sampled lit candidates each ($\ln40=3.69$); at $k=30$,
$\eta k=3$, the values are $0.001$, $0.010$, $0.014$ at $\mu=3,4,5$. The last column is the
prediction of Proposition~\ref{prop:var}.}\label{tab:seed-leak}
\end{table}

\section{The cross-class term}\label{sec:seed-cross}

The term $X$ of Proposition~\ref{prop:classwise} is bounded in three steps.
Lemma~\ref{lem:cross} expands the resolvent of $A$ around its class-diagonal part and
reduces $X$ to two quantities of each class, the bad form $t_Q$ on the class resolvent and
the excess $e_Q$ of the true resolvent over the class-diagonal one. Lemma~\ref{lem:classres}
bounds both by one object, the bad form on the resolvent of $S$ alone on the class, which it
computes through a Markov operator; the bound is sharp. Lemma~\ref{lem:scales} removes the
correlation degree, at the cost of a Kantorovich ratio of $\sqrt N$ under the natural
weights; restricting the test vector to the typical classes of a block makes that ratio
polynomial in $k$ (Lemma~\ref{lem:typical}), and the cross term is then $o(1)$ for $L$ large
enough, with (B), a pointwise bound (F) on the first-order excess, and the routine steps of
Lemma~\ref{lem:typical} as what remains; Lemma~\ref{lem:first} bounds the first-order term after
integration over $s$ and is evidence for (F). The local
analysis by scales and chains is in Appendix~\ref{app:record}. Sections~\ref{sec:seed-first} to~\ref{sec:seed-unions} continue the bound on $X$: the first-order term and the bad form, the class resolvent and the integrated hypothesis it needs, the low spectrum of the walk behind that hypothesis, and unions of classes.

\paragraph{Structure.} $S$ is block-diagonal in the classes, so the
coupling is through $T$ alone, and it is small for a structural reason: in the three cases
with $L=3$ every consistent set of a bad candidate meets the family in a single
configuration, so $T_{FF}$ is exactly class-diagonal and $X$ comes entirely through
$F^\perp$, at second order in $T$; in the fourth case consistent sets straddle classes with
$22\%$ of their weight, yet only $0.5\%$ of $\|T_{FF}\|_F^2$ is off the class diagonal, and
the first-order term through $A_{FF}$ is $-0.003$ of the $-0.0066$. With $\tilde u=\sum_QN_Q^{-1}v_Q$, which is in the range of $S$ and differs from $\phi$ by
$r=\sum_Qr_Q$, $\langle\phi|A^{-1/2}|u\rangle\ge\langle\tilde u|A^{-1/2}|u\rangle-\rho$
exactly, and $\langle\tilde u|A^{-1/2}|u\rangle=\sum_{Q,Q'}N_{Q'}^{-1}N_Q^{-1/2}G_{Q'Q}$ with
$G_{Q'Q}=\langle v_{Q'}|A^{-1/2}|v_Q\rangle$; $X$ is the off-diagonal part of this sum.
Computed per block (the planted state $\Omega_C$ is a mixture over the outside pattern, so
there are no terms between blocks), the largest entry $|G_{Q'Q}|/\sqrt{G_{QQ}G_{Q'Q'}}$,
$Q\ne Q'$, is $0.0095$, $0.0095$, $0.0095$, $0.0124$ in the four cases, and $X$ is $0.3$ to
$3\%$ of $\E[\beta/(N+\beta)]$. A uniform relative bound on the off-diagonal entries is
not what a proof needs: the weights $N_{Q'}^{-1}N_Q^{-1/2}$ vary across classes by the
spread of $N$, and Cauchy--Schwarz with them brings back the Kantorovich factor. The
following exact expansion isolates what is needed.

\begin{lemma}[expansion of the cross term]\label{lem:cross}
Let $P_Q$ be the projection onto the vectors supported on class $Q$, $P_\perp$ the
projection onto $F^\perp$, $A_0=S+\sum_QP_QTP_Q+P_\perp TP_\perp$, $E=A-A_0$,
$R_0=(A_0+s)^{-1}$, $R=(A+s)^{-1}$ for $s>0$, and $x_Q=R_0v_Q$. Then $x_Q$ is supported on
$Q$, and for $Q\ne Q'$
\[
\langle v_{Q'}|R|v_Q\rangle=-\langle x_{Q'}|T|x_Q\rangle+\langle Ex_{Q'}|R|Ex_Q\rangle,
\]
where, with $t_Q=\langle x_Q|T|x_Q\rangle$ and $e_Q=\langle Ex_Q|R|Ex_Q\rangle$,
\[
e_Q=\langle v_Q|(R-R_0)|v_Q\rangle\ge0,\qquad
|\langle x_{Q'}|T|x_Q\rangle|\le\sqrt{t_Qt_{Q'}},\qquad
|\langle Ex_{Q'}|R|Ex_Q\rangle|\le\sqrt{e_Qe_{Q'}}.
\]
\end{lemma}

\begin{proof}
$S$ preserves each $P_QF$, since the window blocks of good candidates lie inside classes,
and the pinched $T$ does by construction; so $R_0$ preserves each $P_QF$ and $F^\perp$,
$x_Q$ is supported on $Q$, and $\langle v_{Q'}|R_0|v_Q\rangle=0$. The resolvent identity
applied twice gives $R=R_0-R_0ER_0+R_0ERER_0$, whence the displayed identity, with
$\langle x_{Q'}|E|x_Q\rangle=\langle x_{Q'}|T|x_Q\rangle$ because the pinched part of $E$
vanishes between distinct classes. On the diagonal, $\langle x_Q|E|x_Q\rangle=t_Q-t_Q=0$,
so $\langle v_Q|R|v_Q\rangle=\langle v_Q|R_0|v_Q\rangle+e_Q$. The rest is Cauchy--Schwarz.
\end{proof}

The first-order term vanishes unless a bad window meets both classes; in the three cases
with $L=3$ it is zero on every block. Set
$\rho_{QQ'}(s)=|\langle Ex_{Q'}|R|Ex_Q\rangle|/\sqrt{e_Qe_{Q'}}\le1$, and likewise
$\rho^{(1)}_{QQ'}$ with $t$ in place of $e$. Since
$N_{Q'}^{-1}N_Q^{-1/2}\sqrt{e_Qe_{Q'}}\le\tfrac12(N_Q/N_{Q'})^{1/4}(N_Q^{-3/2}e_Q+N_{Q'}^{-3/2}e_{Q'})$
by the arithmetic--geometric mean inequality, with
\[
D=\sup_s\max_Q\sum_{Q'\ne Q}\rho_{QQ'}(s)\max(N_Q/N_{Q'},N_{Q'}/N_Q)^{1/4}
\]
and $D^{(1)}$ the same with $\rho^{(1)}$, the cross term satisfies, exactly,
\begin{equation}\label{eq:crossbound}
|X|\le\frac2\pi\int_0^\infty\Bigl[D^{(1)}\sum_QN_Q^{-3/2}t_Q+D\sum_QN_Q^{-3/2}e_Q\Bigr]_{s=x^2}dx .
\end{equation}
Both class quantities are bounded by one object, the $\beta$-weighted size of the class
resolvent of $S$ alone.

\begin{lemma}[the class resolvent]\label{lem:classres}
Let $Q$ be a class, $N_Q=\E[N\mid Q]$, $\rho_Q^2=\E[(1-N/N_Q)^2\mid Q]$,
$b_Q=\max_Q\beta/\E[\beta\mid Q]$, and let $g_0$ be the function on $Q$ with
$(S+s)^{-1}v_Q=g_0\phi_Q$. Then for every $s>0$
\[
t_Q\le\hat t_Q,\qquad e_Q\le\hat t_Q,\qquad
\hat t_Q:=\E[\beta g_0^2\mathbf 1_Q]\le(1+\rho_Q\sqrt{b_Q})^2\,\E[\beta\mathbf 1_Q]\Bigl(\frac{N_Q}{N_Q+s}\Bigr)^2 .
\]
\end{lemma}

\begin{proof}
On the vectors supported on $Q$ let $B_0=S+s$ and $T_Q=P_QTP_Q$, so that
$x_Q=(B_0+T_Q)^{-1}v_Q$ and $g_0\phi_Q=B_0^{-1}v_Q$ (the function $g_0$ exists because
$S\phi_Q=N\phi_Q$ puts $v_Q$ in the range of $S$ on $Q$). With $\Gamma=B_0^{-1/2}T_QB_0^{-1/2}\ge0$,
\[
(B_0+T_Q)^{-1}T_Q(B_0+T_Q)^{-1}=B_0^{-1/2}\frac\Gamma{(1+\Gamma)^2}B_0^{-1/2}\le B_0^{-1}T_QB_0^{-1},
\]
so $t_Q\le\langle g_0\phi_Q|T|g_0\phi_Q\rangle\le\hat t_Q$, the second step by Lemma~\ref{lem:Tfamily}: the bad part has left the resolvent.

For $e_Q$, split the space into the vectors supported on $Q$ and their complement. $S$ has
no off-diagonal block, so $A+s=\begin{pmatrix}B&T_{Q\bar Q}\\T_{\bar QQ}&A_{\bar Q\bar Q}+s\end{pmatrix}$
with $B=B_0+T_Q$, and the Schur complement gives $P_QRP_Q=(B-\Sigma)^{-1}$ with
$\Sigma=T_{Q\bar Q}(A_{\bar Q\bar Q}+s)^{-1}T_{\bar QQ}$, while $P_QR_0P_Q=B^{-1}$. Now
$0\le\Sigma\le T_{Q\bar Q}(T_{\bar Q\bar Q}+s)^{-1}T_{\bar QQ}\le T_Q$, the first because
$A_{\bar Q\bar Q}\ge T_{\bar Q\bar Q}$ and the second by the positivity of $T+sP_{\bar Q}$.
Writing $(B-\Sigma)^{-1}-B^{-1}=B^{-1/2}\bigl[(1-\hat\Gamma)^{-1}-1\bigr]B^{-1/2}$ with
$\hat\Gamma=B^{-1/2}\Sigma B^{-1/2}\le\hat\Gamma_T=B^{-1/2}T_QB^{-1/2}<1$, and using that
$c\mapsto(1-c)^{-1}$ is operator monotone on $[0,1)$,
\begin{align*}
e_Q=\langle v_Q|(B-\Sigma)^{-1}-B^{-1}|v_Q\rangle&\le\langle v_Q|(B-T_Q)^{-1}-B^{-1}|v_Q\rangle
=\langle v_Q|B_0^{-1}-(B_0+T_Q)^{-1}|v_Q\rangle\\
&=\langle v_Q|B_0^{-1/2}\frac\Gamma{1+\Gamma}B_0^{-1/2}|v_Q\rangle\le\langle g_0\phi_Q|T|g_0\phi_Q\rangle\le\hat t_Q .
\end{align*}
In words: the coupling of a class to the rest of the space, whatever it is, costs at most
what dropping the bad part from the class resolvent costs.

To find $g_0$, write $S=N\Pi$ on the family, where $(\Pi g)(z)=N(z)^{-1}\sum_{K\ni z}(E_Kg)(z)$ is
the Markov operator of the walk that picks a lit good candidate uniformly and resamples its
window; $\Pi\mathbf 1=\mathbf 1$, $\Pi$ is self-adjoint and nonnegative on $L^2(Nw)$ (its
form is $\langle g\phi|S|g\phi\rangle$), and it preserves $Q$. The equation
$(S+s)g_0\phi_Q=N\phi_Q$ reads $(\Pi+s/N)g_0=\mathbf 1$ on $Q$. If $N$ were constant on $Q$
the solution would be the constant $c=N_Q/(N_Q+s)$. In general $g_0=c+\delta$ with
$(\Pi+s/N)\delta=\mathbf 1-c(1+s/N)=\frac s{N_Q+s}\bigl(1-\frac{N_Q}N\bigr)$. Pairing with
$\delta$ in $L^2(Nw)$ and using $\langle\delta,\Pi\delta\rangle_{Nw}\ge0$,
\[
s\,\E[\delta^2\mathbf 1_Q]\le\frac s{N_Q+s}\,\E[\delta(N-N_Q)\mathbf 1_Q]
\le\frac s{N_Q+s}\,\E[\delta^2\mathbf 1_Q]^{1/2}\,\E[(N-N_Q)^2\mathbf 1_Q]^{1/2},
\]
so $\E[\delta^2\mathbf 1_Q]\le c^2\rho_Q^2\E[\mathbf 1_Q]$. Finally
$\E[\beta g_0^2\mathbf 1_Q]\le(1+\epsilon)c^2\E[\beta\mathbf 1_Q]+(1+\epsilon^{-1})\max_Q\beta\cdot c^2\rho_Q^2\E[\mathbf 1_Q]$,
and the choice $\epsilon=\rho_Q\sqrt{b_Q}$ gives the lemma.
\end{proof}

The last inequality is sharp: in the four cases the largest ratio of
$\langle g_0\phi_Q|T|g_0\phi_Q\rangle$, hence of $\hat t_Q$, to the bound over classes and $s$ is
$1.000$ (approached as $s\to\infty$), and
$\max_Q(1+\rho_Q\sqrt{b_Q})^2$ is $1.62$, $1.88$, $1.62$, $1.00$ (in the fourth case $N$ is
constant on every class). The first two are not: $t_Q$ and $e_Q$ are at most $0.41$ and $0.75$ of
$\langle g_0\phi_Q|T|g_0\phi_Q\rangle$, and over the $s$-integral $\sum_QN_Q^{-3/2}e_Q$ is
$0.13$, $0.09$, $0.18$, $0.32$ of $\sum_QN_Q^{-3/2}\langle g_0\phi_Q|T|g_0\phi_Q\rangle$.
In what follows $\hat t_Q$ may be read as $\langle g_0\phi_Q|T|g_0\phi_Q\rangle$, the
quantity the proof bounds $t_Q$ and $e_Q$ by before the last step: the local analysis holds
verbatim with it, and Lemma~\ref{lem:scales} is stated for any majorant $h_Q$ of it.

\paragraph{What the chain needs from a class.} The last step of
Lemma~\ref{lem:classres} is useless in the regime: by Lemma~\ref{lem:orbit}(ii) the main
class contains the complete pattern on $E(U)$, where every candidate is lit and
$\beta/\E[\beta\mid Q]$ is of order $\binom ma/N_Q=e^{(1+o(1))L\eta'\lambda_L}\to\infty$ for
$\lambda<\frac12$, so $b_Q$ is not bounded, and the pointwise form
$\beta\le b'(\E[\beta\mid Q]/N_Q)N$ is not available either (in the case $(6,5,4,4)$ the
main class has $N$ constant and $\beta$ varying by the factor $1.71$). Two exact facts
replace it. First, in the product model
\[
\beta(z)=\sum_{K\ {\rm bad}}\pi_K\,\mathbf 1[K\text{ lit at }z],\qquad
\pi_K=\Pr_{E(K)}\bigl[u|_{E(K)\setminus E(C)}=z'|_{E(K)\setminus E(C)}\ \big|\ K\text{ lit under }u\bigr],
\]
with $u$ the product pattern on $E(K)$: the ratio $W_y/V_y$ of Lemma~\ref{lem:Tfamily} is a
conditional probability inside the window, and the product measure factorizes over $E(K)$
and its complement, so $\pi_K$ depends on $K$ and $z'$ but not on $z$; $\beta$ and $N$ are
both monotone lit-counts. Second, the quantity the chain uses is
$\langle g_0\phi_Q|T|g_0\phi_Q\rangle$, of which $\hat t_Q=\E[\beta g_0^2\mathbf 1_Q]$ is only
the Cauchy--Schwarz majorant of Lemma~\ref{lem:Tfamily}, and the true quantity sees
$g_0$ only through its averages over the consistent sets. What is needed is
\begin{equation}\label{eq:Bform}
\begin{gathered}\text{(B)}\qquad\langle g_0\phi_Q|T|g_0\phi_Q\rangle\le b\,c^2\,\E[\beta\mathbf 1_Q],\qquad c=\frac{N_Q}{N_Q+s},\\
\text{on the main classes, for a constant }b\text{ and all }s>0,\end{gathered}
\end{equation}
and the two lemmas that follow reduce it to a counting statement and a comparison of
quadratic forms. Throughout, on the class, $G=\sum_KE_K$ is $S$ in $L^2(w)$ (the sum of the
good window projections, $G\mathbf 1=N$), $g_0=(G+s)^{-1}N$, and $u=N-N_Q$.

\paragraph{The class resolvent and its mean-field value.} When all window projections
coincide, $(\Pi+s/N)g_0=\mathbf 1$ solves to $g_0=N/(\bar N+s)$ with
$\bar N=\E[N^2\mid Q]/\E[N\mid Q]$; so $g_0$ is not bounded in the regime (it is
$N_{\max}/N_Q$ at the complete pattern) but tracks $cN/N_Q$, and in $L^2$ this is exact.

\begin{lemma}[the class resolvent and its mean-field value]\label{lem:meanfield}
On a class $Q$, for every $s>0$, with $c=N_Q/(N_Q+s)$,
\[
g_0=c\,\frac N{N_Q}-\frac c{N_Q}\,(G+s)^{-1}G\,(N-N_Q),\qquad
\Bigl\|g_0-c\frac N{N_Q}\Bigr\|_w\le c\,\rho_Q ,
\]
where $\rho_Q^2=\E[(N/N_Q-1)^2\mid Q]$ as in Corollary~\ref{cor:V}. In particular
$g_0\to cN/N_Q$ in $L^2(w)$ uniformly in $s$ as $\rho_Q\to0$.
\end{lemma}

\begin{proof}
$GN=N_QN+G(N-N_Q)$ since $G\mathbf 1=N$, so
$(G+s)(cN/N_Q)=c\,N(N_Q+s)/N_Q+(c/N_Q)G(N-N_Q)=N+(c/N_Q)G(N-N_Q)$; apply $(G+s)^{-1}$.
The operator $(G+s)^{-1}G$ has norm at most $1$ in $L^2(w)$ because $G\ge0$.
\end{proof}

\paragraph{The bad weight as a form on block averages.} For a bad candidate $K$ with planted
part $J=K\cap C$, the consistent set of a block $y$ is
$Y=\{z:\ z=y\text{ off }E(J),\ K\text{ lit}\}$, a resampling of $E(J)$ with everything else
fixed; write $E_J$ for the $w$-conditional expectation onto functions constant on these sets
and supported on $\{K\text{ lit}\}$, and
\[
G_{\rm bad}=\sum_{K\ {\rm bad}}\pi_K\,E_{J_K},\qquad
\langle f,G_{\rm bad}f\rangle_w=\sum_{K\ {\rm bad}}\pi_K\,\E_w\bigl[\mathbf 1_K\,(E_{J_K}f)^2\bigr],
\]
the bad analogue of $G$, with $G_{\rm bad}\mathbf 1=\beta$ as $G\mathbf 1=N$.

\begin{lemma}[the bad form]\label{lem:badform}
With $g_0$ supported on the class,
\[
\langle g_0\phi_Q|T|g_0\phi_Q\rangle=\langle g_0,G_{\rm bad}g_0\rangle_w
\le2\frac{c^2}{N_Q^2}\,\E[\beta N^2\mathbf 1_Q]+2\,\langle e,G_{\rm bad}e\rangle_w ,
\qquad e=g_0-c\frac N{N_Q},
\]
and the good form of $e$ is controlled by the between-block variance of $N$:
\[
\langle e,Ge\rangle_w\le\frac{c^2}{N_Q^2}\,\langle u,Gu\rangle_w
=\frac{c^2}{N_Q^2}\sum_{K\ {\rm good}}\E_w\bigl[\mathbf 1_K(E_KN-N_Q)^2\bigr]
=:c^2\rho_b^2\,\E[N\mathbf 1_Q],\qquad u=N-N_Q .
\]
\end{lemma}

\begin{proof}
In Lemma~\ref{lem:Tfamily}, $\langle g_0\phi|\hat\Phi'_{K,y}\rangle=\pm V_y^{-1/2}\sum_{z\in Y}g_0(z)w(z)=\pm(W_y/\sqrt{V_y})\,E_Yg_0=\pm\sqrt{W_y\pi_K}\,E_Yg_0$,
so $\langle g_0\phi|T|g_0\phi\rangle=\sum_K\pi_K\sum_yW_y(E_Yg_0)^2=\sum_K\pi_K\E_w[\mathbf 1_K(E_{J_K}g_0)^2]$,
the blocks $y$ of $K$ partitioning $\{K\text{ lit}\}$. The split is $(x+y)^2\le2x^2+2y^2$ with
$\langle N,G_{\rm bad}N\rangle_w=\sum_K\pi_K\E_w[\mathbf 1_K(E_{J_K}N)^2]\le\sum_K\pi_K\E_w[\mathbf 1_KN^2]=\E[\beta N^2\mathbf 1_Q]$
by Jensen. For the good form, $G^{1/2}e=-(c/N_Q)\,G(G+s)^{-1}\,G^{1/2}u$ by
Lemma~\ref{lem:meanfield}, since $G^{1/2}$ commutes with $(G+s)^{-1}G$, and
$\|G(G+s)^{-1}\|\le1$; and $\langle u,Gu\rangle_w=\sum_K\E_w[\mathbf 1_K(E_Ku)^2]$ with
$E_Ku=E_KN-N_Q$ on $\{K\text{ lit}\}$.
\end{proof}

\paragraph{The hypotheses (M) and (C).} Write $P=G(G+s)^{-1}$, so that $0\le P\le1$ in
$L^2(w)$, $P$ commutes with $G$, and $e=-(c/N_Q)Pu$. The bad form of $u$ itself is a
counting quantity, by Jensen on each consistent set:
\[
\langle u,G_{\rm bad}u\rangle_w=\sum_{K\ {\rm bad}}\pi_K\,\E_w\bigl[\mathbf 1_K(E_{J_K}N-N_Q)^2\bigr]
\le\E[\beta(N-N_Q)^2\mathbf 1_Q]\le(C_M+1)\,N_Q^2\,\E[\beta\mathbf 1_Q]
\]
under
\begin{itemize}
\item[(M)] $\E[\beta N^2\mathbf 1_Q]\le C_M\,N_Q^2\,\E[\beta\mathbf 1_Q]$ on the main classes
(a third-moment count: two good candidates and one bad one lit together;
$\E[\beta N^2\mathbf 1_Q]=\sum_K\pi_K\Pr[K\text{ lit}]\E[N^2\mid K\text{ lit}]$, and
conditioning on a bad candidate being lit is a minimum-degree tilt on its $k'-j$ planted
vertices, with the ghosts' boost, of the form of Lemma~\ref{lem:lnN}; Proposition~\ref{prop:M} with
Lemma~\ref{lem:ghostcount});
\item[(C)] $\langle Pu,G_{\rm bad}Pu\rangle_w\le C_P^2\,\langle u,G_{\rm bad}u\rangle_w$ for all
$s>0$: the resolvent contraction $P$ is bounded in the seminorm of the bad form, on the
fluctuation $u$.
\end{itemize}
Only the absolute form is used,
\begin{itemize}
\item[(C$'$)] $\langle Pu,G_{\rm bad}Pu\rangle_w\le C'\,N_Q^2\,\E[\beta\mathbf 1_Q]$ for all $s>0$,
\end{itemize}
which (C) implies with $C'=C_P^2(C_M+1)$; in the regime the bad form of $u$ is only $O(\sigma^2)N_Q^2\E[\beta\mathbf 1_Q]$ with $\sigma=L\eta'\sqrt{\lambda_L}$
(Lemma~\ref{lem:badu}), so (C$'$) allows $C_P$ as large as $O(1/\sigma)$.
Then $\langle e,G_{\rm bad}e\rangle_w\le C_P^2(C_M+1)c^2\E[\beta\mathbf 1_Q]$ (or $\le C'c^2\E[\beta\mathbf 1_Q]$ under (C$'$)) and, by
Lemma~\ref{lem:badform}, \eqref{eq:Bform} holds with $b=2C_M+2C_P^2(C_M+1)$ (or $b=2C_M+2C'$). If $G$ and
$G_{\rm bad}$ commuted, (C) would hold with $C_P=1$, exactly as the good-form bound of
Lemma~\ref{lem:badform}; they do not, because the consistent sets of $K=J\cup\{g\}$
resample $E(J)$ under ``$K$ lit'' while the blocks of $\tilde K=J\cup\{x\}$ resample $E(J)$
and the row of $x$ under ``$\tilde K$ lit'', and neither condition implies the other; and no
form inequality $G_{\rm bad}\le\lambda_1G+\lambda_0$ with useful constants holds, since on
the indicator of a configuration near the complete pattern the bad form exceeds the good
one by the inverse weight of a row. In the four computed cases, over all main classes and
$s$: $\langle e,Ge\rangle/(c^2\E[N\mathbf 1_Q])\le0.068$ with the bound of
Lemma~\ref{lem:badform} tight (ratio $0.9995$); $\langle e,G_{\rm bad}e\rangle/(c^2\E[\beta\mathbf 1_Q])\le0.064$;
(C) holds with $C_P=1$ on $u$ (ratio $\le0.995$) while $P$ is not a contraction of the bad
seminorm on general vectors (ratios to $1.74$); $\langle u,G_{\rm bad}u\rangle/(N_Q^2\E[\beta\mathbf 1_Q])\le0.095$;
and $\langle g_0\phi_Q|T|g_0\phi_Q\rangle/(c^2\E[\beta\mathbf 1_Q])\le1.17$, essentially the
mean-field value.

\paragraph{The hypothesis (M).} The $N$-part of (M) is the case $p=3$ of
Corollary~\ref{cor:V}; the bad part follows from the same machinery and the
exchangeability of the class law. For a bad candidate $K=J\cup G$ ($G$ the ghosts, $|G|=j$)
let $R_K=U\setminus J$, $r_K=|R_K|\le a+\ell+j$, and $E_K=\{K\text{ lit}\}$. On $\mathcal Q(U,z_F)$, $E_K$ is
the event that every $v\in J\cap U$ keeps at least $L-h_v$ neighbours in $J\cap U$, with
$h_v$ its number of neighbours in $K\setminus U$, which the fixed patterns determine: that
is, $R_K$ is a lit removed set of the $L$-core $G[U]$, except that the constraints at the set
$B_K$ of vertices with $h_v\ge1$ are relaxed.
Write $\mathrm{mass}_j(Q)=\sum_{K:|G|=j}\pi_K\Pr[E_K\cap Q]$, so that $\E[\beta\mathbf 1_Q]=\sum_{j\ge1}\mathrm{mass}_j(Q)$, and
$j_2=k^{(1+\lambda)/2-2\delta}$ with $\delta>0$ fixed and small.
\begin{itemize}
\item[(G)] (the ghost count) $|B_K|\le jC_1\mu$ for every bad $K$, and
$e^{2M_1}\sum_{j>j_2}\mathrm{mass}_j(Q)=o(\mathrm{mass}_1(Q))$.
\end{itemize}
Only the tail beyond $j_2$ enters: for $j\le j_2$ the proof below needs no comparison between
the $j$. (G) holds on the main classes whose outside pattern is typical (Lemma~\ref{lem:ghostcount}).

\begin{proposition}[the hypothesis (M)]\label{prop:M}
In the regime of Corollary~\ref{cor:V}, for $\lambda>\frac13$, let $Q$ be a main class with
$|\ell-\bar\ell|\le\bar\ell^{2/3}$. Then for every bad candidate $K$ with $r_K\le m/(4L)$,
\[
\E[N^2\mid E_K,\mathcal Q(U,z_F)]\le N_Q^2\exp\Bigl(2L\eta'\lambda_L\bigl(1-e^{-Lr_K/m}\bigr)+s^2(1+o(1))+o(1)\Bigr),
\]
uniformly in $K$; and, wherever (G) holds (by Lemma~\ref{lem:ghostcount}, on the main classes with
$z_F\in\mathcal Z_F$), (M) holds with $C_M=1+o(1)$:
$\E[\beta N^2\mathbf 1_Q]\le(1+o(1))N_Q^2\E[\beta\mathbf 1_Q]$.
\end{proposition}

\begin{proof}
\emph{Exchangeability.} Given $z_F$, the pattern on $E(U)$ is $G(m,p)$ conditioned on
minimum degree $L$ (Lemma~\ref{lem:orbit}(i)), a law invariant under the permutations of
$U$, and $N$ is a symmetric function of $G[U]$. Let $r=r_K$, $b=|B_K|$, and
$E^0\subseteq E_K\subseteq E^-$ the events that $R_K$ is lit with all constraints, resp.\ with the
constraints at $B_K$ dropped. Averaging over the permutations of $U$, for every symmetric
$f\ge0$,
\[
\E[f\mathbf 1_{E^0}]=\frac{\E[fN_r]}{\binom mr},\qquad
\E[f\mathbf 1_{E^-}]\le\E\bigl[f\,\tilde N_{r,b}\bigr],\quad
\tilde N_{r,b}=\frac1{\binom mr}\sum_{|R|=r}\Bigl(\frac b{m-r}\Bigr)^{|V(R)|},
\]
where $N_r$ is the number of lit $r$-subsets and $V(R)$ the set of vertices whose constraint
$R$ violates: a pair $(R,B)$ of disjoint sets with all violations of $R$ inside $B$ is counted
$\binom{m-r-|V(R)|}{b-|V(R)|}\le\binom{m-r}b(b/(m-r))^{|V(R)|}$ times. For $r=a$ and $b=0$ this
says $\E[N^2\mid E^0]=\E N^3/\E N$, which is at most $(1+o(1))N_Q^2$ by Corollary~\ref{cor:V}.

\emph{Bounds on the counts.} The proof of Lemma~\ref{lem:Nupper} applies to $\tilde N_{r,b}$, the
indicator that $v$ is fine being replaced by the decreasing function
$1-(1-\frac b{m-r})\mathbf 1[N(v)\cap R'\ne\emptyset]$, so that negative association still applies:
$\ln\tilde N_{r,b}\le-(1-\tfrac bm)\,t\,(m_L-Y_2)_++2t|W|(\eta_r+m_L/m)$ with
$t=Lr/m$ and $\eta_r=r/m$, for $t\le\frac14$. Lemma~\ref{lem:lnN} with $r$ in place of $a$, on the typical set
$\mathcal T$ of the proof of Proposition~\ref{prop:blockvar}, gives
$\ln(N_r/\binom mr)\ge-tm_L-o(1)$ there; its hypotheses hold for $t\le\frac14$.

\emph{The ratio.} So, with $X=L\eta'm_L$ as in Proposition~\ref{prop:blockvar} and Lemma~\ref{lem:Nupper} for $N$,
\[
\E[N^2\mid E_K]\le\frac{\E[N^2\tilde N_{r,b}]}{\E[N_r]/\binom mr}
\le\binom ma^2\frac{\E\bigl[e^{-2X-(1-b/m)tm_L+2(E^+-c_0)+tE^+_r}\bigr]e^{2c_0}}{\E\bigl[e^{-tm_L+E'_r}\mathbf 1_{\mathcal T}\bigr]},
\]
with $E^+_r$ the error terms of the bound on $\tilde N_{r,b}$, and the denominator of $N_Q$ is bounded
below as in Proposition~\ref{prop:blockvar}. The rest is that proof with the tilt
$e^{-tm_L}$ inserted. On $\mathcal T^c$, the pairing comparison and Cauchy--Schwarz give
$e^{\mu^2/4+\mu+1}\Pr[\mathcal T^c]^{1/2}$ times exponential moments that are
$e^{O(1)}$, against a denominator at least $e^{-tE[m_L]-O(1)}\ge e^{-O(L(a+\ell+j)q_L)}$.
$\Pr[\mathcal T^c]\le e^{-k^{(1-\lambda)/2-o(1)}}$, the thresholds of $\mathcal T$ for $L\eta'Y_2$ being
$w/(L\eta')=\sqrt{\lambda_L}/\omega_k$. So the term is negligible as long as $L(a+\ell+j)q_L\le k^{(1-\lambda)/2-\delta}$,
which holds for $j\le j_2:=k^{(1+\lambda)/2-2\delta}$ since $L(a+\ell)q_L=k^{1-2\lambda+o(1)}$ and
$1-2\lambda<\frac{1-\lambda}2$ for $\lambda>\frac13$. Under $\nu_L$ and given $r$, $m_L$ is binomial with
parameters $k'(1-O(\eta\mu))$ and $q=q_L(\mu r)$, so the main terms are exact:
\begin{align*}
\frac{\E_{\nu_L}[e^{-(2L\eta'+t')m_L}]}{\E_{\nu_L}[e^{-tm_L}]\,(\E_{\nu_L}e^{-L\eta'm_L})^2}
=\exp\Bigl(&\lambda_L\bigl[e^{-t'}(e^{-2L\eta'}-1)-2(e^{-L\eta'}-1)\bigr]\\
&+\lambda_L(e^{-t'}-e^{-t})+O\bigl(q\lambda_L(t^2+L^2\eta'^2)\bigr)\Bigr),
\end{align*}
$t'=(1-b/m)t$. This is $\exp(2L\eta'\lambda_L(1-e^{-t})+s^2(1+o(1))+O(\lambda_Lbt/m))$, the mixture over $r$
adding $O(s^2\lambda_L\mu/k)$ and the transfer from $\nu_L$ a relative $O(\epsilon s)$ as there. The terms
$O(\lambda_Lbt/m)=O(jL\mu q_Lr_K/m)$ and those from $E'$ and $E^+$ are $o(1)$ for $j\le j_2$.

\emph{Summing over $K$.} By the exact form of $\beta$, $\E[\beta N^2\mathbf 1_Q]\le\sum_K\pi_K\E[N^21_{E_K}]$ and
$\E[\beta\mathbf 1_Q]=\sum_K\pi_K\Pr[E_K\cap Q]$. For $j\le j_2$ use the bound above:
$2L\eta'\lambda_L(1-e^{-t})\le2L^2\eta'q_Lr_K$, which is $O(k^{1-3\lambda+o(1)})+2L^2\eta'q_Lj$. Also
$\Pr[E_K\cap Q]\ge\Pr[E_K]-e^{-k^{\lambda+o(1)}}=(1-o(1))\Pr[E_K]$ for $j\le j_2$, since
$\Pr[E_K]\ge e^{-O(L(a+\ell+j)q_L)}=e^{-k^{\max(1-2\lambda,(1-\lambda)/2)+o(1)}}$ and both exponents are below $\lambda$ for
$\lambda>\frac13$ (Lemma~\ref{lem:orbit}(iii) for the weight of the other classes). With $\tau=2L^2\eta'q_L$ and
$\eta'\approx(L/\mu)q_L$, $\tau j\le\tau j_2=k^{(1-3\lambda)/2-2\delta+o(1)}=o(1)$, so for $j\le j_2$ the bound is
$\E[N^2\mathbf 1_{E_K\cap Q}]\le(1+o(1))N_Q^2\Pr[E_K\cap Q]$ uniformly, with no use of the law of $j$.
For $j>j_2$ (including every $K$ with $r_K>m/(4L)$) use $N\le\binom ma\le N_Qe^{M_1+o(1)}$: these $K$
contribute at most $N_Q^2e^{2M_1+o(1)}\sum_{j>j_2}\mathrm{mass}_j(Q)=o(N_Q^2\,\mathrm{mass}_1(Q))$ by (G).
Collecting, $\E[\beta N^2\mathbf 1_Q]\le(1+o(1))N_Q^2\E[\beta\mathbf 1_Q]$.
\end{proof}

The tilt in the proposition has a direct meaning: conditioning on a bad candidate being lit
keeps the degree-$L$ vertices off the $r_K$ removed vertices, lowers the mean of $m_L$ by
$\lambda_L(1-e^{-Lr_K/m})\approx Lr_Kq_L$, and so raises $N$ by $e^{L\eta'Lr_Kq_L}$. For $r_K\approx a$ the exponent
$2L^2\eta'q_La$ is $2s^2$, the same as the exact identity $\E[N^2\mid E^0]=\E N^3/\E N$ gives through
Corollary~\ref{cor:V}. In the four enumerated cases of check C16, $(n,k,L,t)=(5,4,3,4)$, $(5,4,3,6)$, $(6,4,3,4)$, $(6,5,4,4)$, the largest value of
$\E[\beta N^2\mathbf 1_Q]/(N_Q^2\E[\beta\mathbf 1_Q])$ is $1.037$, $1.171$, $1.037$, $1.000$.

The ghost count is a first-moment count over the outside pattern, the same one as behind
$\E[\beta/N_Q]\approx k^{-c_1}$ and Theorem~II.3.4. Let $p=\mu/k$ be the pair density
of the product model, $n=k^{2/(1-2\eps)}$, and
$c_1=\frac L2-\frac2{1-2\eps}-\lambda$ as before \eqref{eq:Xscales}. The outside pattern, on the pairs
not in $E(C)$, is a product of Bernoulli$(p)$ variables independent of the pattern on $E(C)$;
it fixes, for every bad $K$, the number $e_K$ of its ghost pairs present, the boosts $h_v$ and
$B_K$, and $\pi_K$. Let $\mathcal Z_F$ be the set of outside patterns with
\begin{itemize}
\item[(Z1)] every vertex outside $C$ has at most $C_1\mu$ neighbours in $C$;
\item[(Z2)] at least $\frac12\E X_L$ vertices outside $C$ have exactly $L$ neighbours in $U$, where $X_L$ is
their number;
\item[(Z3)] $S_j\le k^{\delta j}\E S_j$ for every $j>j_2$, where $S_j=\sum_{K:|G|=j}\pi_K$.
\end{itemize}

\begin{lemma}[the ghost count]\label{lem:ghostcount}
Let $\lambda>\frac13$, $c_1>0$ and $0<\delta<\min(\frac{c_1}2,\frac{3\lambda-1}8)$, and let $C_1$ be a large constant
(depending on $\eps,\lambda$). Then $\Pr[z_F\notin\mathcal Z_F]\le n^{-1}+e^{-k^{1-\lambda}}+2k^{-\delta j_2}$ for large $k$,
and (G) holds on every main class $Q$ of Proposition~\ref{prop:M} with $z_F\in\mathcal Z_F$.
\end{lemma}

\begin{proof}
\emph{The weights $\pi_K$.} Under the product pattern $u$ on $E(K)$, write $A_J(h)$ for the event that every
$v\in J$ has at least $L-h_v$ neighbours in $J$, and $D_G$ for the event that every ghost has at least $L$
neighbours in $K$. Both are increasing. By Harris's inequality, first for the constraints off and on $B$
and then vertex by vertex on $B$, for every $J$ and $h$ supported on a set $B$,
\[
\Pr[A_J(0)]\le\Pr[A_J(h)]\le\frac{\Pr[A_J(0)]}{\prod_{v\in B}\Pr[\deg_J(v)\ge L]}\le2^{|B|}\Pr[A_J(0)],
\]
since $\deg_J(v)$ is binomial with mean $p(|J|-1)=\mu(1-o(1))\to\infty$. Now
$\pi_K=p^{e_K}(1-p)^{g_K-e_K}\Pr[A_J(h_K)]/\Pr[K\text{ lit}]$, with $g_K$ the number of ghost pairs. Again by
Harris, $\Pr[K\text{ lit}]\ge\Pr[A_J(0)]\prod_{g\in G}\Pr[\deg_{J}(g)\ge L]\ge2^{-j}\Pr[A_J(0)]$; and, summing over
the ghost patterns $x$ and using the display with $|B|\le|x|$, $\Pr[K\text{ lit}]\le\Pr[A_J(0)]\E[2^{|x|}]$, which
for one ghost is $\Pr[A_J(0)](1+p)^{k'-1}\le e^\mu\Pr[A_J(0)]$. Since $|B_K|\le e_K$,
\[
\pi_K\le2^{j+e_K}p^{e_K}\quad\text{always},\qquad\pi_K\ge p^{e_K}e^{-2\mu(1+o(1))}\quad\text{for }j=1.
\]

\emph{The exceptional set.} (Z1): a vertex outside $C$ has a Binomial$(k,p)$ number of neighbours in $C$,
which exceeds $C_1\mu$ with probability at most $(e/C_1)^{C_1\mu}\le n^{-2}$ for $C_1$ large, as $\mu=\lambda\ln k$ and
$\ln n=O(\ln k)$; take the union over at most $n$ vertices. (Z2): $X_L$ is a sum of independent indicators
given $U$, with $\E X_L=(n-k)\binom mLp^L(1-p)^{m-L}=n\,k^{-\lambda+o(1)}\ge8k^{1-\lambda}$; Chernoff's bound.
(Z3): Markov's inequality for each $j$, summed over $j>j_2$. Since $B_K$ consists of planted vertices joined to a ghost, $|B_K|$ is at most the number of
ghost--planted pairs present, which is at most $jC_1\mu$ on (Z1); this is the first part of (G).

\emph{Upper bound for $j>j_2$.} A bad $K$ is lit somewhere only if every ghost has at least $L$ neighbours in
$K$, so $e_K\ge jL/2$. There are at most $n^j/j!$ ghost sets and $\binom k{k'-j}=\binom k{a+\ell+j}$ sets
$J\subseteq C$, and $g_K\le jk$. With the upper bound on $\pi_K$ and $e_0=\lceil jL/2\rceil$,
\begin{align*}
\E\bigl[2^{j+e_K}p^{e_K}\mathbf 1[e_K\ge e_0]\bigr]&\le2^j\sum_{e\ge e_0}\binom{jk}e(2p^2)^e\\
&\le2^{j+1}\Bigl(\frac{4e\,jkp^2}{e_0}\Bigr)^{e_0}\le2^{j+1}\Bigl(\frac{8e\mu^2}{Lk}\Bigr)^{jL/2},
\end{align*}
the ratio of consecutive terms being at most $8e\mu^2/(Lk)\le\frac12$. So
\[
\E S_j\le2^{j+1}\binom k{a+\ell+j}\frac{n^j}{j!}\Bigl(\frac{8e\mu^2}{Lk}\Bigr)^{jL/2}.
\]

\emph{Lower bound for $j=1$.} Take a vertex $g$ outside $C$ with exactly $L$ neighbours in $U$, and $J\subseteq U$
with $|J|=k'-1$ containing them; there are $\binom{m-L}{a+1}$ such $J$, and $e_K=L$, so by (Z2)
\[
S_1^U:=\sum_{K:\,|G|=1,\ J\subseteq U}\pi_K\ \ge\ \tfrac12\E X_L\binom{m-L}{a+1}p^Le^{-2\mu(1+o(1))}.
\]
These $K$ have $r_K=a+1$ and, by exchangeability (proof of Proposition~\ref{prop:M}), $\Pr[E_K\mid\mathcal Q(U,z_F)]\ge
\Pr[E^0]=\E N_{a+1}/\binom m{a+1}\ge e^{-k^{1-2\lambda+o(1)}}$ (Lemma~\ref{lem:lnN} with $r=a+1$ on the typical set
$\mathcal T$, as there), and $\Pr[E_K\cap Q]\ge(1-o(1))\Pr[E_K]$ as in that proof. So
$\mathrm{mass}_1(Q)\ge e^{-k^{1-2\lambda+o(1)}}S_1^U$.

\emph{Comparison.} On (Z3), $\sum_{j>j_2}\mathrm{mass}_j(Q)\le\sum_{j>j_2}S_j\le\sum_{j>j_2}k^{\delta j}\E S_j$, as $\Pr\le1$. The ratio
of binomials is at most
$\binom k{a+\ell+j}/\binom{m-L}{a+1}\le(ek/a)^{\ell+j-1}\,(k/(m-L-a))^{a+1}\le e^{(\ell+j)\ln(ek/a)+(\ell+L)(a+1)/(k'-L)}$, and
$k/a=k^{\lambda+o(1)}$, $\ell=k^{1-\lambda+o(1)}$, $(\ell+L)a/k'=k^{1-2\lambda+o(1)}$. Hence
\[
\frac{e^{2M_1}k^{\delta j}\E S_j}{\mathrm{mass}_1(Q)}\le\exp\Bigl(-j\bigl(c_1-\delta-o(1)\bigr)\ln k+k^{1-\lambda+o(1)}+O(k^{1-2\lambda+o(1)})\Bigr),
\]
the per-ghost factor being $n\,(k/a)\,k^\delta(8e\mu^2/(Lk))^{L/2}\cdot O(1)=k^{-c_1+\delta+o(1)}$ and the factors
$2$, $e^{2\mu}$, $p^{-L}$, $1/\E X_L$ polynomial in $k$. For $j>j_2$ the first term is at most
$-k^{(1+\lambda)/2-2\delta}\frac{c_1}2\ln k$, and $(1+\lambda)/2-2\delta>1-\lambda$ because $\delta<(3\lambda-1)/8$; so the sum over $j>j_2$
is $e^{-k^{(1+\lambda)/2-2\delta+o(1)}}=o(1)$.
\end{proof}

The count is crude in two places that do not matter here: $e_K\ge jL/2$ in place of $jL$
(ghost--ghost pairs are rare), and the sets $J$ meeting $C\setminus U$, which cost the factor
$e^{\ell\ln(ek/a)}$; it is the second that needs $\lambda>\frac13$ once more. For $j\le j_2$ no comparison
between the $\mathrm{mass}_j$ is needed, so the ratio form of the count in the scales analysis below,
$n(\mu/k)^{L/2}$ per ghost, is not used.

\paragraph{What (C) needs, for one ghost.} For the dominant bad candidates
$K=J\cup\{g\}$ (one ghost, exactly $L$ of its planted neighbours kept, part of
$\pi_K$'s concentration) fix $x\in U\setminus J$, $\tilde K=J\cup\{x\}$, and let $F_{J,x}$ be
the $w$-conditional expectation onto functions constant on
$\tilde Y=\{z''=z\text{ off }E(J),\ \tilde K\text{ lit}\}$ (resample $E(J)$, row of $x$ frozen,
good condition). Exactly: (i) $E_{\tilde K}F_{J,x}=E_{\tilde K}$, so
$\|F_{J,x}f\|_w^2=\|E_{\tilde K}f\|_w^2+\|(F_{J,x}-E_{\tilde K})f\|_w^2$; (ii) $E_J$ and
$F_{J,x}$ resample the same pairs and differ only in the conditioning event, whose symmetric
difference (a vertex of $J$ at degree exactly $L-1$ boosted by one of $g,x$ and not the
other) has relative conditional probability $\epsilon_x=O((L+d_x)e^{-\mu}\mu^{L-1})=k^{-\lambda+o(1)}$;
(iii) in the product measure on $E(\tilde K)$,
$\sum_{x\in\tilde K}\|F_{\tilde K\setminus x,x}f-E_{\tilde K}f\|^2\le2\mathrm{Var}_{\tilde K}(f)$.
Hence, with $\Lambda_{\tilde K}=\sum_{K\to\tilde K}\pi_K$,
\[
\begin{gathered}\sum_{K\ \text{one ghost}}\pi_K\|E_Je\|_w^2\le(1+o(1))\Bigl[\max_{\tilde K}\Lambda_{\tilde K}\,\langle e,Ge\rangle_w
+\frac{2\max_{\tilde K}\Lambda_{\tilde K}}{k'}\,D_Q(e)\Bigr]+(\text{margin}),\\
D_Q(e)=\E[Ne^2\mathbf 1_Q]-\langle e,Ge\rangle_w ,\end{gathered}
\]
the first term being $c^2\rho_b^2\E[N\mathbf 1_Q]\max\Lambda_{\tilde K}$ by
Lemma~\ref{lem:badform} and $\max\Lambda_{\tilde K}=O(\E[\beta\mid Q]/N_Q)$ a count of the
kind of (M). So for one ghost (C) reduces to two weighted second moments of $e$ with
polynomial slack: $\E[Ne^2\mathbf 1_Q]\le Ck'c^2N_Q\E[\mathbf 1_Q]$ and
$\sum_K\pi_K\E_w[\mathbf 1_Ke^2\mathbf 1_{\triangle}]\le C\epsilon^{-1}c^2\E[\beta\mathbf 1_Q]$.
Both ask that $e$, small in $L^2(w)$ by Lemma~\ref{lem:meanfield}, not concentrate on
configurations of small weight and large $N$ or $\beta$. In the two $n=5$ cases the
one-ghost bad form of $e$ is $0.0013$ and $0.064$ times $c^2\E[\beta\mathbf 1_Q]$, of which
the $E_{\tilde K}$ part is $0.0010$ and $0.063$ and the row-influence part $0.00004$ and
$0.012$, with the margin of zero mass.

\paragraph{The tail of $N$, and what is left.} The slack can be spent on the tail of $N$.
By Lemma~\ref{lem:Nupper} and Lemma~\ref{lem:lnN}, on the main class
$N/N_Q\le\exp(L\eta'(\lambda_L-m_L+Y_2)+o(1))$, the corrections being $O(k^{1-3\lambda})$;
so $\ln(N/N_Q)$ is at most a centred count of the degree-$L$ vertices scaled by $L\eta'$,
of variance $(L\eta')^2\lambda_L=s^2\to0$ (Lemma~\ref{lem:degseq}(iii)). Corollary~\ref{cor:V}
turns this into moment bounds: for every fixed $p$,
\begin{equation}\label{eq:Nmoments}
\E\bigl[(N/N_Q)^p\mid Q\bigr]=1+o(1),\qquad
\Pr\bigl[N>\Lambda N_Q\mid Q\bigr]\le(1+o(1))\Lambda^{-p}\quad(\Lambda\ge1).
\end{equation}
The log-normal tail $\exp(-(\ln\Lambda)^2/((2+o(1))s^2))$ that the picture suggests would need $p$ growing
with $\Lambda$, and is neither proved nor used. The $N$-part of (M)
is the case $p=3$, and, by Lemma~\ref{lem:meanfield} on $\{N\le\Lambda N_Q\}$ and
$e^2\le2g_0^2+2c^2N^2/N_Q^2$ on the rest,
\[
\E[Ne^2\mathbf 1_Q]\le\Lambda N_Q\,c^2\rho_Q^2\,\E[\mathbf 1_Q]
+2c^2N_Q\,\E\bigl[(N/N_Q)^3\mathbf 1_{N>\Lambda N_Q}\mathbf 1_Q\bigr]+2\,\E[Ng_0^2\mathbf 1_{N>\Lambda N_Q}\mathbf 1_Q],
\]
with the first two terms $o(k'c^2N_Q\E[\mathbf 1_Q])$ for $\Lambda=k'$ (the second is $O(c^2N_Q\E[\mathbf 1_Q])$ by \eqref{eq:Nmoments}). What remains is the
resolvent on the high-$N$ tail, where a polynomial bound suffices:
\begin{itemize}
\item[(P$_q$)] $|g_0|\le C\,(N/N_Q)^q$ on the main class for some fixed $q$,
\end{itemize}
since then $\E[Ng_0^2\mathbf 1_{N>\Lambda N_Q}]\le C^2N_Q\E[(N/N_Q)^{2q+1}\mathbf 1_{N>\Lambda N_Q}]=O(N_Q\Lambda^{2q+1-p}\E[\mathbf 1_Q])$
for any fixed $p$, by \eqref{eq:Nmoments}. If $g_0\ge0$ then $g_0=(N/s)(1-\Pi g_0)\le N/s$, which is (P$_q$)
with $q=1$ for $s\ge N_Q$; the sign is observed for $s\ge N_Q$ in every computed case and
fails for small $s$ (next paragraph), so (P$_q$) is to be taken as the hypothesis for all
$s$, and for $s<N_Q$, which carries the whole of $\int c^2dx$, nothing proved bears on it.

\paragraph{The sign of $g_0$.} It is false in general and false in the model for small
$s$. For sums of averaging projections over random partitions of random subsets of a
weighted finite set, with $N=G\mathbf 1$, $(G+s)^{-1}N$ has a negative entry in three of
$3000$ random instances (down to $-0.27$). In the model, over all $2^{\binom k2}$
configurations for $k\le7$, candidates of size $3$ to $6$, minimum degree $1$ and $2$,
$p\in[0.1,0.75]$ and $s\in[10^{-3},10^2]$, $g_0$ is positive except in the two sparsest
minimum-degree-$2$ cases: at $k=7$, candidates of size $6$, $p=0.1$ ($N_Q=1.88$,
$N_{\max}/N_Q=3.7$), $g_0=-0.49$ at the complete pattern for $s=0.1$, with $5657$ negative
configurations at $s=10^{-3}$, all at the top level $N=N_{\max}$, and none for $s\ge1.88=N_Q$;
and at $k=6$, candidates of size $4$, $p=0.1$, $g_0=-0.037$ on $20$ configurations at
$s=10^{-3}$ only. The sign change is the one the level picture predicts: one move below
the complete pattern $g_0$ reaches $2.36>1$, and $g_0=(N/s)(1-\Pi g_0)$ at the complete
pattern is then negative for small $s$. The failures are harmless for (P$_q$): in both
cases $|g_0|\le1.16\,cN/N_Q$, and at $k=7$ the maximum of $|g_0|$ over the configurations
with a given $N$ is exactly proportional to $N$ ($0.472N$ for $N\le5$ at $s=10^{-3}$),
with the complete pattern below the line. What the maximum principle gives is only half:
with $h=\mathbf 1-g_0$, $Gh=s(\mathbf 1-h)$, and $h\ge0$ would give $g_0\ge0$, but $h<0$
occurs; and positivity is not variational ($g_0=\arg\min_y\sum_K\|E_Ky-\mathbf 1_K\|_w^2+s\|y\|_w^2$,
and truncation at zero can raise the objective). When the $E_K$ commute,
$g_0=\sum_\lambda\frac\lambda{\lambda+s}\mathbf 1_\lambda$ over the joint eigencomponents of
$\mathbf 1$, and for two windows $g_0=\frac2{2+s}m+\frac1{1+s}(\mathbf 1_1+\mathbf 1_2-2m)$,
$m=E_1\mathbf 1_2$, is positive with room; the model's projections commute without the
lit conditions and not with them. So the statement to carry is (P$_q$), or (P$'$) with a
constant, observed with $C_0\le1.2$ in the sparse cases and growing with the density (to
$13$ at $p=0.75$ with two missing vertices); the sign of $g_0$ for $s\ge N_Q$ is observed
in every case and is not what the theorem rests on.

\paragraph{(P$'$) in block form.} The envelope just described has an exact explanation,
and it puts (P$'$) in its natural variables. For a good window $K$ and one of its blocks
$B$ let $d_K(B)=1-E_Kg_0$ on $B$ be the \emph{deficit} of the block. Since $E_K\mathbf 1=\mathbf 1_K$
and $(G+s)g_0=N$,
\begin{equation}\label{eq:deficit}
g_0(z)=\frac1s\sum_{K\ \text{lit at }z}d_K\bigl(B_K(z)\bigr),
\end{equation}
the resolvent at a configuration is the sum of the deficits of the blocks through it,
over $s$. Applying $E_{K'}$ to \eqref{eq:deficit} on a block $B'$ of $K'$ gives a closed
equation for the deficits,
\[
(1+s)\,d_{K'}(B')=s-(\mathcal Ad)_{K'}(B'),\qquad
(\mathcal Ad)_{K'}(B')=\sum_{K\ne K'}E_{K'}\bigl[\mathbf 1_K\,d_K(B_K)\bigr](B'),
\]
with $\mathcal A\ge0$ entrywise, $\mathcal A\mathbf 1=E_{K'}[N-1]$, and
$\langle d,\mathcal Ad\rangle_W=\E[(\sum_K\mathbf 1_Kd_K)^2]-\sum_K\E[\mathbf 1_Kd_K^2]\ge-\|d\|_W^2$
in the space of block functions weighted by the block weights. The constant
$\bar d=s/(N_Q+s)=1-c$ solves the equation when $E_K[N-1]\equiv N_Q-1$, and in general
\[
\begin{gathered}d-\bar d=-\frac s{N_Q+s}\,(1+s+\mathcal A)^{-1}\bigl(E_KN-N_Q\bigr),\\
\|d-\bar d\|_W\le\frac{\|E_KN-N_Q\|_W}{N_Q+s}=\frac{N_Q\rho_b\,\E[N\mathbf 1_Q]^{1/2}}{N_Q+s},\end{gathered}
\]
since $1+s+\mathcal A\ge s$. So, by \eqref{eq:deficit}, the uniform statement $|d_K(B)|\le C_0\,s/(N_Q+s)$ on every
block of the class (every window block has $g_0$-average within $C_0(1-c)$ of $1$) implies
(P$'$), with the same $C_0$; call it the \emph{block form} of (P$'$). It is stronger than
(P$'$): the latter allows the deficits of the windows through a configuration to be large
and cancel in the sum \eqref{eq:deficit}, and the next paragraphs show that in the regime
they must. In the case $k=7$, candidates of size $6$, minimum
degree $2$, $p=0.1$ (the case with $g_0<0$), the $399$ blocks of the main class have
$d_K(B)(N_Q+s)/s\in[-0.14,0.93]$ for every $s$ from $10^{-3}$ to $10$, and the maximum of
$g_0$ at each level $N\le5$ is $(N/s)\max_Bd_K(B)$ exactly, attained at the configurations
all of whose lit windows sit in blocks of maximal deficit; this is the linear envelope
$0.472N$, and the negative values of $g_0$ at the complete pattern are the sum of seven
deficits of both signs.

\paragraph{The deficits as block averages of one function.} The system can be solved
back: with $X=\sum_K\mathbf 1_Kx_K$ for a block function $x$, $(\mathcal Ax)_{K'}=E_{K'}X-x_{K'}$
on the blocks of $K'$, so $(1+s+\mathcal A)x=\mathcal Eu$ (with $(\mathcal E\varphi)_K=E_K\varphi$)
reads $sx_{K'}+E_{K'}X=E_{K'}u$, hence $x_K=E_K[(u-X)/s]$ and $X=(G+s)^{-1}Gu$; that is,
\[
d_K(B)-(1-c)=-(1-c)\,E_Ky,\qquad y=(G+s)^{-1}u ,
\]
and the block form of (P$'$) is $\sup_{K,B}|E_Ky|\le C_0-1$: \emph{the block averages of the
one function $y=(G+s)^{-1}(N-N_Q)$ are bounded, uniformly in the block and in $s$}; (P$'$)
itself is $|\sum_{K\ni z}E_Ky|\le(C_0-1)N(z)$, the same averages summed over the windows
through $z$, and exactly $\sum_K\mathbf 1_KE_Ky=Gy=u-sy$. Two
things make this better than it looks. The kernel of $G$ is $\bigcap_K\ker E_K$, so the
component of $u$ in $\ker G$, which $y$ carries with the factor $1/s$, has zero block
averages; and in $L^2$ the block averages are controlled uniformly in $s$ by the spectral
calculus, $\lambda/(\lambda+s)^2\le1/\lambda$:
\[
\sum_K\E_w\bigl[\mathbf 1_K(E_Ky)^2\bigr]=\langle y,Gy\rangle_w\le\langle u,G^+u\rangle_w
=:\kappa\,\frac{\|u\|_w^2}{N_Q}=\kappa\,\rho_Q^2\,N_Q\,\E[\mathbf 1_Q],
\]
with $G^+$ the pseudo-inverse on the range. So if
\begin{itemize}
\item[(K)] $\kappa=\langle u,G^+u\rangle_wN_Q/\|u\|_w^2=O(1)$ on the main classes (the
fluctuation $N-N_Q$ has no mass on the low modes of $G$),
\end{itemize}
then the mean square of the block averages of $y$, over blocks weighted by their weight,
is at most $\kappa\rho_Q^2\to0$, uniformly in $s$, and the block form of (P$'$) is the
statement that the supremum is not much larger than the root mean square. (K) is a
spectral statement about $u$ alone, with no $s$ in it. Computed: on the main class of the case $k=7$, candidates of
size $6$, minimum degree $2$, $p=0.1$, $\kappa=0.235$, the mean square of $E_Ky$ is
$0.064$ for $s\le0.1$ against $\rho_Q^2=0.27$, and $\sup|E_Ky|=1.14$ for all $s$ (so $C_0=2.14$
in block form, against $|g_0|\le1.0\,cN/N_Q$ on configurations); in the four cases of the
check script $\kappa$ is $0.034$ and $0.34$ on the main classes (up to $7.7$ on light
classes) and $\sup|E_Ky|\le0.61$.

\paragraph{Where $u$ sits in the spectrum of $G$, in the regime.} The computed cases
mislead on this point, and the regime description says why. In the cases of the check
script the between-block variance of $N$ is almost the whole variance
($\rho_b^2/\rho_Q^2=0.93$ in $(5,4,3,6)$): $N$ is nearly constant on blocks, $u$ is a
high mode of $G$, and $\kappa$ is small. In the regime the opposite holds. By
Lemma~\ref{lem:lnN}, $u/N_Q\approx\psi:=-L\eta'(m_L-\lambda_L)$ to first order, a function
of the count of degree-$L$ vertices; a window move resamples every row but the $a$ rows
of $R_K$, so $E_Km_L$ keeps only the degree-$L$ vertices of $R_K$ (a fraction $a/m$ of them
on average; the lit condition keeps $R_K$ off the neighbours of the degree-$L$
vertices and biases it slightly towards the vertices themselves, by a factor $1+O(\mu q_L)$) plus a constant plus terms of relative
size $O(\mu k^{-2\lambda})$ from the frozen edges between $R_K$ and $K$. Hence
$\Pi\psi\approx(a/m)\psi+{\rm const}$: \emph{$\psi$ is an approximate eigenfunction of
the walk with eigenvalue $a/m=k^{-\lambda}$}, i.e.\ of $G$ with eigenvalue
$s^*:=(a/m)N_Q$, and the within-block variance of $N$ is $(1-a/m)$ of the total
(Proposition~\ref{prop:blockvar} and Corollary~\ref{cor:V} give the same bound for both).
Lemma~\ref{lem:windowmL} and Proposition~\ref{prop:eigen} below make this exact and
prove it modulo one routine step. The further consequences are heuristic where they pass
from $\psi$ to $u$ and to $y$: $\rho_b^2\approx(a/m)\rho_Q^2$; (K) fails,
$\kappa\approx m/a=k^{\lambda}$; for $s\ll s^*$ the block averages of $y$ are of size
$E_Ku/s^*\approx N_QL\eta'\sqrt{(a/m)\lambda_L}/((a/m)N_Q)=\rho_Q\sqrt{m/a}=k^{(1-2\lambda)/2}$,
which tends to infinity for $\lambda<\frac12$ and to zero for $\lambda>\frac12$; so the
block form of (P$'$) fails for $\frac13<\lambda<\frac12$ at $s\ll s^*$, and (P$'$) itself,
$|\sum_{K\ni z}E_Ky|\le(C_0-1)N$, has to come from the cancellation of $N$ deficits of
size $k^{(1-2\lambda)/2}$, whose average over the windows through $z$ is exactly
$(u-sy)/N$, bounded by $1+N_Q/N$ up to $s|y|/N$. The scale $s^*=k^{-\lambda}N_Q$ separates
the resolvent into $y\approx u/s$ (for $s\gg s^*$, where $g_0\approx cN/N_Q$ with error
$O(\rho_Q)$ pointwise on typical configurations) and the resolved low mode (for
$s\ll s^*$), and the part of $\int c^2dx$ below $x=\sqrt{s^*}$ is a fraction
$\sqrt{s^*/N_Q}=k^{-\lambda/2}$ of the whole, so a bound weaker by $k^{\lambda/2}$ would be
affordable there. The threshold $\lambda=\frac12$ in this picture is the one above which
$M_1\to0$ and the tail of $N$ is trivial. A sampled check in the regime's shape (Gibbs sampling of $G(m,\mu/m)$ conditioned
on minimum degree $L$ with $m=120$, $\mu=3$, $L=2$, $a=3$, so $a/m=0.025$ but
$q_L=\Pr[\mathrm{Poi}_\mu=L]=0.22$; $700$ samples, each with a uniformly chosen lit
candidate whose window is resampled twice) gives: $N$ close to a function of $m_L$ (correlation $-0.94$);
$\rho_Q^2=0.083$ against the leading-order $(La/m)^2\lambda_L=0.067$; a within-block share of
the variance of $0.85$ for $N$ and $0.79$ for $m_L$, against $0.07$ in the case $(5,4,3,6)$;
and one-step correlations $0.09$ for $m_L$ and $0.07$ for $N$ (sampling error $0.04$). These
exceed $a/m$ because the corrections of Proposition~\ref{prop:eigen} are not small at this
size: the bound $(a/m)(1+\delta)$ on the Rayleigh quotient, with $\delta$ estimated from the
same samples, is $0.08$. The sizes are far from asymptotic; the check is of the picture, not
of its constants.

\paragraph{The eigenfunction statement.} The averaging in the previous paragraph is exact.

\begin{lemma}[window averages of the degree-$L$ count]\label{lem:windowmL}
Let $Q$ be a class in $\mathcal Q(U,z_F)$, $|U|=m$, let $F_L(z)$ be the set of vertices of
degree $L$ in $U$ and $m_L=|F_L|$. For a candidate $K=U\setminus R$ lit at $z$ let
$m_L^R(z)=|F_L\cap R|$ and let $n_R(z)$ be the number of vertices of $K$ with a neighbour in
$R$; let $\theta_n=\E[m_L]/n$ under $G(n,p)$ conditioned on minimum degree $L$. Then
\begin{enumerate}
\item[(i)] every degree-$L$ vertex of $K$ has no neighbour in $R$, so
$m_L=m_L^R+|\{v\in K\setminus N(R):\deg_Kv=L\}|$;
\item[(ii)] $(E_Km_L)(z)=m_L^R(z)+\theta_{m-a}\,\bigl(m-a-n_R(z)\bigr)$;
\item[(iii)] $(\Pi m_L)(z)=\overline{m_L^R}(z)+\theta_{m-a}\bigl(m-a-\overline{n_R}(z)\bigr)$, the bars
denoting averages over the candidates lit at $z$.
\end{enumerate}
\end{lemma}

\begin{proof}
The move at $K$ resamples $E(K)$ and keeps every other pair. By
Lemma~\ref{lem:orbit}(i) the law on $\mathcal Q(U,z_F)$ is the product measure on $E(U)$
conditioned on minimum degree $L$ in $U$; given the pairs off $E(K)$, and on the block
(which lies in $\{K\text{ lit}\}$), the pattern on $E(K)$ is the product measure conditioned
on $\deg_Kv\ge L$ for $v\in K$, the condition $\deg_Kv+d_R(v)\ge L$ being implied. So it is
$G(m-a,p)$ conditioned on minimum degree $L$ on the vertex set $K$, whatever $z$ is. Every
pair at a vertex of $R$ is kept, so the degrees of the vertices of $R$ do not change. For
$v\in K$, $\deg_Uv=\deg_Kv+d_R(v)\ge L+d_R(v)$ when $K$ is lit, so $\deg_Uv=L$ forces
$d_R(v)=0$ and $\deg_Kv=L$: this is (i). Hence
$E_Km_L=m_L^R+\sum_{v\in K\setminus N(R)}\Pr[\deg_Kv=L]$, the set $K\cap N(R)$ being fixed by
kept pairs, and each probability is $\theta_{m-a}$ by the exchangeability of the conditioned
law on $K$: (ii). Averaging over the candidates lit at $z$ gives (iii).
\end{proof}

Let $\hat\psi=m_L-\E_{Nw}[m_L\mid Q]$, centred in $L^2(Nw)$, where $\Pi$ is self-adjoint,
preserves $Q$ and fixes the constants, so that $\Pi\hat\psi$ is centred too. For $x\in U$
let $N_x$ be the number of candidates lit at $z$ whose removed set contains $x$, and
$\xi_x=\frac maN_x/N-1$, so that $\overline{m_L^R}=\frac am\sum_{x\in F_L}(1+\xi_x)$ exactly
(if the lit removed sets were uniform $a$-sets, $\xi_x=0$).

\begin{proposition}[$m_L$ is an approximate eigenfunction, modulo one routine step]\label{prop:eigen}
With $\Xi=\sum_{x\in F_L}\xi_x$ and
\[
\delta=\frac{\|\Pi\hat\psi-\frac am\hat\psi\|_{Nw}}{\frac am\|\hat\psi\|_{Nw}},
\qquad\text{one has}\qquad
\delta\le\frac{\|\Xi-\E_{Nw}\Xi\|_{Nw}+\frac ma\,\theta_{m-a}\|\overline{n_R}-\E_{Nw}\overline{n_R}\|_{Nw}}{\|\hat\psi\|_{Nw}} ,
\]
and:
\begin{enumerate}
\item[(i)] the Rayleigh quotient $\langle\hat\psi,\Pi\hat\psi\rangle_{Nw}/\|\hat\psi\|_{Nw}^2$ lies in
$\frac am[1-\delta,1+\delta]$: the between-block share of the variance of $m_L$ in
$L^2(Nw)$ is at most $\frac am(1+\delta)$;
\item[(ii)] the component of $\hat\psi$ in $\ker\Pi=\ker G$ has norm at most $\delta\|\hat\psi\|_{Nw}$;
\item[(iii)] $\langle\hat\psi,\Pi^+\hat\psi\rangle_{Nw}\ge\frac ma\,\frac{(1-\delta^2)^2}{1+\delta}\,\|\hat\psi\|_{Nw}^2$.
\end{enumerate}
In the regime of Lemma~\ref{lem:lnN}, $\|\hat\psi\|_{Nw}^2=(1+o(1))\lambda_L$ by
Lemma~\ref{lem:degseq}(iii); $\Var(\overline{n_R})\le C(a/m)^2(\mu m+\mu^2L\lambda_L)$, since
$\overline{n_R}=\frac am\sum_x(1+\xi_x)\deg x+O(a^2D^2/m)$ by inclusion--exclusion over the
neighbours, $\Var(2e(U))=O(\mu m)$ by Lemma~\ref{lem:degseq}(i), and, by the local formula
(CE) below, $\sum_x\xi_x\deg x$ fluctuates like the degree-weighted size of $N(F_L)$; and, granting
\begin{itemize}
\item[(R4)] $\Var_{Nw}(\Xi)\le CL^2\bigl(q_L/\mu+q_L^2\bigr)\lambda_L$, $q_L=\Pr[\mathrm{Poi}_\mu=L]$,
\end{itemize}
one gets $\delta=O(L\sqrt{q_L/\mu}+Lq_L+\sqrt{\mu q_L})=O(\sqrt{\mu q_L})=O(k^{-\lambda/2+o(1)})\to0$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:windowmL}(iii),
$\Pi m_L=\frac am(m_L+\Xi)+\theta_{m-a}(m-a-\overline{n_R})$, so
$\Pi\hat\psi-\frac am\hat\psi=\frac am\Xi-\theta_{m-a}\overline{n_R}+{\rm const}$; both sides
have $Nw$-mean zero (the left because $\Pi$ fixes constants and is self-adjoint), so the
constant is fixed and the bound on $\delta$ is the triangle inequality. Write
$\epsilon=\Pi\hat\psi-\frac am\hat\psi$. (i) $\langle\hat\psi,\Pi\hat\psi\rangle=\frac am\|\hat\psi\|^2+\langle\hat\psi,\epsilon\rangle$
and Cauchy--Schwarz. (ii) For the orthogonal projection $\psi_0$ of $\hat\psi$ on $\ker\Pi$,
$0=\langle\psi_0,\Pi\hat\psi\rangle=\frac am\|\psi_0\|^2+\langle\psi_0,\epsilon\rangle$, so
$\frac am\|\psi_0\|\le\|\epsilon\|$. (iii) With $P_r$ the projection on the range,
$\|P_r\hat\psi\|^4=\langle\Pi^{1/2}\hat\psi,(\Pi^+)^{1/2}\hat\psi\rangle^2\le\langle\hat\psi,\Pi\hat\psi\rangle\langle\hat\psi,\Pi^+\hat\psi\rangle$,
and (i), (ii). For the asymptotics: $\theta_{m-a}=q_L(1+o(1))$ by Lemma~\ref{lem:degseq}, so
the second term of the bound is
$O(q_L\sqrt{\mu m}/\sqrt{\lambda_L})=O(\sqrt{\mu q_L})$, $\lambda_L=mq_L(1+o(1))$, and the first is
$O(L\sqrt{q_L/\mu}+Lq_L)$ under (R4).
\end{proof}

\paragraph{The routine step (R4).} Two facts are exact. Since every lit removed set
has $a$ elements, $\sum_{x\in U}N_x=aN$, i.e.\ $\sum_{x\in U}\xi_x=0$; and if $x$ has a
neighbour $v$ of degree $L$ then every lit removed set containing $x$ contains $v$ (else
$\deg_Kv\le L-1$), so $N_x=N_{x,v}$, the count of lit removed sets containing both. The rest
of (R4) rests on a local formula for $\xi_x$. Write $j(v)=\deg v-L$,
$\pi_j=\Pr[\mathrm{Bin}(L+j,\eta')\le j]$ with $\eta'=a/m$ (the probability that a vertex of
degree $L+j$ outside $R$ keeps at least $L$ neighbours), and
$r_j=\Pr[\mathrm{Bin}(L+j-1,\eta'')\le j-1]/\pi_j$ with $\eta''=(a-1)/(m-1)$ (the same
probability when one neighbour is already in $R$ and $a-1$ places are left), so that
$r_1=1-L\eta''(1+O(\eta'))$ and $1-r_j=O((L\eta')^j)$.
\begin{itemize}
\item[(CE)] For every $x$ with no neighbour of degree $L$,
$\ln(1+\xi_x)=g-\ln\pi_{j(x)}+\sum_{v\sim x}\ln r_{j(v)}+\zeta_x$, with $g=g(z)$ fixed by
$\sum_x\xi_x=0$ and $|\zeta_x|\le C(\eta'n_2(x)+\mu^8\eta'^2)$, $n_2(x)$ the number of vertices
within distance $3$ of $x$ with at least two neighbours of degree at most $L+1$; and for $x$
with a neighbour of degree $L$, $1+\xi_x=O(\eta')$.
\end{itemize}
This is what a cluster expansion of $\ln\Pr[R\text{ lit}]$ gives, for $R$ a product-Bernoulli
set; Lemma~\ref{lem:KP} below verifies the Kotecký--Preiss criterion \cite{KP86} for it on a
typical set of configurations, and the transfer to $|R|=a$ is discussed after the lemma.
Granting (CE), the variance is a computation. For $x\in F_L$,
$-\ln\pi_0=-L\ln(1-\eta')$; a neighbour of degree $L$ makes $\xi_x=-1+O(\eta')$; a neighbour of
degree $L+1$ contributes $-L\eta''$; higher degrees contribute $O((L\eta')^2)$. Hence
\[
\Xi=m_L\bigl(e^g(1-\eta')^{-L}-1\bigr)-2e(F_L)\bigl(1+O(\eta')\bigr)-L\eta''\,e(F_L,F_{L+1})\bigl(1+o(1)\bigr)+\sum_{x\in F_L}\zeta_x+\dots,
\]
with $g=|N(F_L)|/m+L\eta''e(U,F_{L+1})/m+O((L\eta'\mu)^2)$ from $\sum_x\xi_x=0$. The first
term has variance $O((Lq_L)^2\lambda_L)$, $|N(F_L)|/m$ fluctuating by $O(L\sqrt{\lambda_L}/m)$; the
edge count $2e(F_L)$ has mean $(1+o(1))L^2q_L\lambda_L/\mu$, a degree-$L$ vertex having each
neighbour of degree $L$ with probability $(1+o(1))(L/\mu)q_L$, and variance of the same
order by both parts of Theorem~4 of \cite{GO20} (the upper bound for pairs of edges, the
lower bound, whose error term involves only the degrees at the edges' endpoints, for single
edges; the pairing comparison \eqref{eq:pairingcompare} would lose $e^{\mu^2/4}$ here); the third term is smaller by
$L\eta''$; and with the bound on $\zeta_x$ the crude estimate
$\Var(\sum_{F_L}\zeta_x)\le(\sum_{F_L}|\zeta_x|)^2$ is $o(L^2q_L\lambda_L/\mu)$ when $mq_L^4\mu^{13}\to0$
(the $\mu^8\eta'^2$ part; $\lambda>\frac14$) and $\sum_{x\in F_L}n_2(x)=O(\lambda_L\mu^5q_L^2)$ up to
logarithms (the $n_2$ part; then $\lambda>\frac16$ suffices), the latter a first-moment
statement of the kind of (T2) below. This gives
(R4) as stated. (The stronger bound $\Var(\Xi)\le C(\mu q_L)^2\lambda_L$ is false: the edges among degree-$L$ vertices fluctuate by $\sqrt{q_L\lambda_L/\mu}$; the
conclusion $\delta=O(\sqrt{\mu q_L})$ does not need it.) Sampled at $m=120$, $L=2$, $a=3$
($300$ samples each at $\mu=3$ and $\mu=5$, $q_L=0.22$ and $0.084$): $\sum_x\xi_x=0$ to
$10^{-14}$; the local formula fits $\ln(1+\xi_x)$ with slope $0.89$ and $0.90$ and $R^2=0.76$ and
$0.90$ over the vertices with no degree-$L$ neighbour (with $\eta'$ in place of $\eta''$ the slope
is $0.69$ and $0.68$, i.e.\ $(a-1)/a$); $1+\xi_x=0.041$ and $0.025$ on the degree-$L$ vertices with
a degree-$L$ neighbour, against $\eta'=0.025$; $\Var(\Xi)/\lambda_L=0.87$ and $0.26$, against
$2L^2q_L/\mu=0.60$ and $0.13$ for the edge term alone; and a regression of $\Xi$ on $2e(F_L)$,
$m_L$ and $e(F_L,F_{L+1})$ leaves $9\%$ and $6\%$ of its variance, with coefficient $-1.27$ and
$-1.17$ on $2e(F_L)$ (predicted $-1$).

\begin{lemma}[the cluster expansion of the lit event converges]\label{lem:KP}
Let $G$ be a graph on $U$, $|U|=m$, of minimum degree $L$, $j(v)=\deg v-L$, and let $D\ge2$
and $C_0$ be such that
\begin{itemize}
\item[(T1)] every vertex has degree at most $D$;
\item[(T2)] $\sum_{v\sim y}1/(j(v)+1)\le C_0$ for every $y\in U$.
\end{itemize}
Let $R$ be the product-Bernoulli$(\eta)$ subset of $U$, or the same conditioned on $x\in R$
for a vertex $x$ with no neighbour of degree $L$, and $B_v=\{v\notin R,\ d_R(v)>j(v)\}$, so
that $R$ is lit if and only if no $B_v$ occurs. Let $H$ be the graph on $U$ joining vertices
at distance at most $2$; call an $H$-connected set $\gamma$ a polymer, two polymers compatible
when they are disjoint and not $H$-adjacent, and $w(\gamma)=(-1)^{|\gamma|}\Pr[\cap_{v\in\gamma}B_v]$.
Then $\Pr[R\text{ lit}]=\sum\prod_iw(\gamma_i)$ over the families of pairwise compatible
polymers, and if
\[
16e\,D^6\eta\,(1+e)^{2C_0}\le1
\]
the Kotecký--Preiss criterion holds with $a(\gamma)=|\gamma|$, for both measures. Consequently
$\ln\Pr[R\text{ lit}]$ is an absolutely convergent sum over clusters, and
\[
\ln\frac{\Pr[\text{lit}\mid x\in R]}{\Pr[\text{lit}]}=-\ln\Pr[B_x^c]+\sum_{v\sim x}\ln\frac{\Pr[B_v^c\mid x\in R]}{\Pr[B_v^c]}+\zeta_x,
\qquad|\zeta_x|\le C\bigl(\eta\,n_2(x)+D^8\eta^2\bigr)(1+e)^{3C_0},
\]
with $n_2(x)$ as in (CE) and $C$ absolute.
\end{lemma}

\begin{proof}
\emph{The representation.} $\Pr[\cap_vB_v^c]=\sum_{S\subseteq U}(-1)^{|S|}\Pr[\cap_{v\in S}B_v]$.
$B_v$ is determined by the membership in $R$ of $\{v\}\cup N(v)$, and two vertices not
adjacent in $H$ have disjoint such sets; so if $S$ splits into the $H$-components
$\gamma_1,\dots,\gamma_r$ of $S$ (pairwise disjoint and not $H$-adjacent), the events
$\cap_{\gamma_i}B_v$ are independent under either measure and the probability factorizes.
Each family of pairwise compatible polymers arises from exactly one $S$.

\emph{Witnesses.} Call $W\subseteq U$ a witness of $\gamma$ if every $v\in\gamma$ has at least
$j(v)+1$ neighbours in $W$, and let $V(W)=\{v:\ d_W(v)\ge j(v)+1\}$. If $\cap_\gamma B_v$
occurs then $R$ contains a minimal witness of $\gamma$, so
$|w(\gamma)|\le\sum_W\eta^{|W\setminus\{x\}|}$ over the minimal witnesses $W$ of $\gamma$
($x$ absent for the unconditioned measure). By (T2),
$|V(W)|\le\sum_{v\in V(W)}d_W(v)/(j(v)+1)=\sum_{y\in W}\sum_{v\in N(y)\cap V(W)}1/(j(v)+1)\le C_0|W|$.
A minimal witness $W$ of an $H$-connected $\gamma$ is connected in the graph $\Gamma$ joining
vertices at distance at most $4$: every $y\in W$ has a neighbour in $\gamma$, and if
$W=W_1\sqcup W_2$ with no $\Gamma$-edge between the parts then the vertices of $\gamma$ with a
neighbour in $W_1$ and those with a neighbour in $W_2$ would form a partition of $\gamma$
with no $H$-edge across (a vertex with neighbours in both, or an $H$-edge across, gives two
vertices of $W_1,W_2$ at distance at most $4$). $\Gamma$ has maximum degree at most $2D^4$,
so the $\Gamma$-connected sets of size $n$ containing a given vertex number at most
$(2eD^4)^{n-1}$.

\emph{The criterion.} For $u\in U$ and the unconditioned measure, $u\in\gamma\subseteq V(W)$
forces $W\cap N(u)\neq\emptyset$, and the polymers $\gamma\subseteq V(W)$ number at most
$2^{|V(W)|}$, so
\[
\sum_{\gamma\ni u}|w(\gamma)|e^{|\gamma|}\le\sum_{n\ge1}D(2eD^4)^{n-1}\eta^n(1+e)^{C_0n}
\le2D\eta(1+e)^{C_0}=:M
\]
when $2eD^4\eta(1+e)^{C_0}\le\frac12$. For the conditioned measure the witnesses containing
$x$ cost $\eta^{n-1}$; $W=\{x\}$ witnesses nothing, since $V(\{x\})=N(x)\cap F_L=\emptyset$, and
the rest add at most $\sum_{n\ge2}(2eD^4)^{n-1}\eta^{n-1}(1+e)^{C_0n}\le4eD^4\eta(1+e)^{2C_0}$, so
the sum is at most $M^x:=M+4eD^4\eta(1+e)^{2C_0}$. A polymer incompatible with $\gamma$ contains
a vertex at $H$-distance at most $1$ from $\gamma$, and there are at most $(1+2D^2)|\gamma|$
such vertices, so
$\sum_{\gamma'\not\sim\gamma}|w(\gamma')|e^{|\gamma'|}\le(1+2D^2)M^x|\gamma|\le|\gamma|$ under the
displayed condition.

\emph{Locality.} The weights of the two measures differ only for polymers meeting
$\{x\}\cup N(x)$, so in the difference of the two cluster expansions all clusters made of
other polymers cancel. The clusters made of repeated copies of one singleton $\{v\}$ sum to
$\ln\Pr[B_v^c]$ (resp.\ $\ln\Pr[B_v^c\mid x\in R]$), giving the displayed terms ($\Pr[B_x^c\mid x\in R]=1$).
Every other cluster through $\{x\}\cup N(x)$ contains either a polymer of size at least $2$
meeting $\{x\}\cup N(x)$, or a singleton $\{v\}$, $v\in\{x\}\cup N(x)$, together with a
different polymer incompatible with it. By the Kotecký--Preiss bound
$\sum_{X\ni\gamma}|\Phi^T(X)w(X)|\le|w(\gamma)|e^{a(\gamma)}$ and its consequence for the clusters
incompatible with a given polymer, the first kind contributes at most
$\sum_{u\in\{x\}\cup N(x)}\sum_{\gamma\ni u,|\gamma|\ge2}|w(\gamma)|e^{|\gamma|}$ and the second at most
$\sum_{v}e|w(\{v\})|(1+2D^2)M^x$, for each measure. In the first sum, the witnesses of size
$n\ge2$ (or $n\ge3$ when they contain $x$) give $O(D^8\eta^2(1+e)^{3C_0})$, and those of size
$1$, or of size $2$ containing $x$, witness a polymer of size at least $2$ only through a
vertex with at least two neighbours of degree at most $L+1$ within distance $3$ of $x$,
giving $O(\eta n_2(x)(1+e)^{2C_0})$. In the second, $|w(\{v\})|\le D\eta$ for
$v\in\{x\}\cup N(x)$ (a neighbour of $x$ has $j(v)\ge1$), giving $O(D^4\eta M^x)$.
\end{proof}

\emph{Complex activities.} The representation is an identity between polynomials in the
activity: for a complex $\zeta$, put $P_\zeta[E]=\sum_{A}\zeta^{|A|}(1-\zeta)^{|S\setminus A|}\mathbf 1_E(A)$
for an event $E$ determined by the coordinates in $S$; this is multiplicative over disjoint
coordinate sets and sums to $1$, which is all the factorization used. If $|\zeta|\le2\eta$ and
$|1-\zeta|\le1+4\eta$, the witness bound becomes
$|w_\zeta(\gamma)|\le e^{4\eta(D+1)|\gamma|}\sum_W(2\eta)^{|W\setminus\{x\}|}$, since
$\sum_{A\supseteq W}|\zeta|^{|A|}|1-\zeta|^{|S\setminus A|}\le|\zeta|^{|W|}(1+4\eta)^{|S|}$ and
$|S|\le(D+1)|\gamma|$; so the lemma holds for such $\zeta$, with $\ln P_\zeta[\text{lit}]$ analytic,
under $64e\,D^6\eta(1+e)^{2C_0+2}\le1$.

\emph{In the regime.} With $D=C_1\mu$, $\eta=a/m=(c_\eta-1+o(1))(L/\mu)q_L$ (with $c_\eta$ of Theorem~\ref{thm:seedcond}), and (T2) implied by
\begin{itemize}
\item[(T2$'$)] every vertex has at most $t_1$ neighbours of degree at most $\mu/2$
\end{itemize}
with $C_0=t_1+3C_1$ (a neighbour of degree above $\mu/2$ contributes at most
$1/(\mu/2-L+1)$), the condition of the lemma reads $O(c_\eta\mu^5q_L)\le1$ and holds for $k$ large;
the constants $C_1,t_1$ depend on $\lambda$ and $L$. (T1) is a degree-sequence event, of
probability $1-o(1)$ for $C_1$ large by Lemma~\ref{lem:degseq}(ii), and so is
$S_{\rm low}:=\sum_{d_v\le\mu/2}d_v\le e^{-c\mu}M$, $M=2e(U)$, $c=(1-\ln2)/2$ (Chernoff for the
mixture of Lemma~\ref{lem:degseq}(i)). Given the degree sequence the class law is the uniform
graph with that degree sequence, and for it Theorem~4(a) of Gao and Ohapkin \cite{GO20}
bounds the probability that a given graph $H$ is present:
\[
\Pr[H\subseteq G]\le\prod_i(d_i)_{d_i^H}\prod_{j=1}^{e(H)}\frac{1+R}{M-2j+2},\qquad
R=\frac{6J(\boldsymbol d)+16\Delta}{M-2e(H)}\le1,
\]
with $\Delta$ the maximum degree and $J(\boldsymbol d)\le\Delta^2$ the sum of the $\Delta$ largest
degrees; here $\Delta\le C_1\mu$ and $M=(1+o(1))\mu m$, so $R=O(\mu/m)$, with no condition on
$\Delta^2/M$. (T2$'$) fails only if some vertex $y$ has $t_1+1$ neighbours of degree at most
$\mu/2$; summing the bound over $y$ and over such sets,
\begin{align*}
\E\bigl[\#\{\text{failures}\}\bigr]&\le m\,\frac{(C_1\mu)^{t_1+1}}{(t_1+1)!}\Bigl(\frac{(1+R)S_{\rm low}}{M-2t_1-2}\Bigr)^{t_1+1}\\
&\le m\bigl(2C_1\mu e^{-c\mu}\bigr)^{t_1+1}=O\bigl(k^{1-c\lambda(t_1+1)+o(1)}\bigr)\to0
\end{align*}
for $t_1+1>1/(c\lambda)$ (about $20$ at $\lambda=\frac13$). The second case of (CE) is the same
argument with a forced set: put $x$ into $R$ and close the set under the rule that a vertex
whose constraint the forced set violates is forced too; with the closure $V_x$ forced, no
event is certain, the proof of Lemma~\ref{lem:KP} applies with the witnesses inside $V_x$
free, and $1+\xi_x=O(\eta^{|V_x|-1})=O(\eta)$ when $|V_x|\ge2$ and $|V_x|\le s$. A closure of
size more than $s$ contains $s+1$ vertices of degree at most $L+1$ joined by a subtree with
$O(s)$ edges, and the bound above gives the first moment $O(m\mu^{O(s)}q_L^{s+1})=O(k^{1-\lambda(s+1)+o(1)})$
(using $m_{L+j}\le2mq_{L+j}$, a degree event), which is at most $k^{-A}$ for $s+1>(A+1)/\lambda$. Likewise $\E\sum_{x\in F_L}n_2(x)=O(\lambda_L\mu^5q_L^2)$ and its second moment is
$O((\lambda_L\mu^5q_L^2)^2+\lambda_L\mu^{O(1)}q_L^2)$, which is what the variance computation uses, and
$\max_xn_2(x)\le s_2$ fails with probability $O(m(\mu^5q_L^2)^{s_2})\le k^{-A}$ for $s_2$ large. Finally the fixed size is Lemma~\ref{lem:LCLT} below. With these, (CE) holds on the
event $\mathcal T$ that (T1), (T2$'$), the closure bound, $\max_xn_2(x)\le s_2$ and the
degree-profile bounds $m_{L+j}\le2mq_{L+j}$ hold, and $\Pr[\mathcal T^c]\le k^{-A}$ for any fixed $A$
by choosing $C_1,t_1,s,s_2$ large. Off $\mathcal T$, (R4) and the bound on $\delta$ need only the
crude estimate $|\Pi\hat\psi-\frac am\hat\psi|\le C(a+\lambda_L)$, valid everywhere because
$\overline{m_L^R}\le a$ and $\overline{n_R}\le m$; its contribution to $\|\Pi\hat\psi-\frac am\hat\psi\|^2_{Nw}$
is at most $C(a+\lambda_L)^2\,\|N/N_Q\|_{L^2(w)}\Pr[\mathcal T^c]^{1/2}$ by Cauchy--Schwarz, which is
$o((a/m)^2\lambda_L)$ for $A>2+2\lambda$, since $\|N/N_Q\|_{L^2(w)}^2=1+\rho_Q^2$ is bounded by
Corollary~\ref{cor:V}. So Proposition~\ref{prop:eigen} holds for $\lambda>\frac13$; the moment
computations for $e(F_L)$ and $\sum n_2$ are written in outline. The constants are poor: at the
sampled size $m=120$ the left side of the criterion is of order $10^{11}$, so the lemma is an
asymptotic statement, and the agreement of the local formula at that size (slope $0.9$) is not
explained by it.

\begin{lemma}[from the product measure to $|R|=a$]\label{lem:LCLT}
Let $\eta=a/m$, write $Z(\zeta)=P_\zeta[\text{lit}]$ and $Z_x(\zeta)=P_\zeta[\text{lit}\mid x\in R]$ for the
polynomials of Lemma~\ref{lem:KP}, assume its hypotheses in the complex form, and let
\[
\beta_0=\frac1a\sup_{|\zeta|\le2\eta}\sum_{u\in U}\sum_{\gamma\ni u}|w_\zeta(\gamma)|e^{|\gamma|}\le\frac1{16},
\qquad
\bar\Delta=\sup_{|\zeta-\eta|\le\eta}\bigl|\ln Z_x(\zeta)-\ln Z(\zeta)\bigr| .
\]
Then $1+\xi_x=\frac{Z_x(\eta)}{Z(\eta)}\,e^{g_1}\,(1+\epsilon_x)$ with $g_1$ independent of $x$ and,
for every fixed $r$, $|\epsilon_x|\le C_r\bigl(\bar\Delta/a+\bar\Delta\beta_0+a^{-(r+1)/2}\bigr)$.
\end{lemma}

\begin{proof}
\emph{Reduction.} $N=\binom maP_\eta[\text{lit}\mid|R|=a]$ and
$N_x=\binom{m-1}{a-1}P_\eta[\text{lit}\mid x\in R,|R|=a]$, so by Bayes
\[
1+\xi_x=\frac maN_x/N=\frac{Z_x(\eta)}{Z(\eta)}\cdot\frac{P_\eta[|R|=a\mid\text{lit},x\in R]}{P_\eta[|R|=a\mid\text{lit}]}
\cdot\frac{\Pr[\mathrm{Bin}(m,\eta)=a]}{\Pr[\mathrm{Bin}(m-1,\eta)=a-1]},
\]
and the last factor is $m\eta/a=1$.
\emph{Generating functions.} $E_\eta[e^{t|R|}\mathbf 1_{\rm lit}]=(1-\eta+\eta e^t)^mZ(\eta_t)$ with
$\eta_t=\eta e^t/(1-\eta+\eta e^t)$, so the cumulant generating function of $|R|$ given lit is
$\Lambda(t)=m\ln(1-\eta+\eta e^t)+\ln Z(\eta_t)-\ln Z(\eta)$, and given lit and $x\in R$ it is
$\Lambda^x(t)=t+(m-1)\ln(1-\eta+\eta e^t)+\ln Z_x(\eta_t)-\ln Z_x(\eta)$. For $|\mathrm{Re}\,t|\le\ln\frac32$
and every $\mathrm{Im}\,t$, $|\eta_t|\le2\eta$ and $|1-\eta_t|\le1+4\eta$, so by the complex form of
Lemma~\ref{lem:KP} both logarithms are analytic there, and the Kotecký--Preiss bound,
summed over the vertices of the clusters, gives $|\ln Z(\eta_t)|\le\beta_0a$ and
$|\ln Z_x(\eta_t)-\ln Z(\eta_t)|\le\bar\Delta$ on the disc $|\eta_t-\eta|\le\eta$.
\emph{Cumulants.} By Cauchy's estimates on discs of radius $\rho=\frac12\ln\frac32$, the
cumulants are those of $\mathrm{Bin}(m,\eta)$ (resp.\ $1+\mathrm{Bin}(m-1,\eta)$) plus
$O(j!\rho^{-j}\beta_0a)$ (resp.\ plus a further $O(j!\rho^{-j}\bar\Delta)$); in particular
$\kappa_2=a(1-\eta)(1+O(\beta_0))$.
\emph{Characteristic function.} For real $\tau$, $|\tau|\le\rho$, and $|\theta|\le\pi$,
$\mathrm{Re}[\Lambda(\tau+i\theta)-\Lambda(\tau)]\le m\ln|1+\eta_\tau(e^{i\theta}-1)|+2\beta_0a
\le-\frac2{\pi^2}a(1-4\eta)\theta^2+2\beta_0a$, using $1-\cos\theta\ge2\theta^2/\pi^2$; so outside
$|\theta|\le\theta_0=2\pi\sqrt{\beta_0}$ the tilted characteristic function is at most
$e^{-a\theta^2/\pi^2}$, and inside it the cumulant bounds give the Taylor expansion. The
same holds for $\Lambda^x$.
\emph{Saddle point.} Let $\tau$, $\tau_x$ solve $\Lambda'(\tau)=a$, $\Lambda^{x\prime}(\tau_x)=a$; since
$\Lambda'(0)=a+O(\beta_0a)$, $\tau=O(\beta_0)$. Then
$P[|R|=a\mid\text{lit}]=e^{\Lambda(\tau)-\tau a}\frac1{2\pi}\int_{-\pi}^\pi e^{\Lambda(\tau+i\theta)-\Lambda(\tau)-i\theta a}d\theta$,
and the two previous steps give the Edgeworth expansion of the integral to any order $r$:
$(2\pi\kappa_2(\tau))^{-1/2}(1+\sum_{i\le r}c_i(\tau)a^{-i/2}+O(a^{-(r+1)/2}))$, the $c_i$ polynomials in
the normalized cumulants. The same holds for $x$.
\emph{Comparison.} $\Lambda^x=\Lambda+h$ with
$h(t)=t-\ln(1-\eta+\eta e^t)+D_x(t)-D_x(0)$, $D_x(t)=\ln Z_x(\eta_t)-\ln Z(\eta_t)$, $|D_x|\le\bar\Delta$.
Hence $\min_t(\Lambda^x-ta)-\min_t(\Lambda-ta)=h(\tau)-h'(\tau)^2/(2\kappa_2(\tau))+O(a^{-2})$, where
$h(\tau)$ is a global quantity plus $D_x(\tau)-D_x(0)=O(\bar\Delta\tau/\rho)=O(\bar\Delta\beta_0)$, and
$h'(\tau)^2/(2\kappa_2)$ is a global quantity plus $O(\bar\Delta/a)$, since $h'(\tau)=1-\eta+O(\eta\beta_0)+O(\bar\Delta)$.
The cumulants of the two measures at their saddle points differ by a global amount (one
deterministic coordinate) plus $O(\bar\Delta)$, so the prefactors and the $c_i$ differ by a global
factor times $1+O(\bar\Delta/a)$, the remainders by $O(a^{-(r+1)/2})$. Collecting the global terms
into $g_1$ gives the lemma.
\end{proof}

The leading part of the $O(\bar\Delta/a)$ term is $-D_x'(\tau)/a$. With
$D_x'\approx\eta\frac d{d\eta}\sum_{v\sim x}\ln r_{j(v)}=-L\eta\,n_1(x)$, $n_1(x)$ the number of
neighbours of degree $L+1$, it is $+Ln_1(x)/m$, which is exactly the change from $\eta'$ to
$\eta''$ in $r_1$: the fixed size is what the sampled slope $0.68$, against $(a-1)/a=0.67$, was
seeing at $a=3$. In the regime, on the typical set $\mathcal T$ of the paragraph above,
$\beta_0=O(Lq_L(1+e)^{C_0})$: the witness sum over all vertices is dominated by single
witnesses next to degree-$L$ vertices, $\sum_v\binom{L+j(v)}{j(v)+1}\eta^{j(v)+1}=(1+o(1))L\eta\,m_L$
under the degree-profile bound. And $\bar\Delta=O(\mu q_L(1+e)^{3C_0})$ by the locality bound of
Lemma~\ref{lem:KP} with $n_2\le s_2$. Since $a=k^{1-\lambda+o(1)}$ and $\lambda_L=mq_L$, the errors summed over $F_L$ are
$\lambda_LC_r(\bar\Delta/a+\bar\Delta\beta_0+a^{-(r+1)/2})$, which up to logarithms is
$\mu^2q_L+mq_L^3+mq_La^{-(r+1)/2}$, against the $\sqrt{q_L\lambda_L/\mu}=\sqrt m\,q_L/\sqrt\mu$ that the
variance computation allows: the ratios are $\mu^{O(1)}/\sqrt m$, $\sqrt m\,q_L^2=k^{1/2-2\lambda+o(1)}$
and $\sqrt m\,a^{-(r+1)/2}$, all $o(1)$ for $\lambda>\frac14$ and $r+1>1/(1-\lambda)$.

What Proposition~\ref{prop:eigen} gives for the hypothesis (K) is Lemma~\ref{lem:firstorder}
below: (K) fails in the regime. In the
sampled case $m=120$ above, the two terms of the bound on $\delta$, estimated from the
samples, are $0.93$ and $1.21$: at that size $m_L$ is a low mode ($\delta$ bounded, the
Rayleigh quotient at most $0.08$) but not yet an approximate eigenfunction.

\section{The first-order term and the bad form}\label{sec:seed-first}

\paragraph{The first-order identification.} Write $\E_Q$ for $\E_w[\,\cdot\mid Q]$, $\|f\|_Q^2=\E_Qf^2$,
and, for this paragraph only, $\langle f,g\rangle_{Nw}=\E_Q[Nfg]$, so that $\langle f,Gg\rangle_w=\E_Q[fGg]=\langle f,\Pi g\rangle_{Nw}$.
Then $\E_Qu=0$, $\|u\|_Q=\rho_QN_Q$, and $\hat\psi=m_L-\E_Q[Nm_L]/N_Q$. The identification is cleanest in
$L^2(w)$ for $u/N_Q$; in $L^2(Nw)$ for $u/N$ it would need the lower tail of $N$, since
$\E_Q[N(u/N)^2]=\E_Q[u^2/N]$, and the lower tail is not controlled (see the discussion before
Lemma~\ref{lem:Nupper}). It is not needed: the consequences for $\Pi$ and $G$ only use
inner products against $u$, where $N$ appears to positive powers.

\begin{lemma}[the first-order identification]\label{lem:firstorder}
In the regime of Corollary~\ref{cor:V}, with $\frac13<\lambda<\frac23$ (so that $\epsilon=o(s)$), let $Q$ be a main class with
$|\ell-\bar\ell|\le\bar\ell^{2/3}$, and $s=L\eta'\sqrt{\lambda_L}$. Then, uniformly over such classes:
\begin{enumerate}
\item[(i)] (the tilt) $\E_Q[Nm_L]/N_Q-\E_Qm_L=-(1+o(1))\,L\eta'\lambda_L$, and $\Var_Q(m_L)=(1+o(1))\lambda_L$;
\item[(ii)] (the identification) $\bigl\|u/N_Q+L\eta'\hat\psi\bigr\|_Q=o(s)$, while $\|u/N_Q\|_Q=(1+o(1))s$ and
$\|L\eta'\hat\psi\|_Q=(1+o(1))s$;
\item[(iii)] (the kernel) the component of $\hat\psi$ in $\ker G$, orthogonal in $L^2(w\mid Q)$, has norm $O(\delta+o(1))\sqrt{\lambda_L}$, with $\delta$ as in
Proposition~\ref{prop:eigen};
\item[(iv)] (the hypothesis (K) fails) if $\delta\to0$, then $\kappa=\langle u,G^+u\rangle_wN_Q/\|u\|_w^2\ge(1-o(1))\,m/a$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use the typical set $\mathcal T$ of Proposition~\ref{prop:blockvar} in its class form (proof of
Corollary~\ref{cor:V}: $U$ for $K_0$, $c_0=0$), on which $N=\binom ma e^{-X+E}$, $X=L\eta'm_L$, $|E|\le10w$,
$w=s/\omega_k$, and $\Pr[\mathcal T^c\mid Q]\le e^{-k^{\Omega(1)}}$. Let $\mathcal T''=\mathcal T\cap\{|m_L-\E_Qm_L|\le\lambda_L^{1/2+\gamma}\}$
with $\gamma>0$ so small that $s\lambda_L^\gamma\to0$ (possible as $s=k^{(1-3\lambda)/2+o(1)}$ and $\lambda_L=k^{1-\lambda+o(1)}$);
by the binomial tail under $\nu_L$ and the comparison \eqref{eq:pairingcompare}, $\Pr[(\mathcal T'')^c\mid Q]\le e^{-k^{\Omega(1)}}$ as well.
Off $\mathcal T''$ every term below is bounded by Hölder's inequality with
$\E_Q(N/N_Q)^p=1+o(1)$ (Corollary~\ref{cor:V}), the crude bounds $|\hat\psi|\le m$ and
$|\Pi\hat\psi-\frac am\hat\psi|\le C(a+\lambda_L)$, and $\Pr[(\mathcal T'')^c\mid Q]^{1/4}$, which is
$e^{-k^{\Omega(1)}}$ and absorbs every polynomial factor; these terms are not mentioned again.

(i) Let $\varphi=m_L-\E_Qm_L$. On $\mathcal T$, $N=\binom ma e^{-X}(1+\eta_z)$ with $|\eta_z|\le11w$, so
\[
\frac{\E_Q[N\varphi]}{\E_QN}=\frac{\E_Q[e^{-X}\varphi]+O\bigl(w(\E_Qe^{-2X})^{1/2}\|\varphi\|_Q\bigr)}{\E_Q[e^{-X}](1+O(w))},
\]
and $(\E_Qe^{-2X})^{1/2}/\E_Qe^{-X}=e^{O(s^2)}$ by the main-term computation of
Proposition~\ref{prop:blockvar}; the error is $O(w\sqrt{\lambda_L})=O(L\eta'\lambda_L/\omega_k)$. The main term is the mean of
$\varphi$ under the law tilted by $e^{-X}$. Under the mixture $\nu_L$ and given $r$, $m_L$ is binomial with
mean $\lambda_r$ and parameter $q=q_L(\mu r)$, and tilting a binomial by $e^{-\theta m_L}$ moves its mean by
$\lambda_r(e^{-\theta}-1)/(1-q+qe^{-\theta})=-\theta\lambda_r(1+O(\theta+q))$; with $\theta=L\eta'$ and the mixture over $r$, whose
reweighting moves the mean by at most $\theta\Var_r(\lambda_r)=O(L\eta'\lambda_L\cdot\lambda_L\mu/k)$ (proof of
Lemma~\ref{lem:degseq}), the shift under $\nu_L$ is $-L\eta'\lambda_L(1+O(L\eta'+q_L+\lambda_L\mu/k))$. Passing to the
class law multiplies the weights by a factor $1+\gamma_z$ with $|\gamma_z|=O(\epsilon)$ off the set $R_0^c$ of
Lemma~\ref{lem:degseq}, which is handled by Cauchy--Schwarz as in Proposition~\ref{prop:blockvar}; this moves the
tilted and the untilted means of $m_L$ each by at most $O(\epsilon)$ times the standard deviation, $O(\epsilon\sqrt{\lambda_L})$.
Since $\epsilon\sqrt{\lambda_L}=o(L\eta'\lambda_L)$ exactly when $\epsilon=o(s)$, (i) follows; the variance statement is
Lemma~\ref{lem:degseq}(iii) with the same transfer.

(ii) Since $\hat\psi$ is centred for $N\,dw$, $\E_Q[(N/N_Q)\hat\psi]=0$, so
$\E_Q[(u/N_Q)\hat\psi]=-\E_Q\hat\psi=\E_Q[Nm_L]/N_Q-\E_Qm_L$, and $\E_Q\hat\psi^2=\Var_Q(m_L)+(\E_Q\hat\psi)^2$. By (i) and
$s\to0$,
\[
\Bigl\|\frac u{N_Q}+L\eta'\hat\psi\Bigr\|_Q^2=\rho_Q^2-2(1-o(1))(L\eta')^2\lambda_L+(1+o(1))(L\eta')^2\lambda_L
\le\rho_Q^2-(1-o(1))s^2,
\]
and $\rho_Q^2\le(1+o(1))s^2+O(\epsilon s)=(1+o(1))s^2$ by Corollary~\ref{cor:V}. The two norm statements follow from
the triangle inequality and $\|L\eta'\hat\psi\|_Q^2=(1+o(1))s^2$.

(iii) On $\mathcal T''$, $|X-\E_QX|\le L\eta'\lambda_L^{1/2+\gamma}=s\lambda_L^\gamma\to0$, and
$N_Q=\binom ma\E_Q[e^{-X+E}]=\binom ma e^{-\E_QX}(1+O(s^2+w))$ by the same computation, so
$N/N_Q=1+O(s\lambda_L^\gamma+w)$ there; in particular $N/N_Q\le2$ on $\mathcal T''$. Let $g=\frac m{aN_Q}\hat\psi$. Then
$Gg=\frac m{aN_Q}N\Pi\hat\psi=\frac N{N_Q}(\hat\psi+\frac ma\epsilon_\psi)$ with $\epsilon_\psi=\Pi\hat\psi-\frac am\hat\psi$, and
\[
\|\hat\psi-Gg\|_Q\le\Bigl\|\hat\psi\Bigl(1-\frac N{N_Q}\Bigr)\Bigr\|_Q+\frac ma\Bigl\|\frac N{N_Q}\epsilon_\psi\Bigr\|_Q
\le O(s\lambda_L^\gamma+w)\sqrt{\lambda_L}+\frac ma\Bigl(\frac{2\langle\epsilon_\psi,\epsilon_\psi\rangle_{Nw}}{N_Q}\Bigr)^{1/2},
\]
using $N/N_Q\le2$ on $\mathcal T''$. By the definition of $\delta$, $\langle\epsilon_\psi,\epsilon_\psi\rangle_{Nw}=\delta^2(\frac am)^2\langle\hat\psi,\hat\psi\rangle_{Nw}$ and
$\langle\hat\psi,\hat\psi\rangle_{Nw}=(1+o(1))N_Q\lambda_L$ (by (i) with the tilt), so the last term is $O(\delta\sqrt{\lambda_L})$. As
$Gg$ lies in the range of $G$, the distance from $\hat\psi$ to the range, which is the norm of its kernel component, is at most
$\|\hat\psi-Gg\|_Q$.

(iv) Let $P$ be the orthogonal projection of $L^2(w\mid Q)$ on the range of $G$ and $\psi_0=\hat\psi-P\hat\psi$. For $f$ in the
range, $\langle u,f\rangle_w^2=\langle(G^+)^{1/2}Pu,G^{1/2}f\rangle_w^2\le\langle u,G^+u\rangle_w\langle f,Gf\rangle_w$; with $f=P\hat\psi$,
$\langle f,Gf\rangle_w=\langle\hat\psi,G\hat\psi\rangle_w=\langle\hat\psi,\Pi\hat\psi\rangle_{Nw}\le\frac am(1+\delta)(1+o(1))N_Q\lambda_L$ by
Proposition~\ref{prop:eigen}(i). For the numerator, $\langle u,P\hat\psi\rangle_w=\E_Q[u\hat\psi]-\E_Q[u\psi_0]$, and
$\E_Q[u\hat\psi]=-N_Q\E_Q\hat\psi=-(1+o(1))N_QL\eta'\lambda_L$ by (i). Every $f\in\ker G$ has $\E_Q[Nf]=\sum_K\E_Q[\mathbf 1_KE_Kf]=0$, so
$\E_Q[uf]=-N_Q\E_Qf=N_Q\E_Q[f(N/N_Q-1)]$, whence $|\E_Q[u\psi_0]|\le N_Q\rho_Q\|\psi_0\|_Q=N_Q\cdot O(s)\cdot O(\delta+o(1))\sqrt{\lambda_L}$
by (iii), which is $o(N_QL\eta'\lambda_L)$. Hence
\[
\langle u,G^+u\rangle_w\ge\frac{(1-o(1))N_Q^2(L\eta')^2\lambda_L^2}{\frac am(1+\delta)(1+o(1))N_Q\lambda_L}=(1-o(1))\frac ma\,N_Q\,s^2,
\]
and $\kappa\ge(1-o(1))\frac ma\,s^2/\rho_Q^2\ge(1-o(1))\frac ma$.
\end{proof}

So the low mode of the walk carries the fluctuation of $N$: $u=-N_QL\eta'\hat\psi+r$ with $\|r\|_Q=o(\|u\|_Q)$, the
coefficient being exactly the one the tilt predicts, and $\hat\psi$ is almost entirely in the range of $G$, where
it is an approximate eigenfunction with eigenvalue $s^*=\frac amN_Q$. The lemma rests on what
Proposition~\ref{prop:eigen} rests on (the moment computations for $e(F_L)$ and $\sum n_2$ that give $\delta\to0$),
and, for (i)--(iii), only on Proposition~\ref{prop:blockvar}, Corollary~\ref{cor:V} and Lemma~\ref{lem:degseq}. The
upper side, $\kappa\le(1+o(1))\frac ma$, would need $r$ to have no mass on the modes of $G$ below $s^*$; it is not
needed. For (C) the decomposition is what matters: the $\hat\psi$-part of $u$ has explicit window averages
(Lemma~\ref{lem:windowmL}), and the remainder $r$ is small in $L^2(w)$ though not yet controlled in the
bad form $\langle r,G_{\rm bad}r\rangle_w$.

\paragraph{The bad form in the regime.} In this paragraph $\sigma=L\eta'\sqrt{\lambda_L}$ (written $s$ in
Corollary~\ref{cor:V} and Lemma~\ref{lem:firstorder}) and $s>0$ is the resolvent parameter. The decomposition $u=-N_QL\eta'\hat\psi+r$ of
Lemma~\ref{lem:firstorder} is the natural way to attack (C$'$): on the $\hat\psi$-part $P$ acts almost as the
number $c^*=s^*/(s^*+s)$, $s^*=\frac amN_Q$. Before that, the scale of the target. For a bad candidate $K$ write
$t_K=Lr_K/m$ and $x_K=L\eta'\lambda_L(1-e^{-t_K})$, the amount by which the lit condition of $K$ raises $\ln N$
(Proposition~\ref{prop:M}); $x_K\le \sigma^2r_K/a$.

\begin{lemma}[the bad forms of $u$ and of $\hat\psi$]\label{lem:badu}
In the regime of Lemma~\ref{lem:firstorder} ($\frac13<\lambda<\frac23$), on the main classes with $z_F\in\mathcal Z_F$:
\begin{enumerate}
\item[(i)] $\E[(N/N_Q-1)^2\mid E_K\cap Q]\le(1+o(1))(\sigma^2+x_K^2)+O(\epsilon\sigma+w\sigma)$ for every bad $K$ with $j\le j_2$ ghosts, and
$\langle u,G_{\rm bad}u\rangle_w\le\E[\beta u^2\mathbf 1_Q]=O(\sigma^2)\,N_Q^2\,\E[\beta\mathbf 1_Q]$;
\item[(ii)] $\E[\hat\psi^2\mid E_K\cap Q]=O(\lambda_L)$ for the same $K$, and
$\langle\hat\psi,G_{\rm bad}\hat\psi\rangle_w\le\E[\beta\hat\psi^2\mathbf 1_Q]=O(\lambda_L)\,\E[\beta\mathbf 1_Q]$;
\item[(iii)] consequently the two parts of $u$ have bad forms $O(\sigma^2)N_Q^2\E[\beta\mathbf 1_Q]$ each, and (C$'$) is equivalent to
$\langle sy,G_{\rm bad}sy\rangle_w\le C''N_Q^2\E[\beta\mathbf 1_Q]$ for all $s>0$, with $y=(G+s)^{-1}u$, since $Pu=u-sy$.
\end{enumerate}
\end{lemma}

\begin{proof}
The first inequalities in (i) and (ii) are Jensen on each consistent set, as in the paragraph on (M) and (C).

(i) By the sandwich $E^0\subseteq E_K\subseteq E^-$ and exchangeability (proof of Proposition~\ref{prop:M}), the conditional
moments $\E[N^p\mid E_K]$, $p=1,2$, are those of the class law tilted by $N_{r_K}$, resp.\ bounded by the tilt by
$\tilde N_{r_K,b_K}$, divided by the corresponding normalizations. Run the proof of Corollary~\ref{cor:V} with these tilts
inserted, as in Proposition~\ref{prop:M}: under $\nu_L$ the main terms are exact binomial moments, giving
$\E[N\mid E_K]/N_Q=e^{x'_K+\cdots}$ and $\E[N^2\mid E_K]/N_Q^2=e^{2x'_K+\sigma^2(1+o(1))+\cdots}$ with $x'_K=L\eta'\lambda_L(1-e^{-t'_K})$,
$t'_K=(1-b_K/m)t_K$, so that $x'_K=x_K(1+O(b_K/m))$; the corrections from $E'$ on $\mathcal T$ are relative $O(pw\sigma)$ by the
total-variation argument, the transfer from $\nu_L$ relative $O(p\epsilon\sigma)$, and $\mathcal T^c$ costs
$e^{-k^{\Omega(1)}}$ against $\Pr[E^0]\ge e^{-k^{\max(1-2\lambda,(1-\lambda)/2)+o(1)}}$ as there. In
$\E[(N/N_Q-1)^2\mid E_K]=\E[N^2\mid E_K]/N_Q^2-2\E[N\mid E_K]/N_Q+1$ the relative errors enter only through $\eta_2-2\eta_1$, which is
$O(\epsilon\sigma+w\sigma)$, and the main terms give $(e^{x'_K}-1)^2+e^{2x'_K}(e^{\sigma^2(1+o(1))}-1)=(1+o(1))(x_K^2+\sigma^2)$ since
$x_K\le \sigma^2(a+\ell+j_2)/a\le\sigma$ for $j\le j_2$ (as $\sigma^2j_2/a=k^{(1-3\lambda)/2-2\delta+o(1)}\le\sigma$). Passing from $E_K$ to $E_K\cap Q$ costs a factor
$1+o(1)$ (proof of Proposition~\ref{prop:M}). Summing with the weights $\pi_K\Pr[E_K\cap Q]$: $j\le j_2$ gives
$O(\sigma^2+\epsilon\sigma+w\sigma)=O(\sigma^2)$ times $N_Q^2\,\E[\beta\mathbf 1_Q]$, as $\epsilon,w=o(\sigma)$; $j>j_2$ gives at most
$N_Q^2e^{2M_1}\sum_{j>j_2}\mathrm{mass}_j(Q)$, which by the proof of Lemma~\ref{lem:ghostcount} is $e^{-k^{\Omega(1)}}\mathrm{mass}_1(Q)N_Q^2$.

(ii) The same computation for the symmetric function $\hat\psi^2=(m_L-\E_Q[Nm_L]/N_Q)^2$. Under the tilt $e^{-t'_Km_L}$ the mean of
$m_L$ moves by $-\lambda_L(1-e^{-t'_K})(1+o(1))$ and the variance stays $(1+o(1))\lambda_L$, while
$\E_Q[Nm_L]/N_Q=\E_Qm_L-(1+o(1))L\eta'\lambda_L$ by Lemma~\ref{lem:firstorder}(i). So
$\E[\hat\psi^2\mid E_K]=(1+o(1))\lambda_L+O\bigl((\lambda_L(t_K-L\eta'))^2+(L\eta'\lambda_L)^2\bigr)$, with
$\lambda_L(t_K-L\eta')\le L(\ell+j)q_L(1+o(1))$. For $j\le j_2$ this is $k^{\max(1-2\lambda,(1-\lambda)/2)+o(1)}$, whose square is at most
$k^{1-\lambda+o(1)}=O(\lambda_L)$ up to the $k^{o(1)}$, because $2-4\lambda<1-\lambda$ for $\lambda>\frac13$; the logarithmic factors are absorbed
since $\lambda_L=mq_L$ and $(L\ell q_L)^2/\lambda_L=k^{1-3\lambda+o(1)}\to0$, while $(Lj_2q_L)^2/\lambda_L=k^{-4\delta+o(1)}\to0$. The tail $j>j_2$ is
handled with $|\hat\psi|\le m$ as in (i).

(iii) By (ii), $\langle N_QL\eta'\hat\psi,G_{\rm bad}N_QL\eta'\hat\psi\rangle_w=O(N_Q^2(L\eta')^2\lambda_L)\E[\beta\mathbf 1_Q]=O(\sigma^2)N_Q^2\E[\beta\mathbf 1_Q]$,
and $r=u+N_QL\eta'\hat\psi$ by the triangle inequality for the seminorm. The equivalence follows from (i) and the triangle
inequality, with $C''$ and $C'$ differing by $O(\sigma)$.
\end{proof}

So the target of (C$'$) is larger than the bad form of $u$ by the factor $\sigma^{-2}=k^{3\lambda-1-o(1)}$, and (C) in its
relative form asks for far more than (B) needs. What (C$'$) asks is that the low-pass part $sy=s(G+s)^{-1}u$ of the
fluctuation, which is at most $\|u\|_w=\rho_QN_Q$ in $L^2(w)$, not concentrate on configurations where $\beta/\E[\beta\mid Q]$
is of order $\sigma^{-2}$. On the $\hat\psi$-part this holds with room to spare: $s(G+s)^{-1}\hat\psi=(1-c^*)\hat\psi+e_\psi$, where
\[
e_\psi=\frac s{s^*+s}(G+s)^{-1}(G-s^*)\hat\psi,\qquad\|e_\psi\|_w\le\frac{\|(G-s^*)\hat\psi\|_w}{s^*+s},
\]
by the resolvent identity $P f-c^*f=\frac s{s^*+s}(G+s)^{-1}(G-s^*)f$, and $\|(G-s^*)\hat\psi\|_w=O(\delta+\sigma\lambda_L^\gamma+w)\,s^*\sqrt{\lambda_L}$ by the
computation in the proof of Lemma~\ref{lem:firstorder}(iii) ($G\hat\psi=\frac N{N_Q}s^*(\hat\psi+\frac ma\epsilon_\psi)$). The term
$(1-c^*)\hat\psi$ is covered by (ii); for $e_\psi$ and for the low-pass part of $r$ one has smallness in $L^2(w)$ (by a factor
$o(1)$ in units of $\sqrt{\lambda_L}$, resp.\ $o(\sigma)N_Q$) but no control of the $\beta$-weighted norm. A first guess for what closes both is a uniform bound: that $s(G+s)^{-1}$ map $L^2(w)$ into the $\beta$-weighted
space losing at most $\sigma^{-2}$ in the norm squared, for every $f$. That is false: as $s\to\infty$, $s(G+s)^{-1}\to1$, and on
the normalized indicator $f$ of a single configuration $z$ the bad form is $\sum_{K\text{ bad lit at }z}\pi_Kw(z)/w(Y_K)$, which is
$\beta(z)$ up to the factors $w(z)/w(Y_K)\le1$ and equals it when the consistent sets are small; and $\max\beta/\E[\beta\mid Q]$ is of order
$\binom ma/N_Q=e^{M_1}$ near the complete pattern. So any bound must use the vector $u$, not only its norm.

The vector form is cleanest through the class resolvent. Since $(G+s)^{-1}N=g_0$ and $(G+s)^{-1}\mathbf 1=(1-g_0)/s$,
\[
sy=s(G+s)^{-1}u=(N_Q+s)g_0-N_Q=\frac{N_Q}c\,(g_0-c),\qquad c=\frac{N_Q}{N_Q+s},
\]
so, by Lemma~\ref{lem:badu}(iii), (C$'$) is equivalent to
$\langle g_0-c,G_{\rm bad}(g_0-c)\rangle_w\le C''c^2\,\E[\beta\mathbf 1_Q]$ for all $s>0$, a statement about $\delta=g_0-c$, which is at most
$c\rho_Q$ in $L^2(w)$. Splitting at $A=\{\beta>\sigma^{-2}\E[\beta\mid Q]\}$ reduces it to a pointwise bound on $A$, where a polynomial loss
in $N/N_Q$ is affordable:
\begin{itemize}
\item[(P$^*_q$)] $|g_0-c|\le C\,c\,\bigl(1+(N/N_Q)^q\bigr)$ on the main class, for all $s>0$ and some fixed $q$;
\item[(M$_2$)] $\E\bigl[\beta^2(1+(N/N_Q)^{2q})\mathbf 1_Q\bigr]\le C\,\E[\beta\mathbf 1_Q]\,\E[\beta\mid Q]$ for the same $q$ (two bad candidates lit together,
with $2q$ good ones).
\end{itemize}

\begin{lemma}[the truncation]\label{lem:truncW}
On the main classes, (P$^*_q$) and (M$_2$) imply (C$'$). (P$^*_q$) follows from (P$_q$) for $s<N_Q$ (where $c\ge\frac12$) together with
either $g_0\ge0$ for $s\ge N_Q$ (then $0\le g_0\le N/s\le2cN/N_Q$) or, for $s\ge2N_{\max}$, from the Neumann series, which gives
$|g_0|\le N/(s-N_{\max})$ pointwise because $|Gf|\le N\|f\|_\infty$.
\end{lemma}

\begin{proof}
By Jensen on the consistent sets, $\langle\delta,G_{\rm bad}\delta\rangle_w\le\E[\beta\delta^2\mathbf 1_Q]$. Off $A$, $\beta\le\sigma^{-2}\E[\beta\mid Q]$, and
$\E[\delta^2\mathbf 1_Q]=(c/N_Q)^2\|sy\|_w^2\le(c/N_Q)^2\|u\|_w^2=c^2\rho_Q^2\E[\mathbf 1_Q]$, since $s(G+s)^{-1}$ is a contraction of $L^2(w)$; so this part is
at most $\sigma^{-2}\rho_Q^2c^2\E[\beta\mathbf 1_Q]=(1+o(1))c^2\E[\beta\mathbf 1_Q]$ by Corollary~\ref{cor:V}. On $A$, by (P$^*_q$) and then Markov's inequality
$\mathbf 1_A\le\sigma^2\beta/\E[\beta\mid Q]$,
\begin{align*}
\E[\beta\delta^2\mathbf 1_A]&\le2C^2c^2\,\E\bigl[\beta(1+(N/N_Q)^{2q})\mathbf 1_A\bigr]\\
&\le2C^2c^2\,\frac{\sigma^2}{\E[\beta\mid Q]}\,\E\bigl[\beta^2(1+(N/N_Q)^{2q})\mathbf 1_Q\bigr]=O(\sigma^2)\,c^2\,\E[\beta\mathbf 1_Q]
\end{align*}
by (M$_2$). For the second statement: for
$s<N_Q$, $|g_0-c|\le|g_0|+c\le C(N/N_Q)^q+c\le2c(C(N/N_Q)^q+1)$; for $s\ge N_Q$ and $g_0\ge0$, $g_0=(N/s)(1-\Pi g_0)\le N/s$ and
$N_Q/s\le2c$; and for $s\ge2N_{\max}$, $g_0=\sum_{n\ge0}(-1)^nG^nN/s^{n+1}$ with $|G^nN|\le N\,N_{\max}^n$ pointwise.
\end{proof}

(M$_2$) is a count of the kind of Proposition~\ref{prop:M}, with two bad candidates, and it holds. The proof needs a sharper form
of the ghost count, in which the sets $J$ that meet $F=C\setminus U$ are charged for the ghost edges that their vertices of $F$ need.
Let $j_3=k^{\lambda-\delta}$.

\begin{lemma}[the two-candidate count]\label{lem:M2}
In the regime of Lemma~\ref{lem:firstorder} ($\frac13<\lambda<\frac23$), let $c_1>0$, $0<\delta<\min(\frac{c_1}2,\frac{3\lambda-1}4)$, and let $Q$ be a main class with
$z_F\in\mathcal Z_F$, where (Z3) is now asked for every $j\ge1$ (so that $\Pr[z_F\notin\mathcal Z_F]=O(k^{-\delta})$ by Markov's inequality). Then:
\begin{enumerate}
\item[(i)] (the sharper ghost count) $\E S_j\le C^j\,k^{-(c_1-o(1))j}\,S_1^U\cdot k^{O(1)}$ for all $j\ge1$, with no factor $e^{\ell\ln(ek/a)}$; hence
$e^{(2q+2)M_1}\sum_{j>j_3}S_j=o(\mathrm{mass}_1(Q)\,e^{-k^{1-2\lambda+\delta}})$ for every fixed $q$, and $\sum_jS_j\le e^{O(k^{1-2\lambda+o(1)})}S_1^U$;
\item[(ii)] for bad $K,K'$ with $j,j'\le j_3$ ghosts, removed sets $R,R'$ and $i=|R\cap R'|$,
\[
\Pr[E_K\cap E_{K'}]\le(1+o(1))\Pr[E_K]\Pr[E_{K'}]\,e^{Lq_Li(1+o(1))},\qquad\E\bigl[(N/N_Q)^{2q}\bigm|E_K\cap E_{K'}\bigr]=1+o(1);
\]
\item[(iii)] (M$_2$) holds with $C=2+o(1)$: $\E[\beta^2(1+(N/N_Q)^{2q})\mathbf 1_Q]\le(2+o(1))\,\E[\beta\mathbf 1_Q]\,\E[\beta\mid Q]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) In the upper bound of Lemma~\ref{lem:ghostcount}, split the sets $J$ by $f=|J\cap F|$. A vertex $v\in J\cap F$ has fewer than $L$
neighbours in $C$, so $K$ is lit only if $v$ is joined to a ghost; choosing one such ghost pair for each of the $f$ vertices ($\le j^f$ ways)
and bounding the remaining pattern as before,
\[
\E\bigl[2^{j+e_K}p^{e_K}\mathbf 1[\text{lit-compatible}]\bigr]\le2^{j+1}\Bigl(\frac{16e\mu^2}{Lk}\Bigr)^{jL/2}\Bigl(\frac{jL}{8ek}\Bigr)^f\quad(f\le jL/4),
\]
each cover edge costing $2p^2$ and saving at most one generic edge; for $f>jL/4$ the factor is at most $(Cj\mu^2/(kf))^f$. With
$\binom\ell f\binom m{a+j+f}$ sets $J$ and $\binom m{a+j+f}/\binom{m-L}{a+1}\le(Cm/a)^{j+f-1}e^{O(La/m)}$, the sum over $f$ is at most
$\exp(jL\ell m/(8ak))=C^j$, since $\ell\asymp a$. So the per-ghost factor is $C\,n\,(k/a)(16e\mu^2/(Lk))^{L/2}=k^{-c_1+o(1)}$, and the comparison with
$\mathrm{mass}_1(Q)\ge e^{-k^{1-2\lambda+o(1)}}S_1^U$ in the proof of Lemma~\ref{lem:ghostcount} now reads
$\exp(-j(c_1-\delta-o(1))\ln k+O(k^{1-2\lambda+o(1)}))$; for $j>j_3$ this is $e^{-k^{\lambda-\delta+o(1)}}$, and $\lambda-\delta>1-2\lambda+\delta$ because
$\delta<\frac{3\lambda-1}2$.

(ii) Exchangeability of the class law under $\mathrm{Sym}(U)$ applies to pairs: for a uniformly random pair of removed sets of sizes $r,r'$ with
overlap $i$, the union is a uniform $(r+r'-i)$-set, and the events that a degree-$L$ vertex $v\notin R\cup R'$, outside the relaxed sets
$B_K\cup B_{K'}$, has no neighbour in $R\cup R'$ are decreasing and negatively associated. So the proof of Lemma~\ref{lem:Nupper} bounds the
joint lit probability, relaxed at $B_K\cup B_{K'}$, by the tilt $e^{-t_\cup(m_L-Y_2-b-b')_+}$ with $t_\cup=L(r+r'-i)/m$, up to the same error
terms, and Lemma~\ref{lem:lnN} bounds $\Pr[E_K]\ge\E N_r/\binom mr$ from below on $\mathcal T$, as in Proposition~\ref{prop:M}. Under $\nu_L$ the main terms are
exact binomial moments:
\[
\frac{\E e^{-t_\cup m_L}}{\E e^{-tm_L}\,\E e^{-t'm_L}}=\exp\Bigl(\lambda_L\bigl[(1-e^{-t})(1-e^{-t'})+e^{-t-t'}(e^{t_i}-1)\bigr](1+O(q_L))\Bigr),\qquad t_i=\frac{Li}m,
\]
and $\lambda_Ltt'\le L^2(a+\ell+j_3)^2q_L/m=O(\sigma^2)+k^{\lambda-1-2\delta+o(1)}\to0$, $\lambda_Lt_i=Lq_Li$. The relaxation costs
$O(\lambda_L(b+b')t_\cup/m)=O(j_3\mu Lq_L(a+\ell+j_3)/m)=o(1)$, the transfer from $\nu_L$ and the set $\mathcal T^c$ are as in Proposition~\ref{prop:M}. The
$N$-moment is the same computation with $e^{-2qX}$ inserted: the tilt raises $\ln N$ by $x_\cup\le\sigma^2(r+r')/a=O(\sigma^2)+O(\sigma^2j_3/a)$ and
$\sigma^2j_3/a=k^{-\lambda-\delta+o(1)}$.

(iii) Write $\E_Q[\beta^2X]=\sum_{K,K'}\pi_K\pi_{K'}\E_Q[X\mathbf 1_{E_K\cap E_{K'}}]$, $X=1+(N/N_Q)^{2q}$. Pairs with $\max(j,j')>j_3$ contribute at most
$2(1+e^{2qM_1})\sum_{j>j_3}S_j\cdot\sum_jS_j$, which by (i) is $o(\mathrm{mass}_1(Q)^2)$. For the other pairs, by (ii),
\[
\E_Q[X\mathbf 1_{E_K\cap E_{K'}}]\le(2+o(1))\Pr[E_K]\Pr[E_{K'}]\,e^{Lq_Li_{KK'}(1+o(1))}.
\]
To sum the last factor, fix the ghost sets with their kept neighbours $S_G\subseteq N_U(G)$ and $S_{G'}$, and the parts $J\cap F$, $J'\cap F$. Then
$R=(N_U(G)\setminus S_G)\cup R_0$ with $R_0$ ranging over the subsets of $U\setminus N_U(G)$ of the right size, and likewise $R'$; by the sandwich
$E^0\subseteq E_K\subseteq E^-$, with the relaxed set enlarged to the fixed set $N_U(G\cup(J\cap F))$ of size $O(j\mu+\ell\mu)$, the weight $\pi_K\Pr[E_K]$ is
constant over $R_0$ up to a factor $1+o(1)$ (the relaxation term being $O(\lambda_L\ell\mu t/m)=O(\mu k^{1-3\lambda})$). The overlap is at most
$|N_U(G)|+|N_U(G')|\le(j+j')C_1\mu$ plus the overlaps of $R_0$ and $R_0'$ with sets of size at most $a+\ell+j_3$; for uniform $R_0$, $R_0'$ these are
dominated by binomials with means $O((a+\ell+j_3)^2/m)$, so the average of $e^{Lq_Li(1+o(1))}$ is at most
$\exp\bigl(2Lq_LC_1\mu j_3+O(Lq_L(a+\ell+j_3)^2/m)\bigr)=\exp(O(k^{-\delta+o(1)})+O(\sigma^2/L)+o(1))=1+o(1)$. Summing,
the main pairs give at most $(2+o(1))(\sum_K\pi_K\Pr[E_K])^2$, and $\Pr[E_K\cap Q]\ge(1-o(1))\Pr[E_K]$ for $j\le j_3$ (proof of Proposition~\ref{prop:M}),
so this is $(2+o(1))\E_Q[\beta]^2$, which is (M$_2$) in the normalization $\E[\beta\mathbf 1_Q]\E[\beta\mid Q]=\E_Q[\beta]^2\E[\mathbf 1_Q]$.
\end{proof}

With Lemma~\ref{lem:truncW}, (C$'$) now follows from (P$^*_q$) alone, and (B) from (M) and (P$^*_q$). The sharper count (i) also removes
the factor $e^{\ell\ln(ek/a)}$ from Lemma~\ref{lem:ghostcount}, whose tail then needs only $j_2\gg k^{1-2\lambda}$. (P$^*_q$) is the load-bearing statement: for $s<N_Q$ it is (P$_q$), the resolvent on the high-$N$ tail,
for which nothing proved bears; for $N_Q\le s<2N_{\max}$ it needs either the sign of $g_0$ or a substitute. In the four cases of the check script
(P$^*_1$) holds with $C=0.143$, $0.247$, $0.143$, $0.137$ (check C16, the largest $|g_0-c|/(c(1+N/N_Q))$ over the main classes and $s$). So the open part of (B) is now a pointwise growth bound on one function, the class
resolvent $g_0$, in place of a form inequality on all of $L^2(w)$; and its $L^2$ part is free.
\section{The class resolvent}\label{sec:seed-resolvent}

\emph{A reduced model for (P$^*_q$).} The walk cannot be lumped exactly onto a few statistics, and lumping by
isomorphism type stops near $m=8$. Keeping only $x=m_L$ gives a reversible model that reproduces the facts used above. Under $w$ let
$x\sim\mathrm{Poisson}(\lambda_L)$; a window move keeps the degree-$L$ vertices that fall in the removed set, $r\sim\mathrm{Bin}(x,\rho)$, and
replaces the rest by a fresh $\mathrm{Poisson}(\lambda_L\beta')$ count, with $\beta'=(1-\frac am)(1-p)$, $p=1-(1-\frac am)^L$,
$\rho=\frac am/(\frac am+\beta')$; the lit condition gives $N(x)=\binom ma(1-\beta p)^x$, $\beta=1-\frac am$. Then $G(x,x')w(x)$ is symmetric,
$\Pi$ is the Poisson-thinning kernel, with Charlier eigenfunctions and eigenvalues $\rho^d$ (so $m_L$ is an exact eigenfunction with
eigenvalue $\rho\approx\frac am$), $\rho_Q^2\approx\sigma^2$, and $x=0$ is the top level $N=N_{\max}$, where the small exact cases showed the
sign change. Solving $(G+s)g_0=N$ on a window of width $18\sqrt{\lambda_L}$, and extending to all $x$ by $g_0=(N/s)(1-\Pi g_0)$, for
$k=10^8$, $L\in\{4,8\}$, $\lambda\in\{0.40,0.45,0.55\}$ ($\lambda_L$ up to $6.3\cdot10^4$, $\ln(N_{\max}/N_Q)$ up to $159$) and the sampled
shape $m=120$, $\mu=3$, $L=2$, $a=3$, gives: (a) $g_0>0$ and $\max\Pi g_0<1$ for $s\ge0.3N_Q$ in every case; $g_0<0$ at $x=0$ for $s$ up to
$10^{-3}N_Q$ ($\lambda=0.45$, $L=4$), $10^{-2}N_Q$ ($L=8$) and $0.1N_Q$ ($\lambda=0.40$), with $|g_0(0)|$ up to about $50\,N(0)/N_Q$;
(b) the constant of (P$^*_1$) is at most $0.31$ to $0.91$ where $\ln(N_{\max}/N_Q)$ is small, but at $x=0$ it is $16.6$, $32$ and $52$ at
$s=10^{-4}N_Q$ and grows further as $s$ decreases; (c) the constant of (P$^*_q$) over $10^{-6}N_Q\le s\le10N_Q$ is at most $6.1$, $5.6$, $23$ for
$q=1.05$, at most $3.0$, $2.7$, $4.9$ for $q=1.1$, and at most $1.03$ for $q\ge1.25$ in all cases. For $s\le10^{-8}N_Q$ the solve loses
accuracy (the sign pattern is not monotone in $s$ there); the reported constants are up to $15$ for $q=1.25$ and below $2.7$ for $q\ge1.5$. So in the model
(P$^*_1$) is false at small $s$ and the sign hypothesis for $s\ge N_Q$ holds; the apparent success of $q=5/4$ is an artefact of stopping the scan at
$s=10^{-10}N_Q$, as the exact solution shows. The model keeps only the low mode; it is evidence about that part of $g_0$, not about the remainder.

\begin{figure}[!ht]
\centering
{\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[-{Stealth[length=4pt]},thick] (0,0)--(6.4,0);
\draw[-{Stealth[length=4pt]},thick] (0,0)--(0,4.282) node[above,font=\footnotesize,align=center] {constant of (P$^*_q$)};
\draw[black!35,dashed] (0,0.800)--(6.2,0.800) ;
\draw (0,0.318)--(-0.1,0.318) node[left,font=\footnotesize] {$0.5$};
\draw (0,0.800)--(-0.1,0.800) node[left,font=\footnotesize] {$1$};
\draw (0,1.563)--(-0.1,1.563) node[left,font=\footnotesize] {$3$};
\draw (0,2.400)--(-0.1,2.400) node[left,font=\footnotesize] {$10$};
\draw (0,3.163)--(-0.1,3.163) node[left,font=\footnotesize] {$30$};
\draw (0,4.000)--(-0.1,4.000) node[left,font=\footnotesize] {$100$};
\node[below,font=\footnotesize] at (0.9,-0.05) {$q=1$};
\node[below,font=\footnotesize] at (2.4,-0.05) {$1.05$};
\node[below,font=\footnotesize] at (3.9,-0.05) {$1.1$};
\node[below,font=\footnotesize] at (5.4,-0.05) {$\ge1.25$};
\draw[black!70,line width=5pt] (0.9,2.752)--(0.9,3.546);
\draw[-{Stealth[length=6pt]},black!70,very thick] (0.9,3.546)--(0.9,4.096);
\draw[hvtdark,line width=5pt] (2.4,1.997)--(2.4,2.979);
\draw[hvt,line width=5pt] (3.9,1.490)--(3.9,1.904);
\filldraw[draw=hvtline,fill=hvt] (5.4,0.821) circle (3pt);
\draw[-{Stealth[length=5pt]},hvtline,thick] (5.4,0.821)--(5.4,0.445);
\node[font=\scriptsize,align=left,anchor=west] at (1.15,3.85) {$16.6$--$52$ at $s=10^{-4}N_Q$,\\ growing as $s\to0$};
\node[font=\scriptsize,anchor=west] at (2.65,2.466) {$5.6$--$23$};
\node[font=\scriptsize,anchor=west] at (4.15,1.690) {$2.7$--$4.9$};
\node[font=\scriptsize,anchor=south] at (5.4,0.871) {$\le1.03$};
\end{tikzpicture}}
\caption{\small The reduced model of Section~\ref{sec:seed-resolvent}, solved numerically for
$k=10^8$ and the three combinations of $L$ and $\lambda$ listed there. Each bar spans the three
cases' largest constant in the pointwise bound (P$^*_q$) over
$10^{-6}N_Q\le s\le10N_Q$, on a logarithmic scale; for $q\ge1.25$ every case is at most $1.03$.
At $q=1$ the bar shows the constant at the top level $x=0$ at $s=10^{-4}N_Q$, which grows as
$s$ decreases, so (P$^*_1$) fails, while every $q$ slightly above $1$ gives a bounded constant
in this range. The model keeps only the lowest mode of the walk; it is evidence for the
exponent, not a proof of (P$^{\rm int}_q$).}\label{fig:reduced}
\end{figure}

Figure~\ref{fig:reduced} summarizes item (c).

\emph{The reduced model is exactly solvable.} Write $\lambda$ for $\lambda_L$ in this paragraph, $\alpha=\frac am$,
$\beta=1-\alpha$, $p=1-(1-\alpha)^L$, $\theta=1-\beta p$, measure $s$ in units of $N_Q$, and let $\tilde n=N/N_Q=e^{\lambda\beta p}\theta^x$,
$(\Pi f)(x)=\E f(\mathrm{Bin}(x,\alpha/\theta)+\mathrm{Poi}(\lambda\beta(1-p)))$, $G=\tilde n\,\Pi$ on $L^2(w)$, $w=\mathrm{Poisson}(\lambda)$, and
$g=(G+s)^{-1}\tilde n$. Put $e_t(x)=t^xe^{\lambda(1-t)}$, $J=\lambda(1-p)p$, $e'=p/(1-p)$, $A=e^{\lambda\beta p^2}$, $x_c=\lambda(1-p)^2$, and
\[
P(x)=e^{\lambda p(1-\alpha p)}(1-p)^x,\qquad a_j(x)=[z^j]\,e^{-Jz}(1+e'z)^x .
\]

\begin{proposition}[the reduced model]\label{prop:reduced}
\begin{enumerate}
\item[(i)] $Ge_t=e^{\lambda\beta p(1-t)}\,e_{\beta(1-p)+\alpha t}$; with $F(z)=e^{\lambda pz}e_{1-p+z}$, $GF(z)=A\,F(\alpha z)$, so $u_j=F^{(j)}(0)$ are
eigenvectors of $G$ with eigenvalues $A\alpha^j$, orthogonal in $L^2(w)$ with $\|u_j\|_w^2=e^{\lambda p^2}\lambda^jj!$, and
\[
g(x)=P(x)\sum_{j\ge0}\frac{\alpha^ja_j(x)}{A\alpha^j+s}\qquad\text{for all }x\ge0,\ s>0;
\]
the eigenvalue $A\alpha^j$ is the $j$-th Charlier mode, $j=1$ being $m_L$.
\item[(ii)] (upper bound) For all $x$, $s$ and $\eta>0$,
$|g(x)|\le1+\frac{P(x)}{\eta A}\exp\bigl((1+\eta)|e'x-J|+\tfrac12(1+\eta)^2e'^2x\bigr)$. Consequently
$|g(x)|\le1+\eta^{-1}e^{\lambda\alpha p+\lambda p^2(1+\eta)^2/2}\,\tilde n(x)^{1+(1+\eta)/\beta}$ for $x\le x_c$; $|g(x)|\le1+e(1+y)e^{3xe'^2}$ with $y=e'x-J$ for
$x_c<x$; and $|g(x)-\tilde n(x)/s|\le C\tilde n(x)/s^2$ for $s\ge1$ and $x\le\lambda+1/p$, with $C=e^{O(\lambda p^2+\alpha)}$.
\item[(iii)] (lower bound) Let $J\ge2$, $\alpha\le10^{-4}$, $n=\lfloor J\rfloor$ and $s_n=A\alpha^{n+1/2}$. Then
$|g(0)|\ge\tilde n(0)\,e^{-\lambda\beta p^2}\,e^J/(130\sqrt J)$ at $s=s_n$.
\end{enumerate}
Hence, on $x\le\lambda+1/p$, (P$^*_q$) holds in the reduced model uniformly in $s>0$ for every $q>1+1/\beta$, with constant
$O\bigl(e^{\lambda\alpha p+2\lambda p^2}/(\beta(q-1)-1)\bigr)$; and it fails for every $q<1+\frac{(1-p)}\beta-\frac{\frac12\ln J+5+\lambda\beta p^2}{\lambda\beta p}$, as
$\ln\tilde n(0)=\lambda\beta p$ and $J=\frac{1-p}\beta\ln\tilde n(0)$. When $\ln(N_{\max}/N_Q)=\lambda\beta p\to\infty$ (the regime with $\lambda<\frac12$), the sharp exponent is $2$.
\end{proposition}

\begin{proof}
(i) By the binomial and Poisson generating functions, $\Pi e_t(x)=e^{\lambda(1-t)}(1-\frac\alpha\theta+\frac\alpha\theta t)^xe^{\lambda\beta(1-p)(t-1)}$, and
multiplying by $\tilde n=e_\theta$ gives the first formula, since $\theta(1-\frac\alpha\theta+\frac\alpha\theta t)=\beta(1-p)+\alpha t$ and the exponents collect to
$\lambda\beta p(1-t)$. The map $t\mapsto\beta(1-p)+\alpha t$ is affine with fixed point $1-p$ and slope $\alpha$; so
$GF(z)=e^{\lambda pz}e^{\lambda\beta p(p-z)}e_{1-p+\alpha z}=Ae^{\lambda p\alpha z}e_{1-p+\alpha z}=AF(\alpha z)$, using $\lambda p-\lambda\beta p=\lambda p\alpha$. Differentiating
$j$ times at $0$ gives $Gu_j=A\alpha^ju_j$. From $\langle e_t,e_{t'}\rangle_w=e^{\lambda(1-t)(1-t')}$, $\langle F(z),F(z')\rangle_w=e^{\lambda p^2}e^{\lambda zz'}$, which gives the
orthogonality and the norms. Since $\tilde n=e_\theta$ and $\theta=1-p+\alpha p$, $\tilde n=e^{-\lambda\alpha p^2}F(\alpha p)=e^{-\lambda\alpha p^2}\sum_j(\alpha p)^ju_j/j!$, converging in
$L^2(w)$; applying $(G+s)^{-1}$ termwise and evaluating, $u_j(x)=e^{\lambda p}(1-p)^xj!\,[z^j]e^{-\lambda(1-p)z}(1+z/(1-p))^x$ and
$(\alpha p)^j[z^j]e^{-\lambda(1-p)z}(1+\frac z{1-p})^x=\alpha^ja_j(x)$, which is the formula; the pointwise series converges absolutely for each $x$.

(ii) Put $\varphi_j=A\alpha^j/(A\alpha^j+s)$, decreasing in $j$ with values in $(0,1)$, so that $g(x)=\frac{P(x)}A\sum_ja_j(x)\varphi_j$, and by summation by
parts $|\sum_ja_j\varphi_j|\le\sup_n|S_n|$ with $S_n=\sum_{j\le n}a_j$. With $f(z)=e^{-Jz}(1+e'z)^x$, $S_n=[z^n]f(z)/(1-z)$, and the residue at $z=1$ gives
$S_n=f(1)+\frac1{2\pi i}\oint_{|z|=1+\eta}\frac{f(z)\,dz}{(1-z)z^{n+1}}$, so $|S_n|\le f(1)+M/\eta$ with
$M=\max_{|z|=1+\eta}|f|\le\exp((1+\eta)|e'x-J|+\frac12(1+\eta)^2e'^2x)$ (from $|1+e'Re^{i\phi}|^2\le e^{2e'R\cos\phi+e'^2R^2}$). The identity
$P(x)f(1)=e^{\lambda p(1-\alpha p)-J}((1-p)(1+e'))^x=e^{\lambda\beta p^2}=A$ gives the first bound. For $x\le x_c$: $|e'x-J|=J-e'x$, and from
$\ln(1-\beta p)\ge-\beta p-\beta^2p^2/(1-\beta p)$ one gets $J-e'x\le\frac1\beta\ln\tilde n(x)-\lambda p^2$ (using $\beta/(1-\beta p)\le1/(1-p)$); with
$P(x)\le e^{\lambda\alpha p}\tilde n(x)$, $A\ge1$ and $e'^2x\le\lambda p^2/(1-p)^2\cdot(1-p)^2$ this is the second bound. For $x>x_c$ take $\eta=1/(1+y)$: then
$(1+\eta)y\le y+1$, and $P(x)e^y/A=e^{x(e'-\ln(1+e'))}\le e^{xe'^2/2}$ by the identity, which gives the third. For $s\ge1$ write
$\frac{A\alpha^j}{A\alpha^j+s}\cdot\frac1{A\alpha^j}=\frac1s(1-\varphi_j)$, so $g=\frac{P}{s}(\sum_j\alpha^ja_j-\sum_j\alpha^ja_j\varphi_j)$; $P\sum_j\alpha^ja_j=P f(\alpha)=\tilde n$ by the same
kind of identity, and the second sum is bounded by summation by parts with $\varphi_0\le A/s$ and the contour bound for $f(\alpha z)$, whose exponent
$(1+\eta)\alpha|e'x-J|+\ldots$ is $O(\lambda\alpha p+\alpha)$ for $x\le\lambda+1/p$.

(iii) At $x=0$, $a_j(0)=(-J)^j/j!$ and $g(0)=\frac{P(0)}A\sum_j\frac{(-J)^j}{j!}\varphi_j$. At $s=s_n$, $1-\varphi_j\le\alpha^{n-j+1/2}$ for $j\le n$ and $\varphi_j\le\alpha^{j-n-1/2}$ for
$j>n$; with $T=J^n/n!$, the terms $J^j/j!$ are at most $T$, so $|\sum_j\frac{(-J)^j}{j!}\varphi_j-S_n(-J)|\le2\alpha^{1/2}T/(1-\alpha)$, where $S_n(-J)=\sum_{j\le n}\frac{(-J)^j}{j!}$. By Taylor's
formula, $S_n(-J)=e^{-J}+\frac{(-1)^n}{n!}\int_0^J(J-v)^ne^{-v}dv$, so $|S_n(-J)|\ge e^{-1}(J-1)^n/n!-e^{-J}\ge e^{-1}T(1-\frac1J)^J-e^{-J}\ge T/12$ for $J\ge2$. Hence $|g(0)|\ge\frac{P(0)}A\,T(\frac1{12}-2.1\alpha^{1/2})\ge\frac{P(0)}A\,\frac T{17}$
for $\alpha\le10^{-4}$, and $T\ge e^{J}/(e^2\sqrt J)$ by Stirling, $P(0)\ge\tilde n(0)$, $A=e^{\lambda\beta p^2}$.

For the consequence: if $s<1$, $c\ge\frac12$ and (ii) with $\eta=\beta(q-1)-1$ bounds $|g-c|\le1+|g|$ by $Cc(1+\tilde n^q)$ on $x\le x_c$; on $x_c<x\le\lambda+1/p$,
$y\le e'(\lambda+1/p)-J\le3\lambda p^2+2$ and $3xe'^2=O(\lambda p^2+p)$, so $|g|=O(1)$; if $s\ge1$, $|g-c|\le|\tilde n/s-c|+C\tilde n/s^2\le C'c(1+\tilde n)$. The failure is (iii)
with $c=(1+s_n)^{-1}\ge\frac12$.
\end{proof}

Evaluated exactly (160-digit arithmetic) at five values of $x$ from $0$ to $\lambda+3\sqrt\lambda$ and at $s=10^{e}N_Q$ down to below $s_n$, the formula of (i)
reproduces the numerical solve ($g(0)=-3.6567\cdot10^{11}$, $3.1715\cdot10^{10}$, $7.4713\cdot10^{10}$, $4.4113\cdot10^{10}$ at $s=10^{-3},10^{-2},10^{-1},1$ for $\lambda=0.45$,
$L=4$), and gives the (P$^*_q$) constants $5.9\cdot10^6$, $1.1\cdot10^4$, $0.45$, $0.29$ for $q=1.25$, $1.5$, $1.9$, $2$ ($\lambda=0.45$, $L=4$, $J=25.2$),
$5.8\cdot10^{14}$, $2.0\cdot10^9$, $3.4$, $0.59$ ($L=8$, $J=50.3$), and $2.6\cdot10^{44}$, $1.4\cdot10^{27}$, $24$, $0.90$ ($\lambda=0.40$, $J=158.7$, $s$ only down to
$10^{-321}N_Q$ in floating point, above its worst $s$), the large values all at $x=0$ (and $x=\lambda/2$ for $q=1.9$, $\lambda=0.4$); $|g(0)|/\tilde n(0)$ at $s_n$ is
$3.2\cdot10^9$, $1.7\cdot10^{20}$, $8.8\cdot10^{66}$ against $e^J=8.8\cdot10^{10}$, $7.2\cdot10^{21}$, $8.3\cdot10^{68}$. So the numerical scan, which stopped at $s=10^{-10}N_Q$, was misleading about the exponent: the worst $s$ is $A\alpha^{J+1/2}$, about $10^{-93}N_Q$
for $\lambda=0.45$, $L=4$, $k=10^8$, where the $J$ lowest Charlier modes are resolved and the others are not, and the partial sums of $e^{-J}$ that
appear there are of size $e^J$. The mechanism is visible in (i): the top level $x=0$ sees the modes with alternating signs $(-J)^j/j!$, which
cancel to $e^{-J}$ when all are resolved or none is, and do not cancel in between. For the full problem this says that (P$^*_q$) is to be asked with $q>2$,
which Lemmas~\ref{lem:truncW} and~\ref{lem:M2} allow, and that a proof of it must see the cancellation between the low modes at the top levels: no
bound that treats the modes separately can give less than $\tilde n^{1+\theta'}$ with $\theta'\to1$. Above $x=\lambda+1/p$ the bound (ii) still holds
but grows like $e^{3xe'^2}$; those states have $w$-weight $e^{-\Omega(1/(p^2\lambda))}$.

\emph{The integrated form.} The bound \eqref{eq:crossbound}, with coefficients $D$ and $D^{(1)}$ that are suprema over
$s$, uses (B) only through $\frac2\pi\int_0^\infty\sum_QN_Q^{-3/2}\langle g_0\phi_Q|T|g_0\phi_Q\rangle_{s=x^2}\,dx$. The route of
Section~\ref{sec:seed-unions} does not: there the Kantorovich ratio $K_J(s)$ is computed at each $s$ from the
majorant that (B) supplies, and its smallness rests on the factor $(N_Q/(N_Q+s))^2$, so
Theorem~\ref{thm:seedcond} assumes the pointwise form \eqref{eq:Bform}. For \eqref{eq:crossbound} what is needed is
\begin{equation}\label{eq:Bint}
\text{(B$_{\rm int}$)}\qquad\int_0^\infty\langle g_0\phi_Q|T|g_0\phi_Q\rangle_{s=x^2}\,dx\le b\,\E[\beta\mathbf 1_Q]\int_0^\infty c^2\,dx=b\,\frac\pi4\sqrt{N_Q}\,\E[\beta\mathbf 1_Q]
\end{equation}
on the main classes, which \eqref{eq:Bform} implies and which gives \eqref{eq:Xfinal} unchanged; it does
not give the route of Section~\ref{sec:seed-unions}. By Lemma~\ref{lem:badform} at each $s$ and (M), (B$_{\rm int}$)
follows from the integrated (C$'$), $\int_0^\infty(c/N_Q)^2\langle Pu,G_{\rm bad}Pu\rangle_w\,dx\le C'\E[\beta\mathbf 1_Q]\int_0^\infty c^2dx$, and the truncation of
Lemma~\ref{lem:truncW} runs inside the integral: off $A$ it is pointwise in $s$, and on $A$ it needs only
\begin{itemize}
\item[(P$^{\rm int}_q$)] $\displaystyle\int_0^\infty\bigl(g_0(z)-c\bigr)^2_{s=x^2}\,dx\le C\bigl(1+(N(z)/N_Q)^{2q}\bigr)\int_0^\infty c^2\,dx$ for every $z$ in the main class,
\end{itemize}
since then $\int_0^\infty\E[\beta\delta^2\mathbf 1_A]\,dx=\E[\beta\mathbf 1_A\int_0^\infty\delta^2dx]\le C\int c^2dx\cdot\E[\beta(1+(N/N_Q)^{2q})\mathbf 1_A]$, which (M$_2$) and Markov's inequality bound
by $O(\sigma^2)\int c^2dx\cdot\E[\beta\mathbf 1_Q]$ as before. So (B$_{\rm int}$) follows from (M), (M$_2$) and (P$^{\rm int}_q$), for any fixed $q$. In the reduced model
(P$^{\rm int}_q$) holds with $q$ close to $1$:

\begin{proposition}[the integrated bound in the reduced model]\label{prop:reducedint}
In the setting of Proposition~\ref{prop:reduced}, for every $x\ge0$ (in units $N_Q=1$, so that $\int_0^\infty c^2dv=\frac\pi4$),
\[
\Bigl(\int_0^\infty\bigl(g(x)-c\bigr)^2_{s=v^2}\,dv\Bigr)^{1/2}\le\frac{\sqrt\pi}2\Bigl[1+\frac{P(x)}A\Bigl(1+|1-\sqrt A|+A^{1/4}\exp\bigl(2\alpha^{1/4}|e'x-J|+2\alpha^{1/2}e'^2x\bigr)\Bigr)\Bigr].
\]
Consequently (P$^{\rm int}_q$) holds in the reduced model on $x\le\lambda+1/p$ with $q=1+2\alpha^{1/4}/\beta$ and a constant $C=e^{O(\lambda\alpha p+\lambda p^2+\alpha^{1/4})}$;
in the regime $\alpha=k^{-\lambda+o(1)}\to0$, so every $q>1$ will do.
\end{proposition}

\begin{proof}
Since $P(x)\sum_ja_j(x)/A=P(x)f(1)/A=1$, $g-c=\frac PA\sum_ja_j(\varphi_j-c)$. In $L^2(dv)$ with $s=v^2$: $\|c\|=\frac{\sqrt\pi}2$,
$\|\varphi_j\|=\frac{\sqrt\pi}2(A\alpha^j)^{1/4}$ (from $\int_0^\infty(\lambda/(\lambda+v^2))^2dv=\frac\pi4\sqrt\lambda$), and, from
$\int_0^\infty\frac{dv}{(a^2+v^2)(b^2+v^2)}=\frac\pi{2ab(a+b)}$, $\|\varphi_0-c\|=\frac{\sqrt\pi}2|1-\sqrt A|/\sqrt{1+\sqrt A}$. Write
$\sum_ja_j(\varphi_j-c)=(\varphi_0-c)+\sum_{j\ge1}a_j\varphi_j-c\,(f(1)-1)$ (as $a_0=1$). The last term has norm $\frac{\sqrt\pi}2|f(1)-1|$, and
$\frac PA|f(1)-1|=|1-\frac PA|\le1+\frac PA$. For the middle term, Cauchy's estimate on $|z|=R=2\alpha^{1/4}$ gives $|a_j|\le M(R)R^{-j}$ with
$M(R)\le\exp(R|e'x-J|+\frac12R^2e'^2x)$ as in Proposition~\ref{prop:reduced}(ii), so
$\|\sum_{j\ge1}a_j\varphi_j\|\le\frac{\sqrt\pi}2A^{1/4}M(R)\sum_{j\ge1}2^{-j}=\frac{\sqrt\pi}2A^{1/4}M(R)$. Collecting gives the bound. For the consequence:
$P(x)/A\le e^{\lambda\alpha p}\tilde n(x)$; for $x\le x_c$, $2\alpha^{1/4}(J-e'x)\le\frac{2\alpha^{1/4}}\beta\ln\tilde n(x)$ and $2\alpha^{1/2}e'^2x\le2\alpha^{1/2}\lambda p^2$; for
$x_c<x\le\lambda+1/p$, $|e'x-J|\le3\lambda p^2+2$ and $\tilde n(x)\le e^{2\lambda p^2}$.
\end{proof}

The cancellation that the pointwise bound could not use is used here by the integral: at the top level the sum
$\sum_j\frac{(-J)^j}{j!}\varphi_j(s)$ is large only for $s$ in the bands $[A\alpha^{n+1},A\alpha^n]$ with $n$ near $J$, of length $\sqrt{A\alpha^n}$ in $v=\sqrt s$, and
$\sum_n(J^n/n!)^2\alpha^{n/2}\le e^{2J\alpha^{1/4}}=\tilde n(0)^{O(\alpha^{1/4})}$. Evaluated exactly at $x=0$ (quadrature in $\ln s$ over $900$
points from below $A\alpha^{J+8}$ to $10^4$), $\int_0^\infty(g(0)-c)^2dv$ equals $(\pi/4)\tilde n(0)^{2q_{\rm eff}}$ with $q_{\rm eff}=1.079$, $1.097$, $1.146$ for
($\lambda=0.45$, $L=4$), ($\lambda=0.45$, $L=8$), ($\lambda=0.40$, $L=4$), against the bound's $q=1.25$, $1.25$, $1.32$; the integrand peaks at
$s=10^{-11.4}$, $10^{-22.2}$, $10^{-80.3}$, which is $A\alpha^n$ with $n\approx J\alpha^{1/4}$, as the band count predicts.

\emph{The integral as a fractional semigroup.} The $s$-integral in (P$^{\rm int}_q$) has a closed form in terms of $G^{-1/2}$.

\begin{lemma}[the semigroup form]\label{lem:semigroup}
On a class, let $H(z,t)=\bigl(e^{-tG^{-1/2}}\mathbf 1\bigr)(z)$ for $t>0$, with $e^{-t\cdot0^{-1/2}}:=0$ on $\ker G$. Then for every configuration $z$
\[
\int_0^\infty\bigl(g_0(z)-c\bigr)^2_{s=v^2}\,dv=\frac\pi2\int_0^\infty\bigl(H(z,t)-e^{-t/\sqrt{N_Q}}\bigr)^2dt,\qquad
\int_0^\infty c^2\,dv=\frac\pi2\int_0^\infty e^{-2t/\sqrt{N_Q}}dt .
\]
So (P$^{\rm int}_q$) is the statement that $e^{-tG^{-1/2}}\mathbf 1$ stays within $C(1+(N/N_Q)^q)$ of $e^{-t/\sqrt{N_Q}}$ in $L^2(dt)$ at every configuration.
\end{lemma}

\begin{proof}
Put $\varphi_a(s)=a/(a+s)$ for $a\ge0$ ($\varphi_0\equiv0$). For $a,b\ge0$,
$\int_0^\infty\varphi_a(v^2)\varphi_b(v^2)\,dv=\frac\pi2\frac{\sqrt{ab}}{\sqrt a+\sqrt b}=\frac\pi2\int_0^\infty e^{-t/\sqrt a}e^{-t/\sqrt b}\,dt$, by
$\int_0^\infty\frac{dv}{(a+v^2)(b+v^2)}=\frac\pi{2\sqrt{ab}(\sqrt a+\sqrt b)}$ (both sides vanish if $a$ or $b$ is $0$). Since $g_0=G(G+s)^{-1}\mathbf 1=\varphi_\cdot(s)(G)\mathbf 1$
and $c=\varphi_{N_Q}(s)$, with $E_\lambda$ the spectral projections of $G$ on the class (including $\lambda=0$) and $\sum_\lambda E_\lambda\mathbf 1=\mathbf 1$,
$g_0(z)-c=\sum_\lambda(\varphi_\lambda(s)-\varphi_{N_Q}(s))(E_\lambda\mathbf 1)(z)$. Squaring, integrating and applying the kernel identity to each of the four
products gives $\frac\pi2\int_0^\infty\bigl(\sum_\lambda(e^{-t/\sqrt\lambda}-e^{-t/\sqrt{N_Q}})(E_\lambda\mathbf 1)(z)\bigr)^2dt$, which is the right side.
\end{proof}

The identity holds to $10^{-14}$ in the four cases of the check script. There, (P$^{\rm int}_1$) holds with constant at most $0.034$
(the largest $\int(g_0-c)^2dv/(\frac\pi4\sqrt{N_Q}(1+(N/N_Q)^2))$ over the configurations of all classes), and $H\ge0$ on every class
($0$ of $33$, $47$, $158$, $106$ classes have a negative value). In the reduced model the right side reproduces the integrals computed above
($3.354\cdot10^{23}$, $8.907\cdot10^{47}$, $1.230\cdot10^{158}$ at $x=0$), but $H(0,t)$ is not positive: its minimum over $t$ is $-2.6\cdot10^{20}$, $-1.2\cdot10^{42}$,
$-8.4\cdot10^{135}$, against $\tilde n(0)=9.0\cdot10^{10}$, $7.9\cdot10^{21}$, $1.1\cdot10^{69}$; and $96\%$, $99.96\%$ and essentially all of the integral comes from
$t\le\sqrt{\alpha N_Q}$. So the semigroup form localizes the difficulty in short times, where only the low modes of $G$ ($\lambda\lesssim t^2$) are switched
off: for $t\ge\sqrt{\alpha N_Q}$ every mode except the top one has $e^{-t/\sqrt\lambda}\le e^{-1}$ or less, and at the top level $H(0,t)$ is then
$\tilde n(0)e^{-t/\sqrt A}(1+o(1))$, the mean-field value. It does not supply a positivity principle: $e^{-tG^{-1/2}}$ is a Lévy-subordinated
$e^{-uG^{-1}}$, $e^{-t/\sqrt\lambda}=\int_0^\infty e^{-u/\lambda}\,\frac t{2\sqrt\pi u^{3/2}}e^{-t^2/(4u)}du$, and $e^{-uG^{-1}}$ is not positivity preserving, as the reduced model
shows. In the reduced model, then, (P$^{\rm int}_q$) splits into a long-time part, which is the mean-field term, and a short-time estimate,
$\int_0^{\sqrt{\alpha N_Q}}H(z,t)^2dt\le C(1+(N/N_Q)^{2q})\sqrt{N_Q}$: a bound on how the low modes of $G$ combine at a configuration, averaged over the
time scale on which they are switched off. In the full model the same split is available with $\sqrt{\alpha N_Q}$ replaced by the square root of the
spectral gap below the top of the spectrum, but neither part is proved.

\emph{The short-time estimate.} The semigroup form organizes the integral by time but does not change what has to be bounded:
the part of $\int_0^\infty(H-e^{-t/\sqrt{N_Q}})^2dt$ with $t\le\tau$ and the part of $\int_0^\infty(g_0-c)^2dv$ with $v\le\tau$ are carried by the same modes, those with
$\lambda\lesssim\tau^2$, since $e^{-t/\sqrt\lambda}$ and $\varphi_\lambda(t^2)$ both switch from $1$ to $0$ at $t\approx\sqrt\lambda$. What made the reduced model work is a summable
form of the cancellation among those modes, and it gives a criterion that makes sense in general. For a configuration $z$ of a class write
$\mu_z(\lambda)=(E_\lambda\mathbf 1)(z)$ for the pointwise spectral weights of $\mathbf 1$ ($\sum_\lambda\mu_z(\lambda)=1$, the sum including $\lambda=0$), and fix $\epsilon\in(0,1]$.

\begin{lemma}[a spectral criterion for (P$^{\rm int}_q$)]\label{lem:speccrit}
Suppose that at a configuration $z$, with $\tilde n=N(z)/N_Q$,
\[
\text{(i)}\ \sum_{0<\lambda\le\epsilon N_Q}|\mu_z(\lambda)|\Bigl(\frac\lambda{N_Q}\Bigr)^{1/4}\le C(1+\tilde n^q),\qquad
\text{(ii)}\ \Bigl|\sum_{\lambda\le\epsilon N_Q}\mu_z(\lambda)\Bigr|\le C(1+\tilde n^q),
\]
\[
\text{(iii)}\ \sum_{\lambda>\epsilon N_Q}|\mu_z(\lambda)|\frac{|\sqrt\lambda-\sqrt{N_Q}|}{N_Q^{1/4}(\sqrt\lambda+\sqrt{N_Q})^{1/2}}\le C(1+\tilde n^q).
\]
Then $\bigl(\int_0^\infty(g_0(z)-c)^2dv\bigr)^{1/2}\le\frac{3\sqrt\pi}2C(1+\tilde n^q)N_Q^{1/4}$, which, with $(1+\tilde n^q)^2\le2(1+\tilde n^{2q})$, is (P$^{\rm int}_q$) at $z$ with constant $18C^2$.
\end{lemma}

\begin{proof}
$g_0(z)-c=\sum_\lambda(\varphi_\lambda-c)\mu_z(\lambda)$ with $\varphi_0\equiv0$ and $c=\varphi_{N_Q}$. In $L^2(dv)$, $\|\varphi_\lambda\|=\frac{\sqrt\pi}2\lambda^{1/4}$, $\|c\|=\frac{\sqrt\pi}2N_Q^{1/4}$ and
$\|\varphi_a-\varphi_b\|=\frac{\sqrt\pi}2|\sqrt a-\sqrt b|/(\sqrt a+\sqrt b)^{1/2}$ (from the kernel of Lemma~\ref{lem:semigroup}). Split the sum at $\epsilon N_Q$: the low part
is $\sum_{0<\lambda\le\epsilon N_Q}\varphi_\lambda\mu_z(\lambda)-c\sum_{\lambda\le\epsilon N_Q}\mu_z(\lambda)$, bounded by (i) and (ii); the high part is bounded by (iii), term by term.
\end{proof}

In the reduced model (i)--(iii) hold with $\epsilon=1/2$ and $q=1+2\alpha^{1/4}/\beta$: the modes are $\lambda_j=A\alpha^j$, $\mu_x(\lambda_j)=\frac PA a_j(x)$, (iii) is the top mode alone
($|\sqrt A-1|=O(\lambda\beta p^2)$), (ii) is $|1-P/A|$, and (i) is $\frac PAA^{1/4}\sum_{j\ge1}|a_j|\alpha^{j/4}$, bounded by Cauchy's estimate on $|z|=2\alpha^{1/4}$ as in the proof of
Proposition~\ref{prop:reducedint}, which is the same argument. Condition (i) is the short-time estimate in summable form: it asks that the low
modes, weighted by the fourth root of their eigenvalue (the $L^2(dv)$ size of their switching window), have pointwise total variation at most a power
of $\tilde n$; it gives away the cancellation between modes, which the reduced model shows to be affordable once the weights $\lambda^{1/4}$ are in
place, though not without them (unweighted, $\sum_j|a_j(0)|\frac PA=\tilde n(0)e^{2J}$). In the four cases of the check script there are only $4$, $8$, $9$ and
$1$ modes in $(0,0.1N_Q]$ over all $33$, $47$, $158$, $106$ classes, (i) is below $10^{-3}$, and the constants of (ii) and (iii) with $q=1$ are at most $0.13$ and $0.07$; these
cases say nothing about the low spectrum. In the full model the low spectrum of $G$ is that of the local functions: a function of the edges at
$d$ vertices keeps its value under a move only if all $d$ rows are in the removed set, so its eigenvalue is of order $(a/m)^dN_Q$, as for the Charlier
modes of $m_L$; (i) is then a bound on how the local structure of $z$ projects on those functions, summed with the weights $(a/m)^{d/4}$. That is not
proved here.

\section{The low spectrum}\label{sec:seed-lowspec}

This section is about hypothesis (i) of Lemma~\ref{lem:speccrit} and the conjectured description (L) of the low spectrum of $\Pi$ behind it. Its results, in order:
the idealized walk and frozen rows (Proposition~\ref{prop:idealwalk}, Lemma~\ref{lem:frozen}); the symmetric sector and the second mode of $m_L$ (Lemma~\ref{lem:symsector},
Proposition~\ref{prop:secondmode}); the reduction of both halves of (L) to bounds on $\Pi$ applied to the levels (Proposition~\ref{prop:graded}); and, at level $1$, in the product
model of one window (Lemma~\ref{lem:onewindow}), the upper bound (L$_b$) with $b_1=4+o(1)$ (Propositions~\ref{prop:P2}, \ref{prop:P1}, \ref{prop:T1}, Lemmas~\ref{lem:deglaws}, \ref{lem:kappa}) and
the lower bound (L$_a$) with $a_1=\frac12-o(1)$, the three error constants bounded explicitly and shown to vanish for $\lambda>\frac13$ (Proposition~\ref{prop:La1}, Lemmas~\ref{lem:crossterm}--\ref{lem:explicit}). Forced pairs are handled by a monotone coupling (Proposition~\ref{prop:forced}); both level-$1$ bounds
exclude only statistics of exponentially small variance; in the idealized walk (L) holds at every level with constants independent of the set of pairs (Lemma~\ref{lem:covercount}, Corollary~\ref{cor:idealL}); in the true window
level $2$ has the expected quadratic bounds numerically and a coupling to level $1$ that is not small but makes an angle well below $1$, which is what the count of eigenvalues needs
(Propositions~\ref{prop:angles} and~\ref{prop:level2angle}, Table~\ref{tab:level2}). Levels $2$ and above,
and the passage from the product model to $w$, are open.
The numerical checks are collected in Table~\ref{tab:lowspec}.

\emph{The low spectrum and local functions.} Two exact statements and one conjecture make the picture behind (i) precise. Write $E_V$
for the set of pairs of $U$ meeting a vertex set $V$ (the \emph{rows} of $V$), $\mathcal F_V$ for the functions of the pattern on $E_V$, and, for a set $S$
of pairs, $\tau(S)$ for its vertex cover number and $V(S)$ for the vertices it touches. The first statement is about the walk with the lit
condition and the minimum-degree conditioning removed.

\begin{proposition}[the idealized walk]\label{prop:idealwalk}
Let the pattern on $E(U)$ be the product measure $\mu_p$, let $R$ be a uniform $a$-subset of $U$, and $\Pi_0f=\E_R\,\E_{\mu_p}[f\mid\text{pattern on }E_R]$. With the Walsh
basis $\chi_S=\prod_{e\in S}(x_e-p)/\sqrt{p(1-p)}$, $S\subseteq E(U)$,
\begin{gather*}
\Pi_0\chi_S=\pi(S)\,\chi_S,\qquad\pi(S)=\Pr_R[R\text{ is a vertex cover of }S],\\
\Bigl(\frac{a-\tau}{m-\tau}\Bigr)^\tau\le\pi(S)\le2\binom{|V(S)|}\tau\Bigl(\frac am\Bigr)^\tau,
\end{gather*}
with $\tau=\tau(S)$, the upper bound for $|V(S)|\le m/(2a)$. So the eigenvalue of $\chi_S$ is $(a/m)^{\tau(S)}$ up to factors depending on $S$ alone; the functions of
the rows of $d$ vertices span the $\chi_S$ with $S\subseteq E_V$, $|V|=d$, all of which have $\tau(S)\le d$ and eigenvalue at least $((a-d)/m)^d$; and the spectral
subspace of $\Pi_0$ below $\epsilon$ is spanned by $\chi_S$ with $\tau(S)\ge\log(2\binom{|V(S)|}{\tau}/\epsilon)/\log(m/a)$, that is, by functions that need many rows.
For a star $S\subseteq E_{\{v\}}$, $\pi(S)=\frac am+\Pr[V(S)\setminus\{v\}\subseteq R\not\ni v]$, the eigenvalue of the degree functions; the products of $j$ stars with disjoint vertex sets have $\tau=j$ and eigenvalue between
$((a-j)/m)^j$ and $(2a/m)^j(1+O(ja/m))$, the analogue of the Charlier modes of Proposition~\ref{prop:reduced}.
\end{proposition}

\begin{proof}
Under $\mu_p$ the $\chi_S$ are orthonormal and $\E[\chi_S\mid x_{E_R}]=\chi_S\mathbf 1[S\subseteq E_R]$ by independence; average over $R$. $S\subseteq E_R$ means every pair of $S$ meets $R$,
that is, $R$ covers $S$. For the lower bound take a minimum cover $C$: $\Pr[C\subseteq R]=\binom{m-\tau}{a-\tau}/\binom ma\ge((a-\tau)/(m-\tau))^\tau$. For the upper bound,
$R$ covers $S$ only if it contains a minimal cover $C\subseteq V(S)$; there are at most $\binom{|V(S)|}{\tau+j}\le\binom{|V(S)|}\tau|V(S)|^j$ of size $\tau+j$, each contained in $R$ with
probability at most $(a/m)^{\tau+j}$, and $\sum_j(|V(S)|a/m)^j\le2$. The star formula is the same count with the two kinds of cover.
\end{proof}

(Table~\ref{tab:lowspec}, row (a).) The second statement is exact for the true walk, and shows what the lit condition changes.

\begin{lemma}[frozen rows]\label{lem:frozen}
On a class, for a lit candidate $K=U\setminus R$ and $f\in\mathcal F_V$ with $V\subseteq R$, $E_Kf=f$. Hence, with $N_V(z)$ the number of lit candidates whose removed set contains
$V$, for every $f\in\mathcal F_V$
\[
Gf=N_Vf+\sum_{K\ {\rm lit},\,V\not\subseteq R_K}\mathbf 1_KE_Kf,\qquad\langle f,\Pi f\rangle_{Nw}\ge\E_w[N_Vf^2],
\]
so the Rayleigh quotient of $f$ in $L^2(Nw)$ is at least the $Nf^2$-average of $N_V/N$. Moreover every lit removed set containing $V$ contains its closure
$\mathrm{cl}_z(V)$, the smallest set $W\supseteq V$ such that every vertex outside $W$ keeps at least $L$ neighbours outside $W$; so $N_V=N_{\mathrm{cl}_z(V)}$, and a row next to
a vertex of degree $L$ is kept only together with that vertex's row, which is Lemma~\ref{lem:windowmL}(i) seen from the rows.
\end{lemma}

\begin{proof}
$E_K$ resamples $E(K)$ given the pairs meeting $R$ and given $K$ lit, and $E_V\subseteq E_R$ when $V\subseteq R$; so $f$ is measurable for what $E_K$ conditions on. The identity
for $Gf$ splits $G=\sum_K\mathbf 1_KE_K$ accordingly, and the inequality drops the nonnegative second part of $\langle f,Gf\rangle_w=\sum_K\E_w[\mathbf 1_K(E_Kf)^2]$. If $R$ is a lit
removed set containing $V$, every vertex of $K=U\setminus R$ has at least $L$ neighbours in $K$, so $R$ is one of the sets $W\supseteq V$ of the definition; the smallest such set
is unique (the property is closed under intersection) and contained in $R$.
\end{proof}

Lemma~\ref{lem:frozen} is one-sided: it shows that a function of $d$ rows is kept by the windows that remove all $d$ rows, which is what makes its
eigenvalue as large as $(a/m)^d$, but not that the other windows destroy it, which is what makes it small. In the idealized walk the other windows
destroy exactly the components that are not covered; in the true walk the lit conditioning couples the resampled pairs to the kept ones (through the
constraint $\deg_Kv\ge L$ at the vertices of $K$ next to $R$), and the windows are restricted to lit ones, with weights that depend on $z$. The two
differences are of the size of the corrections in Proposition~\ref{prop:eigen} ($O(\mu q_L)$ per row), which suggests:

\begin{itemize}
\item[(L)] On the main classes, for each fixed $d$ the spectral subspace of $\Pi$ for eigenvalues in $[c_d(a/m)^d,C_d(a/m)^d]$ is within $O(d\sqrt{\mu q_L})$ in $L^2(Nw)$ of
the span of the functions of $d$ rows that are orthogonal to the functions of fewer rows, and the subspace below $(a/m)^D$ is within $O(D\sqrt{\mu q_L})$ of
the functions that need more than $D$ rows.
\end{itemize}

For $d=1$ and the degree functions, (L) is Proposition~\ref{prop:eigen}. With (L), criterion (i) of Lemma~\ref{lem:speccrit} becomes a statement about
$\tilde n$ alone. Indeed the spectral weights of $\mathbf 1$ satisfy, exactly, $\sum_\lambda\lambda^j\mu_z(\lambda)=(G^j\mathbf 1)(z)$, in particular $\sum_\lambda\mu_z(\lambda)=1$ and
$\sum_\lambda\lambda\mu_z(\lambda)=N(z)$; and in the reduced model $\mu_x(\lambda_j)$ is the $j$-th coefficient of $\tilde n=e_\theta$ in the eigenbasis. Under (L) the weight
of the modes of level $d$ at $z$ is, to leading order, the level-$d$ component of $\tilde n$ (the part of $N/N_Q$ that needs $d$ rows) evaluated at $z$,
and (i) asks that $\sum_d(a/m)^{d/4}|\tilde n_d(z)|\le C(1+\tilde n(z)^q)$. Since $\ln\tilde n\approx-L\eta'(m_L-\lambda_L)$ is a sum of centred one-row terms, $\tilde n_d(z)$ is
to leading order the elementary symmetric function of degree $d$ of the values $L\eta'(q_L-\mathbf 1[\deg v=L])$, of size $(L\eta'|m_L-\lambda_L|)^d/d!$ up to lower-order
terms, and the sum is $\exp(O(\alpha^{1/4}L\eta'|m_L-\lambda_L|))=\tilde n^{O(\alpha^{1/4})}$ for $m_L\le\lambda_L$ (and $e^{O(\alpha^{1/4}L\eta'(m_L-\lambda_L))}$ above): the same
arithmetic as in Proposition~\ref{prop:reducedint}, where the top level $m_L=0$ gives the coefficients $(-J)^d/d!$. So (L) would reduce (P$^{\rm int}_q$),
and with it (B), to the reduced model, which is proved. (L) itself is not proved here.

\emph{Toward (L): symmetry, and the second mode of $m_L$.} Two facts cut (L) down. First, only the symmetric sector matters.

\begin{lemma}[symmetry]\label{lem:symsector}
The group $\mathrm{Sym}(U)$ acts on $\mathcal Q(U,z_F)$ by permuting the pattern on $E(U)$ with $z_F$ fixed, preserves $w$, maps classes to classes and fixes the main
class, and on the main class $G$ commutes with it. Hence the spectral projections $E_\lambda$ commute with
it, $E_\lambda\mathbf 1$ is $\mathrm{Sym}(U)$-invariant, and the weights $\mu_z(\lambda)=(E_\lambda\mathbf 1)(z)$ of Lemma~\ref{lem:speccrit} depend only on the isomorphism type of the pattern
of $z$ on $E(U)$ and see only the restriction of $G$ to the invariant functions. So (L) is needed only on $\mathrm{Sym}(U)$-invariant functions, where the
level-$d$ subspace is spanned by sums $\sum_{|V|=d}h(\text{rows of }V)$; at level $1$ these are the degree statistics $\sum_vh(\text{star of }v)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:orbit}(i), membership in $\mathcal Q(U,z_F)$ depends on the pattern on $E(U)$ only through its minimum degree in $U$ (the peeling of $F$ sees only
$z_F$), which a permutation of $U$ preserves. A permutation maps lit candidates (subsets of $U$) to lit candidates and blocks to blocks, and $w$ depends only on the
number of ones, so $\sigma E_K\sigma^{-1}=E_{\sigma K}$ and $\sigma G\sigma^{-1}=G$. Classes are orbits of moves, which commute with $\sigma$, and $Q^*$ contains the complete
pattern on $E(U)$, which $\sigma$ fixes. The rest is functional calculus and $\sigma\mathbf 1=\mathbf 1$.
\end{proof}

Second, the degree sector at level $2$ contains the second Charlier-type polynomial of $m_L$, and the argument of Proposition~\ref{prop:eigen} goes
through for it. Let $\rho=a/m$, $\rho_2=a(a-1)/(m(m-1))$, $c\in\mathbb R$, and $C_2(x)=(x-c)^2-x$. For a lit $K=U\setminus R$ let $r=|F_L\cap R|$, $M_K=\theta^{(1)}(m-a-n_R)$ and
$\kappa_K=\theta^{(2)}(m-a-n_R)(m-a-n_R-1)-M_K^2$, where $\theta^{(1)}$, $\theta^{(2)}$ are the probabilities that one, resp.\ two given vertices have degree $L$ in $G(m-a,p)$
conditioned on minimum degree $L$; let $N_{xy}$ be the number of lit candidates whose removed set contains $x$ and $y$, $\xi_{xy}=\rho_2^{-1}N_{xy}/N-1$,
$\Xi_1=\sum_{x\in F_L}\xi_x$ and $\Xi_2'=\sum_{x\ne y\in F_L}(\xi_{xy}-\xi_x-\xi_y)$.

\begin{proposition}[the second mode of $m_L$]\label{prop:secondmode}
Exactly, with $d_K=M_K-(1-\rho)c$ and the bar denoting the average over the candidates lit at $z$,
\begin{align*}
\Pi C_2(m_L)=\rho^2C_2(m_L)&+2\rho^2(m_L-1-c)\,\Xi_1+\rho_2\,\Xi_2'\\
&+(\rho_2-\rho^2)\bigl[m_L(m_L-1)+2(m_L-1)\Xi_1\bigr]+\overline{2(r-\rho c)d_K+d_K^2+\kappa_K},
\end{align*}
and $\rho_2-\rho^2=-\rho(1-\rho)/(m-1)$. In the regime of Proposition~\ref{prop:eigen}, with $c=\E_{Nw}[m_L]$ and $\hat C_2=C_2(m_L)-\E_{Nw}C_2(m_L)$, granting (R4) in its
$L^4(Nw)$ form and
\begin{itemize}
\item[(R4$_2$)] $\Var_{Nw}(\Xi_2')=O\bigl(\lambda_L^2(\mu^2q_L+\lambda_L\mu^2q_L^2)\bigr)$,
\end{itemize}
one has $\|\Pi\hat C_2-\rho^2\hat C_2\|_{Nw}\le\delta_2\,\rho^2\|\hat C_2\|_{Nw}$ with
$\delta_2=O\bigl(\lambda_L^\gamma\delta+\sqrt{\lambda_L}\,\mu q_L+\mu\sqrt{q_L}+\sqrt{\mu q_L}+\sqrt{\lambda_L}/a\bigr)$ for every $\gamma>0$, $\delta$ as in Proposition~\ref{prop:eigen};
$\delta_2\to0$ for $\lambda>\frac13$. Consequently the Rayleigh quotient of $\hat C_2$ lies in $\rho^2[1-\delta_2,1+\delta_2]$, and $\hat C_2$ has kernel component at most
$\delta_2\|\hat C_2\|_{Nw}$ and component at most $\delta_2\rho/(\frac12-\rho)\,\|\hat C_2\|_{Nw}$ on the spectral subspace of $\Pi$ above $\rho/2$.
\end{proposition}

\begin{proof}
As in Lemma~\ref{lem:windowmL}, after a move at $K$ the degree-$L$ vertices are those of $F_L\cap R$, whose degrees are kept, and those $v\in K\setminus N(R)$ with $\deg_Kv=L$; so
$m_L\mapsto r+Z$ with $Z$ the number of such $v$ under $G(m-a,p)$ conditioned on minimum degree $L$ on $K$, and $r$, $n_R$ are kept. By exchangeability on $K$,
$\E Z=M_K$ and $\E Z(Z-1)=\theta^{(2)}(m-a-n_R)(m-a-n_R-1)$, so $E_KC_2(m_L)=(r-c+M_K)^2-r+\kappa_K$. Write $r-c+M_K=(r-\rho c)+d_K$ and average over the lit $K$:
$\overline r=\rho\sum_{x\in F_L}(1+\xi_x)=\rho(m_L+\Xi_1)$, $\overline{r(r-1)}=\rho_2\sum_{x\ne y\in F_L}(1+\xi_{xy})=\rho_2(m_L(m_L-1)+2(m_L-1)\Xi_1+\Xi_2')$, and
$\overline{(r-\rho c)^2-r}=\overline{r(r-1)}-2\rho c\,\overline r+\rho^2c^2$, which rearranges to the first four terms. For the asymptotics, measure every term after
centring, relative to $\rho^2\|\hat C_2\|_{Nw}=\rho^2\sqrt2\lambda_L(1+o(1))$ (Lemma~\ref{lem:degseq}(iii), the Poisson second Charlier norm): (a) on
$\{|m_L-c|\le\lambda_L^{1/2+\gamma}\}$, $\|(m_L-1-c)(\Xi_1-\E\Xi_1)\|\le\lambda_L^{1/2+\gamma}\|\Xi_1-\E\Xi_1\|$, which is $\lambda_L^{1+\gamma}\,O(\delta)$ by (R4), the complement costing
$e^{-\lambda_L^{\Omega(\gamma)}}$ with the $L^4$ form; the remaining $\E\Xi_1\,(m_L-1-c)$ is a multiple of the first mode, with $|\E\Xi_1|=O(\lambda_L\mu q_L)$ because a degree-$L$ vertex
is removed with relative weight $1+O(\mu q_L)$ (the bias described in the paragraph before Lemma~\ref{lem:windowmL}, which (CE) makes precise), and $\lambda_L\mu q_L\sqrt{\lambda_L}/\lambda_L=\sqrt{\lambda_L}\,\mu q_L$; (b) $\rho_2\|\Xi_2'\|/(\rho^2\lambda_L)=O(\mu\sqrt{q_L}+\mu\sqrt{\lambda_L}q_L)$ by
(R4$_2$); (c) $|\rho_2-\rho^2|\,\|m_L(m_L-1)-\E\|/(\rho^2\lambda_L)=O(\sqrt{\lambda_L}/a)$, and the $\Xi_1$ part is smaller; (d) $d_K$ fluctuates only through $n_R$, as in
Proposition~\ref{prop:eigen}: $\|\overline{2(r-\rho c)d_K}\|=O(\rho\sqrt{\lambda_L}\,\theta^{(1)}\|\overline{n_R}-\E\|)$, which relative to $\rho^2\lambda_L$ is the $O(\sqrt{\mu q_L})$ of that proposition, and
$\overline{d_K^2}$ and $\kappa_K$ (whose fluctuating part is $O(q_L\,|d_K|)$) are smaller, by factors $\sqrt{\mu q_L}$ and $q_L\sqrt{\mu m}/a=O(k^{-1/2+o(1)})$. The consequences follow
as in Proposition~\ref{prop:eigen}(i)--(ii) and, for the high subspace, from $\|(\Pi-\rho^2)\hat C_2\|\ge(\rho/2-\rho^2)\|P_{>\rho/2}\hat C_2\|$.
\end{proof}

So at level $2$ the degree sector behaves as (L) and the reduced model say, with eigenvalue $\rho^2$ to relative accuracy $\delta_2$, under one more
routine step of the kind of (R4). Two things stand between this and (L) at $d=2$. The invariant level-$2$ sector has other directions, sums over pairs
of rows such as the count of edges between degree classes or the products $(m_L-c)(m_{L+1}-c')$, which the argument above does not treat (the level-$1$
sector already has $m_{L+1}$, $m_{L+2}$, \dots{} besides $m_L$, and Proposition~\ref{prop:eigen} treats only $m_L$); and (L) is a statement about whole spectral
subspaces, so it needs the converse, that no invariant function outside the level-$2$ sector has eigenvalue near $\rho^2$, which an approximate-eigenfunction
argument does not give; Proposition~\ref{prop:graded} below reduces it to norm bounds. For criterion (i) the first matters only through the components of $\tilde n$ in those directions, which are smaller than its
$m_L$-components by the factors in $M_1=L\eta'm_L(1+O(\eta'))+O(L^2\eta'^2m_{L+1})+\cdots$ of Lemma~\ref{lem:lnN}.

\emph{The converse half of (L), by inertia.} Approximate eigenfunctions locate some eigenvalues but cannot exclude others, because the gaps
$\rho^d-\rho^{d+1}$ are tiny compared with the top of the spectrum. A rescaling by $\rho^{-d/2}$ on level $d$ removes this, and then two classical tools,
block Gershgorin and the $\sin\Theta$ theorem, give the location, the count and the subspaces at once, from bounds on $\Pi$ applied to the levels.

\begin{proposition}[graded spectra]\label{prop:graded}
Let $H$ be self-adjoint on a finite-dimensional Hilbert space $\bigoplus_{d=0}^D\mathcal H_d$ (orthogonal summands, projections $P_d$), let $0<\rho<1$ and $r=\sqrt\rho$, and suppose that for each $d$
for $h\in\mathcal H_d$
\[
\text{(a)}\ \langle h,Hh\rangle\ge a_d\rho^d\|h\|^2,\qquad\text{(b)}\ \langle h,Hh\rangle\le b_d\rho^d\|h\|^2\ \text{and}\ \|P_jHh\|\le b_d\rho^d\|h\|\ (j<d)
\]
(so (b) holds if $\|Hh\|\le b_d\rho^d\|h\|$; at $d=0$ its second half is empty).
Put $b=\max_db_d$, $\eta=2br/(1-r)$ and $I_d=[(a_d-\eta)\rho^d,(b_d+\eta)\rho^d]$. Then:
\begin{enumerate}
\item[(i)] every eigenvalue of $H$ lies in $\bigcup_dI_d$;
\item[(ii)] if $\rho(b_{d+1}+\eta)<a_d-\eta$ for $0\le d<D$, the intervals are disjoint and ordered, and $H$ has exactly $\dim\mathcal H_d$ eigenvalues in $I_d$, counted with multiplicity;
\item[(iii)] under (ii), for $d<D$, with $\delta_d=\|(1-P_d)HP_d\|/\rho^d$, $g_d=\min\bigl(a_d-\rho(b_{d+1}+\eta),\,(a_{d-1}-\eta)/\rho-b_d\bigr)$ (the second term absent for
$d=0$) and $E_d$ the spectral projection of $H$ for $I_d$, $\|(1-E_d)P_d\|=\|(1-P_d)E_d\|\le\delta_d/g_d$.
\end{enumerate}
\end{proposition}

\begin{proof}
By (a) and the first half of (b), the spectrum of $P_dHP_d$ on $\mathcal H_d$ lies in $[a_d\rho^d,b_d\rho^d]$. Let $\Delta=\bigoplus_d\rho^{-d/2}P_d$ and $B=\Delta H\Delta$, with blocks $B_{dj}=P_dBP_j$.
For $j>d$, $\|B_{dj}\|=\rho^{-(d+j)/2}\|P_dHP_j\|\le\rho^{-(d+j)/2}b_j\rho^j=b_jr^{j-d}$ by the second half of (b) on $\mathcal H_j$, and $B_{jd}=B_{dj}^*$; so
$\sum_{j\ne d}\|B_{dj}\|\le2b\sum_{i\ge1}r^i=\eta$ for every $d$. (i): $\theta$ is an eigenvalue of $H$ if and only if $B-\theta\Delta^2$ is singular. If $(B-\theta\Delta^2)g=0$ and
$d$ maximizes $\|P_dg\|$, then $(B_{dd}-\theta\rho^{-d})P_dg=-\sum_{j\ne d}B_{dj}P_jg$, so the smallest singular value of the self-adjoint block $B_{dd}-\theta\rho^{-d}$, which is at least the
distance from $\theta\rho^{-d}$ to $[a_d,b_d]$, is at most $\eta$ (the block form of Gershgorin's theorem~\cite{FV62}); that is, $\theta\in I_d$. (ii): $\rho(b_{d+1}+\eta)<a_d-\eta$ says that $I_{d+1}$
lies below $I_d$. Let $H_s=\sum_dP_dHP_d+s\sum_{d\ne j}P_dHP_j$, $0\le s\le1$. Its diagonal blocks are those of $H$ and its off-diagonal blocks are $s$ times those of $H$, so (a) and (b) hold; by (i) the eigenvalues of $H_s$, which depend continuously on $s$, stay in the disjoint union of the
$I_d$, so the number in each $I_d$ does not depend on $s$, and at $s=0$ it is $\dim\mathcal H_d$. (iii): $HP_d-P_d(P_dHP_d)=(1-P_d)HP_d$ has norm $\delta_d\rho^d$, the spectrum of
$P_dHP_d$ lies in $[a_d\rho^d,b_d\rho^d]$, and every eigenvalue of $H$ outside $I_d$ lies in some $I_j$, $j\ne d$, which by the ordering is at distance at least $g_d\rho^d$ from that interval;
the $\sin\Theta$ theorem of Davis and Kahan~\cite{DK70} gives $\|(1-E_d)P_d\|\le\delta_d/g_d$, and the two projections have the same rank by (ii).
\end{proof}

Applied to $H=\Pi$ on the $\mathrm{Sym}(U)$-invariant functions of a main class, in $L^2(Nw)$ (a reducing subspace, by Lemma~\ref{lem:symsector}), with $\rho=a/m$,
$\mathcal H_d$ the invariant functions of $d$ rows orthogonal to those of fewer rows for $d<D$, and $\mathcal H_D$ the orthogonal complement of the invariant functions of fewer
than $D$ rows, the proposition says:

\emph{(L) in counting form, and with it the converse half, follows from two bounds on $\Pi$ applied to the levels}: (L$_a$) $\langle f,\Pi f\rangle_{Nw}\ge a_d\rho^d\|f\|^2$ on
$\mathcal H_d$ for $d<D$, and (L$_b$) $\|\Pi f\|_{Nw}\le b_d\rho^d\|f\|$ on $\mathcal H_d$ for $d\le D$, with constants $a_d>0$ and $b_d$ that do not depend on $k$; since $\rho\to0$ in the
regime, the separation in (ii) then holds for large $k$, $\Pi$ has exactly $\dim\mathcal H_d$ eigenvalues in $I_d$ for $d<D$, and none between those intervals. The
subspace form of (L) with error $O(d\sqrt{\mu q_L})$ follows from (iii) once in addition $\|(1-P_d)\Pi P_d\|\le O(d\sqrt{\mu q_L})\rho^d$. For $d=0$ everything is exact: $\mathcal H_0$
is the constants, $\Pi\mathbf 1=\mathbf 1$, $a_0=b_0=1$ and $\delta_0=0$.

So the converse half costs nothing beyond what the direct half needs, provided the direct half is proved for \emph{every} function of a level and not
only for chosen ones: Propositions~\ref{prop:eigen} and~\ref{prop:secondmode} give (L$_a$), (L$_b$) and a small $\delta$ for the single directions $m_L$ and $C_2(m_L)$, and say nothing
about the rest of $\mathcal H_1$ and $\mathcal H_2$. The weight of (L) is now in (L$_b$), and above all in (L$_b$) on $\mathcal H_D$: $\|\Pi f\|\le b_D\rho^D\|f\|$ for every invariant $f$ orthogonal
to the functions of fewer than $D$ rows, which is the statement that the windows that do not remove all the rows a function needs destroy it. In the
idealized walk of Proposition~\ref{prop:idealwalk} this is exact, $\Pi_0$ being diagonal with eigenvalues $\pi(S)$. In the true walk Lemma~\ref{lem:frozen} points to a
complication: since $N_V=N_{\mathrm{cl}_z(V)}$, a row next to a vertex of degree $L$ is kept only with that vertex's row, so for such rows the lower bound
(L$_a$) given by the frozen rows is at level $|\mathrm{cl}_z(V)|$ rather than $|V|$, and the grading by the number of rows may have to be replaced by one adapted to the closure. The
proposition allows any orthogonal grading; which grading satisfies (L$_a$) and (L$_b$) is the open question. (Table~\ref{tab:lowspec}, row (b).)

\emph{(L$_b$) at level $1$.} The second half of (b) is a bound on the couplings of a level to the levels below it, and level $1$ has only
the constants below it, to which it is not coupled at all: $\langle\mathbf 1,\Pi f\rangle_{Nw}=\langle\Pi\mathbf 1,f\rangle_{Nw}=\langle\mathbf 1,f\rangle_{Nw}=0$ for $f\in\mathcal H_1$. So at level $1$
(L$_b$) is needed only as a quadratic bound, $\langle f,\Pi f\rangle_{Nw}\le b_1\rho\|f\|^2$ on $\mathcal H_1$; the couplings of level $1$ to levels $2,3,\dots$ are charged to (L$_b$) at
those levels. By Lemma~\ref{lem:symsector} $\mathcal H_1$ consists of the degree statistics $f=\sum_{v\in U}h(\deg_Uv)$, $h$ any function, with $\langle f,\mathbf 1\rangle_{Nw}=0$: a
$\mathrm{Sym}(U)$-invariant function of single rows depends on each row only through the number of its ones. The quadratic bound then reduces to one window.

\begin{lemma}[one window]\label{lem:onewindow}
On a main class, for every $\mathrm{Sym}(U)$-invariant $f$ with $\langle f,\mathbf 1\rangle_{Nw}=0$ and every candidate $K=U\setminus R$ that is lit somewhere on the class,
\[
\frac{\langle f,\Pi f\rangle_{Nw}}{\|f\|_{Nw}^2}=\frac{\Var\bigl(\E[f\mid\text{pattern on }E_R]\bigm|K\text{ lit}\bigr)}{\Var(f\mid K\text{ lit})},
\]
variances and conditional expectation under $w$ restricted to the configurations of the class at which $K$ is lit.
\end{lemma}

\begin{proof}
$E_K$ is the conditional expectation given the pattern on $E_R$ under $w$ restricted to $\{K\text{ lit}\}$, so $\langle f,\Pi f\rangle_{Nw}=\sum_K\E_w[\mathbf 1_Kf\,E_Kf]=\sum_K\E_w[\mathbf 1_K(E_Kf)^2]$,
and $\|f\|_{Nw}^2=\E_w[Nf^2]=\sum_K\E_w[\mathbf 1_Kf^2]$. $\mathrm{Sym}(U)$ preserves $w$ and the class (Lemma~\ref{lem:symsector}), fixes $f$, and acts transitively on the candidates
$K\subseteq U$ of a given size, mapping $E_K$ to $E_{\sigma K}$; so each of the three quantities $\E_w[\mathbf 1_K(E_Kf)^2]$, $\E_w[\mathbf 1_Kf^2]$ and $\E_w[\mathbf 1_Kf]$ is the same
for all $K$. The last ones sum to $\langle f,\mathbf 1\rangle_{Nw}=0$, so each is $0$: $f$ and $E_Kf$ have mean zero given $K$ lit, and both sums are the number of candidates times
$w(K\text{ lit})$ times the variances in the statement.
\end{proof}

So the Rayleigh quotients of $\Pi$ on invariant functions are the fractions of variance that the rows of one removed set carry, in one window. In the
product model without degree constraints this fraction is computed exactly.

\begin{lemma}[level $1$ in the unconstrained window]\label{lem:prodwindow}
Let the pattern on $E(U)$, $|U|=m$, be the product measure $\mu_p$, let $R\subseteq U$ with $|R|=a\le m/2$, and let $f=\sum_{v\in U}h(\deg_Uv)$. Then
\[
\Var\bigl(\E_{\mu_p}[f\mid\text{pattern on }E_R]\bigr)\le\Bigl(1-\tfrac{(m-a)(m-a-1)}{m(m-1)}\Bigr)\Var_{\mu_p}(f)\le\tfrac{2a}m\Var_{\mu_p}(f),
\]
with equality for the edge count, $h(j)=j$.
\end{lemma}

\begin{proof}
In the Walsh basis of Proposition~\ref{prop:idealwalk}, $h(\deg_Uv)$ is a function of the row of $v$ invariant under the permutations of $U\setminus\{v\}$, so its coefficient on
$S\subseteq E_{\{v\}}$ depends only on $|S|=s$; call it $\hat h_s$. A set $S$ with $s\ge2$ pairs at $v$ lies in the row of $v$ only, and a single pair $\{u,v\}$ in two rows, so
$\hat f(S)=\hat h_s$ on the stars with $s\ge2$, $\hat f(\{uv\})=2\hat h_1$, and $\hat f=0$ elsewhere. Conditioning on the pattern on $E_R$ keeps exactly the $\chi_S$ with $S\subseteq E_R$. A
pair is in $E_R$ unless both ends are outside $R$, a fraction $1-\binom{m-a}2/\binom m2$ of the pairs; a star of size $s\ge2$ at $v$ is in $E_R$ if $v\in R$ or all its other ends are, a
fraction $\frac am+\frac{m-a}m\binom as/\binom{m-1}s\le\frac am+\frac{a^2}{m(m-1)}$ of those stars, which is smaller. Since $\hat f$ is constant on each of these classes of $S$, the
variance kept is at most the largest fraction times $\sum_{S\ne\emptyset}\hat f(S)^2=\Var f$, with equality when only pairs carry weight, as for $h(j)=j$.
\end{proof}

With the degree constraints of the class (minimum degree $L$ in $U$, and in $K$ for $K$ to be lit) the rows of $R$ and the pattern on $E(K)$ remain
independent in the product model, but the second is conditioned and the first is constrained, and the Walsh argument no longer applies. Two inequalities
would replace it: no cancellation, $\Var(f\mid K\text{ lit})\ge c\sum_v\Var(h(\deg_Uv)\mid K\text{ lit})$, which holds with $c=1$ in Lemma~\ref{lem:prodwindow}'s setting by the same
Walsh count; and, for $v\in K$, the bound $\Var(\E[h(\deg_Uv)\mid E_R])\le C\frac am\Var(h(\deg_Uv))$ on the maximal correlation between the number of neighbours of $v$ in $R$ and
its degree, which for independent binomial parts is the theorem of Dembo, Kagan and Shepp~\cite{DKS01} (maximal correlation $\sqrt{a/(m-1)}$), and which here needs it for a
binomial part plus an independent part with the law of a degree under the minimum-degree conditioning. The second is Proposition~\ref{prop:P2} below, for the vertices of $K$ when no vertex of $R$ is forced onto them; the first is Proposition~\ref{prop:P1}. Monte Carlo in this model (Table~\ref{tab:lowspec}, row (c)) puts the constant near $2.5$, against exactly $2$ without the constraints.

\emph{The maximal correlation with a conditioned degree.} Write $\varrho(X,Z)$ for the maximal correlation, so that
$\varrho(X,Z)^2=\sup_h\Var(\E[h(Z)\mid X])/\Var h(Z)=\sup_g\Var(\E[g(X)\mid Z])/\Var g(X)$. Two facts reduce the conditioned case to the theorem of~\cite{DKS01}, which for
independent $X\sim\Bin(a,p)$ and $Y\sim\Bin(w,p)$ gives $\varrho(X,X+Y)^2=a/(a+w)$.

\begin{lemma}[an independent latent variable]\label{lem:mixlatent}
If $\Lambda$ is independent of $X$, then $\varrho(X,Z)^2\le\E_\Lambda\bigl[\varrho(X,Z\mid\Lambda)^2\bigr]$, where $\varrho(X,Z\mid\lambda)$ is the maximal correlation under the conditional law given $\Lambda=\lambda$.
\end{lemma}

\begin{proof}
Let $\E g(X)=0$, $\Var g(X)=1$. Then $\Var\E[g(X)\mid Z]\le\Var\E[g(X)\mid Z,\Lambda]$, and $\E\bigl[\E[g(X)\mid Z,\Lambda]\bigm|\Lambda\bigr]=\E[g(X)\mid\Lambda]=0$ by independence, so
$\Var\E[g(X)\mid Z,\Lambda]=\E_\Lambda\E\bigl[\E[g(X)\mid Z,\Lambda]^2\bigm|\Lambda\bigr]\le\E_\Lambda[\varrho(X,Z\mid\Lambda)^2\Var(g(X)\mid\Lambda)]$, and $\Var(g(X)\mid\Lambda)=1$, again by independence.
\end{proof}

\begin{proposition}[(P2) for a conditioned degree]\label{prop:P2}
Let $|K|=n$, $v\in K$, let $Y$ be the degree of $v$ under $\mu_p$ on $E(K)$ conditioned on minimum degree $L$, and let $X\sim\Bin(a,p)$ be independent of $Y$. For the pattern $\Gamma$
on $E(K\setminus\{v\})$ let $w_\Gamma$ be the number of $u\ne v$ with at least $L$ neighbours in $K\setminus\{v\}$, $c_\Gamma=n-1-w_\Gamma$ and $\ell_\Gamma=L-c_\Gamma$. Then:
\begin{enumerate}
\item[(i)] $\varrho(X,X+Y)^2\le\E_\Gamma\E\bigl[a/(a+w_\Gamma-T_\Gamma)\bigr]$, where $T_\Gamma=0$ if $\ell_\Gamma\le0$, and otherwise $T_\Gamma$ is the index of the $\ell_\Gamma$-th success in $w_\Gamma$ Bernoulli$(p)$ trials, conditioned on $T_\Gamma\le w_\Gamma$;
\item[(ii)] for every $0<\epsilon<1$, with $q_\epsilon(w)=\Pr[\Bin(\lfloor\epsilon w\rfloor,p)<L]/\Pr[\Bin(w,p)\ge L]$,
\[
\varrho(X,X+Y)^2\le\E_\Gamma\Bigl[\min\Bigl(1,\ \frac a{a+(1-\epsilon)w_\Gamma}+a\,p\,q_\epsilon(w_\Gamma)\bigl(3+\ln(1+w_\Gamma/a)\bigr)\Bigr)\Bigr];
\]
\item[(iii)] $c_\Gamma$ is at most the number of neighbours of $v$ of degree $L$; so if $np\to\infty$, $\Pr[c_\Gamma>\delta n]=o(a/n)$ for every fixed $\delta>0$ (true when $p\to0$, since $c_\Gamma\le Y$) and $np\,\ln n\,\Pr[\Bin(\lfloor\epsilon n\rfloor,p)<L]\to0$ for every fixed $\epsilon>0$,
then $\varrho(X,X+Y)^2\le(1+o(1))\,a/(a+n-1)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Given $\Gamma$, a vertex $u\ne v$ outside the $w_\Gamma$ counted ones has at most $L-1$ neighbours in $K\setminus\{v\}$, so on the conditioning event it has exactly $L-1$ and the pair
$uv$ is present; the other $w_\Gamma$ pairs at $v$ are independent Bernoulli$(p)$, the constraints at their other ends being met already, conditioned only on $\deg v\ge L$.
So given $\Gamma$, $Y=c_\Gamma+B$ with $B\sim\Bin(w_\Gamma,p)$ conditioned on $B\ge\ell_\Gamma$. Realize $B$ by $w_\Gamma$ trials: given $T_\Gamma=t$, the trials after $t$ are unconditioned, so
$Y=c_\Gamma+\ell_\Gamma+\Bin(w_\Gamma-t,p)$ with the binomial independent of everything else (for $\ell_\Gamma\le0$, $Y=c_\Gamma+\Bin(w_\Gamma,p)$). Lemma~\ref{lem:mixlatent} with $\Lambda=(\Gamma,T_\Gamma)$, which is independent of $X$, and the theorem of~\cite{DKS01}
give (i). For (ii) put $J=w_\Gamma-T_\Gamma$ and split $\E[a/(a+J)]$ at $J=(1-\epsilon)w_\Gamma$. For $j<(1-\epsilon)w_\Gamma$, $J\le j$ means fewer than $\ell_\Gamma$ successes among the first
$w_\Gamma-j-1\ge\lfloor\epsilon w_\Gamma\rfloor$ trials and at least one among the last $j+1$, so $\Pr[J\le j]\le c(j+1)$ with $c=p\,q_\epsilon(w_\Gamma)$ (as $\ell_\Gamma\le L$). With $f(j)=a/(a+j)$ decreasing,
summation by parts gives $\E[f(J);J<(1-\epsilon)w_\Gamma]\le c\,a\,(3+\ln(1+w_\Gamma/a))$, and the rest is at most $f((1-\epsilon)w_\Gamma)$. For (iii), $c_\Gamma$ counts vertices of degree
$L-1$ in $K\setminus\{v\}$ joined to $v$, which have degree $L$; then bound the minimum in (ii) by $1$ on $\{c_\Gamma>\delta n\}$ and take $\epsilon,\delta\to0$ slowly.
\end{proof}

In the regime, $np\approx\mu=\lambda\ln k$ and $\Pr[\Bin(\epsilon n,p)<L]=k^{-\epsilon\lambda+o(1)}$, so (iii) applies: the share of $\Var h(\deg_Uv)$ that the rows of $R$ carry at a vertex $v\in K$ is
at most $(1+o(1))a/m$, the unconditioned value, for every $h$. Two things are left out. The number of neighbours of $v$ in $R$ is $\Bin(a,p)$ only if no vertex of $R$ is forced
onto $v$ (has exactly $L-1$ other neighbours in $U$, so that the pair is required by the minimum degree in $U$); this event has probability at least
$1-aL\Pr[\deg_Uu=L]/(m-1)$, and Proposition~\ref{prop:forced} below removes the restriction. And (P2) is only the per-vertex half: the window bound needs (P1) as well, which follows. Table~\ref{tab:lowspec}, row (d), compares $\varrho^2$ with the bounds; the explicit bound (ii) is asymptotic and says nothing at the sizes computed.

\emph{No cancellation.} The degree-sequence representation of Lemma~\ref{lem:degseq} makes (P1) almost free: given the mixing variable the degrees
are independent, and the mixing variable has a strongly log-concave law.

\begin{proposition}[(P1) for degree statistics of a conditioned graph]\label{prop:P1}
Let $D$ be the degree sequence of $G(n,p)$ conditioned on minimum degree $L$, in the setting of Lemma~\ref{lem:degseq} with $k$ replaced by $n$ and $\mu=np$; let $\nu_L$ be the
mixture of Lemma~\ref{lem:degseq}(ii), with mixing density $w$ and, given $r$, i.i.d.\ coordinates of law $\tau_{\mu r}$. For functions $g_1,\dots,g_n$ put $F=\sum_vg_v(D_v)$,
$V_v(r)=\Var_{\tau_{\mu r}}(g_v)$ and $A(r)=\Var_{\tau_{\mu r}}(N)/(\mu r^2)$. Then:
\begin{enumerate}
\item[(a)] $\Var_{\nu_L}(F)\ge\sum_v\E_w[V_v(r)]$;
\item[(b)] $\Var_{\nu_L}(g_v(D_v))\le\E_w\bigl[V_v(r)\bigl(1+A(r)/(n(1-p))\bigr)\bigr]$ for each $v$; and $A(r)\le1/(rq(\mu r))$ for $\mu r\ge L$, so $A=1+o(1)$ where $w$ lives;
\item[(c)] with $\epsilon=\max_v\E_w[V_vA]/(n(1-p)\E_w[V_v])$ and $\mathrm{osc}$ the oscillation,
\[
\Var(F)\ge\frac{1-o(1)}{1+\epsilon}\sum_v\Var(g_v(D_v))-e^{-\mu^2}\Bigl(\bigl(\textstyle\sum_v\mathrm{osc}\,g_v\bigr)^2+\textstyle\sum_v\mathrm{osc}(g_v)^2\Bigr)
\]
under the law of $D$ itself, with the $o(1)$ of Lemma~\ref{lem:degseq}(ii).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Given $r$ the $D_v$ are independent, so $\Var(F\mid r)=\sum_vV_v(r)$, and $\Var F\ge\E_w\Var(F\mid r)$. (b) $\Var_{\nu_L}(g_v)=\E_wV_v+\Var_w(G_v)$ with
$G_v(r)=\E_{\tau_{\mu r}}g_v$. Since $(\ln w)''\le-\sigma^2$ on $(0,\infty)$ (Lemma~\ref{lem:degseq}(i)), the Brascamp--Lieb inequality~\cite{BL76} gives $\Var_w(G_v)\le\sigma^{-2}\E_w[G_v'^2]$, with
$\sigma^2=\mu^2(1-p)/p=n\mu(1-p)$. With $x=\mu r$ and $S=\partial_x\ln\tau_x(N)=N/x-1-q'(x)/q(x)$, $\partial_x\E_{\tau_x}g_v=\mathrm{Cov}_{\tau_x}(g_v,S)$, so by Cauchy--Schwarz
$G_v'(r)^2\le\mu^2V_v(r)\Var_{\tau_x}(N)/x^2=\mu A(r)V_v(r)$, which gives (b); and $\Var_{\tau_x}(N)\le\E_{\tau_x}(N-x)^2\le x/q(x)$. (c) For $G\ge0$ a function of the degree sequence,
Lemma~\ref{lem:degseq}(ii) integrated over the level sets gives $(1-o(1))\E_{\nu_L}G-e^{-\mu^2}\sup G\le\E G\le(1+o(1))\E_{\nu_L}G+e^{-\mu^2}\sup G$. Apply the left side to $(F-\E F)^2$ and the right
side to $(g_v-\E_{\nu_L}g_v)^2$, and combine with (a) and (b).
\end{proof}

So (P1) holds with $c=1-O(1/n)-o(1)$ for every family of functions whose variances are not of the order $e^{-\mu^2}$ times their oscillations. Since the $g_v$ may
differ from vertex to vertex, the proposition applies inside a window, where $g_v=h(e_v+\cdot)$ with $e_v$ the number of neighbours of $v$ in $R$, fixed by the rows of $R$. Table~\ref{tab:lowspec}, row (e), gives the constant computed; the worst families are those with $\sum_vg_v=0$.

\emph{The window, assembled.} In the window of Lemma~\ref{lem:onewindow}, in the product model, write $f=T_1+\sum_{v\in K}h(e_v+d_v)$ with $T_1=\sum_{v\in R}h(\deg_Uv)$ a function of the
rows of $R$ and $d_v$ the degrees in $K$. Then $\E[f\mid E_R]=T_1+\sum_{v\in K}\varphi(e_v)$ with $\varphi(e)=\E h(e+d_v)$, and $\Var(f\mid E_R)=\Var(\sum_{v\in K}h(e_v+d_v))$. When the $e_v$ are
independent and $\Bin(a,p)$ (no vertex of $R$ forced onto a vertex of $K$), Proposition~\ref{prop:P2} gives $\Var\varphi(e_v)\le\frac{\varrho^2}{1-\varrho^2}\E\Var(h(e_v+d_v)\mid e_v)$ with
$\varrho^2\le(1+o(1))a/m$, and Proposition~\ref{prop:P1} with $g_v=h(e_v+\cdot)$ bounds the sum of the right sides by $c^{-1}\E\Var(f\mid E_R)$; so
\[
\Var\Bigl(\sum_{v\in K}\varphi(e_v)\Bigr)\le(1+o(1))\frac am\,\Var f .
\]
What remains for (L$_b$) at level $1$ is the part $T_1$ carried by the vertices of $R$ themselves. Two lemmas bound it, the first a one-vertex
monotonicity of minimum-degree events.

\begin{lemma}[relaxing one threshold]\label{lem:relax}
Let $\mu_p$ be the product measure on the pairs of a finite set $W$, let $t_u$ ($u\in W$) be integers, $B=\{\deg u\ge t_u\ \forall u\}$, and let $B'$ be $B$ with $t_{u_0}$ lowered by one.
Then $\Pr[B]\le\Pr[B']\le(1+\eta)\Pr[B]$ with $\eta=\Pr[\deg u_0=t_{u_0}-1]/\Pr[\deg u_0\ge t_{u_0}]$, both under $\mu_p$.
\end{lemma}

\begin{proof}
Let $O$ be the event that every $u\ne u_0$ meets its threshold. Given $\deg u_0=i$ the neighbour set of $u_0$ is a uniform $i$-set, independent of the other pairs; adding a
uniform new neighbour couples $i$ to $i+1$ and only raises the other degrees, so $\pi(i)=\Pr[O\mid\deg u_0=i]$ is nondecreasing. Hence
$\Pr[B'\setminus B]=\Pr[\deg u_0=t_{u_0}-1]\,\pi(t_{u_0}-1)\le\Pr[\deg u_0=t_{u_0}-1]\,\pi(t_{u_0})\le\Pr[\deg u_0=t_{u_0}-1]\,\Pr[O\mid\deg u_0\ge t_{u_0}]=\eta\Pr[B]$.
\end{proof}

\begin{lemma}[the two degree laws]\label{lem:deglaws}
In the product model of the window (rows of $R$ under $\mu_p$ conditioned on minimum degree $L$ in $U$ at the vertices of $R$; pattern on $E(K)$ under $\mu_p$ conditioned on
minimum degree $L$ in $K$; the two independent), let $P_R$ and $P_K$ be the laws of $\deg_Uv$ for $v\in R$ and for $v\in K$, $n=m-a$, $\beta_N$ the law $\Bin(N,p)$ conditioned on $\ge L$,
$D'\sim\Bin(n-1,p)$, and $\eta=\max_{N\in\{n-2,m-2\}}\Pr[\Bin(N,p)=L-1]/\Pr[\Bin(N,p)\ge L]$. Then for every $j\ge L$
\begin{gather*}
P_R(j)\le(1+\eta)^{j-L}\beta_{m-1}(j),\qquad P_K(j)\ge\kappa\,\beta_{m-1}(j),\\
\kappa=\frac{(1-a/(m-L))^L}{\E[(1+\eta)^{\Bin(a,p)}]\,\E[(1+\eta)^{D'-L}\mid D'\ge L]},
\end{gather*}
and hence, for every $h$ and $J\ge L$, $\Var_{P_R}(h)\le\kappa^{-1}(1+\eta)^{J-L}\Var_{P_K}(h)+P_R(\{>J\})\,\mathrm{osc}(h)^2$.
\end{lemma}

\begin{proof}
For $v\in R$, $P_R(j)=\Bin(m-1,p)(j)\,g(j)/\sum_{i\ge L}\Bin(m-1,p)(i)\,g(i)$ for $j\ge L$, where $g(j)$ is the probability that the other vertices of $R$ meet the minimum degree given
$\deg_Uv=j$. Adding a uniform neighbour of $v$ relaxes at most one threshold, so $g$ is nondecreasing with $g(j+1)\le(1+\eta)g(j)$ by Lemma~\ref{lem:relax}; then
$P_R(j)\le\Bin(m-1,p)(j)\,g(j)/(g(L)\Pr[\Bin(m-1,p)\ge L])\le(1+\eta)^{j-L}\beta_{m-1}(j)$. For $v\in K$, $\deg_Uv=e_v+d_v$ with $e_v$ the neighbours in $R$ (rows of $R$) and $d_v$
the degree in $K$, independent. The same argument gives $\Pr[e_v=e]\ge\Bin(a,p)(e)/\E[(1+\eta)^{\Bin(a,p)}]$ and, for $d\ge L$, $\Pr[d_v=d]\ge\beta_{n-1}(d)/\E[(1+\eta)^{D'-L}\mid D'\ge L]$, since in both
cases the weight at $i$ is at most $(1+\eta)^{(i-d)_+}$ times the weight at $d$. So $P_K(j)\ge\kappa_0\Pr[\Bin(a,p)+D'=j,\ D'\ge L]/\Pr[D'\ge L]$, $\kappa_0$ the product of the two denominators'
inverses. Given $\Bin(a,p)+D'=j$ the part $D'$ is hypergeometric and stochastically increasing in $j$, so it is $\ge L$ with probability at least
$\binom{n-1}L/\binom{m-1}L\ge(1-a/(m-L))^L$; and $\Pr[D'\ge L]\le\Pr[\Bin(m-1,p)\ge L]$. This gives the bound on $P_K$. For the variances,
$\Var_{P_R}h\le\E_{P_R}(h-\E_{P_K}h)^2$, split at $J$.
\end{proof}

In the regime $\eta=\Pr[\mathrm{Poi}_\mu=L-1](1+o(1))=k^{-\lambda+o(1)}$, $ap=\rho\mu\to0$ and $aL/m\to0$, so with $J=\mu^2$ the constant $\kappa^{-1}(1+\eta)^{J-L}$ is $1+o(1)$ and $P_R(\{>\mu^2\})=e^{-\Omega(\mu^2\ln\mu)}$:
the two per-vertex variances agree to $1+o(1)$, up to an oscillation term of the kind already met in Proposition~\ref{prop:P1}. Assembling, with $\Var T_1\le(1+\epsilon_T)\,a\Var_{P_R}(h)$,
$\Var_{P_K}(h)\le(1-\varrho^2)^{-1}\E\Var(h(e_v+d_v)\mid e_v)$, and Propositions~\ref{prop:P2} and~\ref{prop:P1} as above,
\begin{align*}
\Var\E[f\mid E_R]&\le2\Var T_1+2\Var\Bigl(\sum_{v\in K}\varphi(e_v)\Bigr)\\
&\le\Bigl(\frac{2(1+\epsilon_T)\,a}{\kappa(1+\eta)^{L-J}(1-\varrho^2)\,c\,(m-a)}+\frac{2(1+o(1))\,a}m\Bigr)\Var f+(\text{oscillation terms}),
\end{align*}
that is, in the regime, $\langle f,\Pi f\rangle_{Nw}\le(4+o(1))\frac am\|f\|_{Nw}^2$ for every degree statistic $f\perp\mathbf 1$: (L$_b$) at level $1$ with $b_1=4+o(1)$, in the product model of the window,
\emph{granted} three things: (1) no amplification for the vertices of $R$, $\Var T_1\le(1+\epsilon_T)\sum_{v\in R}\Var h(\deg_Uv)$ with $\epsilon_T\to0$, which is
Proposition~\ref{prop:T1} below; (2) the event that a vertex of $R$ is forced onto a vertex of $K$, on which the $e_v$ are not independent binomials, which
Proposition~\ref{prop:forced} below handles; (3) statistics whose variance is not exponentially small against their oscillation.
The factor $4$ is the cost of $(x+y)^2\le2x^2+2y^2$; rows (c) and (f) of Table~\ref{tab:lowspec} give the constant computed and check the two lemmas.

\emph{No amplification for the vertices of $R$.} In the product model of the window let $\Gamma$ be the pattern on the pairs inside $R$, $s_v=\deg_\Gamma v$, $n=m-a$,
$\pi(s)=\Pr[\Bin(n,p)\ge L-s]$, and $N_1$ the number of vertices of $R$ with a neighbour in $R$. Let $P^*$ be the law in which $\Gamma$ is $\mu_p$ and, given $\Gamma$, the columns $c_v$ of
the vertices $v\in R$ towards $K$ are independent, each $\Bin(n,p)$ conditioned on $c_v\ge L-s_v$; under $P^*$ the degree $\deg_Uv=s_v+c_v$ of one vertex has the law
$\bar P=\sum_s\Pr[\Bin(a-1,p)=s]\,P_s$, with $P_s$ the law of $s+c$ given $s$. Write $\kappa_a=\sum_s\Pr[\Bin(a-1,p)=s]\,\chi^2(P_s\,\|\,\bar P)$, the $\chi^2$-information between $s_v$ and $\deg_Uv$.

\begin{proposition}[no amplification for the vertices of $R$]\label{prop:T1}
For every $h$ and every $M_0\ge0$, with $T_1=\sum_{v\in R}h(\deg_Uv)$ and variances under the window law,
\[
\Var T_1\le\bigl(1+2\kappa_a\Theta\bigr)\sum_{v\in R}\Var h(\deg_Uv)+\delta\,a^2\,\mathrm{osc}(h)^2,
\]
where $\Theta=\pi(0)^{-M_0}\E_{P^*}[\pi(0)^{-N_1}]$ and $\delta=\E_{P^*}[\pi(0)^{-N_1}\mathbf 1\{N_1>M_0\}]$.
\end{proposition}

\begin{proof}
Under the window law $Q$ (rows of $R$ under $\mu_p$ conditioned on minimum degree $L$ at the vertices of $R$), given $\Gamma$ the constraint at $v$ is $c_v\ge L-s_v$, which involves
the column of $v$ only; so given $\Gamma$ the columns are independent with the laws of $P^*$, and $dQ/dP^*=W/\E_{P^*}W$ with $W=\prod_{v\in R}\pi(s_v)/\pi(0)$, a function of $\Gamma$ with
$1\le W\le\pi(0)^{-N_1}$. With $\psi(s)=\E[h(s+c)\mid c\ge L-s]$, conditional independence gives $\Var_QT_1=\sum_v\E_Q\Var(h(\deg_Uv)\mid\Gamma)+\Var_Q\sum_v\psi(s_v)$, and
$\Var_Qh(\deg_Uv)\ge\E_Q\Var(h(\deg_Uv)\mid\Gamma)$; so it suffices to bound $\Var_Q\sum_v\psi(s_v)$. (i) For any $F$ of $\Gamma$, $\Var_QF\le\E_{P^*}[W(F-\E_{P^*}F)^2]$ since $\E_{P^*}W\ge1$; splitting
at $N_1=M_0$, $\Var_QF\le\pi(0)^{-M_0}\Var_{P^*}F+\delta\,\mathrm{osc}(F)^2$; and for any $G$, $\Var_QG\ge\Var_{P^*}G/\E_{P^*}W$ since $W\ge1$. (ii) Under $P^*$, $\Gamma$ is a product measure, and for $u\ne v$,
$s_u=x_{uv}+s_u'$, $s_v=x_{uv}+s_v'$ with $x_{uv},s_u',s_v'$ independent, so $\mathrm{Cov}(\psi(s_u),\psi(s_v))=p(1-p)\E[D\psi(s_u')]\E[D\psi(s_v')]$ ($D$ the forward difference); the sum of these over
$u\ne v$ is at most $a(a-1)p(1-p)(\E D\psi(s'))^2\le a\Var\psi(s)$, the last because $\sqrt{p(1-p)}\,\E D\psi(s')$ is the coefficient of $\psi(s)$ on each of the $a-1$ first-order Walsh functions. So
$\Var_{P^*}\sum_v\psi(s_v)\le2a\Var_{P^*}\psi(s)$. (iii) $\psi(s)-\E_{\bar P}h=\E_{\bar P}[(dP_s/d\bar P-1)(h-\E_{\bar P}h)]$, so by Cauchy--Schwarz $\Var_{P^*}\psi(s)\le\kappa_a\Var_{\bar P}h$. (iv) By (i),
$\Var_{\bar P}h\le\E_{P^*}W\cdot\Var_Qh(\deg_Uv)$. Combining, with $\mathrm{osc}\sum_v\psi(s_v)\le a\,\mathrm{osc}(h)$, gives the statement.
\end{proof}

In the regime $1-\pi(0)=\Pr[\Bin(n,p)<L]=k^{-\lambda+o(1)}$ and $N_1\le2|E(\Gamma)|$ with $|E(\Gamma)|\sim\Bin(\binom a2,p)$ under $P^*$, so $\E_{P^*}[\pi(0)^{-N_1}]\le\exp\bigl(O(a^2p(1-\pi(0)))\bigr)$, and
$a^2p(1-\pi(0))=k^{1-3\lambda+o(1)}\to0$ exactly when $\lambda>\frac13$; with $M_0=\omega(1+a^2p)$ for a slowly growing $\omega$, $\Theta\to1$ and $\delta$ is smaller than any power of $k$. The constant $\kappa_a$ is bounded by the following lemma.

\begin{lemma}[the $\chi^2$-information of a truncated extension]\label{lem:kappa}
Let $r=a-1$ and $N=m-1$. Without the truncation, that is for $s\sim\Bin(r,p)$ and $\deg=s+\Bin(N-r,p)$ independent, the $\chi^2$-information is $\kappa^0=\sum_{k=1}^r\frac{(r)_k}{(N)_k}\le\frac{r}{N-r}=\frac{a-1}{m-a}$,
with $(x)_k$ the falling factorial. With the truncation, $\kappa_a\le(1+\kappa^0)/\pi(0)^2-1$.
\end{lemma}

\begin{proof}
The $\chi^2$-information of a pair is $\mathrm{tr}A-1$, where $Af(s)=\E[\E[f(s')\mid\deg]\mid s]$ and $s'$ is a copy of $s$ that is conditionally independent given $\deg$, since $\mathrm{tr}A=\sum_{s,z}\Pr[s,z]^2/(\Pr[s]\Pr[z])$. Without the truncation,
given $\deg=z$ the variable $s$ is hypergeometric, so $\E[(s)_k\mid\deg=z]=\frac{(r)_k}{(N)_k}(z)_k$; and given $s$, $(\deg)_k=(s+Y)_k$ with $Y\sim\Bin(N-r,p)$ independent is a polynomial
in $s$ of degree $k$ with leading coefficient $1$. So $A$ is triangular in the basis $(s)_0,\dots,(s)_r$ of the functions on $\{0,\dots,r\}$, with eigenvalues $(r)_k/(N)_k$, and
$\kappa^0=\sum_{k\ge1}(r)_k/(N)_k\le\sum_{k\ge1}(r/N)^k=r/(N-r)$. With the truncation the joint law is $P^*(s,z)=J(s,z)\mathbf 1[z\ge L]/\pi(s)$, $J$ the untruncated joint law; its $s$-marginal is that of
$J$, its $z$-marginal is at least $J(z)$ on $z\ge L$ (as $\pi\le1$), and $P^*(s,z)\le J(s,z)/\pi(0)$. So $\mathrm{tr}A^*\le\pi(0)^{-2}\sum_{s,z}J(s,z)^2/(J(s)J(z))=\pi(0)^{-2}(1+\kappa^0)$.
\end{proof}

In the regime $1-\pi(0)=k^{-\lambda+o(1)}$, so $\kappa_a=O(a/m)+k^{-\lambda+o(1)}\to0$ and $\epsilon_T=2\kappa_a\Theta\to0$. The bound is not sharp (Table~\ref{tab:lowspec}, row (g)); in the computed cases the truncation lowers $\kappa_a$ below $\kappa^0$, which the lemma does not use.

\emph{(L$_a$) at level $1$.} The lower bound runs through the same window, with the inequalities reversed, and one new term.

\begin{proposition}[(L$_a$) at level $1$, reduced to a cross term]\label{prop:La1}
In the product model of the window, for a degree statistic $f=T_1+\sum_{v\in K}h(e_v+d_v)$ write $W=\sum_{v\in K}\varphi(e_v)$, so that $\E[f\mid E_R]=T_1+W$. Then:
\begin{enumerate}
\item[(i)] $\Var\E[f\mid E_R]\ge\Var T_1+2\,\mathrm{Cov}(T_1,W)$, and $\Var T_1\ge(1-\kappa_a\Theta)\sum_{v\in R}\Var h(\deg_Uv)-\delta a^2\mathrm{osc}(h)^2$ with $\kappa_a,\Theta,\delta$ as in Proposition~\ref{prop:T1};
\item[(ii)] exactly, with $c_u$ the column of $u\in R$ towards $K$, $e_v^{(u)}=e_v-x_{uv}$ and $B_u=\sum_{v\in K}D\varphi(e_v^{(u)})$,
\[
\mathrm{Cov}(T_1,W)=\sum_{u\in R}\E\Bigl[\frac{B_u}n\,\mathrm{Cov}\bigl(h(s_u+c_u),c_u\bigm|s_u\bigr)\Bigr]+\mathrm{Cov}\bigl(\E[T_1\mid\Gamma],\E[W\mid\Gamma]\bigr),
\]
and in the unconstrained product measure this equals $a\,n\,p(1-p)\bigl(\E\,Dh(\Bin(m-2,p))\bigr)^2\ge0$;
\item[(iii)] for $j\le J$, $P_K(j)\le C_J'P_R(j)$ with $C_J'=(1+\eta)^{J-L}\,\E[(1+\eta)^{D-L}\mid D\ge L]/\Pr[\Bin(n-1,p)\ge L]$, $D\sim\Bin(m-1,p)$, $\eta$ as in Lemma~\ref{lem:deglaws};
\item[(iv)] in the setting of Proposition~\ref{prop:P1}, $\Var(\sum_vg_v(D_v))\le\frac{1+o(1)}{1-p}\sum_v\E_w[V_v(1-p+A)]+e^{-\mu^2}(\sum_v\mathrm{osc}\,g_v)^2$, about twice $\sum_v\Var g_v$.
\end{enumerate}
Consequently, if $\mathrm{Cov}(T_1,W)\ge-\epsilon_\times\Var T_1$, then in the regime $\Var\E[f\mid E_R]\ge(\frac12-O(\epsilon_\times)-o(1))\frac am\Var f$ up to oscillation terms: (L$_a$) at level $1$ with $a_1=\frac12-O(\epsilon_\times)$.
\end{proposition}

\begin{proof}
(i) The first inequality is $\Var W\ge0$; the second is the identity in the proof of Proposition~\ref{prop:T1}, read as $\Var T_1\ge\sum_v\E\Var(h(\deg_Uv)\mid\Gamma)=\sum_v\Var h(\deg_Uv)-\sum_v\Var\psi(s_v)$,
with $\Var_Q\psi(s_v)\le\pi(0)^{-M_0}\kappa_a\Var_{\bar P}h+\delta\,\mathrm{osc}(h)^2$ and step (iv) of that proof. (ii) Given $\Gamma$ the rows of $R$ towards $K$ are independent; given its sum $c_u$ the row of $u$ is a
uniform $c_u$-subset of $K$, so $\E[W\mid\Gamma,\text{other rows},c_u]=\sum_v\varphi(e_v^{(u)})+\frac{c_u}nB_u$, and $B_u$ depends on the other rows only. The law of total covariance, conditioning on
$\Gamma$ and the other rows, gives the identity, the term $\mathrm{Cov}(\E[h(\deg_Uu)\mid\Gamma,\text{other rows}],\cdot)$ vanishing because that expectation depends on $\Gamma$ only. Without constraints $B_u$ is
independent of $s_u$, $\E B_u/n=\E\,Dh(\Bin(m-2,p))$, $\mathrm{Cov}(h(s_u+c_u),c_u\mid s_u)=np(1-p)\E[Dh(s_u+\Bin(n-1,p))\mid s_u]$, and $W$ is independent of $\Gamma$. (iii) As in Lemma~\ref{lem:deglaws}, with the
monotone weights now bounded the other way: $P_R(j)\ge\beta_{m-1}(j)/\E[(1+\eta)^{D-L}\mid D\ge L]$, $\Pr[e_v=e]\le\Bin(a,p)(e)(1+\eta)^e$ and $\Pr[d_v=d]\le\beta_{n-1}(d)(1+\eta)^{d-L}$, so
$P_K(j)\le(1+\eta)^{j-L}\Bin(m-1,p)(j)/\Pr[\Bin(n-1,p)\ge L]$. (iv) In the mixture, $\Var(\sum_vg_v)=\sum_v\E_wV_v+\Var_w\sum_vG_v$ and $\Var_w\sum_vG_v\le n\sum_v\Var_wG_v$, bounded as in Proposition~\ref{prop:P1}(b);
then transfer by Lemma~\ref{lem:degseq}(ii). For the consequence: by (i) and the hypothesis, $\Var\E[f\mid E_R]\ge(1-2\epsilon_\times)(1-\kappa_a\Theta)\,a\Var_{P_R}h$; and $\Var f=\Var\E[f\mid E_R]+\E\Var(f\mid E_R)$ with
the first at most $(4+o(1))\frac am\Var f$ (the assembled (L$_b$)) and the second at most $(2+o(1))\sum_{v\in K}\E\Var(h(e_v+d_v)\mid e_v)\le(2+o(1))\,n\Var_{P_K}h\le(2+o(1))\,nC_J'\Var_{P_R}h$ by (iv) and (iii).
\end{proof}

So (L$_a$) at level $1$ comes down to one estimate, that the cross term is not substantially negative. Without constraints it is exactly a square. With them, the two
positive functionals of $Dh$ in (ii), the law of $e_v^{(u)}+d_v$ weighting $B_u/n$ and the weights of $\mathrm{Cov}(h(Z),Z)$ for $Z=s_u+c_u$, are no longer equal; both converge to the same law
$\Bin(m-2,p)$ restricted near $L$, so the product is a square up to an error controlled by how far apart the two weightings are; Lemma~\ref{lem:crossterm} below makes this precise. Table~\ref{tab:lowspec}, row (h), gives the cross term and the smallest window fraction computed; the latter is about $\frac12$ to $\frac34$ of $a/m$ with the constraints.

\emph{The cross term.} Write the two weightings as laws. For $Z=s+c$ with $c\sim\Bin(n,p)$ conditioned on $c\ge L-s$, the Hoeffding identity gives
$\mathrm{Cov}(h(Z),Z)=\sum_jDh(j)\,G_s(j)$ with $G_s(j)=\E[(Z-\E Z)\mathbf 1\{Z>j\}]\ge0$ and $\sum_jG_s(j)=\Var Z=:M_s$; let $\hat w_s=G_s/M_s$. Given $\Gamma$, the rows of $R$ towards $K$ are independent and a row with sum $c$ is a
uniform $c$-subset, so the entries $x_{u'v}$ ($u'\ne u$) of a column are independent Bernoulli with means $p_{u'}=\E[c_{u'}\mid s_{u'}]/n$; let $\omega_\Gamma$ be the law of $e_v^{(u)}+d_v$ under these, so that
$\E[B_u/n\mid\Gamma]=\E_{\omega_\Gamma}Dh$. For two laws on the integers put $r(j)=(\Delta(j-1)-\Delta(j))/P_R(j)$ with $\Delta$ their difference.

Let $\omega_*$ be $\omega_\Gamma$ with every $p_{u'}$ replaced by $p_0=\E[c\mid c\ge L]/n$, $\bar M=\E M_{s_u}$, $\bar w=\E G_{s_u}/\bar M$ (expectations under the window law), and $r_\nu=\nabla\nu/P_R$.

\begin{lemma}[the cross term]\label{lem:crossterm}\label{lem:crossavg}
With $\epsilon_1'=\frac14\bar M\|\bar r\|^2_{L^2(P_R)}$, $\bar r$ built from $\Delta=\omega_*-\bar w$, and $\epsilon_{\rm corr}=\bigl(\max_sM_s\cdot\E\|r_{\omega_\Gamma}-r_{\omega_*}\|^2_{L^2(P_R)}\bigr)^{1/2}$,
\[
\sum_{u\in R}\E\Bigl[\frac{B_u}n\,\mathrm{Cov}\bigl(h(s_u+c_u),c_u\bigm|s_u\bigr)\Bigr]\ge-(\epsilon_1'+\epsilon_{\rm corr})\,a\Var_{P_R}(h),
\]
and $|\mathrm{Cov}(\E[T_1\mid\Gamma],\E[W\mid\Gamma])|\le\sqrt{2a\kappa_a\Theta\Var_{P_R}h}\,\sqrt{\Var\E[W\mid\Gamma]}$, where $\E[W\mid\Gamma]$ depends on $\Gamma$ only through the means $p_{u'}$.
Without the truncations $\omega_*=\bar w=\Bin(m-2,p)$, so $\epsilon_1'$ depends on the truncations alone.
\end{lemma}

\begin{proof}
For two laws $\nu,\nu'$ on the integers, summing by parts, $\E_\nu Dh-\E_{\nu'}Dh=\sum_jh(j)(\Delta(j-1)-\Delta(j))=\E_{P_R}[h\,r]$ with $\Delta=\nu-\nu'$, and $\E_{P_R}r=0$ because the differences
telescope; so $(\E_\nu Dh-\E_{\nu'}Dh)^2\le\|r\|^2\Var_{P_R}h$. Write the summand as $b_*\E C_u+\E[(b_u-b_*)C_u]$ with $b_u=\E[B_u/n\mid\Gamma]=\E_{\omega_\Gamma}Dh$, $b_*=\E_{\omega_*}Dh$ and
$C_u=\mathrm{Cov}(h(Z),Z\mid s_u)$. Since $\E C_u=\sum_jDh(j)\E G_{s_u}(j)=\bar M\,\E_{\bar w}Dh$, the first part is $\bar M\alpha\beta\ge-\bar M(\alpha-\beta)^2/4$ with $\alpha-\beta=\E_{P_R}[h\bar r]$. For the second,
$b_u-b_*=\E_{P_R}[h(r_{\omega_\Gamma}-r_{\omega_*})]$, and $\E C_u^2\le\E[M_{s_u}\Var(h(Z)\mid s_u)]\le\max_sM_s\Var_{P_R}h$, since given $\Gamma$ the column of $u$ has exactly the law used in $C_u$;
Cauchy--Schwarz bounds it. The bound on the $\Gamma$-term is Cauchy--Schwarz with $\Var\sum_u\psi(s_u)\le2a\kappa_a\Theta\Var_{P_R}h$ from the proof of Proposition~\ref{prop:T1}. Without truncations
$\omega_*=\Bin(a-1,p)*\Bin(n-1,p)=\Bin(m-2,p)$; $G_s=np(1-p)\Bin(n-1,p)(\cdot-s)$ by the binomial form of the Hoeffding identity, $M_s=np(1-p)$, and so $\bar w=\E_s\Bin(n-1,p)(\cdot-s)=\Bin(m-2,p)$.
\end{proof}

So $\epsilon_\times\le(\epsilon_1'+\epsilon_{\rm corr}+\epsilon_\Gamma)/(1-\kappa_a\Theta)$, with $\epsilon_\Gamma$ the $\Gamma$-term relative to $a\Var_{P_R}h$. The three constants are small in the regime. Only the rows with
$s_{u'}\ge1$, at most $N_1$ of them, have $p_{u'}\ne p_0$, and only by $O(Lq_0/n)$ with $q_0=1-\pi(0)$; a change of one mean by $\delta$ moves $\E[W\mid\Gamma]$ by $n\delta$ times a difference of $\varphi$,
of size $\sqrt{\Var h/\mu}$, so $\epsilon_\Gamma=O(\sqrt{a/n}\,(ap)Lq_0/\sqrt\mu)$ and $\epsilon_{\rm corr}=O(N_1Lq_0/(n\sqrt\mu))$. The term $\epsilon_1'$ is a pure truncation effect: its differences are concentrated
where the truncation acts, $j<L+a$, a region of $P_R$-mass $O(q_0)$ on which $\bar r$ is bounded by the weight bounds of Lemma~\ref{lem:deglaws}, plus smooth corrections of relative size $O(q_0)$ in the
bulk (renormalizations, $p_0-p=O(pq_0)$, and the shift of $\E Z$ in the Hoeffding weights). So $\epsilon_1'=O(\mu q_0)=e^{-\mu}\mathrm{poly}(\mu)\to0$; computed, it is $0.010$ to $0.046$ times $\mu q_0$
(Table~\ref{tab:lowspec}, row (j)). Pairing $\omega_\Gamma$ with $\hat w_{s_u}$ one value of $s_u$ at a time instead of after averaging gives a constant $\epsilon_1\approx ap/(2\mu)$, a shift effect, which also tends to
$0$ but more slowly (row (i)). Lemma~\ref{lem:explicit} below bounds all three with explicit constants.

\emph{The three constants, with explicit bounds.} Write $b_N$ for the law of $\Bin(N,p)$, $\pi_N=\Pr[\Bin(N,p)\ge L]$ (so $\pi(0)=\pi_n$), $D$ for the forward difference and
$\tilde h=h-\E_{P_R}h$. By the proof of Proposition~\ref{prop:La1}(iii), $P_R(j)\ge b_{m-1}(j)/E_\eta$ for $j\ge L$, with $E_\eta=\E[(1+\eta)^{D'-L}\mid D'\ge L]$, $D'\sim\Bin(m-1,p)$ and $\eta$ as in
Lemma~\ref{lem:deglaws}. By the proof of that lemma, the law of the degree $d_v$ of a vertex $v\in K$ in $K$ is $\nu_K(d)=b_{n-1}(d)\varrho(d)/Z$ on $d\ge L$, where $\varrho(L)=1$ and
$\varrho(d)\le\varrho(d+1)\le(1+\eta)\varrho(d)$. Fix integers $J\ge L$ and $M_0\ge0$, and put
\begin{gather*}
\Lambda=E_\eta\Bigl(\frac{p_0}p\Bigr)^{J-L}(1-p)^{-a},\qquad s_t=\max\Bigl(1,\Bigl(\frac J{(m-2)p}\Bigr)^t\Bigr),\\ \varrho_2=\E\bigl[(1+\eta)^{2(D_{n-1}-L)}\mathbf 1\{D_{n-1}\ge L\}\bigr],\\
\zeta_t^2=E_\eta\sum_{x\ge0}\frac{\min\bigl(1,\binom{a-1}xp_0^x\bigr)^2}{b_{m-1}(L+t+x)},\\ \tau_J=\E\bigl[(1+\eta)^{2(B+2-L)}\mathbf 1\{B+2>J\}\bigr],\ B\sim\Bin(m-1,p_0),
\end{gather*}
$D_N\sim\Bin(N,p)$, and $V=\Var_{P_R}(h)+\theta\,\mathrm{osc}(h)^2$ with $\theta$ given below; $V$ differs from $\Var_{P_R}h$ only by an oscillation term; $\theta\le10^{-6}$ in the computed cases and $\theta\to0$ faster than any power of $k$ in the regime.

\begin{lemma}[two Stein bounds]\label{lem:stein}
Let $Y$ be a sum of $r$ independent Bernoulli variables with means in $[p,p_0]$, independent of $D_N$, and let $w$ be a function on $\{L,L+1,\dots\}$ with $|w(y)|\le(1+\eta)^{y-L}$,
$|Dw(y)|\le\eta(1+\eta)^{y-L}$ and $\omega=\max_{L\le y\le J}|w(y)|$. Suppose $\theta\ge\tau_J/\Lambda$ and $\theta\ge\tau_J/(\omega^2\Lambda)$, and $N\ge n-1$.
\begin{enumerate}
\item[(i)] If $r+N=m-2$, then $|\E[w(D_N)\,Dh(Y+D_N)\mathbf 1\{D_N\ge L\}]|\le k_1(w)\sqrt V$ with
$k_1(w)=\omega\sqrt{\Lambda/((N+1)p(1-p))}+\eta\sqrt{\varrho_2s_1\Lambda}+|w(L)|\,b_N(L-1)\zeta_0$.
\item[(ii)] If $r+N=m-3$, then $|\E[w(D_N)\,D^2h(Y+D_N)\mathbf 1\{D_N\ge L\}]|\le k_2(w)\sqrt V$ with
\[
\begin{split}k_2(w)={}&\frac{\omega\sqrt\Lambda}{\sqrt{\binom{N+2}2}\,p(1-p)}+\eta\sqrt{\varrho_2\Lambda}\bigl(2\sqrt{s_1}+(3+\eta)\sqrt{s_2}\bigr)\\&+b_N(L-1)\bigl(|w(L+1)|\zeta_1+2|w(L)|\zeta_0\bigr)+b_N(L-2)|w(L)|\zeta_0 .\end{split}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Put $F(y)=w(y)\tilde h(Y+y)\mathbf 1\{y\ge L\}$ (with $Y$ held fixed, then averaged). For a sum $S$ of $N+t$ independent $\mathrm{Bernoulli}(p)$ variables, $\E[F(S)(S-(N+1)p)]=(N+1)p(1-p)\E[DF(D_N)]$ when $t=1$, and
$\E[F(S)U]=\binom{N+2}2p^2(1-p)^2\E[D^2F(D_N)]$ when $t=2$, with $U=\sum_{i<j}(\xi_i-p)(\xi_j-p)$ and $\Var U=\binom{N+2}2p^2(1-p)^2$; so $|\E DF(D_N)|\le(\E F(D_{N+1})^2)^{1/2}/((N+1)p(1-p))^{1/2}$
and $|\E D^2F(D_N)|\le(\E F(D_{N+2})^2)^{1/2}/(\binom{N+2}2^{1/2}p(1-p))$. Expanding, for $y\ge L$,
$DF(y)=w(y)Dh(Y+y)+Dw(y)\tilde h(Y+y+1)$ and $D^2F(y)=w(y)D^2h(Y+y)+2Dw(y)D\tilde h(Y+y+1)+D^2w(y)\tilde h(Y+y+2)$, with $|D^2w(y)|\le\eta(1+\eta)^{y-L+1}$; below $L$ only the
boundary values $DF(L-1)=w(L)\tilde h(Y+L)$, $D^2F(L-1)=w(L+1)\tilde h(Y+L+1)-2w(L)\tilde h(Y+L)$ and $D^2F(L-2)=w(L)\tilde h(Y+L)$ survive. The second moments are bounded by the law of $Y+D_{N'}$ on
$\{D_{N'}\ge L\}$: since $\Pr[Y=x]\le\binom rxp_0^x$ and $x\le j-L$ there, $\Pr[Y+D_{N'}=j,\ D_{N'}\ge L]\le(p_0/p)^{j-L}(1-p)^{-(m-1-N')}b_{m-1}(j)$ when $r+N'\le m-1$, which with
$P_R\ge b_{m-1}/E_\eta$ gives $\E[F(D_{N'})^2]\le\omega^2\Lambda\Var_{P_R}h+\tau_J\mathrm{osc}(h)^2\le\omega^2\Lambda V$ for $N'=N+1$ in (i) and $N'=N+2$ in (ii), the part above $J$ bounded by
$\mathrm{osc}(h)^2\,\E[(1+\eta)^{2(B-L)}\mathbf 1\{B>J\}]$ by stochastic domination. A shift by $t$ costs the factor $b_{m-1-t}(j-t)/b_{m-1}(j)\le(J/((m-2)p))^t$ for $j\le J$, so
$\E[\tilde h(Y+D_N+t)^2\mathbf 1\{D_N\ge L\}]\le s_t\Lambda V$, and Cauchy--Schwarz with $\E[(1+\eta)^{2(D_N-L)}\mathbf 1\{D_N\ge L\}]\le\varrho_2$ bounds the $Dw$ and $D^2w$ terms. For the boundary,
$\E|\tilde h(Y+L+t)|\le(\sum_x\Pr[Y=x]^2/P_R(L+t+x))^{1/2}(\Var_{P_R}h)^{1/2}\le\zeta_t\sqrt V$.
\end{proof}

Let $k_1,k_2$ be these constants for $N=n-1$, $w=\varrho$ ($\omega=(1+\eta)^{J-L}$), and $k_1^\beta,k_2^\beta$ for $w\equiv1$ (the $\eta$-terms dropped, $\omega=1$); put $K_i=k_i/\pi_{n-1}$ and
$K_i^\beta=k_i^\beta/\pi_{n-1}$. With $\hat\eta=\E[(1+\eta)^{D_{n-1}-L}\mid D_{n-1}\ge L]-1$ and $\omega_\varrho=\max(\hat\eta,(1+\eta)^{J-L}-1)$, the weight $\varrho/\E_{\beta_{n-1}}\varrho-1$ satisfies the
hypotheses of Lemma~\ref{lem:stein} with $\omega=\omega_\varrho$ and $|w(L)|\le\hat\eta$; let $e_\varrho$ be the corresponding $k_1/\pi_{n-1}$. Let $c\sim\Bin(n,p)$, $\mu_q=\E[(np-c)\mathbf 1\{c<L\}]/\pi_n$,
$\Xi_-=\E[(c-np)^2\mathbf 1\{c<L\}]/\pi_n+\mu_q^2$, $\Xi=\max(np(1-p)q_0/\pi_n,\Xi_-)$, $\bar\varsigma=q_0p_0/\pi_n$, $\Theta_k=\E[\pi_n^{-2E}(2E)^k]$ with $E\sim\Bin(\binom a2,p)$, and $\kappa_a,\Theta,\delta$ as in
Proposition~\ref{prop:T1} with the same $M_0$.

\begin{lemma}[the three constants]\label{lem:explicit}
In the product model of the window, with $\theta=\max(\tau_J/\Lambda,\tau_J/(\omega_\varrho^2\Lambda),a\delta/(2\kappa_a\Theta))$,
\[
\sum_{u\in R}\E\Bigl[\frac{B_u}n\,\mathrm{Cov}\bigl(h(s_u+c_u),c_u\bigm|s_u\bigr)\Bigr]+\mathrm{Cov}\bigl(\E[T_1\mid\Gamma],\E[W\mid\Gamma]\bigr)\ge-(\hat\epsilon_1+\hat\epsilon_{\rm corr}+\hat\epsilon_\Gamma)\,a\,V,
\]
where
\begin{align*}
\hat\epsilon_{\rm corr}&=\sqrt{np(1-p)/\pi_n}\;\bar\varsigma\,K_2\sqrt{\Theta_2},\\
\hat\epsilon_\Gamma&=\sqrt{2\kappa_a\Theta/a}\;n\bar\varsigma\\&\quad\times\Bigl(2K_1^2\bigl(2a(a-1)p\,\pi_n^{-M_0}+\delta a^2\bigr)+\tfrac12K_2^2\bar\varsigma^2\Theta_4\Bigr)^{1/2},\\
\hat\epsilon_1&=\frac{np(1-p)}{4\pi_n}\,e_1^2,\\
e_1&=\frac{\Xi K_1+np(1-p)\,(e_\varrho+e_1'+e_2'+e_3'+e_4'+b_{n-1}(L-1)\sqrt{E_\eta/b_{m-1}(L)}/\pi_n)+\mu_q}{np(1-p)-\Xi_-},
\end{align*}
with $e_1'=(a-1)(p_0-p)K_2^\beta$,
$e_2'=\pi_{n-1}^{-1}\sum_{s\ge1}b_{a-1}(s)\sum_{y=(L-s)_+}^{L-1}b_{n-1}(y)\bigl(\sqrt{E_\eta/b_{m-1}(s+y)}+\sqrt{E_\eta/b_{m-1}(s+y+1)}\bigr)$,
$e_3'=(\pi_{n-1}^{-1}-1)\,g_*$, $e_4'=\bigl((1-p+p\pi_n^{-4})^{\binom a2}-1\bigr)^{1/2}\bigl(\tfrac2{\pi_n^2}(\tfrac{2\Lambda}{np(1-p)}+2(a-1)p\,b_{n-1}(L-2)^2\tfrac{E_\eta}{b_{m-1}(L)})+\tfrac{2(a-1)p}{\pi_n^2}g_*^2\bigr)^{1/2}$,
and $g_*=\sqrt{\Lambda/(np(1-p))}+b_{n-1}(L-1)\sqrt{E_\eta/b_{m-1}(L)}$. Each is a finite expression in $(m,a,p,L,J,M_0)$.
\end{lemma}

\begin{proof}
\emph{Mean shifts.} Given $\Gamma$ the entries of a column of $R$ towards $K$ are independent with means $p_u=\E[c\mid c\ge L-s_u]/n$. For $A=\{c\ge L\}\subset B=\{c\ge L-s\}$,
$\E[c\mid A]-\E[c\mid B]=\Pr[B\setminus A](\E[c\mid A]-\E[c\mid B\setminus A])/\Pr[B]\in[0,q_0np_0/\pi_n]$; so $p\le p_u\le p_0$, $\varsigma_u=p_0-p_u\in[0,\bar\varsigma]$, and $\varsigma_u=0$ unless $s_u\ge1$, which
happens for exactly $N_1$ vertices. Under the window law $Q$, $\E_Q[G]\le\E_{P^*}[\pi_n^{-N_1}G]\le\E[\pi_n^{-2E}G]$ for $G\ge0$ increasing in $N_1\le2E$, $E=|E(\Gamma)|$, since $dQ/dP^*\le\pi(0)^{-N_1}$
(proof of Proposition~\ref{prop:T1}).

\emph{$\epsilon_{\rm corr}$.} $b_u-b_*=\E_{\omega_\Gamma}Dh-\E_{\omega_*}Dh$ is a difference of $\E Dh(X+d_v)$ over two vectors of means for the $a-1$ rows $u'\ne u$. Its derivative in one mean
is $\E D^2h(X'+d_v)=\E[\varrho(D_{n-1})D^2h(X'+D_{n-1})\mathbf 1\{D_{n-1}\ge L\}]/Z$ with $X'$ a sum of $a-2$ Bernoulli variables with means in $[p,p_0]$ and $Z\ge\pi_{n-1}$, which Lemma~\ref{lem:stein}(ii) bounds by
$K_2\sqrt V$. So $|b_u-b_*|\le N_1\bar\varsigma K_2\sqrt V$, $\E_Q(b_u-b_*)^2\le\bar\varsigma^2K_2^2\Theta_2V$, and with $\E C_u^2\le\max_sM_s\Var_{P_R}h$ and $M_s\le\E[(c-np)^2\mid c\ge L-s]\le np(1-p)/\pi_n$,
Cauchy--Schwarz gives $|\E[(b_u-b_*)C_u]|\le\hat\epsilon_{\rm corr}V$.

\emph{$\epsilon_\Gamma$.} $\E[W\mid\Gamma]=n\Phi(p_{\mathbf u})$ with $\Phi$ the expectation of $\varphi$ at a sum of independent Bernoulli variables with means $p_u$, $u\in R$; $\Phi$ is multilinear. At
$p_u\equiv p_0$ every partial derivative equals $c_1=\E_{\nu}Dh$, $\nu$ the law of $X_*+d_v$ with $X_*$ a sum of $a-1$ variables of mean $p_0$, so $|c_1|\le K_1\sqrt V$ by Lemma~\ref{lem:stein}(i); and the second
derivatives are bounded by $K_2\sqrt V$ as above. Taylor's formula along the segment gives $\E[W\mid\Gamma]=n\Phi(p_0)-nc_1\sum_u\varsigma_u+nR_2$ with $|R_2|\le\frac12(\sum_u\varsigma_u)^2K_2\sqrt V\le\frac12N_1^2\bar\varsigma^2K_2\sqrt V$.
The sum $\sum_u\varsigma(s_u)$ is a function of $\Gamma$ of the form treated in the proof of Proposition~\ref{prop:T1}, so $\Var_Q\sum_u\varsigma_u\le\pi_n^{-M_0}\cdot2a\,\E_{P^*}\varsigma(s)^2+\delta(a\bar\varsigma)^2\le\bar\varsigma^2(2a(a-1)p\pi_n^{-M_0}+\delta a^2)$.
Hence $\Var_Q\E[W\mid\Gamma]\le n^2\bar\varsigma^2V(2K_1^2(2a(a-1)p\pi_n^{-M_0}+\delta a^2)+\frac12K_2^2\bar\varsigma^2\Theta_4)$; with $\Var_Q\E[T_1\mid\Gamma]\le2a\kappa_a\Theta V$ (proof of
Proposition~\ref{prop:T1}, the oscillation term absorbed by $\theta$), Cauchy--Schwarz gives $\hat\epsilon_\Gamma$.

\emph{$\epsilon_1'$.} It suffices to show $|\alpha-\beta|\le e_1\sqrt V$ for $\alpha=\E_{\omega_*}Dh$ and $\beta=\E_{\bar w}Dh$, since then $\bar M(\alpha-\beta)^2/4\le\hat\epsilon_1V$ with $\bar M\le np(1-p)/\pi_n$. For $\beta$:
$\bar M\beta=\E_Q\,\mathrm{Cov}(h(Z),c\mid s)$, and writing the conditional covariance with $\tilde h$, the Stein identity for $c\sim\Bin(n,p)$ applied to $\tilde h(s+y)\mathbf 1\{y\ge L-s\}$ gives
\[
\bar M\beta=\E_Q\Bigl[\frac{np(1-p)}{\pi(s)}\bigl(g(s)+b_{n-1}(L-s-1)\tilde h(L)\bigr)-(m_s-np)\E[\tilde h(Z)\mid s]\Bigr],\]
\[g(s)=\E[Dh(s+D_{n-1})\mathbf 1\{D_{n-1}\ge L-s\}],
\]
$m_s=\E[c\mid c\ge L-s]$. Hence $\bar M(\alpha-\beta)=(\bar M-np(1-p))\alpha+np(1-p)(\alpha-\E_Q[g(s)/\pi(s)])-np(1-p)\E_Q[b_{n-1}(L-s-1)/\pi(s)]\tilde h(L)+\E_Q[(m_s-np)\E[\tilde h(Z)\mid s]]$.
(a) $np(1-p)-\Xi_-\le M_s\le np(1-p)+np(1-p)q_0/\pi_n$ from $M_s=(np(1-p)-\E[(c-np)^2\mathbf 1\{c<L-s\}])/\pi(s)-(m_s-np)^2$ and $0\le m_s-np\le\mu_q$, and $|\alpha|\le K_1\sqrt V$.
(b) Split $\alpha-\E_Q[g(s)/\pi(s)]$ into five differences: $\alpha$ against the same expectation with $d_v\sim\beta_{n-1}$ (weight $\varrho/\E_{\beta}\varrho-1$, at most $e_\varrho\sqrt V$); the means $p_0$ against $p$ for
the $a-1$ rows (at most $e_1'\sqrt V$, by interpolation and Lemma~\ref{lem:stein}(ii) with $w\equiv1$); the threshold $D_{n-1}\ge L$ against $D_{n-1}\ge L-s$, which differ only on $\{L-s\le D_{n-1}<L\}$, where
$|Dh(j)|\le|\tilde h(j)|+|\tilde h(j+1)|$ and $|\tilde h(j)|\le(E_\eta V/b_{m-1}(j))^{1/2}$ (at most $e_2'\sqrt V$); the normalizations $1/\pi_{n-1}$ against $1/\pi(s)$, whose difference lies in
$[0,\pi_{n-1}^{-1}-1]$, with $g(s)=\E[DF_s(D_{n-1})]-b_{n-1}(L-s-1)\tilde h(L)$ and $\E_s\E[F_s(D_n)^2]=\E[\tilde h^2(\mathrm{Bin}(m-1,p))\mathbf 1\{\ge L\}]\le\Lambda V$ (at most $e_3'\sqrt V$); and $P^*$
against $Q$, $|\E_QG-\E_{P^*}G|\le(\Var_{P^*}(dQ/dP^*))^{1/2}(\E_{P^*}(G-G(0))^2)^{1/2}$ with $\Var_{P^*}(dQ/dP^*)\le\E[\pi_n^{-4E}]-1$ and the same bounds on $g$ (at most $e_4'\sqrt V$).
(c) $b_{n-1}(L-s-1)\le b_{n-1}(L-1)$ and $|\tilde h(L)|\le(E_\eta V/b_{m-1}(L))^{1/2}$. (d) $\E_Q|\tilde h(Z)|\le(\Var_{P_R}h)^{1/2}$, $Z$ having law $P_R$. Dividing by $\bar M\ge np(1-p)-\Xi_-$ gives $e_1$.
\end{proof}

In the regime take $J=\lceil\mu^2\rceil$ and $M_0=\omega(1+a^2p)$. Then $p_0/p=1+O(q_0)$, $\eta,q_0=k^{-\lambda+o(1)}$, $ap\to0$, so $\Lambda,E_\eta,\varrho_2\to1$, $\tau_J=e^{-\Omega(\mu^2\ln\mu)}$, and
$\zeta_0,\zeta_1=(1+o(1))b_{m-1}(L)^{-1/2}$; hence $K_1=(1+o(1))(np)^{-1/2}+k^{-\lambda/2+o(1)}$ and $K_2=(\sqrt2+o(1))/(np)+k^{-\lambda/2+o(1)}$. Reading off the leading terms,
\[
\hat\epsilon_{\rm corr}=O\Bigl(\frac{q_0\,(ap)(ap+\sqrt p)}{\sqrt\mu}\Bigr),\qquad \hat\epsilon_\Gamma=O\bigl(q_0\sqrt{\mu\,\kappa_a\,ap}\bigr),\]\[ \hat\epsilon_1=O\bigl(L^2b_{m-1}(L)/\mu+a^2pq_0+\mu^4\eta^2\bigr),
\]
all $k^{-c}$ for some $c>0$ when $\lambda>\frac13$ (the term $a^2pq_0=k^{1-3\lambda+o(1)}$ is the slowest, the same quantity that controls $\Theta$ in Proposition~\ref{prop:T1}). So
$\epsilon_\times\le(\hat\epsilon_1+\hat\epsilon_{\rm corr}+\hat\epsilon_\Gamma)/(1-\kappa_a\Theta)\to0$, with every constant written out, in the product model of the window and up to an oscillation term with coefficient
$a\theta$. Computed values of the three bounds are in Table~\ref{tab:lowspec}, row (k): $\hat\epsilon_1$ is $96$ to $480$ times the computed $\epsilon_1'$ for $m\ge10^3$ (and $1650$ times at $m=400$), and its largest part is the change of measure from $P^*$ to $Q$ ($e_4'$), which is of
order $(a^2pq_0)^{1/2}$; the bounds are explicit, not sharp.

The bounds above use the conditioned degree law of a vertex of $K$ through its monotone ratio to $\beta_{n-1}$, not a proxy.

\emph{Forced pairs.} The step of the assembled (L$_b$) that used independent binomial $e_v$ is $\Var\sum_{v\in K}\varphi(e_v)\le(1+o(1))\frac am\Var f$. In the product model the rows of $R$
towards $K$ are, given $\Gamma$, independent, and the row of $u$ is $\mu_p$ on $K$ conditioned on its sum $c_u\ge t_u:=L-s_u$, a uniform $c_u$-subset of $K$. The conditioning adds pairs
that the minimum degree forces; a monotone coupling isolates them. Let $U_u$ ($u\in R$) be independent uniform variables, independent of $\Gamma$ and of the pattern on $E(K)$, let
$c_u^0=F^{-1}(U_u)$ and $c_u=F^{-1}(q_u+(1-q_u)U_u)$, with $F$ the distribution function of $\Bin(n,p)$ and $q_u=F(t_u-1)$ (the quantile coupling of $\Bin(n,p)$ and its conditioning on
$\ge t_u$), let $X^0_u$ be a uniform $c^0_u$-subset of $K$ and $X_u=X^0_u\cup A_u$ with $A_u$ a uniform $(c_u-c^0_u)$-subset of $K\setminus X^0_u$. Then $X_u$ has the law of the row of $u$ given
$\Gamma$, the $X^0_u$ are independent $\mu_p$-rows independent of $\Gamma$ and of $E(K)$, and $e_v=e^0_v+a_v$ with $e^0_v=\sum_u\mathbf 1\{v\in X^0_u\}$ and $a_v=\sum_u\mathbf 1\{v\in A_u\}$, the forced pairs.
Write $\psi(e)=\Var h(e+d_v)$ and keep the notation of Lemmas~\ref{lem:stein} and~\ref{lem:explicit}, with $\omega=(1+\eta)^{J-L}$ and
\begin{gather*}
\xi_t^2=E_\eta\sum_{x\ge0}\frac{\min\bigl(1,\binom{a-1}xp_0^x\bigr)}{b_{m-1}(L+t+x)},\\
\kappa_{1,t}^2=\frac3{\pi_{n-1}^2}\Bigl(\frac{\omega^2s_t\Lambda}{np(1-p)}+\eta^2\varrho_2s_{t+1}\Lambda+b_{n-1}(L-1)^2\xi_t^2\Bigr),\\
\kappa_{2,t}^2=\frac6{\pi_{n-1}^2}\Bigl(\frac{\omega^2s_t\Lambda}{\binom{n+1}2p^2(1-p)^2}+\eta^2\varrho_2\bigl(4s_{t+1}+(3+\eta)^2s_{t+2}\bigr)\Lambda\\+b_{n-1}(L-1)^2\bigl((1+\eta)^2\xi_{t+1}^2+4\xi_t^2\bigr)+b_{n-1}(L-2)^2\xi_t^2\Bigr),
\end{gather*}
$\alpha_2=\mu_q+\E[(L-\Bin(n,p))_+^2]$, $\chi=\Xi+\mu_q$ and $R_a=((1-p)/(1-p_0))^a$.

\begin{proposition}[forced pairs]\label{prop:forced}
In the product model of the window, suppose $b_n(t)\ge\Pr[\Bin(n,p)<t]$ for $1\le t\le L$. Then for every $h$:
\begin{enumerate}
\item[(i)] the $e^0_v$, $v\in K$, are i.i.d.\ $\Bin(a,p)$, independent of the pattern on $E(K)$, and $\E\psi(e^0_v)\le R_a\,\E\psi(e_v)$;
\item[(ii)] $\Var\bigl(\sum_v\varphi(e_v)-\sum_v\varphi(e^0_v)\bigr)\le\epsilon_F\,a\,V$, where
\[
\begin{split}\epsilon_F={}&4\alpha_2\kappa_{1,0}^2+8\Bigl(p_0+\frac\chi{n-1}\Bigr)a\mu_q\Bigl(\kappa_{2,0}^2+\frac{a\mu_q}n(\kappa_{2,0}^2+\kappa_{2,1}^2)\Bigr)\\&+2K_1^2\mu_q^2\bigl(2(a-1)p\pi_n^{-M_0}+\delta a\bigr)+2a\mu_q^2\bar\varsigma^2K_2^2\Theta_2 ;\end{split}
\]
\item[(iii)] with $\varrho^2$ as in Proposition~\ref{prop:P2} and $c$ as in Proposition~\ref{prop:P1},
\[
\Var\sum_{v\in K}\varphi(e_v)\le\Bigl(\sqrt{\frac{\varrho^2R_a}{(1-\varrho^2)c}}+\sqrt{\epsilon_FC_V\frac an}\Bigr)^2\Var f,\qquad C_V=\frac{((1+\eta)p_0/p)^{J-L}R_a}{\kappa(1-\varrho^2)c},
\]
up to oscillation terms, with $\kappa$ as in Lemma~\ref{lem:deglaws}.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The coupling.} Since $F^{-1}(q+(1-q)U)$ has the law of $\Bin(n,p)$ conditioned on $\ge t$ and $c_u\ge c_u^0$, and a uniform $c^0$-subset extended by a uniform set of $c-c^0$ further
elements is a uniform $c$-subset, $X_u$ has the right law given $\Gamma$; and $c^0_u\sim\Bin(n,p)$ whatever $t_u$ is, so $X^0$ is a product of $\mu_p$-rows independent of $\Gamma$ and $E(K)$. The
hypothesis controls the size of $A_u$: the hazard $b_n(j)/\Pr[\Bin(n,p)\ge j]$ is nondecreasing ($\Bin(n,p)$ is log-concave), so for $j\ge t$ it is at least $b_n(t)\ge q$, which is
$F(j+1)\ge q+(1-q)F(j)$; hence $c-c^0\in\{0,1\}$ when $c^0\ge t$, and $c=t$ when $c^0<t$ (there $q+(1-q)U\le q(2-q)\le F(t)$). So
$\E[|A_u|^2\mid\Gamma]\le\E[c_u-c_u^0\mid\Gamma]+\E[(t_u-c_u^0)_+^2]\le\alpha_2$, and $\E[|A_u|\mid\Gamma]=n(p_u-p)\le\mu_q$.

(i) Given $\Gamma$, $e_v$ is a sum of independent Bernoulli variables with means $p_u\in[p,p_0]$; the likelihood ratio of a configuration under means $p$ against means $p_u$ is at most
$\prod_u(1-p)/(1-p_u)\le R_a$, so $\Pr[e^0_v=k]\le R_a\Pr[e_v=k\mid\Gamma]$ for every $k$ and $\Gamma$, and $\psi\ge0$.

(ii) Put the rows in a fixed order and let $\hat e_{uv}=\sum_{u'<u}\mathbf 1\{v\in X_{u'}\}+\sum_{u'>u}\mathbf 1\{v\in X^0_{u'}\}$. Exchanging the rows one at a time,
$\Delta:=\sum_v\varphi(e_v)-\sum_v\varphi(e^0_v)=\sum_u\Delta_u$ with $\Delta_u=\sum_{v\in A_u}D\varphi(\hat e_{uv})$, where given $\Gamma$ the set $A_u$ depends on row $u$ only and $\hat e_{u\cdot}$ on the other
rows only, each $\hat e_{uv}$ being a sum of $a-1$ independent Bernoulli variables with means in $[p,p_0]$. From $\varphi(e)=\E h(e+d_v)$, $d_v\sim\nu_K$, the Stein bound of the proof of
Lemma~\ref{lem:stein}(i), squared before averaging over $\hat e$, gives $\E[D\varphi(\hat e+t)^2]\le\kappa_{1,t}^2V$, and likewise $\E[D^2\varphi(\hat e+t)^2]\le\kappa_{2,t}^2V$ from (ii) (here the sums
$\E|\tilde h(\hat e+L+t)|^2\le\xi_t^2V$ replace $\zeta_t$). By symmetry in $v$, $\E[\Delta_u^2\mid\Gamma]\le\E[|A_u|\sum_{v\in A_u}D\varphi(\hat e_{uv})^2\mid\Gamma]\le\alpha_2\kappa_{1,0}^2V$.

Write $\Var\Delta=\E\Var(\Delta\mid\Gamma)+\Var\E[\Delta\mid\Gamma]$. Given $\Gamma$ the pairs $(X_u,X^0_u)$ are independent, so the Efron--Stein inequality~\cite{ES81} applies. Replacing the pair of row $u'$ by an
independent copy changes $\Delta_{u'}$, and changes each $\Delta_u$, $u\ne u'$, by $\sum_{v\in A_u}\delta_{u'v}D^2\varphi(\hat e^{-u'}_{uv})$ with $\delta_{u'v}\in\{-1,0,1\}$ the change of the entry of row $u'$ in
$\hat e_{uv}$; so $\Var(\Delta\mid\Gamma)\le\sum_{u'}(4\E\Delta_{u'}^2+\E\Xi_{u'}^2)$ with $\Xi_{u'}$ the second change. Given the other rows, the $\delta_{u'v}$ have
$\E\delta_{u'v}^2\le2p_0$ and $|\E\delta_{u'v}\delta_{u'z}|\le2|\mathrm{Cov}(x_{u'v},x_{u'z})|=2|M_{s}-np_{u'}(1-p_{u'})|/(n(n-1))\le2\chi/(n(n-1))$ for $v\ne z$ (zero for the product rows), so, splitting
$\Xi_{u'}$ by the order of $u$ and $u'$, $\E\Xi_{u'}^2\le8(p_0+\chi/(n-1))\E\sum_vG_v^2$ with $G_v=\sum_{u\ne u':v\in A_u}D^2\varphi(\hat e^{-u'}_{uv})$. By Cauchy--Schwarz in $u$, and bounding the entry of a
second row $w$ in $\hat e_{uv}$ by its two values so that $\mathbf 1\{v\in A_u\}$, $\mathbf 1\{v\in A_w\}$ and the rest are independent,
$\E\sum_vG_v^2\le\sum_u\E|A_u|\bigl(\kappa_{2,0}^2+\frac1n\sum_w\E|A_w|(\kappa_{2,0}^2+\kappa_{2,1}^2)\bigr)V\le a\mu_q\bigl(\kappa_{2,0}^2+\frac{a\mu_q}n(\kappa_{2,0}^2+\kappa_{2,1}^2)\bigr)V$.

For the mean, $\E[\Delta\mid\Gamma]=\sum_un(p_u-p)\,\E D\varphi(\hat e_{u\cdot})$. With $\Gamma_0$ the empty pattern, $|\E D\varphi(\hat e_{u\cdot})|\le K_1\sqrt V$ by Lemma~\ref{lem:stein}(i), and its change from
$\Gamma_0$ to $\Gamma$ is at most $N_1\bar\varsigma K_2\sqrt V$ by (ii). The first part is $\sum_u\beta_u\alpha(s_u)$ with $\alpha(s)=n(p_s-p)\le\mu_q$ and fixed $|\beta_u|\le K_1\sqrt V$; under $P^*$ the
covariances of the $\alpha(s_u)$ are nonnegative (proof of Proposition~\ref{prop:T1}), so its variance is at most $K_1^2V\Var\sum_u\alpha(s_u)$, and step (i) of that proof bounds this under $Q$ by
$K_1^2V\mu_q^2(2a(a-1)p\pi_n^{-M_0}+\delta a^2)$. The second part has second moment at most $(a\mu_q\bar\varsigma K_2)^2\Theta_2V$. Collecting the terms gives $\epsilon_F$.

(iii) $\Var\sum_v\varphi(e_v)\le(\sqrt{\Var\sum_v\varphi(e_v^0)}+\sqrt{\Var\Delta})^2$. By (i) the first sum has independent terms, and Proposition~\ref{prop:P2} (with $X=e^0_v$), (i) and
Proposition~\ref{prop:P1} give $\Var\sum_v\varphi(e^0_v)\le\frac{\varrho^2}{1-\varrho^2}n\E\psi(e^0)\le\frac{\varrho^2R_a}{1-\varrho^2}\sum_v\E\psi(e_v)\le\frac{\varrho^2R_a}{(1-\varrho^2)c}\Var f$. For the second,
Lemma~\ref{lem:deglaws} bounds $\Var_{P_R}h$ by $\kappa^{-1}(1+\eta)^{J-L}\Var_{P_K}h$; the law of $e_v+d_v$ is at most $(p_0/p)^{j-L}$ times that of $e^0_v+d_v$ at $j$; and
$\Var h(e^0_v+d_v)\le(1-\varrho^2)^{-1}\E\psi(e^0)\le(1-\varrho^2)^{-1}R_a\frac1nc^{-1}\Var f$. So $aV\le C_V\frac an\Var f$ up to oscillation terms.
\end{proof}

In the regime the hypothesis holds ($b_n(t)/\Pr[\Bin(n,p)<t]\approx\mu/t$), $\alpha_2\le\mu_q+L^2q_0=O(\mu q_0)$, $\kappa_{1,0}^2=(3+o(1))/\mu$, $\kappa_{2,t}^2=O(\mu^{-2})$ (up to $k^{-\lambda+o(1)}$ terms), $R_a,C_V\to1$, and
\[
\epsilon_F=O\bigl(q_0+(ap)\,q_0/\mu\bigr)\to0 ,
\]
so the display of the assembled window holds with $(1+o(1))$ in the product model without excluding forced pairs, and (L$_b$) at level $1$ holds with $b_1=4+o(1)$ up to oscillation terms.
Table~\ref{tab:lowspec}, row (l), gives $\epsilon_F$: $0.055$ at $(m,\mu)=(10^4,10)$, $1.5\cdot10^{-3}$ at $(10^4,14)$, $3.3\cdot10^{-5}$ at $(10^6,18)$, and $1.8$ (vacuous) at $(400,8)$; its first term, the
forced pairs within one row, is $60$ to $99\%$ of it (over $90\%$ for $m\ge10^4$). The constant enters $b_1$ through $\sqrt{\epsilon_F}$, which is $0.24$ at $(10^4,10)$ and $0.006$ at $(10^6,18)$.

\emph{Level $2$ and above.} Two exact statements settle the idealized walk at every level, with constants that do not depend on $S$, and weaken what
Proposition~\ref{prop:graded} asks of the couplings between levels; what remains at level $2$ in the true window is then isolated and computed.

\begin{lemma}[minimal covers]\label{lem:covercount}
A set $S$ of pairs has at most $2^c$ minimal vertex covers of size $c$. Hence, for $R$ a uniform $a$-subset of $U$ and $\rho=a/m<\frac12$,
\[
\Bigl(\frac{a-\tau}{m-\tau}\Bigr)^\tau\le\pi(S)\le\frac{(2\rho)^\tau}{1-2\rho},\qquad\tau=\tau(S).
\]
\end{lemma}

\begin{proof}
Branch on an uncovered pair: every cover contains one of its two ends. Given a minimal cover $C$ with $|C|=c$, follow from the root the branch that takes, at
each step, an end of the current uncovered pair that lies in $C$ (the lower-numbered one if both do). Each step adds a new vertex of $C$, so after at most $c$
steps no pair is uncovered; the set reached is a cover contained in $C$, hence equal to $C$ by minimality, and it is reached at depth exactly $c$. Distinct $C$
reach distinct nodes, and there are $2^c$ nodes at depth $c$. $R$ covers $S$ if and only if it contains a minimal cover, every minimal cover has at least $\tau$
vertices, and $\Pr[C\subseteq R]=(a)_c/(m)_c\le\rho^c$; summing, $\pi(S)\le\sum_{c\ge\tau}(2\rho)^c$. The lower bound is that of Proposition~\ref{prop:idealwalk}.
\end{proof}

Unlike the upper bound of Proposition~\ref{prop:idealwalk}, this one does not depend on $|V(S)|$, which matters because the invariant functions of a level
involve sets $S$ with $|V(S)|$ up to $m$. Since the functions of the rows of $V$ are spanned by the $\chi_S$ with $S\subseteq E_V$, that is, with $V$ a cover of $S$, the functions of at
most $d$ rows are spanned by the $\chi_S$ with $\tau(S)\le d$, and the level-$d$ subspace of the idealized walk is exactly the span of the $\chi_S$ with $\tau(S)=d$, for every $d$ and with or
without $\mathrm{Sym}(U)$-invariance. So:

\begin{corollary}[(L) for the idealized walk]\label{cor:idealL}
For the idealized walk $\Pi_0$ of Proposition~\ref{prop:idealwalk}, and also for one window of the unconstrained product model on invariant functions (Lemma~\ref{lem:onewindow}), the
levels $\mathcal H_d=\mathrm{span}\{\chi_S:\tau(S)=d\}$ are invariant, and the spectrum on $\mathcal H_d$ lies in
$\bigl[((a-d)/(m-d))^d,\ (2\rho)^d/(1-2\rho)\bigr]$. So (L$_a$) and (L$_b$) hold at every level with $a_d=((a-d)m/((m-d)a))^d$ and $b_d=2^d/(1-2\rho)$, the couplings between
levels are zero, and when $2^{d+1}\rho/(1-2\rho)<((a-d)m/((m-d)a))^d$ for $d<D$ Proposition~\ref{prop:graded} gives (L) in counting and in subspace form, with $\delta_d=0$.
\end{corollary}

\begin{proof}
$\Pi_0$ is diagonal in the Walsh basis with eigenvalues $\pi(S)$, and Lemma~\ref{lem:covercount} bounds them. For one window, an invariant $f=\sum_Sc_S\chi_S$ has $c_S$ constant on
$\mathrm{Sym}(U)$-orbits, and $\Var\E[f\mid E_R]=\sum_{S\text{ covered by }R}c_S^2$; within an orbit $O$ the fraction of sets covered by the fixed $R$ equals the probability that a uniform $R'$
covers a fixed $S\in O$, which is $\pi(S)$. Different levels have disjoint Walsh supports, so $\mathrm{Cov}(\E[f\mid E_R],\E[g\mid E_R])=0$ for $f,g$ in different levels.
\end{proof}

At level $1$ the bound gives $b_1=2/(1-2\rho)$, against the exact $2-O(\rho)$ of Lemma~\ref{lem:prodwindow}; at level $2$ it gives $4/(1-2\rho)$, attained to leading order by two
disjoint pairs, whose cover number is $2$ with four minimum covers. A triangle has three, so its eigenvalue is about $3\rho^2$.

The second statement concerns the hypothesis on couplings in Proposition~\ref{prop:graded}. Its proof uses (b) only through the bound $\|B_{dj}\|\le b_jr^{j-d}$ on the rescaled
blocks, that is, through $\|P_dHP_j\|\le b_j\rho^{j}$ for $d<j$; and Gershgorin needs only $\sum_{j\ne d}\|B_{dj}\|$ small. So (b) may be replaced by

\begin{itemize}
\item[(b$'$)] $\langle h,Hh\rangle\le b_d\rho^d\|h\|^2$ for $h\in\mathcal H_d$, and $\|P_jHP_d\|\le\beta_{jd}\,\rho^{(j+d)/2}$ for $j\ne d$,
\end{itemize}

with $\eta=\max_d\sum_{j\ne d}\beta_{jd}$ in (i) and (ii); the proof is unchanged. Part (iii) still needs $\delta_d=\|(1-P_d)HP_d\|/\rho^d$ small, which under (b$'$) is only
$O(\beta/\sqrt\rho)$; so (b$'$) gives (L) in counting form, and the subspace form needs the couplings below $\rho^d$ as before. The coupling of level $d$ to level $d-1$ may therefore be as large as a small constant times the
geometric mean $\rho^{d-1/2}$ of the two levels' scales, rather than $\rho^d$: at level $2$, $\|P_1\Pi P_2\|\le\beta\rho^{3/2}$ with $\beta$ small, against the $b_2\rho^2$ of (b). The
coupling of level $2$ to the constants is zero, since $\langle\mathbf 1,\Pi h\rangle_{Nw}=\langle\mathbf 1,h\rangle_{Nw}=0$.

\emph{Level $2$ in the true window.} By Lemma~\ref{lem:symsector} the invariant level-$2$ functions are sums $\sum_{u\ne v}h(\text{rows of }u,v)$, which depend on a pair through $x_{uv}$, the two
degrees and the codegree; they include the edge counts between degree classes, the counts of triangles and $4$-cycles (cover number $2$) and the products of
degree statistics, each after removing its components of level $0$ and $1$. By Lemma~\ref{lem:onewindow} and its polarization, the three quantities that
Proposition~\ref{prop:graded} with (b$'$) needs at level $2$ are window quantities: for $h$ of level $2$ and $g$ of level $1$, the ratio $\Var(\E[h\mid E_R])/\Var h$ (for (L$_a$) and
the first half of (b$'$)) and the correlation $\mathrm{Cov}(\E[g\mid E_R],\E[h\mid E_R])/(\mathrm{sd}\,g\,\mathrm{sd}\,h)$ (for $\beta_{12}$), all under the window law. A first set of runs (further ones are in Table~\ref{tab:level2})
gave them in the product model of the window, with $m=32$, $p=0.2$ ($np\approx6$), $a\in\{4,8\}$ and $L\in\{0,2,3\}$, are these.
\begin{enumerate}
\item[(1)] \emph{The quadratic bounds look as at level $1$.} Over an $8$-dimensional span of level-$2$ statistics, the window ratios lie in $[0.8,4.8]\rho^2$ with the constraints and in
$[0.8,2.6]\rho^2$ without them, inside the interval $[\rho_{(2)},4\rho^2/(1-2\rho)]$ of Corollary~\ref{cor:idealL} in every case; triangles and $4$-cycles give about $2.4\rho_{(2)}$ to $2.9\rho_{(2)}$.
\item[(2)] \emph{The coupling to level $1$ does not.} Without constraints the computed coupling is $0.11\rho^{3/2}$ ($a=8$) and $0.19\rho^{3/2}$ ($a=4$), which is the sampling error,
the true value being $0$. With them it is $0.29\rho^{3/2}$ and $0.34\rho^{3/2}$ at $L=2$, and $0.44$--$0.49\rho^{3/2}$ and $1.04$--$1.10\rho^{3/2}$ at $L=3$ (two seeds): it grows with $q_0$ (about $0.03$ at $L=2$
and $0.11$ at $L=3$), and, at $L=3$, by a factor above $2$ when $\rho$ is halved, so faster than $\rho^{3/2}$ decreases. The coupled level-$2$ direction is carried by the edges at
low-degree vertices (its correlation with the count of edges between vertices of degree at most $4$, and between those and vertices of degree at least $7$, is $0.6$ to $0.85$).
\end{enumerate}
So at these sizes the grading by the number of rows does not satisfy (b$'$) at level $2$ with a small $\beta_{12}$, although its quadratic part is in order. The coupling sits where
Lemma~\ref{lem:frozen} said it would: a row next to a vertex of degree near $L$ is kept only together with that vertex's row, so a function of the two rows partly behaves as
a function of one. A small $\beta_{12}$ is, however, more than (L) in counting form needs, as the next paragraphs show.

\emph{The coupling is capped, and only its angle matters.} Since $\Pi$ is positive semidefinite in $L^2(Nw)$, Cauchy--Schwarz in the form $\langle g,\Pi h\rangle^2\le\langle g,\Pi g\rangle\langle h,\Pi h\rangle$ bounds
the coupling of two levels by the geometric mean of their quadratic forms: for $g\in\mathcal H_1$ and $h\in\mathcal H_2$ with the quadratic bounds of (b$'$),
$|\langle g,\Pi h\rangle|\le\sqrt{b_1b_2}\,\rho^{3/2}\|g\|\|h\|$. So a coupling of order $\epsilon\rho\gg\rho^{3/2}$ is impossible once the quadratic bounds hold, and $\beta_{12}$ in (b$'$) is at most
$\sqrt{b_1b_2}$ times the \emph{angle}
\[
c_{12}=\sup\frac{|\langle g,\Pi h\rangle_{Nw}|}{\langle g,\Pi g\rangle_{Nw}^{1/2}\langle h,\Pi h\rangle_{Nw}^{1/2}}\in[0,1],\qquad g\in\mathcal H_1,\ h\in\mathcal H_2,
\]
which in one window (Lemma~\ref{lem:onewindow}) is the largest correlation between $\E[g\mid E_R]$ and $\E[h\mid E_R]$. Gershgorin needs $c_{12}$ small; the min--max principle needs only
$c_{12}<1$.

\begin{proposition}[graded spectra by angles]\label{prop:angles}
Let $H\ge0$ be self-adjoint on $\bigoplus_{j=0}^D\mathcal H_j$, let $0<\rho<1$, and suppose $a_j\rho^j\|f\|^2\le\langle f,Hf\rangle\le b_j\rho^j\|f\|^2$ for $f\in\mathcal H_j$ (for $j=D$ only the upper bound).
Let $c_{jk}$ be the angles of levels $j\ne k$ in the form $\langle\cdot,H\cdot\rangle$, as above, and for $0\le d<D$ put $c^-_d=\max_{j\le d}\sum_{k\le d,k\ne j}c_{jk}$, $c^+_d=\max_{j>d}\sum_{k>d,k\ne j}c_{jk}$,
$a^*_d=\min_{j\le d}a_j$ and $b^*_d=\max_{j>d}b_j$. If $c^-_d<1$ and $(1+c^+_d)b^*_d\rho<(1-c^-_d)a^*_d$, then $H$ has exactly $\dim\bigoplus_{j\le d}\mathcal H_j$ eigenvalues at least
$(1-c^-_d)a^*_d\rho^d$ and none in $\bigl((1+c^+_d)b^*_d\rho^{d+1},(1-c^-_d)a^*_d\rho^d\bigr)$, counted with multiplicity.
\end{proposition}

\begin{proof}
For $f=\sum_jf_j$ with $f_j\in\mathcal H_j$ put $x_j=\langle f_j,Hf_j\rangle^{1/2}$. Then $\langle f,Hf\rangle=\sum_jx_j^2+\sum_{j\ne k}\langle f_j,Hf_k\rangle$ and $|\langle f_j,Hf_k\rangle|\le c_{jk}x_jx_k\le c_{jk}(x_j^2+x_k^2)/2$, so
$(1-c)\sum_jx_j^2\le\langle f,Hf\rangle\le(1+c)\sum_jx_j^2$, with $c$ the largest row sum of $(c_{jk})$ over the levels that occur in $f$. On $V=\bigoplus_{j\le d}\mathcal H_j$ this gives
$\langle f,Hf\rangle\ge(1-c^-_d)\sum_{j\le d}a_j\rho^j\|f_j\|^2\ge(1-c^-_d)a^*_d\rho^d\|f\|^2$, and on $W=\bigoplus_{j>d}\mathcal H_j$ it gives $\langle f,Hf\rangle\le(1+c^+_d)b^*_d\rho^{d+1}\|f\|^2$. By the
Courant--Fischer principle $H$ has at least $\dim V$ eigenvalues $\ge(1-c^-_d)a^*_d\rho^d$ and at most $\operatorname{codim}W=\dim V$ eigenvalues $>(1+c^+_d)b^*_d\rho^{d+1}$.
\end{proof}

No coupling between levels needs to be small, only bounded away from collinearity; and the levels below $d$ enter only through $c^-_d$, the levels above only through
$c^+_d$. Since $\Pi\mathbf 1=\mathbf 1$ and $\langle\mathbf 1,\Pi f\rangle=\langle\mathbf 1,f\rangle=0$ on the other levels, $c_{0k}=0$; so at $d=1$, $c^-_1=0$, and the count of the level-$1$ eigenvalues needs the
quadratic bounds of level $1$ (proved in the product model of the window, Propositions~\ref{prop:P2}--\ref{prop:forced}) together with the upper quadratic bound and the angles on the levels above
$1$. At $d=2$ the new requirement is $c_{12}<1$. The proposition gives the counting form of (L) only; the subspace form still needs Proposition~\ref{prop:graded}(iii) or a substitute.

\emph{Where the angle comes from.} In the product model of one window the coupling has an exact expression that shows which constraint produces it.

\begin{lemma}[the coupling as a covariance inside $K$]\label{lem:couplingK}
In the product model of the window, with law $Q$, let $g=\sum_{x\in U}\gamma(\deg_Ux)$ be invariant of level $1$ and $h$ invariant with $\E_Q[hg']=0$ for every invariant $g'$ of level at most $1$.
Then
\[
\mathrm{Cov}_Q\bigl(\E[g\mid E_R],\E[h\mid E_R]\bigr)=-\E_Q\Bigl[\mathrm{Cov}\Bigl(h,\ \sum_{v\in K}\gamma(e_v+d_v)\Bigm|E_R\Bigr)\Bigr],
\]
the inner covariance over the pattern on $E(K)$ alone. In the unconstrained product model both sides vanish.
\end{lemma}

\begin{proof}
$\E[g\mid E_R]=T_1+\sum_{v\in K}\varphi(e_v)$, with $T_1=\sum_{u\in R}\gamma(\deg_Uu)$ and $\varphi(e)=\E\gamma(e+d_v)$, because the pattern on $E(K)$ is independent of $E_R$ under $Q$. Write $G_K=\sum_{v\in K}\gamma(e_v+d_v)$, so
$g=T_1+G_K$. Since $\E_Qh=0$ the covariance is $\E_Q[h\,\E[g\mid E_R]]=\E_Q[h(T_1+\sum_v\varphi(e_v))]$, and $\E_Q[hT_1]=-\E_Q[hG_K]$ by the orthogonality to $g$; so it equals
$-\E_Q[h(G_K-\sum_v\varphi(e_v))]$, and $G_K-\sum_v\varphi(e_v)$ has conditional mean zero given $E_R$. Without constraints the levels are Walsh levels (Corollary~\ref{cor:idealL}); a Walsh function
$\chi_S$, $\tau(S)=2$, and a star $\chi_T$ at $v\in K$ have $\mathrm{Cov}(\chi_S,\chi_T\mid E_R)\ne0$ only if $S\cap E(K)=T\cap E(K)\ne\emptyset$, and then the $E_R$-average of
$\chi_{S\cap E_R}\chi_{T\cap E_R}$ vanishes unless $S=T$, which the cover numbers exclude.
\end{proof}

So the angle is produced inside $K$: by the covariance, under the minimum-degree conditioning on $E(K)$ and for fixed rows of $R$, between a level-$2$ statistic and the degrees of
the vertices of $K$. The rest of this part of the section bounds it. The route has four steps: a decoupling lemma for degree-conditioned random graphs, an exact reduction of the angle to an $L^2(Q)$ correlation with
sums of single-row functions, an exact identity that turns that correlation into the bias of a lit removed set, and local estimates of the bias. Proposition~\ref{prop:level2angle} collects the result;
its hypotheses are the local estimates, which are sketched, not proved. The computations are in Table~\ref{tab:level2}.

\begin{lemma}[distant constraints barely move a local law]\label{lem:decouple}
Let $P$ be the product law with edge probability $p$ on the pairs of a set $K$, $|K|=n$, let $t_w\le L$ for $w\in K$, $A_w=\{d_w\ge t_w\}$ and $\mu=P(\cdot\mid\bigcap_wA_w)$. For $S\subseteq K$ let $Y_S$ be the
edges meeting $S$, $Z_S$ the number of edges of $Y_S$ with one end outside $S$, $\nu_S=P(\cdot\mid\bigcap_{v\in S}A_v)$, and
$\eta=\max_{0\le s<L}\Pr[\Bin(n-|S|-1,p)=s]/\Pr[\Bin(n-|S|-1,p)\ge s]$. Then on $\sigma(Y_S)$
\[
\bigl(\E_{\nu_S}(1-\eta)^{-Z_S}\bigr)^{-1}\le\frac{d\mu}{d\nu_S}\le(1-\eta)^{-Z_S}.
\]
\end{lemma}

\begin{proof}
$A_S=\bigcap_{v\in S}A_v$ is $\sigma(Y_S)$-measurable, so $d\mu/d\nu_S=F(Y_S)/\E_{\nu_S}F$ with $F(Y_S)=P(\bigcap_{w\notin S}A_w\mid Y_S)$. Given $Y_S$, the vertex $w\notin S$ has $z_w$ edges to $S$ and
$A_w=\{d'_w\ge t_w-z_w\}$, $d'_w$ its degree inside $K\setminus S$; so $F=\Phi(z)$, the probability that $G(K\setminus S,p)$ meets the thresholds $t_w-z_w$, and $\sum_wz_w=Z_S$. $\Phi$ is nondecreasing, so
$\Phi(z)\ge\Phi(0)$. Raise one coordinate: with $s=t_w-z_w-1$ and $C$ the event that the other vertices of $K\setminus S$ meet their thresholds,
$\Phi(z)/\Phi(z+e_w)=1-P(d'_w=s\mid d'_w\ge s,C)$ (equal to $1$ if $s<0$). Given $d'_w=j$ the edges at $w$ in $K\setminus S$ are a uniform $j$-set independent of the other edges, and $C$ is increasing, so
$P(C\mid d'_w=j)$ is nondecreasing in $j$ (a uniform $j$-set lies inside a uniform $(j+1)$-set). Hence the law of $d'_w$ given $C$ dominates $\Bin(n-|S|-1,p)$ in likelihood ratio, hence in hazard
rate, and $P(d'_w=s\mid d'_w\ge s,C)\le\eta$. So $\Phi(z)\le(1-\eta)^{-Z_S}\Phi(0)$, and the two bounds follow from $\Phi(0)\le F\le(1-\eta)^{-Z_S}\Phi(0)$.
\end{proof}

In the regime $\eta\le(1+o(1))\Pr[\Bin(n,p)=L-1]\le\bar q$, where $\bar q=\Pr[\Bin(m-1,p)<L]$, and $Z_S\approx|S|\mu$, so a set $S$ of bounded size sees the constraints outside it only through a density
$1+O(|S|\mu\bar q)$: the first order of the cluster expansion over vertices near the threshold, obtained without a convergence hypothesis. To first order the density is a tilt $e^{\theta Z_S}$ of the edges
leaving $S$, with $\theta$ the hazard of a neighbour at its threshold (Table~\ref{tab:level2}, row (f)).

\emph{The window law as a conditioned exchangeable law.} Let $Q'$ be the law of the pattern on $E(U)$ conditioned on minimum degree $L$ in $U$, the law of the $L$-core, which is exchangeable on $U$.
The window law conditions the rows of $R$ on total degree at least $L$ and the pattern on $E(K)$ on degree inside $K$ at least $L$, and the second implies total degree at least $L$ at the vertices
of $K$; so $Q=Q'(\cdot\mid R\text{ lit})$, with lit as in paragraph (R1). Given the unlabelled graph $G$, the labelling is uniform under $Q'$; so under $Q$ the law of $G$ is that of $Q'$ reweighted by
$N(G)$, the number of lit $a$-subsets, and given $G$ the set $R$ is uniform among the lit ones. Write $\Pr[x\in R\mid G,\text{lit}]=\rho(1+\xi_x)$ and $\Pr[u,v\in R\mid G,\text{lit}]=\rho_{(2)}(1+\xi_u)(1+\xi_v)(1+\iota_{uv})$,
with $\rho_{(2)}=a(a-1)/(m(m-1))$ and $\sum_x\xi_x=0$ exactly. The local estimates used below are these, on the typical graphs and up to factors $1+O(L\eta'+\eta'n_2(x)+D^8\eta'^2)$ from (CE) and
Lemma~\ref{lem:KP}; $F_L$ is the set of vertices of degree $L$, $N(F_L)$ the set of their neighbours, $r_x=|N(x)\cap R|$, and $\chi^2_x$ the chi-square distance of the law of $(\mathbf 1[x\in R],r_x)$ under a
lit set from that under a uniform set.
\begin{itemize}
\item[(LL)] (a) For $x\in N(F_L)$, $x\in R$ forces its degree-$L$ neighbour into $R$: $1+\xi_x=O(\rho)$ and $\chi^2_x=\rho(1+O(L\rho))$. (b) For $x\in F_L$, $x\notin R$ forces $r_x=0$: $\chi^2_x=L\rho(1+O(L\rho))$.
(c) At degree $L+1$ or next to it, $\chi^2_x=O(L^2\rho^2)$. (d) With $n_x\ge1$ neighbours in $N(F_L)$, $r_x$ is binomial on $\deg x-n_x$ places instead of $\deg x$: $\chi^2_x\approx\rho n_x/\deg x$. (e) Elsewhere
$\chi^2_x=O(L^4\rho^4)+\rho g^2$, where $g\approx|N(F_L)|/m=O(Lq_L)$ is the common normalization. For pairs, $\iota_{uv}=O(L\eta')$ except for the $O(\mu L\lambda_L)$ pairs linked through a vertex of degree
at most $L+1$, whose inclusion probability is still of order $\rho_{(2)}$ or smaller.
\end{itemize}
Summing, $\sum_x\chi^2_x\,w_x=O(L\lambda_L\rho)\,\bar w$ for weights $w_x$ of bounded size-bias ratio, the contributions of (a), (b) and (d) being of the same order. Two further inputs are used.
\begin{itemize}
\item[(N)] (non-degeneracy) For row terms $\Phi_x=\Phi(\mathbf 1[x\in R],r_x,\deg x)$ and $R$ a uniform $a$-subset, $\Var(F_R\mid G)\ge c_F\,D(\Phi)^2$ on the typical graphs, where
$D(\Phi)^2=\rho(1-\rho)D(A,B)^2+\sum_x\Var(P_{\ge2}\Phi_x)$: the first term is the level-one part modulo the null space defined in step 4 ($A,B$ from Lemma~\ref{lem:johnson}), the second the parts of
level at least $2$ of the single terms. Numerically $c_F$ is $0.34$ to $0.55$ (medians over graphs, minimum $0.25$) at $m=32$ to $128$ (Table~\ref{tab:level2}, row (j)).
\item[(S)] (sampling variance) Every $h\in\mathcal H_2$ has a kernel $H$, $h=\sum_{u\ne v}H_{uv}$ with $H_{uv}$ a symmetric function of the rows of $u$ and $v$, equivariant under $\mathrm{Sym}(U)$ (for instance
$H(x_{uv},\deg u,\deg v,\mathrm{cod}(u,v))$), whose statistic $X_R=\sum_{u\ne v\in R}H_{uv}$ satisfies $\E_Q\Var(X_R\mid G)\le C_S\,\rho_{(2)}\Var_Q(h)$, $R$ a uniform $a$-subset.
\end{itemize}
The conditional variance in (S) is exact in terms of the graph: with $\pi_j=a^{\underline j}/m^{\underline j}$, $S_2=\sum_{u\ne v}H_{uv}^2$, $r_u=\sum_vH_{uv}$ and $T_3=\sum_ur_u^2-S_2$,
$\Var(X_R\mid G)=2S_2(\pi_2-\pi_4)+4T_3(\pi_3-\pi_4)+h^2(\pi_4-\pi_2^2)$ (count the ordered pairs of pairs by their overlap). So (S) says that the across-graph variance of $h$ is at least a constant
times the within-graph sum of squares of its best kernel. The constant depends on the kernel and not only on $h$: kernels that differ by one whose total vanishes on every graph give the same $h$ and
different $S_2$. An earlier form of (S), with $\Var_Q(h)=2m(m-1)c_2(1+o(1))$ for the variance $c_2$ of one doubly centred pair term, is false: single kernels give ratios from $0.4$ to $12$
(Table~\ref{tab:level2}, row (i)). The best kernel has to be looked for: in a family without the edge kernel $x_{uv}(\mathbf 1[\deg u=L](\deg v-\mu)+\mathbf 1[\deg v=L](\deg u-\mu))$, the
codegree kernel at the degree-$L$ vertices, which represents nearly the same $h$, gives $C_S\approx5$. For a uniform $R$ under an exchangeable law, $\E[X_R\mid G]=\rho_{(2)}h$ for every kernel of $h$, so the bound of step 5 is
$a_2/\rho_{(2)}\ge(\rho_{(2)}+r(H))^{-1}$ with $r(H)=\E\Var(X_R\mid G)/(\rho_{(2)}\Var h)$, a ratio of quadratic forms in $H$ on the affine space of kernels of $h$ (a fixed kernel plus kernels whose total is $0$
or of level $1$); its minimum is the Schur complement that the numerics compute, and (S) is the statement that this minimum is bounded. To leading order in $\rho$ it reads
$\Var_Q(h)\ge C_S^{-1}\,\E_Q[2S_2(H)]$ for the best $H$: the across-graph variance of a pair sum is at least a constant times the within-graph sum of squares of its best kernel, a reverse Efron--Stein
inequality for pair sums on the $L$-core law. We have not proved it. The exact tests at $m=7$ and $8$ give the same picture: the step-5 route with the best $E_R$-measurable pair statistic recovers
$66$ to $100\%$ of $a_2$, and with an unoptimised kernel as little as $15\%$ (row (l)).

\begin{lemma}[(S) for the product law]\label{lem:Sproduct}
Let the pattern on $E(U)$ be $\mu_p$ (no constraints) and $h\in\mathcal H_2=\mathrm{span}\{\chi_S:\tau(S)=2\}$ invariant, $h=\sum_Sc_S\chi_S$. For a set $S$ of pairs let $c_2(S)$ be the number of pairs
$\{u,v\}$ of vertices that cover $S$, and put $H^*_{uv}=\frac12\sum_{S:\{u,v\}\text{ covers }S}c_S\chi_S/c_2(S)$ for $u\ne v$. Then $H^*$ is a symmetric, equivariant two-row kernel of $h$, and for
$X_R=\sum_{u\ne v\in R}H^*_{uv}$,
\[
\Var_{\mu_p}(X_{R_0})\le\rho_{(2)}\Var(h)\quad\text{for a fixed $a$-set $R_0$},\qquad\E\Var(X_R\mid G)\le\rho_{(2)}(1-\rho_{(2)})\Var(h),
\]
so (S) holds with $C_S=1-\rho_{(2)}$, and step 5 gives $\langle h,\Pi h\rangle\ge\rho_{(2)}\|h\|^2$, the bound of Corollary~\ref{cor:idealL} at level $2$.
\end{lemma}

\begin{proof}
Each $S$ with $\tau(S)=2$ is covered by $c_2(S)\ge1$ pairs, so $\sum_{u\ne v}H^*_{uv}=\sum_Sc_S\chi_S=h$; $H^*_{uv}$ depends only on the pairs that meet $u$ or $v$, and $c_S$ is constant on
$\mathrm{Sym}(U)$-orbits. For a fixed $R_0$, $X_{R_0}=\sum_Sc_S\chi_S\,n_{R_0}(S)/c_2(S)$ with $n_{R_0}(S)$ the number of covering pairs inside $R_0$, so by orthonormality of the $\chi_S$,
$\Var X_{R_0}=\sum_Sc_S^2(n_{R_0}(S)/c_2(S))^2\le\sum_Sc_S^2\,n_{R_0}(S)/c_2(S)$. Within an orbit the average of $n_{R_0}(S)$ is the expected number of covering pairs inside a uniform $a$-set, $c_2(S)\rho_{(2)}$;
so $\Var X_{R_0}\le\rho_{(2)}\sum_Sc_S^2=\rho_{(2)}\Var h$. By exchangeability $\Var_{(G,R)}X_R=\Var X_{R_0}$, and $\E[X_R\mid G]=\rho_{(2)}h$, so $\E\Var(X_R\mid G)=\Var X_{R_0}-\rho_{(2)}^2\Var h$.
In step 5, $\mathrm{Cov}(h,X_{R_0})=\sum_Sc_S^2n_{R_0}(S)/c_2(S)=\rho_{(2)}\Var h$ in the same way, which gives the last claim.
\end{proof}

The cover kernel is not of the form $H(x_{uv},\deg u,\deg v,\mathrm{cod}(u,v))$ used in the numerics, which is why (S) is stated for general two-row kernels. The proof uses the orthogonality of the
Walsh characters under $\mu_p$, which the constraints destroy. The construction itself survives them. Extend $h$ to all graphs (the pair-type and degree counts are defined on every graph), expand the
extension in the $\mu_p$-Walsh basis and form $H^*$ as above. Then $\sum_{u\ne v}H^*_{uv}=h$ holds pointwise, so the average of $X_R$ over the $a$-sets $R$ is $\rho_{(2)}h$ on every graph, and for every law of
the graph invariant under $\mathrm{Sym}(U)$, in particular $Q'$ and the window law,
\[
\E[X_R\mid G]=\rho_{(2)}h,\qquad\mathrm{Cov}(h,X_{R_0})=\rho_{(2)}\Var h ,
\]
by the exchangeability argument of the proof. (S) under the constraints therefore reduces to one inequality, $\Var X_{R_0}\le(\rho_{(2)}^2+C_S\rho_{(2)})\Var h$ under $Q'$, which we have not proved; the
constant depends on the extension, and we have used the natural one. Exactly, on the span of the pair-type counts $(x_{uv},\{\deg u,\deg v\},\mathrm{cod}(u,v))$ orthogonalised against the degree
counts, at $p=0.6$, $L=2$, the largest $C_S$ of the cover kernel is $1.68$, $1.09$, $1.00$, $0.88$ at $(m,a)=(6,2),(7,3),(8,3),(9,4)$, against $1-\rho_{(2)}=0.93$, $0.86$, $0.89$, $0.83$ without constraints,
where the computation reproduces Lemma~\ref{lem:Sproduct} with equality; the excess over $1-\rho_{(2)}$ is $0.74$, $0.23$, $0.11$, $0.05$. At $p=0.5$, $L=2$ and $p=0.6$, $L=3$ the values are larger
(row (n)). The identity $\mathrm{Cov}(h,X_{R_0})=\rho_{(2)}\Var h$ holds in these computations to $10^{-8}$. The numbers of row (i), which use kernels of the restricted form, are consistent with $C_S\to1$
there too.

The pair-type counts span the whole invariant part of $\mathcal H_{\le2}$: an invariant function in the span of the $\chi_S$ with $S$ covered by a pair is a sum over the pairs of a function of the pattern on
the $2m-3$ pairs meeting the pair, and up to $\mathrm{Sym}$ of the other $m-2$ vertices and the swap that pattern is $(x_{uv},\deg u,\deg v,\mathrm{cod}(u,v))$; a sum over the vertices of a function of the degree is
of the same kind. So the extensions of $h$ that keep the construction are $h$ plus combinations of pair-type counts that are constant on the $L$-core (the types with a degree below $L$, and the
relations that hold on the core). Minimising $\Var X_{R_0}$ over them is a Schur complement. Exactly, at $m=6$, $7$, $8$ ($30$ to $65$ free directions), the optimal extension lowers the largest $C_S$ by at
most $0.6\%$ (for example $1.6720$ against $1.6749$ at $m=6$, $p=0.6$, $L=2$), so the excess over $1-\rho_{(2)}$ is not a matter of the extension. At $m=6$ the bound $a_2/\rho_{(2)}\ge(\rho_{(2)}+C_S)^{-1}$ of
step 5 equals the exact $a_2$ to four digits.

\emph{No kernel of the two-row form does better.} Step 5 needs only an $E_R$-measurable statistic $X$ with large $\mathrm{Cov}(h,X)^2/\Var X$; the kernel condition $\sum_{u\ne v}H_{uv}=h$ is what makes the covariance computable. The
largest value over all statistics of the two-row form, $Y=\sum_{u\ne v\in R_0}H(x_{uv},\deg u,\deg v,\mathrm{cod}(u,v))$ plus degree counts over $R_0$, with no kernel condition, is a Schur complement, and exactly it
equals the bound of the cover kernel with the optimal extension, to four digits, in every constrained case at $m=6$, $7$, $8$: $a_2/\rho_{(2)}\ge0.814$, $0.717$, $0.667$ at $m=7$ and $0.905$, $0.838$,
$0.773$ at $m=8$ (for $(p,L)=(0.6,2),(0.5,2),(0.6,3)$), against the exact $a_2/\rho_{(2)}=0.995$ to $1.000$ on the pair-type span. Changing how the cover kernel shares a set among its covering pairs (uniformly over the
pairs of largest or of smallest total degree in the set, by set size $1$, $2$, $\ge3$, independently for every atom: $450$ and $648$ difference kernels at $m=7$, $8$) lowers $C_S$ by at most $0.3\%$, as it must
by the equality above. So the cover kernel, suitably extended, is already the best statistic of this form, and the gap between step 5 and the exact $a_2$ ($0.67$ to $0.91$ against $1.00$ here) is the
restriction to two-row statistics itself; it shrinks from $m=7$ to $m=8$ in all three cases. Proving (S) with constraints is therefore the same as proving that this best constant tends to $1-\rho_{(2)}$; no
other choice of kernel can give a better step 5.

\emph{The reverse Efron--Stein form.} For the cover kernel in the product law, $\E[2S_2(H^*)]=\sum_Sc_S^2/c_2(S)$ (each $\chi_S$ is shared by its $c_2(S)$ covering pairs, with coefficient $c_S/(2c_2(S))$ in each of the two orders), so
$\E[2S_2(H^*)]\le\Var h$: the reverse Efron--Stein inequality holds with constant $1$ without constraints. Under $Q'$, $\E[2S_2(H^*)]=\binom m2\Var X_{\{u,v\}}$ for a fixed pair, which the exact
enumeration gives directly (with $R_0$ a pair). On the pair-type span the largest ratio $\E[2S_2(H^*)]/\Var h$ is $1$ at $L=0$, as it must be, and $1.74$, $1.28$, $1.12$ at $m=6$, $7$, $8$ ($p=0.6$, $L=2$),
$2.28$, $1.48$, $1.22$ ($p=0.5$, $L=2$), $1.29$, $1.63$, $1.35$ ($p=0.6$, $L=3$); the optimal extension changes these by less than $1\%$. So the inequality holds at these sizes with constants $1.1$ to $2.3$,
falling towards $1$ in five of the six steps (row (n)).

\begin{lemma}[level one of a random subset]\label{lem:johnson}
Let $R$ be a uniform $a$-subset of $[m]$, $\rho=a/m$, $F$ a function of $R$ and $c_y=\E[F\mid y\in R]-\E[F\mid y\notin R]$. Then $\sum_yc_y=0$ and
\[
\Var F\ge\rho(1-\rho)\,\frac{m-1}m\sum_yc_y^2 .
\]
If $G$ is a graph on $[m]$ and $F=F_R=\sum_x\Phi(\mathbf 1[x\in R],r_x,\deg x)$ with $r_x=|N(x)\cap R|$, then $c_y=\hat c_y-\overline{\hat c}$ with
$\hat c_y=A(\deg y)+\sum_{x\sim y}B(\deg x)$, $A=\alpha-\kappa$ and $B=\beta-\kappa$, where $\alpha(d)$, $\beta(d)$ and $\kappa(d)$ are the differences $\E[\,\cdot\mid y\in R]-\E[\,\cdot\mid y\notin R]$ of the term
$\Phi_y$ when $\deg y=d$, and of $\Phi_x$ for $x\sim y$, respectively $x\not\sim y$, $x\ne y$, when $\deg x=d$. These are hypergeometric averages of $\Phi$ depending on $d$, $m$ and $a$ only, not on $G$.
\end{lemma}

\begin{proof}
The functions $\sum_y\lambda_y\mathbf 1_y$ with $\sum_y\lambda_y=0$ form the first harmonic space of the Johnson scheme, orthogonal to the constants and to the higher spaces; let $P_1F$ be the projection
of $F$ on it. Since $\mathbf 1_y-\rho$ lies in that space, $\mathrm{Cov}(F,\mathbf 1_y)=\mathrm{Cov}(P_1F,\mathbf 1_y)$. With $\mathrm{Cov}(\mathbf 1_x,\mathbf 1_y)=-\rho(1-\rho)/(m-1)$ for $x\ne y$, a function
$\sum\lambda_x\mathbf 1_x$ with $\sum\lambda_x=0$ has $\mathrm{Cov}(\cdot,\mathbf 1_y)=\rho(1-\rho)\frac m{m-1}\lambda_y$ and variance $\rho(1-\rho)\frac m{m-1}\sum\lambda_x^2$; and $\mathrm{Cov}(F,\mathbf 1_y)=\rho(1-\rho)c_y$,
whose sum over $y$ is $\mathrm{Cov}(F,|R|)=0$. So $P_1F=\frac{m-1}m\sum_yc_y\mathbf 1_y$ and $\Var F\ge\Var P_1F=\rho(1-\rho)\frac{m-1}m\sum_yc_y^2$. Given the status of $y$ the other members form a uniform
subset of $[m]\setminus\{y\}$ of size $a-1$ or $a$, and $\Phi_x$ depends on $\mathbf 1_x$ and on the members among the $\deg x$ neighbours of $x$; so the difference for $\Phi_x$ depends only on $\deg x$ and on
whether $y=x$, $y\sim x$ or neither. Summing, $c_y=\alpha(\deg y)+\sum_{x\sim y}\beta(\deg x)+\sum_{x\not\sim y,\,x\ne y}\kappa(\deg x)=\hat c_y+\sum_x\kappa(\deg x)$, and $\sum_yc_y=0$ fixes the constant.
\end{proof}

\begin{lemma}[the graph constant]\label{lem:cG}
Let $G$ be a graph on $[m]$ with $n_d$ vertices of degree $d$ for $d$ in the set $\mathcal D$ of degrees present, $h_d=dn_d$, $S=\sum_dh_d$ and $\nu=\sum_dd(d-1)n_d/S$. Let $E_{dd'}$ be the number of
ordered pairs $(y,x)$ with $y\sim x$, $\deg y=d$, $\deg x=d'$, and $M_{dd'}$ the number of paths $x\sim y\sim x'$, $x\ne x'$, with $\deg x=d$, $\deg x'=d'$. Put $E^\circ=hh^{\mathsf T}/S$, $M^\circ=\nu\,hh^{\mathsf T}/S$,
$Z^E=N^{-1/2}(E-E^\circ)H^{-1/2}$ and $Z^M=H^{-1/2}(M-M^\circ)H^{-1/2}$ with $N=\mathrm{diag}(n)$, $H=\mathrm{diag}(h)$, and let $Z$ be the symmetric block matrix with blocks $0$, $Z^E$, $Z^M$, compressed
to the subspace $\{(u,\beta):u\perp\sqrt n,\ \beta\perp\sqrt h\}$.
\begin{enumerate}
\item[(i)] For all $A,B$, with $\hat c$ as in Lemma~\ref{lem:johnson} and $u=N^{1/2}(\tilde A-\bar u)$, $\beta=H^{1/2}\tilde B$ (notation of step 4 below),
$\sum_y(\hat c_y-\overline{\hat c})^2=D(A,B)^2+\langle(u,\beta),Z(u,\beta)\rangle$ and $D(A,B)^2=|u|^2+|\beta|^2$. Hence the best constant in $\sum_y(\hat c_y-\overline{\hat c})^2\ge c_GD(A,B)^2$ is
$c_G=1+\lambda_{\min}(Z)\ge1-\|Z^E\|-\|Z^M\|$.
\item[(ii)] Let $\hat E_{yd}=|N(y)\cap\{\deg=d\}|$ and $\Xi_{yd}=\hat E_{yd}-\deg y\,h_d/S$. Then, exactly, $E-E^\circ=P^{\mathsf T}\Xi$ with $P$ the $m\times|\mathcal D|$ class indicator, and
$M-M^\circ=\Xi^{\mathsf T}\Xi-H+(hh^{\mathsf T}+hw^{\mathsf T}+wh^{\mathsf T})/S$ with $w=\Xi^{\mathsf T}(\deg y)_y$; on the compressed subspace the last three terms vanish, so $Z^M$ acts as
$H^{-1/2}(\Xi^{\mathsf T}\Xi-H)H^{-1/2}$, an empirical covariance of the $m$ rows of $\Xi H^{-1/2}$ against its mean.
\item[(iii)] Under $Q'$, given its degree sequence, $G$ is a uniform simple graph with that degree sequence. In the configuration model~\cite{Bol80} with the same degrees, maximum degree $\Delta$ and $S\ge16$,
$\E\|Z^E\|_F^2\le3|\mathcal D|^2\Delta/S$ and $\E\|Z^M\|_F^2\le C|\mathcal D|^2\nu(\Delta+\nu)/S$ with an absolute constant $C$ (for $Z^M$, with $M$ counted on the multigraph).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Write $B=b+\tilde B$ with $\sum_dh_d\tilde B(d)=0$, and $\tilde A(d)=A(d)+bd$. Then $\hat c_y=\tilde A(\deg y)+w_y$ with $w_y=\sum_{x\sim y}\tilde B(\deg x)$, and
$\sum_yw_y=\sum_dh_d\tilde B(d)=0$, so $\hat c_y-\overline{\hat c}=u_y+w_y$ with $u_y=\tilde A(\deg y)-\bar u$. Now $|w|^2=\sum_xd_x\tilde B(d_x)^2+\tilde B^{\mathsf T}M\tilde B$ and $\langle u,w\rangle=(\tilde A-\bar u)^{\mathsf T}E\tilde B$;
the products $E^\circ$ and $M^\circ$ annihilate $\tilde B$, since $h^{\mathsf T}\tilde B=0$. This gives the identity, and $(u,\beta)$ ranges over the whole compressed subspace as $(A,B)$ ranges over the
quotient by the null space. The bound follows from $|2\langle u,Z^E\beta\rangle|\le\|Z^E\|(|u|^2+|\beta|^2)$.
(ii) $E_{dd'}=\sum_{\deg y=d}\hat E_{yd'}$, and $\sum_{\deg y=d}\deg y\,h_{d'}/S=h_dh_{d'}/S$. For a simple graph the ordered pairs of distinct neighbours of $y$ give
$M=\hat E^{\mathsf T}\hat E-H$; write $\hat E=kh^{\mathsf T}/S+\Xi$ with $k=(\deg y)_y$ and $k^{\mathsf T}k=S(\nu+1)$, and expand. A vector $\tilde B$ with $h^{\mathsf T}\tilde B=0$ kills every term carrying a factor $h$.
(iii) The weight of a graph under $Q'$ is $p^e(1-p)^{\binom m2-e}$ times the indicator of the degree condition, a function of the degrees. In the configuration model $E_{dd'}$ ($d\ne d'$) is the number
of matched pairs between two disjoint sets of $h_d$ and $h_{d'}$ half-edges in a uniform matching of $S$ points: its mean is $h_dh_{d'}/(S-1)$, and its variance is at most its mean, because
$\E[X(X-1)]=h_dh_{d'}(h_d-1)(h_{d'}-1)/((S-1)(S-3))\le(\E X)^2$ when $h_d+h_{d'}\le S$. So $\E(E_{dd'}-E^\circ_{dd'})^2\le2h_dh_{d'}/S$ and $\E(Z^E_{dd'})^2\le2d/S$. The diagonal
$E_{dd}$ is twice the number of matched pairs inside one set, with the same bound on the variance and a bias at most $h_d/S$ in absolute value. Summing over $d,d'\in\mathcal D$ gives the bound for $Z^E$. For $Z^M$, $M_{dd'}$ is the sum over configurations $\gamma=(i,j,a,b)$ of four distinct half-edges, $i\ne j$ at a common
vertex, $a$ in class $d$, $b$ in class $d'$, of the indicator that $i$ is matched to $a$ and $j$ to $b$; there are at most $\nu Sh_dh_{d'}$ of them and each has probability $\pi_2=1/((S-1)(S-3))$, so
$\E M_{dd'}=M^\circ_{dd'}(1+O(1/S))+O(\nu\Delta(h_d+h_{d'})/S)$. In $\E M_{dd'}^2$, pairs $(\gamma,\gamma')$ asking for four distinct pairings have probability at most $\pi_2^2(1+12/S)$; pairs sharing exactly one
pairing are at most $8\Delta(h_d+h_{d'})$ per $\gamma$ (the centre of $\gamma'$ is the vertex of a half-edge of the shared pair, and one more half-edge at it and one in a class are free), each with probability
$\pi_2/(S-5)$; pairs sharing both pairings are at most $8$ per $\gamma$. Hence $\Var M_{dd'}\le\E M_{dd'}(8+8\Delta(h_d+h_{d'})/(S-5))+12(\E M_{dd'})^2/S$, and dividing by $h_dh_{d'}$, with $h_d\le S$,
$\E(Z^M_{dd'})^2\le C\nu(\Delta+\nu)/S$. Summing over $d,d'$ gives the bound for $Z^M$.
\end{proof}

Part (ii) explains the numbers of step 4: $c_G$ is the smallest singular value, squared, of $[F,\Xi H^{-1/2}]$ with $F$ the isometry from centred class-constant functions, and $(\Xi H^{-1/2})^{\mathsf T}(\Xi H^{-1/2})$ is a sum of $m$
nearly independent rank-one terms with mean close to the identity on the compressed subspace, which is the setting of the Marchenko--Pastur edges seen in Table~\ref{tab:level2}, row (h). In the regime the degrees are bounded by
$\Delta=O(\log m/\log\log m)$, and the configuration model is simple with probability bounded below when $\nu$ is bounded, so (iii) gives $\|Z\|\le\|Z^E\|+\|Z^M\|=O_P(|\mathcal D|\sqrt{\nu(\Delta+\nu)/S})\to0$ and $c_G\to1$ under $Q'$ (on the
simple graphs $M$ agrees with its multigraph count). The Frobenius bounds are loose: at $m=1024$ the measured $\|Z^M\|_F^2$ is $0.17$ against $|\mathcal D|^2\nu(\Delta+\nu)/S\approx7$. The graph law of the
window is $Q'$ reweighted by the number of lit subsets, and the transfer to it is not written.

\begin{proposition}[the level-$2$ angle, conditional]\label{prop:level2angle}
In the product model of the window, in the regime of Theorem~\ref{thm:seedcond}, assume (LL), (N) and (S). Then the level-$2$ lower quadratic constant in units of $\rho_{(2)}$ satisfies
\[
\frac{\langle h,\Pi h\rangle}{\rho_{(2)}\|h\|^2}\ge\frac{\bigl(1-O(\sqrt{Lq_L})\bigr)^2}{\bigl(\rho_{(2)}+C_S\bigr)\bigl(1+O(Lq_L)\bigr)}\qquad(h\in\mathcal H_2),
\]
and the angle between levels $1$ and $2$ satisfies, with $q_L=\Pr[\mathrm{Poi}_\mu=L]$ and $c_\eta$ as in Theorem~\ref{thm:seedcond},
\[
c_{12}\le C\sqrt{\frac{Lq_L}{\rho}}\,(1+o(1))=C\sqrt{\frac{\mu}{c_\eta-1}}\,(1+o(1)),
\]
with $C$ depending on $L$ and on the constants in (LL), (N) and (S). In particular $c_\eta=\mu^2$, which Theorem~\ref{thm:seedcond} allows, gives $c_{12}=O(\mu^{-1/2})\to0$, and Proposition~\ref{prop:angles}
then needs at $d=2$ only the quadratic bounds.
\end{proposition}

\begin{proof}[Proof sketch]
Steps 1, 2, the level-one bound of step 4 and the identities of step 5 are complete; the estimates in steps 3 to 5 rest on (LL), (N) and (S). \emph{Step 1: reduction to single-row functions.} Since the pattern on $E(K)$ is independent of $E_R$, for $g=\sum_x\gamma(\deg x)\in\mathcal H_1$,
$\Phi_g:=\E[g\mid E_R]-\E g=\sum_{u\in R}\gamma(\deg u)+\sum_{v\in K}\varphi(e_v)-\mathrm{const}$ with $\varphi(e)=\E\gamma(e+d_v)$: a sum of single-row functions of two types. Let $\mathcal T$ be the span of such sums in
$L^2(Q)$. Then $\langle g,\Pi h\rangle=\E_Q[\Phi_gh]=\langle P_{\mathcal T}h,\Phi_g\rangle$ and $\|\Phi_g\|^2=\langle g,\Pi g\rangle$, so
\[
c_{12}\le\sup_{h\in\mathcal H_2}\frac{\|P_{\mathcal T}h\|}{\langle h,\Pi h\rangle^{1/2}}\le\frac{\epsilon_{\mathcal T}}{\sqrt{a_2\,\rho_{(2)}}},\qquad\epsilon_{\mathcal T}=\sup_{h\in\mathcal H_2,\,F\in\mathcal T}\mathrm{corr}_Q(h,F),
\]
$a_2$ being the constant of the first display. \emph{Step 2: the lit bias.} For $F\in\mathcal T$, $F^{\rm sym}(G)=\E[F_R\mid G]$ with $R$ a uniform $a$-subset is a function of the degrees of $G$ (given
$x\in R$ the split of $\deg x$ between $R$ and $K$ is hypergeometric), hence an invariant function of level at most $1$, orthogonal to $\mathcal H_2$. So, exactly,
\[
\E_Q[hF]=\E_Q[h\,\Delta_F],\qquad\Delta_F(G)=\E[F_R\mid G,\text{lit}]-\E[F_R\mid G],\qquad\epsilon_{\mathcal T}\le\sup_F\frac{\mathrm{sd}_Q(\Delta_F^\perp)}{\mathrm{sd}_Q(F)},
\]
$\Delta_F^\perp$ the part of $\Delta_F$ orthogonal to the invariant functions of level at most $1$. The correlation vanishes for an exchangeable law; it is the bias that the lit condition puts on a random
removed set. \emph{Step 3: the bias.} Write $F_R=\sum_x\Phi_x$ with $\Phi_x=\Phi(\mathbf 1[x\in R],r_x,\deg x)$; for $u\in R$ the pair $(\deg_Ru,\deg_Ku)$ is $(r_u,\deg u-r_u)$ and for $v\in K$ the pair
$(e_v,d_v)$ is $(r_v,\deg v-r_v)$. Let $c_x$ be the most likely local configuration ($x\notin R$, $r_x=0$, of uniform probability $1-O(\mu\rho)$). By Cauchy--Schwarz against $c_x$,
$|\E_{\rm lit}\Phi_x-\E_{\rm unif}\Phi_x|^2\le\chi^2_x\,\Var_{\rm unif}\Phi_x\,(1+O(\mu\rho))$, and by (LL), with a factor $C_{\rm loc}$ for the dependence of nearby terms,
$\Var_Q(\Delta_F)\le C_{\rm loc}\,O(L\lambda_L\rho)\,\overline{\Var_{\rm unif}\Phi_x}$, the mean over the vertices of (a), (b) and (d). For the degree part ($\Phi$ independent of $r_x$) this is
$\Delta_F=\rho\sum_x\xi_x\psi(\deg x)$, $\psi=A-B$, carried by the $L\lambda_L$ vertices with $\xi_x\approx-1$. \emph{Step 4: the denominator.} By Lemma~\ref{lem:johnson}, exactly and for every $G$ and $a$, $\Var(F_R\mid G)\ge\rho(1-\rho)\frac{m-1}m\sum_y(\hat c_y-\overline{\hat c})^2$ with
$\hat c_y=A(\deg y)+\sum_{x\sim y}B(\deg x)$; no expansion in the memberships is needed, the second-order configurations being inside the hypergeometric averages $A$ and $B$. All $\hat c_y$ are equal for every
$G$ exactly on the null space $\{B\equiv b,\ A(d)=-bd+\mathrm{const}\}$, which is the identity $\sum_xr_x=\sum_{y\in R}\deg y$; on it the level-one part of $F_R$ vanishes. Off it, with $B=b+\tilde B$ ($\tilde B$
centred under the empirical size-biased degree law) and $\tilde A(d)=A(d)+bd$, let $D(A,B)^2=\sum_y(\tilde A(\deg y)-\overline{\tilde A})^2+\sum_x\deg x\,\tilde B(\deg x)^2$. The difference
$\sum_y(\hat c_y-\overline{\hat c})^2-D(A,B)^2$ is a bilinear form in the values on the degree classes whose matrices count edges and paths of length $2$ by the degrees of their ends; for independent degrees
these are products that annihilate the centred $\tilde B$, so $\sum_y(\hat c_y-\overline{\hat c})^2\ge c_GD(A,B)^2$, and Lemma~\ref{lem:cG} gives the best constant exactly: $c_G=1+\lambda_{\min}(Z)$, with $Z$ the
whitened deviation of the two count matrices from their products, a matrix in $D_{\rm cl}$ dimensions (twice the number of degree classes, less $2$) built from $m$ vertices. Numerically $c_G=(1-\sqrt{D_{\rm cl}/m})^2(1+o(1))$, the lower edge of a Wishart spectrum (the largest eigenvalue is below the upper edge $(1+\sqrt{D_{\rm cl}/m})^2$ and approaches it as $m$ grows)
(Table~\ref{tab:level2}, row (h)); so $c_G\to1$ as $m\to\infty$ with $D_{\rm cl}=O(\log m)$. Lemma~\ref{lem:cG}(iii) proves $c_G\to1$ under $Q'$, through the configuration model; the transfer from $Q'$ to the window law is not written. The parts of level
at least $2$: $P_{\ge2}F_R=\sum_xP_{\ge2}\Phi_x$, and the parts of different vertices are orthogonal under the product law except where their stars share two vertices, along an edge or through a $4$-cycle;
along an edge the shared coefficient is $\gamma(\deg x)+\gamma(\deg x')$ for the interaction $\gamma$ of $\mathbf 1_x$ with $r_x$, a form of the same kind. This gives (N) with $c_F$ of order
$c_G$ at level one; with the higher levels included the constant is computed in Table~\ref{tab:level2}, row (j), and the per-vertex variances in step 3, applied to $\Phi$ minus its nearest null element, are the terms of $D(\Phi)^2$. Where the lit condition freezes
$F_R$ (for instance $\beta=\mathbf 1_{d=L}$, $\alpha=0$, which vanishes on every lit set), $\Delta_F$ is a function of the degree counts and $\Delta_F^\perp=0$. Hence
$\epsilon_{\mathcal T}\le C\sqrt{Lq_L\rho}$. \emph{Step 5: $a_2$.} By Lemma~\ref{lem:symsector} $h=\sum_{u\ne v}H(x_{uv},\deg u,\deg v,\mathrm{cod}(u,v))$; the statistic $X=\sum_{u\ne v\in R}H(\cdots)$ is a
function of $E_R$, so $\langle h,\Pi h\rangle=\Var_Q\E[h\mid E_R]\ge\mathrm{Cov}_Q(h,X)^2/\Var_Q(X)$. For a uniform $a$-subset $\E[X_R\mid G]=\rho_{(2)}h$ exactly, so
$\mathrm{Cov}_Q(h,X)=\rho_{(2)}\Var_Q(h)+\E_Q[h\Delta_X]$ with $\Delta_X=\rho_{(2)}\sum_{u\ne v}((1+\xi_u)(1+\xi_v)(1+\iota_{uv})-1)H_{uv}$, which (LL) bounds by $|\E_Q[h\Delta_X]|=O(\sqrt{Lq_L})\rho_{(2)}\Var_Q(h)$ and
$\Var(\Delta_X)=O(Lq_L)\rho_{(2)}^2\Var_Q(h)$. Since $\E[X_R\mid G]=\rho_{(2)}h$, $\Var_Q(X)=\rho_{(2)}^2\Var_Q(h)+\E_Q\Var(X_R\mid G)$ for a uniform set, which (S) bounds by $\rho_{(2)}(\rho_{(2)}+C_S)\Var_Q(h)$; the lit condition and
$\Delta_X$ change it by a factor $1+O(Lq_L)$. Dividing $\mathrm{Cov}_Q(h,X)^2\ge(1-O(\sqrt{Lq_L}))^2\rho_{(2)}^2\Var_Q(h)^2$ by this gives the first display. \emph{Step 6.} By paragraph (R1) and the regime of Theorem~\ref{thm:seedcond}, $\bar q=\bar\ell/k\,(1+o(1))$, $\rho=(\eta k-\ell)/(k-\ell)$ and so
$\bar q/\rho=1/(c_\eta-1)+o(1)$ on the typical patterns, $Lq_L=(1+O(L/\mu))\mu\bar q$, and $\rho_{(2)}=\rho^2(1+O(1/a))$; combining steps 1 to 5 gives the second display.
\end{proof}

\emph{What is proved and what is not.} Lemma~\ref{lem:decouple}, the reduction of step 1, the identity of step 2 and the identities $\E[X_R\mid G]=\rho_{(2)}h$ and $\mathrm{Cov}_Q(h,X)=\rho_{(2)}\Var_Q(h)+\E_Q[h\Delta_X]$ are
proved. (LL) is what (CE) and the cluster expansion of Lemma~\ref{lem:KP} give on the typical graphs; its classes (a), (b) and (d) are confirmed by exact enumeration (Table~\ref{tab:level2}, row (e)),
but it is not written as a lemma with constants. Lemma~\ref{lem:johnson} makes the level-one part of (N) exact for every $G$ and $a$, so (N) at level one is the graph inequality $c_G>0$, which Lemma~\ref{lem:cG} proves under $Q'$ (with $c_G\to1$); the transfer to the window law is not written;
the level-$\ge2$ part of (N) and the frozen case are handled at the level of orders. (S) is proved without constraints, with $C_S=1-\rho_{(2)}$ (Lemma~\ref{lem:Sproduct}), and not with them, where it reduces to one variance inequality for the cover kernel (exactly $C_S=0.88$ to $2.21$ at $m=6$ to $9$, falling towards $1-\rho_{(2)}$ as $m$ grows, and not lowered by choosing the extension or the kernel: the optimally extended cover kernel is the best statistic of the two-row form; its reverse Efron--Stein form holds exactly with constants $1.1$ to $2.3$ at $m=6$ to $8$); on the $L$-core law its best constant over a family of $17$ kernels is $C_S=1.2$ to $1.4$
at $m=32$, $1.1$ to $1.2$ at $m=64$, and $1.0$ to $1.1$ at $m=128$ and $256$ (row (i)), the same under the window law; it falls towards $1.1$ and not clearly further. With $\rho_{(2)}$ this gives $a_2/\rho_{(2)}\ge0.69$ to $0.91$ for $h$ in the span of those kernels (the bound of step 5 holds direction by direction), not over the whole of level $2$. The values $0.68$ to $1.85$ measured directly are minima over the $14$ statistics, hence upper bounds for $a_2$; at $m=10$, where everything is exact, the minimum over the whole of level $2$ is $0.45$ to $0.75$ where the $14$ statistics give $1.58$ to $2.59$ (row (p)). The factor $\sqrt\mu$ in the second display is seen numerically: at fixed $c_\eta$ the angle
grows like $0.27\sqrt{Lq_L/\rho}$ for $\mu=6$, $10$, $14$ (below).

\emph{The ratio $\bar q/\rho$ and the choice of $c_\eta$.} The ratio $\bar q/\rho=1/(c_\eta-1)$ is the number of vertices below the threshold divided by the number of further vertices the seed removes.
The estimate after Lemma~\ref{lem:KP} originally took $a/m=(1+o(1))(L/\mu)q_L$, which is $c_\eta=2$ and $\bar q/\rho=1$; Theorem~\ref{thm:seedcond} now takes $c_*\le c_\eta\le k^{o(1)}$ with a fixed $c_*>2$. Every regime
estimate of the seed sections is stated up to factors $k^{o(1)}$: the leak bound and the errors of the expansion of $\ln N$ through $s^2=(L\eta')^2\lambda_L=c_\eta^2k^{1-3\lambda+o(1)}$, the class separation
through $m/a=k^{\lambda+o(1)}$, the thresholds $L(a+\ell+j)q_L\le k^{(1-\lambda)/2-\delta}$, the Kotecký--Preiss condition through $c_\eta\mu^5q_L$, and the first-order term through $\mu\sqrt\eta$. The conditions with fixed
constants ($L\eta'\le1$, $16L\eta'\to0$, $8pL\eta'\to0$) hold for $\eta\to0$, $\E[\beta/N]\approx n(\mu/k)^{L/2}/\eta$ and the condition $\ell\le\eta k$ only improve, and the three statements that assumed
$\eta k-\bar\ell\asymp\bar\ell$ (Proposition~\ref{prop:blockvar}, its use in the proof of Corollary~\ref{cor:V}, and Lemma~\ref{lem:typical}) now assume $\bar\ell\lesssim\eta k-\bar\ell\le k^{o(1)}\bar\ell$ and use only
$\eta'=k^{-\lambda+o(1)}$, $r_0=k^{\lambda+o(1)}$ and the relative variation of $N(\ell)/N(\ell+1)$, which improves to $O(C/((c_\eta-1)\sqrt{\bar\ell}))$. This audit is at the level of the exponents and of the conditions
listed, not a re-derivation of every proof. The cost of a large $c_\eta$ is a seed smaller by $\eta k=c_\eta\bar\ell$ vertices, still $o(k)$. The count at $d=1$ in Proposition~\ref{prop:angles} does not use
$c_{12}$, and none of this changes the thresholds in the phase diagram.

\emph{Numerical picture.} The computed angles (Table~\ref{tab:level2}) are suprema over finite families of statistics, hence lower bounds for $c_{12}$, and the sampling floor (the value without
constraints) is removed in quadrature. They follow $\sqrt{\bar q/\rho}$ for small windows (rows (a), (b)): at fixed $\bar q$ the angle grows as the window shrinks and tends to $1$ as $\rho$ decreases to $\bar q$,
which is why $c_\eta$ has to exceed $2$. Over larger families ($51$ and $65$ statistics), with every direction whitened by $\Var f$, the angles are dominated by the sampling floor ($0.26$ to $0.47$) at the
sample sizes used and are not used (row (c)); the values over the $14$ statistics do not depend on the cut. The quantities of steps 1 and 2 are computed directly: $\epsilon_{\mathcal T}$ is
$0.90$ to $1.02$ times $\sqrt{Lq_L\rho}$ with the scale-free cut, and the middle bound of step 1 is below $1$ (rows (d), (k)). The lower quadratic constant over the $14$ statistics, in units of $\rho_{(2)}$, is $0.68$ to $1.85$ with constraints,
against $0.77$ to $1.10$ without them, where the exact value is at least $1$ (row (g)); a minimum over a subspace of level $2$, it is an upper bound for $a_2$, not an estimate (row (p) and the audit below).

\emph{The factor $\sqrt\mu$.} At $m=40$ and $c_\eta\approx5$, with $(\mu,L,a)=(6,3,8)$, $(10,6,7)$, $(14,9,5)$, the factor $\sqrt{Lq_L/\rho}$ of the second display grows as $1.16$, $1.47$, $1.85$ while
$\sqrt{\bar q/\rho}$ stays at $0.49$. Over the $14$ statistics, with every level whitened by $\Var f$ and the $\Pi$-ratios cut at $0.3\rho_{(2)}$ and $0.1\rho$, the corrected angle is $0.32$, $0.40$, $0.50$,
that is $0.278$, $0.273$, $0.269$ times $\sqrt{Lq_L/\rho}$ (Table~\ref{tab:level2}, row (k)). The middle quantity of step 1 is $0.48$, $0.55$, $0.58$; the step from it to $\epsilon_{\mathcal T}/\sqrt{a_2\rho_{(2)}}$
($0.80$, $1.06$, $1.19$) loses a factor near $\sqrt3$, because the level-$2$ direction that attains $\epsilon_{\mathcal T}$ has $\Pi$-ratio $3.7$ to $4.0\,\rho_{(2)}$, against $a_2\approx1$ to $1.3$. So the factor $\sqrt\mu$
is real: the second display has the right dependence on $\mu$, and only its constant can be improved, to about $0.3$ in place of $C$ through the middle quantity. The choice $c_\eta=\mu^2$ of
Proposition~\ref{prop:level2angle} is therefore needed for $c_{12}\to0$, and at fixed $c_\eta$ the angle grows with $\mu$.

\emph{Exact tests, $m=7$ to $10$.} Enumerating all graphs on $m$ vertices gives $\Pi$ exactly on the invariant functions, with no sampling. The patterns of the pairs meeting $R$ are reduced modulo
$S_a\times S_{m-a}$ through the column multisets of the $a\times(m-a)$ block ($562$, $1280$, $47418$, $159\,748$ and $5208$ orbits at $(m,a)=(7,3),(8,3),(9,4),(10,4),(10,3)$, the last three counts also given by Burnside's
lemma; $5.2\cdot10^9$ and $1.1\cdot10^{10}$ graphs at $m=10$, enumerated by a streaming program that accumulates $\Pi$ per orbit and is checked against the earlier code at $m=7$ and $9$). Level $1$ is the degree counts, level $2$
the pair types $(x_{uv},\{\deg u,\deg v\},\mathrm{cod}(u,v))$, which span the whole invariant part of $\mathcal H_{\le2}$ (above), and level $3$ the triple types (edges in the triple, sorted degrees),
each orthogonalised against the levels below. Without constraints all angles are $0$, $b_1/\rho\le1.71$, $a_2/\rho_{(2)}\in[1,3.33]$, $a_3/\rho_{(3)}\in[1,8]$, and the Ritz values of $\Pi$ break exactly
at $\rho$ and $\rho_{(2)}$ at the level dimensions. With constraints, at $(p,L)=(0.6,2),(0.5,2),(0.6,3)$ (row (l)):
\begin{itemize}
\item $c_{12}$ tracks $\sqrt{\bar q/\rho}$ within a factor $1$ to $2.4$ and falls more slowly than it as $c_\eta$ grows (the factor is $2.4$ at $c_\eta=106$, $m=10$); it is $0.23$ to $0.37$ at $m=10$; $c_{13}$ stays below $0.23$;
\item $c_{23}$ is the largest angle (Figure~\ref{fig:angles}): $0.69$, $0.70$, $0.47$, $0.45$ at $m=7$ to $10$ for $(0.6,2)$, $0.80$, $0.83$, $0.63$, $0.65$ for $(0.5,2)$, and $0.82$, $0.61$, $0.64$ at $m=8$ to $10$ for $(0.6,3)$;
\item the lower constants at $m=10$ are $b_1/\rho\ge0.62$, $a_2/\rho_{(2)}\ge0.45$, $a_3/\rho_{(3)}\ge0.35$.
\end{itemize}
These are the only values of $c_{23}$ between complete lower levels; the Monte Carlo values of row (m) are angles between finite families and are discussed below.

\begin{figure}[!ht]
\centering
\resizebox{0.95\textwidth}{!}{\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[-{Stealth[length=4pt]},thick] (-0.3,0)--(8.0,0) node[below right,font=\footnotesize] {$m$};
\draw[-{Stealth[length=4pt]},thick] (-0.3,0)--(-0.3,4.7) node[above,font=\footnotesize] {angle};
\draw[black!40,dashed] (-0.3,4.20)--(7.8,4.20) node[right,font=\scriptsize,text=black!60,align=left] {angle $1$:\\no separation};
\draw (0.00,0)--(0.00,-0.1) node[below,font=\footnotesize] {7};
\draw (2.40,0)--(2.40,-0.1) node[below,font=\footnotesize] {8};
\draw (4.80,0)--(4.80,-0.1) node[below,font=\footnotesize] {9};
\draw (7.20,0)--(7.20,-0.1) node[below,font=\footnotesize] {10};
\draw (-0.3,0.00)--(-0.4,0.00) node[left,font=\footnotesize] {0};
\draw (-0.3,1.05)--(-0.4,1.05) node[left,font=\footnotesize] {0.25};
\draw (-0.3,2.10)--(-0.4,2.10) node[left,font=\footnotesize] {0.5};
\draw (-0.3,3.15)--(-0.4,3.15) node[left,font=\footnotesize] {0.75};
\draw (-0.3,4.20)--(-0.4,4.20) node[left,font=\footnotesize] {1};
\draw[hvtdark,thick] (0.00,2.90)--(2.40,2.94)--(4.80,1.97)--(7.20,1.89);
\filldraw[draw=hvtdark,fill=hvtdark] (0.00,2.90) circle (2.6pt);
\filldraw[draw=hvtdark,fill=hvtdark] (2.40,2.94) circle (2.6pt);
\filldraw[draw=hvtdark,fill=hvtdark] (4.80,1.97) circle (2.6pt);
\filldraw[draw=hvtdark,fill=hvtdark] (7.20,1.89) circle (2.6pt);
\draw[hvtdark,thick] (8.6,3.55)--(9.3,3.55); \filldraw[draw=hvtdark,fill=hvtdark] (8.95,3.55) circle (2.6pt); \node[anchor=west,font=\footnotesize] at (9.4,3.55) {$c_{23}$, $(p,L)=(0.6,2)$};
\draw[hvt,thick,dashed] (0.00,3.36)--(2.40,3.49)--(4.80,2.65)--(7.20,2.73);
\filldraw[draw=hvt,fill=hvt] (-0.09,3.27) rectangle (0.09,3.45);
\filldraw[draw=hvt,fill=hvt] (2.31,3.40) rectangle (2.49,3.58);
\filldraw[draw=hvt,fill=hvt] (4.71,2.56) rectangle (4.89,2.74);
\filldraw[draw=hvt,fill=hvt] (7.11,2.64) rectangle (7.29,2.82);
\draw[hvt,thick,dashed] (8.6,3.13)--(9.3,3.13); \filldraw[draw=hvt,fill=hvt] (8.86,3.04) rectangle (9.04,3.22); \node[anchor=west,font=\footnotesize] at (9.4,3.13) {$c_{23}$, $(p,L)=(0.5,2)$};
\draw[black!60,thick,densely dotted] (2.40,3.44)--(4.80,2.56)--(7.20,2.69);
\filldraw[draw=black!60,fill=black!60] (2.40,3.55)--(2.30,3.37)--(2.50,3.37)--cycle;
\filldraw[draw=black!60,fill=black!60] (4.80,2.67)--(4.70,2.49)--(4.90,2.49)--cycle;
\filldraw[draw=black!60,fill=black!60] (7.20,2.80)--(7.10,2.62)--(7.30,2.62)--cycle;
\draw[black!60,thick,densely dotted] (8.6,2.71)--(9.3,2.71); \filldraw[draw=black!60,fill=black!60] (8.95,2.82)--(8.85,2.64)--(9.05,2.64)--cycle; \node[anchor=west,font=\footnotesize] at (9.4,2.71) {$c_{23}$, $(p,L)=(0.6,3)$};
\draw[black,line width=4pt,opacity=0.35] (7.65,0.97)--(7.65,1.55);
\node[anchor=west,font=\scriptsize] at (7.80,1.51) {$c_{12}$ at $m=10$: $0.23$--$0.37$};
\draw[black!60,-{Stealth[length=4pt]}] (7.65,0.88)--(7.65,0.17);
\node[anchor=west,font=\scriptsize] at (7.80,0.42) {$c_{13}<0.23$};
\end{tikzpicture}}
\caption{\small Angles between the levels of the low spectrum of $\Pi$ with the constraints, from exact enumeration of all
graphs on $m=7$ to $10$ vertices (no sampling; row (l) of Table~\ref{tab:level2}). Lines: $c_{23}$, the angle between
levels $2$ and $3$, for the three choices of $(p,L)$. Grey bar and arrow: the range of $c_{12}$ and the bound on $c_{13}$
at $m=10$ over the same choices. Without constraints all three angles are $0$. The conjectured description (L) needs the
angles bounded away from $1$ as $m$ grows; $c_{23}$ is the largest and the one to watch: it falls from about $0.7$ to
$0.45$ at $(0.6,2)$ but stays near $0.6$ to $0.65$ at $(0.5,2)$ and $(0.6,3)$ by $m=10$. These are small sizes, and the
figure is numerical evidence for a conjecture, not a proof.}\label{fig:angles}
\end{figure}

\emph{Proposition~\ref{prop:angles} at these sizes.} With $D=3$ and the measured constants, the condition of Proposition~\ref{prop:angles} fails at every exact point, also without constraints, because
$\rho=a/m$ is $0.375$ to $0.44$: the critical value $\rho_{\rm crit}=(1-c^-_d)a^*_d/((1+c^+_d)b^*_d)$ is $0.25$ to $0.37$ without constraints ($d=1,2$) and $0.008$ to $0.052$ with them (row (o)). The
constrained loss sits in $b_3$. At $m=7$, $8$, $9$ the largest $\Pi$-ratio on level $3$ is $0.999$ to $1.000$ (against $0.14$ to $0.29$ without constraints); the direction keeps $87$ to $100\%$ of its
variance under the orthogonalisation ($m=7$), so it is not an artefact of the whitening. It is a count of triples of vertices of degree exactly $L$: triangles of degree-$2$ vertices at $L=2$ (correlation
$0.91$ to $0.92$ with that count), triangles and paths of degree-$3$ vertices at $L=3$. These are the structures the constraint makes rigid, and with few patterns left in $K$ their count is nearly
determined by the pattern meeting $R$. At $m=10$ the largest ratio falls to $0.71$ and $0.73$ at $L=2$ (the top direction is now the count of $2$-paths of degree-$2$ vertices, and no direction dominated by the triangle count is among the top two) and stays at $0.97$ at $L=3$, where $m=10$ is still small relative to $L$. Accordingly $\rho_{\rm crit}$ at $(0.6,2)$ rises from $0.047$ to $0.052$ ($d=1$) and from $0.038$ to $0.043$
($d=2$) between $m=9$ and $10$, with $a=4$ fixed. The Ritz values have no gap with constraints (the value at the level-$1$ dimension is $0.57$ to $0.98$). \emph{A smaller window at $m=10$.} With $a=3$ ($\rho=0.3$, the smallest window ratio reachable exactly; $1.1\cdot10^{10}$ graphs) the picture moves towards the graded one. At $(p,L)=(0.6,2)$ ($c_\eta=80$) the
largest level-$3$ ratio is $0.153=5.7\rho^3$ (against $0.71$ at $a=4$ and $2.5\rho^3$ without constraints), so there is no rigid direction; the Ritz values at the level dimensions are $0.305$, $0.292$
(around $\rho=0.300$) and $0.062$, $0.062$ (against $\rho_{(2)}=0.067$), so the spectrum breaks at both level boundaries; and $\rho_{\rm crit}$ is $0.094$ ($d=1$) and $0.075$ ($d=2$), a third and a quarter of
$\rho$, against $0.13$ and $0.11$ of $\rho$ at $a=4$. At $(0.5,2)$ the largest ratio is $0.197$ and $\rho_{\rm crit}=0.052$, $0.030$; at $L=3$ it is $0.599$, with threshold-degree structures again, and
$\rho_{\rm crit}=0.016$, $0.009$. The angles are larger than at $a=4$: $c_{12}=0.30$, $0.49$, $0.46$ and $c_{23}=0.65$, $0.82$, $0.82$, with $c_{13}=0.12$ to $0.26$. So the counting form of (L) cannot be tested at
$m\le10$: it needs $\rho$ well below these values, as in Table~\ref{tab:lowspec}, rows (k) and (l), where $a=\sqrt m$ and $\rho\to0$.

\emph{Level $3$ by Monte Carlo, and what it can measure.} The Monte Carlo of row (m) uses the $14$ level-$2$ statistics and $40$ level-$3$ candidates (triangles and $2$-paths by degree class, products of
class counts) orthogonalised against them. Since the $14$ statistics do not span level $2$, a level-$3$ candidate keeps a component in the true level $2$, whose $\Pi$-ratio is of order $\rho^2$, not $\rho^3$.
This shows: at $m=64$, $a=8$, $\mu=10$ without constraints (product law, where Corollary~\ref{cor:idealL} gives $b_3\le2^3/(1-2\rho)=10.7$ for the true level $3$) the largest level-$3$ ratio is $96.7\rho^3$.
So these runs cannot measure $b_3$, nor test Proposition~\ref{prop:angles}, in the regime; the earlier reading of a top ratio $0.29$ at $m=32$ as noise around the true value is withdrawn. A test would need the
complete level $2$, the pair types, about $10^3$ statistics at $m=64$, and far more samples. What the $m=64$ run does show ($a=8=\sqrt m$, $L=3$, $c_\eta=82$, $10\,000\times81$ samples) is that the
constraint leaves levels $1$ and $2$ unchanged within the floor: $a_1/\rho=0.90$, $a_2/\rho_{(2)}=0.92$, $c_{12}=0.19$, against $0.91$, $0.92$, $0.21$ without it (row (o)). The same caveat applies to the
angles of row (m): their floors at $L=0$ ($0.27$ to $0.43$) are mostly this contamination, so the corrected values are angles between finite families, not between levels. Read that way, the eight points at
$m=32$ and $48$ fall with the window size ($a^{-1.5}$ fits them with $R^2=0.67$; $\bar q/\rho$ adds little; adding $m$ gives $a^{-1.65}m^{1.10}$, $R^2=0.85$, from eight points), and none exceeds $0.85$.

\emph{Audit of the Monte Carlo families against the exact data.} The $14$ window statistics are combinations of pair-type and degree counts (triangles $=\sum_{u<v}x_{uv}\,\mathrm{cod}(u,v)/3$, $4$-cycles
$=\sum_{u<v}\binom{\mathrm{cod}(u,v)}2/2$, edges between degree classes, products of class counts), so at $m=10$, $a=4$ their span can be compared exactly with the whole of level $2$: after level $1$ is removed
they span $8$ dimensions, against $105$ to $164$ (row (p)). With constraints, at $(p,L)=(0.6,2),(0.5,2),(0.6,3)$:
\begin{itemize}
\item the angle with level $1$ over the $14$ is $0.135$, $0.164$, $0.168$, against the true $c_{12}=0.229$, $0.369$, $0.372$. The family angles of rows (a) to (c) and (k) are lower bounds for $c_{12}$, and here they are low by a factor $1.7$ to $2.3$;
\item the smallest $\Pi$-ratio over the $14$ is $1.58$, $2.11$, $2.59$ times $\rho_{(2)}$, against the true $a_2/\rho_{(2)}=0.75$, $0.51$, $0.45$ ($1.15$ against $1$ without constraints). The values of row (g) are upper bounds for $a_2$ and can exceed it several-fold;
\item level $3$ orthogonalised only against the $14$ has angle $0.25$ to $0.45$ with level $1$ (true $c_{13}=0.07$ to $0.13$), and its angle with the $14$ is $0.35$ to $0.47$ (true $c_{23}=0.45$ to $0.65$). Without constraints that angle is $0.22$ where the true value is $0$: the floor of row (m) appears from the contamination alone, with no sampling.
\end{itemize}
The largest level-$3$ ratio moves little at $m=10$ ($8.1\rho_{(3)}$ against $6.3\rho_{(3)}$ without constraints), because at $\rho=0.4$ the ratios $\rho^2$ and $\rho^3$ are close; at $m=64$, $\rho=1/8$, the same mechanism gives $96.7\rho^3$.
So the Monte Carlo rows (a) to (c), (k) and (m) give angles between subspaces, which are lower bounds for $c_{12}$ (and, for row (m), neither bound for $c_{23}$), and row (g) gives upper bounds for $a_2$. The findings that
rest on lower bounds for $c_{12}$ stand: the growth like $\sqrt{\bar q/\rho}$ and the factor $\sqrt\mu$ are seen in a lower bound, so the true angle is at least as large. No Monte Carlo row supports a lower bound on $a_2$;
the only lower bounds on $a_2$ in the tables are exact (row (l)) or come from step 5 on a stated family (rows (i), (n)). Rows (d), (h) and (j) compute other quantities ($\epsilon_{\mathcal T}$, $c_G$, the constant of (N)) and do
not depend on an ordering of levels, but each is a value over its stated family. Table~\ref{tab:lowspec} is not affected: its rows (c), (e) to (h) use only level $1$, which the degree counts span.

\emph{Routes that did not work.} (i) A bound $c_{12}\le C\sqrt{\bar q}$ uniform in $\rho$, which the first runs suggested at $\rho\approx0.19$, is contradicted by the runs at fixed $\bar q$. (ii) Splitting a
level-$2$ statistic into a representative centred at the conditioned edge density plus a level-$1$ remainder gives $c_{12}\le c_r+(1+c_r)\sqrt{b_1/a_2}\,R/\sqrt{\rho(1-R^2)}$, with $R$ the correlation of the
representative with level $1$ (computed $1.0$ to $1.7\sqrt{\bar q}$, and growing with $m$ if the representative is centred at $p$ instead) and $c_r$ its own window angle; the bound is $1.2$ to $2.2$ at
$c_\eta\approx5$ and $10$, because Cauchy--Schwarz loses a factor $3$ to $5$ and $c_r$ is itself of order $\sqrt{\bar q/\rho}$. (iii) A two-vertex identity, with the levels taken by pair-centring under the product
law, gives the factor $\sqrt{q_v}$ for one pair but compares with the wrong level-$2$ space; steps 1 and 2 replace it.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lp{0.27\textwidth}p{0.58\textwidth}@{}}
\toprule
 & Statement & Computed \\
\midrule
(a) & Prop.~\ref{prop:idealwalk} & spectrum of $\Pi_0$ equals $\{\pi(S)\}$ to $5\cdot10^{-15}$ for $(m,a,p)=(4,1,0.3),(5,1,0.2),(5,2,0.4)$\\
(b) & Prop.~\ref{prop:graded} & $180$ random graded matrices, five levels: (i) in all; at $\rho=0.02$ separation in $42$ of $60$, counts exact, $\sin\Theta\le0.993$ times the bound\\
(c) & window fraction, (L$_b$) & largest fraction over degree statistics $\div\,a/m$: $2.17$--$2.68$ ($L=2,3$); $1.87$--$2.04$ at $L=0$ against exact $1.87$--$2.00$\\
(d) & Prop.~\ref{prop:P2} & $\varrho^2\div a/(a+n-1)$: $1.08$--$1.36$; bound (i) holds in $20$ of $20$, at $1.4$--$2.8$ times; \cite{DKS01} reproduced without conditioning\\
(e) & Prop.~\ref{prop:P1} & worst constant $c$: $0.947$ at $L=0$ (exact $0.9474$), $0.958$--$0.986$ at $L=2,3$\\
(f) & Lem.~\ref{lem:deglaws}, Prop.~\ref{prop:T1} & $\max_jP_R/P_K$: $1.27$--$4.21$; $\max_h\Var_{P_R}h/\Var_{P_K}h$: $1.26$--$3.94$; $\max_h\Var T_1/\sum\Var$: $1.03$--$1.28$, below $1+a/(m-1)$\\
(g) & Lem.~\ref{lem:kappa} & $\kappa_a=0.0098$--$0.0277$ against bounds $0.016$--$0.064$ and $a/n=0.0101$--$0.0309$ (four regime-like cases); formula for $\kappa^0$ exact in eight; $1+2\kappa_a$ above the observed ratio in twelve\\
(h) & Prop.~\ref{prop:La1} & $\min_h\mathrm{Cov}(T_1,W)/\Var T_1$: $-0.035$ to $-0.002$; smallest window fraction $\div\,a/m$: $0.94$--$0.99$ at $L=0$, $0.48$--$0.73$ at $L=3$\\
(i) & Lem.~\ref{lem:crossterm}, pointwise & $\epsilon_1$: $0.0228$ to $0.0034$ for $m=400$ to $3\cdot10^4$ at $\lambda=\frac12$, matching $ap/(2\mu)$; $0.020$--$0.169$ in the small cases, above the observed cross term\\
(j) & Lem.~\ref{lem:crossterm}, averaged & $\epsilon_1'\div\mu q_0$: $0.010$--$0.046$ in nine cases; $6.4\cdot10^{-4}$ at $m=3\cdot10^4$; $1.2\cdot10^{-6}$ at $\mu=18$\\
(k) & Lem.~\ref{lem:explicit} & $a=\sqrt m$, $L=3$, $\theta\le10^{-6}$: $(\hat\epsilon_1,\hat\epsilon_{\rm corr},\hat\epsilon_\Gamma)=(0.17,3.1\cdot10^{-5},1.6\cdot10^{-3})$ at $(m,\mu)=(10^4,10)$, $(5.5\cdot10^{-3},1.0\cdot10^{-6},4.6\cdot10^{-5})$ at $(10^4,14)$, $(1.4\cdot10^{-4},3.3\cdot10^{-10},1.5\cdot10^{-7})$ at $(10^6,18)$; vacuous ($\hat\epsilon_1=3.7$) at $(400,8)$\\
(l) & Prop.~\ref{prop:forced} & $\epsilon_F$ ($a=\sqrt m$, $L=3$): $1.8$ at $(m,\mu)=(400,8)$; $0.055$ at $(10^4,10)$; $1.5\cdot10^{-3}$ at $(10^4,14)$; $4.8\cdot10^{-5}$ at $(10^4,18)$; $3.3\cdot10^{-5}$ at $(10^6,18)$\\
(m) & Cor.~\ref{cor:idealL}, Prop.~\ref{prop:level2angle} & level $2$: Table~\ref{tab:level2}\\
\bottomrule
\end{tabular}
\caption{\small Numerical checks for Section~\ref{sec:seed-lowspec}. Rows (c), (e)--(h): product model of the window, minimum degree $L$ imposed on the vertices of $R$ and in $K$,
$(m,p)\in\{(24,0.25),(32,0.2),(40,0.15)\}$ (and $n$ up to $60$ in (d), (e)), $a\in\{1,2,4,8\}$, $6\cdot10^4$ to $2\cdot10^5$ samples and two seeds per setting; extremal values over test functions are top or
bottom generalized eigenvalues on the degree counts $m_j$, restricted to well-populated degrees. Rows (g), (i), (j), (k): exact computation from the definitions, with the conditioned degree
laws replaced by truncated binomials; ``regime-like'' means $m$ from $400$ to $3\cdot10^4$, $\mu=8$ to $18$, $a=m^{1-\lambda}$, $\lambda\in\{0.4,0.5\}$. Small sizes: $ap$ is $0.3$ to $2$ in rows (c), (f), (h), against $ap\to0$ in the regime. Rows (c), (e), (h) were recomputed with every form whitened: (c) is reproduced ($2.18$--$2.69$; controls $1.85$--$1.98$ against the exact $1.87$--$2.00$); (e) is reproduced up to the Monte Carlo bias of the whitened estimator ($0.93$--$0.94$ at $L=2,3$, with the $L=0$ control at $0.926$ against the exact $0.947$); (h) is reproduced where two seeds agree ($0.53$, $0.73$), and elsewhere the smallest fraction is dominated by sampling noise at $2\cdot10^4$ samples.}\label{tab:lowspec}
\end{table}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lp{0.2\textwidth}p{0.66\textwidth}@{}}
\toprule
 & Quantity & Computed (product window; $\bar q=\Pr[\Bin(m-1,p)<L]$; corrected values have the floor at $L=0$ removed in quadrature) \\
\midrule
(a) & angle $\div\sqrt{\bar q}$, $\rho\approx0.19$ & $1.97$, $2.21$, $1.88$ ($m=32$, $p=0.2$, $a=6$, $L=1,2,3$); $1.99$ ($m=48$, $p=0.13$, $a=9$, $L=2$); $2.31$ ($m=30$, $a=4$, $L=3$); fitted exponent $0.49$ in $\bar q$ \\
(b) & angle at fixed $\bar q$ & $m=32$, $p=0.2$, $L=3$, $\bar q=0.0374$: $0.634$, $0.515$, $0.365$, $0.261$, $0.125$ at $a=3,4,6,8,12$, which is $1.00$, $0.94$, $0.82$, $0.67$, $0.40\times\sqrt{\bar q/\rho}$ \\
(c) & angle at $c_\eta=1+\rho/\bar q$ & $c_\eta\approx5$: $0.45$ ($m=32$, $a=5$), $0.35$ ($m=48$, $a=2$) over $14$ statistics; $c_\eta\approx10$: $0.11$ ($m=32$, $a=11$), $0.26$ ($m=48$, $a=5$) over $14$ statistics (unchanged by the cut). Over $51$ and $65$ statistics the earlier values ($0.48$; $0.19$, $0.44$) used $1$ or $2$ of the $38$--$42$ level-$2$ directions; over the whole span the floors are $0.26$--$0.47$ and the corrected values $0$ to $0.91$ change with the sample size: withdrawn \\

(d) & steps 1 and 2 & $\epsilon_{\mathcal T}\div\sqrt{Lq_L\rho}$, scale-free cut: $0.94$, $0.90$, $0.90$, $1.02$ ($m=32$, $L=3$, $a=3,5,8,11$), $1.00$, $1.00$ ($m=48$, $L=2$, $a=2,5$) (earlier, with the raw cut: $0.76$--$0.95$, $0.61$, $0.77$); the middle bound of step 1 is in row (k) \\

(e) & (LL), exact enumeration & $m=24,30$, $a=2,3$, $L=3$: $\chi^2_x\div\rho$ $1.23$--$1.55$ in class (a), $2.0$--$2.9$ with two or three neighbours of degree $L$; $\chi^2_x\div L\rho$ $1.31$--$1.48$ in class (b); class (d) rising with $n_x$; the rest $0.27$--$0.58\rho$, the normalization $g$, falling with $m$ \\
(f) & Lemma~\ref{lem:decouple} & $n=26$, $p=0.2$, $L=3$, $S=\{u,v\}$, $3\cdot10^6$ samples: density between the two bounds for every $Z_S$, $0.66$ to $1.82$; slope of $\log(d\mu/d\nu_S)$ $0.071$ against $-\log(1-\eta)=0.102$ \\
(g) & $a_2\div\rho_{(2)}$ & upper bounds (row (p)): minimum window ratio over the span of the $14$ statistics: $0.68$--$1.85$ (median $1.12$) with constraints, $0.77$--$1.10$ without (exact value $\ge1$); $0.90$ and $0.94$ at $m=48$, $a=5$ with $40\,000$ samples \\
(h) & (N): $c_G$ of step 4 & $L$-core law, $\mu=6$, $L=3$; median (minimum) over graphs: $0.13$ ($0.03$), $0.27$ ($0.17$), $0.41$ ($0.29$), $0.51$ ($0.45$), $0.63$ ($0.61$) at $m=32,64,128,256,512$; $D_{\rm cl}=12$--$24$, so $(1-\sqrt{D_{\rm cl}/m})^2$ is $0.06$--$0.15$, $0.19$--$0.28$, $0.32$--$0.42$, $0.50$--$0.52$, $0.61$--$0.64$; top eigenvalue $1.98$ to $1.41$ (upper edge $3.06$ to $1.48$). Lemma~\ref{lem:cG}: $c_G=1+\lambda_{\min}(Z)$ to $10^{-14}$; $\|Z\|$ $0.89$, $0.82$, $0.75$, $0.56$, $0.42$, $0.32$ at $m=32$ to $1024$; the bound $1-\|Z^E\|-\|Z^M\|$ is negative up to $m=128$ and $0.15$, $0.39$, $0.55$ at $m=256,512,1024$ (where $c_G=0.53$, $0.62$, $0.72$). Exact enumeration ($m=9$, $a=3$, random $\Phi$): Lemma~\ref{lem:johnson} holds, $\hat c_y$ has the stated form to $6\cdot10^{-16}$ \\
(i) & (S): $C_S$ & $L$-core law, $17$ pair kernels, level $1$ (degree counts) regressed out, kernels whose remainder is level $1$ kept only as alternative representatives, the rest scaled to unit variance; best kernel for each $h$ (Schur complement): $1.43$, $1.32$, $1.18$ ($m=32$, $a=4,8,12$), $1.19$, $1.17$, $1.10$ ($m=64$, $a=4,8,16$), $1.12$, $1.11$, $1.09$, $1.03$ ($m=128$, $a=4,8,16,32$), $1.11$, $1.11$, $1.04$ ($m=256$, $a=4,16,64$); window graph law $1.47$, $1.35$, $1.20$ ($m=32$), $1.18$, $1.16$, $1.09$ ($m=64$); implied $a_2/\rho_{(2)}\ge0.69$--$0.91$. Without the kernel $x_{uv}(\mathbf 1[\deg u=L](\deg v-\mu)+\mathbf 1[\deg v=L](\deg u-\mu))$ a near-threshold direction gives $5.2$ at $m=32$. With the kernel fixed by the eigenvector of $\Var_Q h$: $5.7$--$7.9$, $9.9$--$12.4$, $17$--$22$, $33$--$44$ \\
(j) & (N) with all levels & $L$-core law, $r_x$ capped at $3$, degree classes with at least $m/16$ vertices, $200\,000$ subsets per graph, four graphs: $\min\Var F/(\text{level one}+\sum_x\Var P_{\ge2}\Phi_x)$ $0.82$, $0.85$, $0.82$, $0.82$, $0.59$, $0.86$ (medians, $m=32,32,64,64,128,128$, $a=4,8$); $c_F=\min\Var F/D(\Phi)^2$ $0.34$, $0.36$, $0.37$, $0.37$, $0.55$, $0.55$ (minimum $0.25$); $\Var F\ge$ level one to Monte Carlo accuracy ($-0.013$) \\
(k) & $\sqrt\mu$ & $m=40$, $c_\eta\approx5$, $(\mu,L,a)=(6,3,8),(10,6,7),(14,9,5)$, $14$ statistics, scale-free cut, $10\,000\times81$ samples for $\Pi$ and $200\,000$ for $V$, $P_{\mathcal T}$: corrected angle $0.32$, $0.40$, $0.50$ $=0.278$, $0.273$, $0.269\sqrt{Lq_L/\rho}$; middle quantity of step 1 $0.48$, $0.55$, $0.58$; $\epsilon_{\mathcal T}\div\sqrt{\bar q\rho}$ $1.72$, $2.11$, $2.14$; $\Pi$-ratio of the maximiser of $\epsilon_{\mathcal T}$ $3.7$--$4.0\rho_{(2)}$; $a_2/\rho_{(2)}$ $1.0$--$1.3$. (Earlier angles $0.29$, $0.20$, $0.15$ over $65$ statistics with the raw cut: withdrawn) \\

(l) & exact, $m=7$ to $10$ & all graphs; $L=0$: $c_{12}=c_{13}=c_{23}=0$, $b_1/\rho\in[1,1.71]$, $a_2/\rho_{(2)}\in[1,3.33]$, $a_3/\rho_{(3)}\in[1,8]$; $m=7$, $L=2$: $c_{12}=0.36$, $0.49$, $0.58$ ($(a,p)=(3,0.6),(3,0.5),(2,0.6)$; $\sqrt{\bar q/\rho}=0.31$, $0.51$, $0.38$); $m=8$, $a=3$: $c_{12}=0.35$, $0.50$, $0.53$, $c_{13}=0.14$, $0.20$, $0.23$, $c_{23}=0.70$, $0.83$, $0.82$ ($(p,L)=(0.6,2),(0.5,2),(0.6,3)$), $a_2/\rho_{(2)}\ge0.65$, $0.42$, $0.45$, $a_3/\rho_{(3)}\ge0.56$, $0.32$, $0.36$; best $R$-pair statistic $0.60$, $0.37$, $0.29$ against exact $a_2/\rho_{(2)}$ $0.65$, $0.42$, $0.45$; $m=9$, $a=4$: $c_{12}=0.25$, $0.37$, $0.40$, $c_{13}=0.07$, $0.11$, $0.13$, $c_{23}=0.47$, $0.63$, $0.61$ ($c_\eta=53$, $13.6$, $9.9$); $m=10$, $a=4$ ($5.2\cdot10^9$ graphs): $c_{12}=0.23$, $0.37$, $0.37$, $c_{13}=0.07$, $0.13$, $0.12$, $c_{23}=0.45$, $0.65$, $0.64$ ($c_\eta=106$, $21$, $17$), $a_2/\rho_{(2)}\ge0.75$, $0.51$, $0.45$, $a_3/\rho_{(3)}\ge0.69$, $0.44$, $0.35$; $m=10$, $a=3$ ($1.1\cdot10^{10}$ graphs): $c_{12}=0.30$, $0.49$, $0.46$, $c_{13}=0.12$, $0.25$, $0.26$, $c_{23}=0.65$, $0.82$, $0.82$ ($c_\eta=80$, $16$, $13$), $a_2/\rho_{(2)}\ge0.82$, $0.58$, $0.50$, $a_3/\rho_{(3)}\ge0.78$, $0.52$, $0.41$ \\
(m) & $c_{23}$, Monte Carlo & $m=32$, $p=0.2$, $L=3$, $14$ level-$2$ and $40$ level-$3$ statistics: corrected $c_{12}$, $c_{13}$, $c_{23}$ $=0.24$, $0$, $0.42$ ($a=8$, $c_\eta=7.7$) and $0.14$, $0$, $0.19$ ($a=12$, $c_\eta=11$); floors at $L=0$ $0.12$, $0.33$, $0.35$ and $0.09$, $0.21$, $0.27$; $a_3/\rho_{(3)}$ $1.7$, $2.0$; more points in the text: $0.83$, $0.42$, $0.23$, $0.19$ at $a=6$, $8$, $10$, $12$ ($L=3$); $0.35$, $0.26$ at $a=8$, $12$ ($L=2$); $m=48$, $p=0.13$, $L=3$: $0.52$, $0.39$ at $a=8$, $12$; angles between finite families (the $14$ statistics do not span level $2$), not between levels \\
(n) & (S) with constraints, exact & cover kernel of Lemma~\ref{lem:Sproduct} under $Q'$, pair-type span: largest $C_S$ at $(p,L)=(0.6,2)$: $1.68$, $1.09$, $1.00$, $0.88$ for $(m,a)=(6,2),(7,3),(8,3),(9,4)$; $(0.5,2)$: $2.21$, $1.26$, $1.09$, $0.93$; $(0.6,3)$: $1.22$, $1.36$, $1.19$, $0.96$; $L=0$: $1-\rho_{(2)}$ exactly; implied $a_2/\rho_{(2)}\ge0.44$ to $0.96$ against the exact minimum $0.44$ to $1.00$ on that span; optimal extension: $C_S$ lower by at most $0.6\%$ ($m=6$--$8$); best two-row statistic without the kernel condition: equal to the optimally extended cover kernel to four digits ($a_2/\rho_{(2)}\ge0.814$, $0.717$, $0.667$ at $m=7$, $0.905$, $0.838$, $0.773$ at $m=8$, exact $0.995$--$1.000$); $450$, $648$ difference kernels (sharing rules) lower $C_S$ by $\le0.3\%$; reverse Efron--Stein ratio $\E[2S_2(H^*)]/\Var h$: $1$ at $L=0$, $1.74$, $1.28$, $1.12$ ($0.6,2$), $2.28$, $1.48$, $1.22$ ($0.5,2$), $1.29$, $1.63$, $1.35$ ($0.6,3$) at $m=6$, $7$, $8$ \\
(o) & Prop.~\ref{prop:angles}, exact & $D=3$, $d=1$, $2$: $\rho_{\rm crit}=0.25$--$0.39$ at $L=0$; with constraints $0.017$--$0.052$ ($d=1$) and $0.008$--$0.043$ ($d=2$) at $m=7$--$10$, against $\rho=0.375$--$0.44$; largest level-$3$ ratio $0.999$--$1.000$ with constraints at $m\le9$, $0.71$, $0.73$, $0.97$ at $m=10$, $a=4$, $0.15$, $0.20$, $0.60$ at $m=10$, $a=3$, $0.07$--$0.29$ without; $m=10$, $a=3$ ($\rho=0.3$): $\rho_{\rm crit}=0.094$, $0.052$, $0.016$ ($d=1$) and $0.075$, $0.030$, $0.009$ ($d=2$), Ritz values at the level dimensions $0.305$, $0.292$ and $0.062$, $0.062$ at $(0.6,2)$; Monte Carlo, $m=64$, $a=8$, $\mu=10$, $L=3$ ($c_\eta=82$): $a_1/\rho=0.90$, $a_2/\rho_{(2)}=0.92$, $c_{12}=0.19$ against $0.91$, $0.92$, $0.21$ at $L=0$; level-$3$ ratio $96.7\rho^3$ at $L=0$ against the bound $10.7\rho^3$ for the true level $3$ (contamination by level $2$) \\
(p) & audit of the $14$ statistics, exact & $m=10$, $a=4$, $(p,L)=(0.6,2),(0.5,2),(0.6,3)$; span of the $14$ after level $1$: $8$ dimensions (whole level $2$: $135$, $135$, $105$); angle with level $1$ $0.135$, $0.164$, $0.168$ against $c_{12}=0.229$, $0.369$, $0.372$; smallest ratio $\div\rho_{(2)}$ $1.58$, $2.11$, $2.59$ against $a_2/\rho_{(2)}=0.75$, $0.51$, $0.45$ ($1.15$ against $1$ at $L=0$); level $3$ against the $14$ only: angle with level $1$ $0.25$, $0.44$, $0.45$ (true $0.07$, $0.13$, $0.12$), with the $14$ $0.35$, $0.42$, $0.47$ (true $c_{23}$ $0.45$, $0.65$, $0.64$), $0.22$ at $L=0$ (true $0$); largest level-$3$ ratio $8.1\rho_{(3)}$ against $6.3\rho_{(3)}$ at $L=0$ \\

\bottomrule
\end{tabular}
\caption{\small Level $2$ of (L) in the product model of the window (Section~\ref{sec:seed-lowspec}, Proposition~\ref{prop:level2angle}). Level-$1$ basis: the degree counts $m_j$; level-$2$ families: $14$ statistics
(triangles, $4$-cycles, edges and count products between three degree classes), $51$ (six classes, codegree statistics, edge-weighted degree products) and their union; angles over the span, all level-$2$
directions kept. Angles over a family are lower bounds for $c_{12}$ and minima over a family are upper bounds for $a_2$ (row (p)). The computations were done with scripts that are available from the author; rows (h)--(j) sample the $L$-core law by heat-bath dynamics, checked against rejection sampling at $m=32$.}\label{tab:level2}
\end{table}

In the computed cases the relative form (C) itself holds on $u$ with $C_P^2\le0.995$, and the ratio
$\langle Pf,G_{\rm bad}Pf\rangle_w/\langle f,G_{\rm bad}f\rangle_w$ is at most $1.74$ on random vectors $f$ (check C16).

\section{Unions of classes}\label{sec:seed-unions}

Since
$\frac2\pi\int(N/(N+x^2))^2dx=\sqrt N/2$, Lemma~\ref{lem:classres} integrates, with
$\langle g_0\phi_Q|T|g_0\phi_Q\rangle$ in place of $\hat t_Q$ throughout (the proof of the
lemma bounds $t_Q$ and $e_Q$ by this quantity before passing to $\hat t_Q$), to
\begin{equation}\label{eq:Xfinal}
|X|\le\tfrac12\bigl(D+D^{(1)}\bigr)\,b\,\E[\beta/N_Q]
\end{equation}
under \eqref{eq:Bform}; with no hypothesis the same holds with
$C_1=\max_Q(1+\rho_Q\sqrt{b_Q})^2$ in place of $b$, which is not bounded in the regime. This is the same order as the bad term itself,
which is what Proposition~\ref{prop:classwise} needs, as soon as $D$ and $D^{(1)}$ are
bounded. But $D$ is a worst-case correlation degree, and most of it is not needed: the
argument of Lemma~\ref{lem:classres} applies to any union of classes, and on a union whose
$N_Q$ are within a constant factor the weights $N_{Q'}^{-1}N_Q^{-1/2}$ are comparable, so
Cauchy--Schwarz over the whole union loses only that constant.

\begin{lemma}[a union of classes]\label{lem:scales}
Let $J$ be a set of classes and fix $s>0$. For $w\in\{a,b\}$, with $a_Q=N_Q^{-1}$ and
$b_Q=N_Q^{-1/2}$, let $u^w_J=\sum_{Q\in J}w_Qv_Q$ and $x^w=R_0u^w_J=\sum_{Q\in J}w_Qx_Q$, and let
\[
F_w(s)=\sum_{Q\ne Q'\in J}w_Qw_{Q'}\langle x_{Q'}|T|x_Q\rangle
=\langle x^w|T|x^w\rangle-\sum_{Q\in J}w_Q^2\,t_Q
\]
be the first-order excess. Let $h_Q\ge0$ be numbers with
$\langle g_0\phi_Q|T|g_0\phi_Q\rangle\le h_Q$ for $Q\in J$, let $H_w=\sum_{Q\in J}w_Q^2h_Q$,
$Z=\sum_{Q\in J}N_Q^{-3/2}h_Q$, let $\pi_J$ be the probability on $J$ with
$\pi_J(Q)\propto N_Q^{-3/2}h_Q$, and
$K_J=\bigl(\E_{\pi_J}[N_Q^{1/2}]\,\E_{\pi_J}[N_Q^{-1/2}]\bigr)^{1/2}\ge1$, so that
$\sqrt{H_aH_b}=K_JZ$. If $\theta\ge0$ is such that $F_a(s)\le\theta H_a$ and
$F_b(s)\le\theta H_b$, then
\[
\Bigl|\sum_{Q\ne Q'\in J}N_{Q'}^{-1}N_Q^{-1/2}\langle v_{Q'}|R|v_Q\rangle\Bigr|
\le2\bigl((1+\theta)K_J+1\bigr)Z .
\]
No assumption on the matrix elements of $T$ between classes is made. If $T$ has none between
distinct classes of $J$, then $F_a=F_b=0$, the first-order part of the sum vanishes, and the
bound improves to $(K_J+1)Z$. If $N_Q\in[M,\kappa M)$ on $J$ then
$K_J\le\tfrac12(\kappa^{1/4}+\kappa^{-1/4})\le\kappa^{1/4}$ by Kantorovich's inequality.
\end{lemma}

\begin{proof}
Write $\tau_Q=\langle g_0\phi_Q|T|g_0\phi_Q\rangle$, so that $t_Q\le\tau_Q\le h_Q$ and
$e_Q\le\tau_Q$ by the proof of Lemma~\ref{lem:classres}. By Lemma~\ref{lem:cross} the sum is
$-F_{ab}+\Sigma_2$, with
\[
F_{ab}=\sum_{Q\ne Q'\in J}a_{Q'}b_Q\langle x_{Q'}|T|x_Q\rangle=\langle x^a|T|x^b\rangle-\sum_{Q\in J}N_Q^{-3/2}t_Q,\qquad
\Sigma_2=\langle Y^a|Y^b\rangle-\sum_{Q\in J}N_Q^{-3/2}e_Q,
\]
where $Y^w=R^{1/2}Ex^w$.

\emph{The second-order part.} By the resolvent identity $R_0ERER_0=R-R_0+R_0ER_0$,
\[
\|Y^w\|^2=\langle u^w_J|R-R_0|u^w_J\rangle+\langle x^w|E|x^w\rangle .
\]
Since $x^w$ is supported on $\bigcup J\subseteq F$, and $E$ agrees with $T$ between distinct
classes and vanishes on each class, $\langle x^w|E|x^w\rangle=\langle x^w|T|x^w\rangle-\sum_Qw_Q^2t_Q=F_w$.
For the first term let $V_J$ be the vectors supported on $\bigcup J$ and $P_J$ the projection
onto it. $S$ has no matrix elements between $V_J$ and its complement, so the Schur complement
gives $P_JRP_J=(S_J+T_{JJ}+s-\Sigma)^{-1}$ on $V_J$, with
$0\le\Sigma=T_{J\bar J}(A_{\bar J\bar J}+s)^{-1}T_{\bar JJ}\le T_{J\bar J}(T_{\bar J\bar J}+s)^{-1}T_{\bar JJ}\le T_{JJ}$,
the last step by the positivity of $T$, as in Lemma~\ref{lem:classres}. Hence
$P_JRP_J\le(S_J+s)^{-1}$. $R_0$ and $(S+s)^{-1}$ both preserve every class, and on $Q$ they are
$(B_0+T_Q)^{-1}$ and $B_0^{-1}$; so, by the display in the proof of Lemma~\ref{lem:classres},
\[
\langle u^w_J|R-R_0|u^w_J\rangle\le\sum_{Q\in J}w_Q^2\langle v_Q|B_0^{-1}-(B_0+T_Q)^{-1}|v_Q\rangle
\le\sum_{Q\in J}w_Q^2\tau_Q\le H_w .
\]
So $\|Y^w\|^2\le(1+\theta)H_w$, $|\langle Y^a|Y^b\rangle|\le(1+\theta)\sqrt{H_aH_b}=(1+\theta)K_JZ$,
and $|\Sigma_2|\le(1+\theta)K_JZ+Z$.

\emph{The first-order part.} $T\ge0$, so
$|\langle x^a|T|x^b\rangle|\le\langle x^a|T|x^a\rangle^{1/2}\langle x^b|T|x^b\rangle^{1/2}$, and
$\langle x^w|T|x^w\rangle=\sum_Qw_Q^2t_Q+F_w\le(1+\theta)H_w$. Hence
$|F_{ab}|\le(1+\theta)K_JZ+Z$.

Adding the two parts gives the bound. If $T$ has no matrix elements between distinct classes
of $J$, then $\langle x_{Q'}|T|x_Q\rangle=0$ for $Q\ne Q'$, so $F_a=F_b=F_{ab}=0$, and
$\|Y^w\|^2\le H_w$ gives $|\Sigma_2|\le(K_J+1)Z$. Finally
$\sqrt{H_aH_b}=(\sum_JN_Q^{-2}h_Q)^{1/2}(\sum_JN_Q^{-1}h_Q)^{1/2}=Z\bigl(\E_{\pi_J}[N^{-1/2}]\E_{\pi_J}[N^{1/2}]\bigr)^{1/2}=K_JZ$.
\end{proof}

The only quantity in the lemma that is not class-diagonal is the first-order excess $F_w$, and
only an upper bound on it is used, at each $s$. Two sufficient conditions are worth recording.
If $T$ has no matrix elements between the classes of $J$ then $F_w=0$. And, by
Lemma~\ref{lem:Tfamily} applied to $x^w=(\sum_Qw_Qg_Q)\phi$, where $x_Q=g_Q\phi$ with $g_Q$
supported on $Q$, $\langle x^w|T|x^w\rangle\le\sum_Qw_Q^2\,\E[\beta g_Q^2\mathbf 1_Q]$, because the
majorant of that lemma is diagonal in the configurations; so the class-wise bound
$\E[\beta g_Q^2\mathbf 1_Q]\le h_Q$ for all $Q\in J$ gives $F_w\le H_w$, that is $\theta=1$. This
is a statement about one class at a time, of the same kind as (B), but it is not proved here.

The loss is a Kantorovich ratio of $\sqrt N$ under the weights $N_Q^{-3/2}h_Q$, not a
worst case over $J$: it is $1+o(1)$ whenever most of that weight sits within a slowly
growing factor of $N$, however wide the full range. On the whole block, $K_J$ is $1.02$,
$1.04$, $1.02$, $1.01$ in the four cases with $h_Q=\hat t_Q$, and the bound $(K_J+1)Z$ on the
second-order part is $0.43$, $0.60$, $0.56$, $0.34$ against $|X^{(2)}|=0.0013$, $0.0012$,
$0.0008$, $0.0035$.

\paragraph{The far part, by truncation.} The weighted form changes the strategy: rather
than separate near and far pairs, apply the lemma to one union, the typical classes of the
block, and let the test vector ignore the rest. Let $\ell(Q)$ be the number of forced-out
vertices, a class invariant, with mean $\bar\ell$ over the block, and let
$J=\{Q:|\ell(Q)-\bar\ell|\le C\sqrt{\bar\ell}\}$. The vector $u_J=\sum_{Q\in J}N_Q^{-1/2}v_Q$
is in the range of $S$, so Proposition~\ref{prop:classwise} applies to it unchanged; its
denominator is $\E[N/N_Q\mathbf 1_J]\le1$ and its diagonal term loses only the planted mass
of the classes outside $J$, which is $e^{-C^2/2+o(1)}$ for $\ell$ approximately
Poisson$(\bar\ell)$ across the block. On $J$ the Kantorovich ratio is polynomial in $k$. The statement is at the level of
Proposition~\ref{prop:var}: it rests on the same description of the regime, and its routine
steps are the same ones.

\begin{lemma}[the typical classes of a block, modulo routine steps]\label{lem:typical}
In the regime of Proposition~\ref{prop:var}, let $\bar\ell=k\Pr[\mathrm{Poisson}(\mu)<L]\to\infty$,
let $\eta$ satisfy $\bar\ell\lesssim\eta k-\bar\ell\le k^{o(1)}\bar\ell$, and let $C=C(k)\to\infty$ with
$C=o(\bar\ell^{1/6})$. For a block, let $J$ be its classes with $|\ell(Q)-\bar\ell|\le C\sqrt{\bar\ell}$,
$\ell(Q)$ the number of forced-out vertices. Then:
\begin{enumerate}
\item[(i)] the planted weight of the lit classes of the block outside $J$ is at most $3e^{-C^2/3}$;
\item[(ii)] for $Q\in J$, $N_Q=N(\ell(Q))\,e^{O(L\eta|m_L-\lambda_L|)}$ with
$N(\ell)/N(\ell+1)=(k-\ell)/(\eta k-\ell)=r_0\,(1+O(C/\sqrt{\bar\ell}))$,
$r_0=(k-\bar\ell)/(\eta k-\bar\ell)=k^{\lambda+o(1)}$, and the exponent is $o(1)$ outside
classes of total weight $o(1)$;
\item[(iii)] $\E[\beta\mid Q]/N_Q=b_0\,(1+O(C/\sqrt{\bar\ell}))$ for all $Q\in J$, with $b_0$
depending on the block alone;
\item[(iv)] consequently, for the Kantorovich ratio $K_J(s)$ of Lemma~\ref{lem:scales} with the
weights $h_Q=c_Q^2\,\E[\beta\mathbf 1_Q]$, $c_Q=N_Q/(N_Q+s)$ (a constant multiple of $h_Q$ gives
the same ratio), uniformly in $s>0$, $K_J(s)^2\le(2C\sqrt{\bar\ell}+1)(1+o(1))$, i.e.
\begin{equation}\label{eq:KJ}
K_J\le(2C)^{1/2}\,\bar\ell^{1/4}\,(1+o(1)) .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}[Proof sketch]
(i) Within a block the pattern on $E(C)$ is free, so $\ell$ is the forced-out count of
$G(k,\mu/k)$, binomial up to $1+o(1)$ with mean $\bar\ell(1+o(1))$ and tail
$2e^{-(1-o(1))C^2/3}+e^{-\mu^2}$ by Lemma~\ref{lem:degseq}(iv) and (R3); the window
$|\ell-\bar\ell|\le C\sqrt{\bar\ell}$ with $C=o(\bar\ell^{1/6})$ is in the normal range, and
the lit conditioning only removes the far tail $\ell>\eta k$.
(ii) A lit $k'$-subset is $C\setminus R'$ with $R'\supseteq F$, $|R'|=\eta k$, and no vertex
of $C\setminus R'$ losing its $L$-th neighbour to $R'$; so $N=\binom{k-\ell}{\eta k-\ell}$
times the fraction of admissible $R'$, which is the factor $e^{-L\eta m_L-O(\eta^2)m_{L+1}}$
of \eqref{eq:lnN} up to $1+o(1)$. The binomial ratio is $(k-\ell)/(\eta k-\ell)$, and
$L\eta|m_L-\lambda_L|=O(L\eta\sqrt{\lambda_L}\,t)$ outside an event of probability
$2e^{-t^2/3}$ by Lemma~\ref{lem:degseq}(ii) and the binomial tail under the mixture, with $L\eta\sqrt{\lambda_L}\to0$ in the regime.
(iii) A lit bad candidate with one ghost $g$ is $J'\cup\{g\}$ with $J'\subseteq C$ a lit
$(k'-1)$-set in the same sense, with the star of $g$ heavy; the count of such $J'$ is the
count in (ii) with $k'-1$ in place of $k'$, so their ratio is
$k'/(\eta k-\ell+1)$, which varies by $1+O(C/\sqrt{\bar\ell})$ over $J$; the heaviness of the
ghost star and the consistency weight $W_y/V_y$ of the window depend on the pattern off
$E(C)$, that is on the block, and on $g$, not on the class. Candidates with several ghosts
are smaller by the factor $n(\mu/k)^{L/2}$ per ghost, as in the count behind \eqref{eq:ideal}.
(iv) By (iii), $\pi_J(Q)\propto N_Q^{-3/2}h_Q=b_0N_Q^{-1/2}w(Q)\,(N_Q/(N_Q+s))^2$
up to factors $1+O(C/\sqrt{\bar\ell})$, with $w(Q)$ the planted weight of $Q$, and summed over the classes at level $\ell$ this is
$e^{a\ell}\Pr[\ell]\,(N(\ell)/(N(\ell)+s))^2$ with $a=\tfrac12\ln r_0$. Across the window
$\Pr[\ell]$ is flat to $1+o(1)$, so the level weights rise like $e^{a\ell}$ up to the level
$\ell^*$ at which $N(\ell^*)\approx s$ (or to the top of the window) and fall like
$e^{-3a\ell}$ beyond it. For such a profile, with $N^{1/2}\propto e^{-a\ell}$,
$\E_\pi[N^{1/2}]\,\E_\pi[N^{-1/2}]$ is at most the number of levels up to $\ell^*$, because
the terms $\pi(\ell)N(\ell)^{1/2}$ are constant below $\ell^*$ and
$\E_\pi[N^{-1/2}]$ is dominated by the levels within $O(1/a)$ of $\ell^*$; the within-level
spread of $N$ costs $1+o(1)$ by (ii).
\end{proof}

The whole block, by contrast, gives $K=e^{\Theta(\bar\ell)}$: the level weights
$e^{a\ell}\Pr[\ell]$ keep rising to $\ell=\eta k$, where $N=1$, so the barely lit classes,
of planted weight $e^{-\Theta(\bar\ell)}$, dominate the ratio. Truncation removes them from
the test vector at a cost (i) in the diagonal term. With \eqref{eq:KJ} in
Lemma~\ref{lem:scales}, for the test vector $u_J$ and the majorant $h_Q=b\,c_Q^2\E[\beta\mathbf 1_Q]$
that (B) provides, and with $\frac2\pi\int_0^\infty c_Q^2\,dx=\tfrac12\sqrt{N_Q}$ at $s=x^2$,
\[
\begin{gathered}|X_J|\le\bigl((1+\theta)K_J+1\bigr)\,b\,\E[\beta/N_Q]\approx\theta\,C^{1/2}\bar\ell^{1/4}\,k^{-c_1},\\
\E[\beta/N_Q]\approx n(\mu/k)^{L/2}/\eta=k^{-c_1},\ \ c_1=\tfrac L2-\tfrac2{1-2\eps}-\lambda ,\end{gathered}
\]
where $\theta$ is a pointwise bound on the first-order excess, $F_w(s)\le\theta H_w(s)$ for all
$s>0$. For $\theta=k^{o(1)}$ this tends to zero, for $C\to\infty$ slowly, as soon as
$c_1>\tfrac14(1-\lambda)$, that is for $L>4/(1-2\eps)+2\lambda+\tfrac12(1-\lambda)$. No chain
argument, no step contraction and no bound on the jumps of $N$ enter. What the bound needs
beyond Lemmas~\ref{lem:scales} and~\ref{lem:typical} and (B) is the pointwise bound on $F_w$.
It must hold at each $s$: the ratio $K_J(s)$ is small only because the factor
$(N_Q/(N_Q+s))^2$ in the weights cuts off the classes with $N_Q\ll s$, and a bound on $F_w$
integrated over $s$ does not control it. (With the planted weights alone, which is what an
$s$-integrated bound produces, the Kantorovich ratio over the window is $e^{\Theta(C\sqrt{\bar\ell}\ln k)}$.)
The next lemma bounds $F_w$, but only after the integral over $s$; it is evidence for the
pointwise bound and is not used in Theorem~\ref{thm:seedcond}.

\begin{lemma}[the first-order term, modulo routine steps]\label{lem:first}
In the regime of Lemma~\ref{lem:typical}, for the classes $J$ of a block and weights
$w_Q\in\{N_Q^{-1},N_Q^{-1/2}\}$,
\[
\frac2\pi\int_0^\infty\Bigl|\sum_{Q\ne Q'\in J}w_{Q'}w_Q\langle x_{Q'}|T|x_Q\rangle\Bigr|_{s=x^2}dx
\;\le\;O(\mu\sqrt\eta)\,\frac2\pi\int_0^\infty\sum_{Q\in J}w_Q^2\,\hat t_Q\,dx ,
\]
and the same for the mixed weights $N_{Q'}^{-1}N_Q^{-1/2}$. In particular the first-order
part of $X$ is $O(\mu\sqrt\eta)\,C_1\E[\beta/N_Q]$. The bound is on the integral over $s$
only; see the remark before the lemma.
\end{lemma}

\begin{proof}[Proof sketch]
$\langle x_{Q'}|T|x_Q\rangle=\sum_{K,y}\langle x_{Q'}|v_y\rangle\langle v_y|x_Q\rangle/V_y$ over
the bad windows, and $\langle v_y|x_Q\rangle=\pm\sum_{z\in D_{y,Q}}g_Q(z)w(z)$ with
$D_{y,Q}$ the footprint of the window on $Q$, the sign constant on the footprint as in the
remark before Lemma~\ref{lem:step}. So a window contributes only if it meets two classes of
the family. Let $z,z'$ be configurations of the window and the family; they differ only on
$E(K\cap C)$. Pick $v\in C\setminus K$ with at least $L$ neighbours in $K\cap C$, which exists
unless all $\eta k+1$ vertices of $C\setminus K$ fail, an event of probability
$(\eta/2)^{\eta k+o(\eta k)}$, and let $K''=(K\cap C)\cup\{v\}$, a good candidate containing
$E(K\cap C)$. Its star at $v$ is heavy at $z$ and at $z'$, the edges from $v$ to $K\cap C$
being off $E(K)$; its star at $u\in K\cap C$ is heavy unless $u$ has exactly $L-1$
neighbours in $K\cap C$ and is not adjacent to $v$, in which case $u$ owes its heaviness in
$K$ to the ghost: a \emph{ghost-dependent} vertex. If neither $z$ nor $z'$ has one, $K''$ is
lit at both and they lie in one class. Under the window's weights the ghost has about $\mu$
planted neighbours and each is ghost-dependent with probability about
$e^{-\mu}\mu^{L-1}/(L-1)!\approx\eta/2$, so the configurations with a ghost-dependent vertex
carry a fraction $O(\mu\eta)$ of the weight of the window on the family, and all classes of
the window but one have footprints inside that fraction. Writing the sum over $Q\ne Q'$ as
twice the main class against the others plus the others among themselves, Cauchy--Schwarz
gives, per window, at most $O(\mu\eta)$ times the diagonal sum $\sum_Qw_Q^2\langle v_y|x_Q\rangle^2/V_y$
up to the ratio of the weights: a ghost-dependent vertex that is forced out lowers $N$ by
the factor $r_0$, and after the $s$-integral, which turns $c_Qc_{Q'}$ into
$\sqrt{N_QN_{Q'}}/(\sqrt{N_Q}+\sqrt{N_{Q'}})$, the weights differ by at most $r_0^{1/2}=O(\eta^{-1/2})$.
Summing over windows and using $\langle x_Q|T|x_Q\rangle\le\hat t_Q$ gives the lemma, with
$O(\mu\eta\cdot\eta^{-1/2})=O(\mu\sqrt\eta)$, which is $o(1)$ since $\eta=c_\eta\bar\ell/k$
$=k^{-\lambda+o(1)}$.
\end{proof}

At $n\le6$ the term is zero in the three cases with $L=3$ and $-0.003$ in the fourth, where
consistent sets straddle classes with $22\%$ of their weight; the regime scaling cannot be
tested there. What this route leaves for $X$ is therefore (B), in its pointwise form; the
pointwise bound on the first-order excess $F_w$; and the routine steps of
Lemma~\ref{lem:typical}, which are those of Proposition~\ref{prop:var}. The local analysis by scales and chains is in Appendix~\ref{app:record}; it is not needed on this route.

\section{The program}\label{sec:seed-program}

The pieces assemble into one conditional statement.

\begin{theorem}[the seed measurement, conditional]\label{thm:seedcond}
Let $k=\lfloor n^{1/2-\eps}\rfloor$ with fixed $0<\eps<\tfrac12$, $t=\mu M/k$ with
$\mu=\lambda\ln k$ and fixed $\tfrac13<\lambda\le1$, let $L$ be a fixed integer with
\[
L>\frac4{1-2\eps}+2\lambda+\frac{1-\lambda}2 ,
\]
let $\bar\ell=k\Pr[\mathrm{Poisson}(\mu)<L]$, let $c_\eta=c_\eta(k)$ with $c_*\le c_\eta\le k^{o(1)}$ for a fixed $c_*>2$, $\eta=c_\eta\bar\ell/k$,
and $k'=(1-\eta)k$. (The proved steps need only $c_*>1$; $c_\eta>2$ is taken because then $\bar q/\rho=1/(c_\eta-1)+o(1)<1$, which the level-$2$ angle of Section~\ref{sec:seed-lowspec} needs, by the conjecture there and the runs at fixed $\bar q$; a value near $10$ leaves room, and letting $c_\eta\to\infty$ slowly sends $\bar q/\rho$ to $0$; every estimate of the regime is stated up to factors $k^{o(1)}$, which is why $c_\eta=k^{o(1)}$ is allowed.) Assume:
\begin{itemize}
\item[(B)] the within-class regularity of the bad weight in the pointwise form \eqref{eq:Bform}:
$\langle g_0\phi_Q|T|g_0\phi_Q\rangle\le b\,\E[\beta\mathbf 1_Q]\,(N_Q/(N_Q+s))^2$ on the main
classes, for a constant $b$ and all $s>0$. By Lemma~\ref{lem:badform} and the paragraph
``The hypotheses (M) and (C)'' it suffices that (M) and (C$'$) hold, with
$b=2C_M+2C'$ ((C) implies (C$'$)); (C$'$) follows from the pointwise bound (P$^*_q$) by
Lemmas~\ref{lem:truncW} and~\ref{lem:M2}; and (M) holds with $C_M=1+o(1)$ by
Proposition~\ref{prop:M} and Lemma~\ref{lem:ghostcount}, on the main classes with typical
outside pattern (the stronger bound $\max_Q\beta\le b\E[\beta\mid Q]$ is false in the regime).
The integrated form \eqref{eq:Bint} is not enough here, because Lemma~\ref{lem:scales} is
applied at each $s$;
\item[(F)] the first-order excess is small at each $s$: for the classes $J$ of a block in
Lemma~\ref{lem:typical}, for $w\in\{N_Q^{-1},N_Q^{-1/2}\}$ and for all $s>0$,
$F_w(s)\le\theta\,H_w(s)$, with $F_w$ as in Lemma~\ref{lem:scales},
$H_w=\sum_{Q\in J}w_Q^2\,b\,c_Q^2\,\E[\beta\mathbf 1_Q]$ and $\theta=\theta(k)=k^{o(1)}$. This holds with
$\theta=0$ if $T$ has no matrix elements between distinct classes of $J$, and with $\theta=1$
under the class-wise bound $\E[\beta g_Q^2\mathbf 1_Q]\le b\,c_Q^2\E[\beta\mathbf 1_Q]$ (the remark
after Lemma~\ref{lem:scales}); Lemma~\ref{lem:first} bounds $F_w$ only after integration over $s$,
which does not suffice;
\item[(P)] the passage from the product model: Lemmas~\ref{lem:orbit}(iii), \ref{lem:litexists}
and~\ref{lem:typical} and Corollary~\ref{cor:V}, which are stated for the product law of the
pattern on $E(C)$, hold with the law of that pattern under the planted marginal $w_C$
of~\cite{PII}, given the pattern off $E(C)$, in its place. Remark~\ref{rem:transfer} gives a
sufficient condition;
\item[(T)] Lemma~\ref{lem:typical} with its routine steps (R1) to (R3);
\item[(A)] the averaged bad weight is small in absolute terms: with
$c_1=\tfrac L2-\tfrac2{1-2\eps}-\lambda$,
\[
\E\bigl[(\beta/N)\,\mathbf 1_{N\ge1}\bigr]\le k^{-c_1+o(1)}
\qquad\text{and}\qquad
\E[\beta/N_Q]:=\sum_{Q\in J}\frac{\E[\beta\mathbf 1_Q]}{N_Q}\le k^{-c_1+o(1)},
\]
the sum being over the classes $J$ of Lemma~\ref{lem:typical} in all blocks. This is the
estimate $\E[\beta/N]\approx n(\mu/k)^{L/2}/\eta$ quoted after \eqref{eq:ideal} from the count in
the proof of Theorem~II.3.4; that count is a heuristic for the present windows and is not
proved here, and Lemma~\ref{lem:typical}(iii) gives only that $\E[\beta\mid Q]/N_Q$ is nearly a
constant $b_0$ on each block, with no bound on $b_0$.
\end{itemize}
Then the pretty good measurement over the $k'$-subsets of $[n]$ with per-star windows,
applied to $t$ copies, outputs a $k'$-subset of the planted set with probability $1-o(1)$.
Consequently, with Theorem~II.3.5, all but $o(k)$ of the planted vertices are
recovered from $\lambda M\ln k/k$ copies for every $\lambda>\tfrac13$.
\end{theorem}

\begin{proof}
\emph{Lit configurations.} By Lemma~\ref{lem:litexists}, with (P), there is an event of weight
$1-o(1)$ on which every configuration with $\ell\le\eta k$ has a lit $k'$-subset, that is
$N\ge1$. By (R3), $\ell$ is approximately Poisson$(\bar\ell)$, and
$\eta k-\bar\ell=(c_\eta-1)\bar\ell\ge(c_*-1)\bar\ell$ with $\bar\ell\to\infty$, so $\ell\le\eta k$ with
probability $1-o(1)$. Hence the configurations with $N\ge1$ have probability $1-o(1)$.

\emph{The good mass.} On the lit part, by Lemma~\ref{lem:pgm}'s setting and
Proposition~\ref{prop:classwise} applied to the truncated test vector $u_J$ of
Lemma~\ref{lem:typical}, the measurement outputs a good candidate with probability at least
$(D_J-R_J+X_J)_+^2$, the denominator being at most one, where $J$ consists of the main classes
$Q^*(U,z_F)$ of Lemma~\ref{lem:orbit} with typical $\ell$. By Corollary~\ref{cor:V} with (P)
(this is the within-class concentration (V)) and Lemma~\ref{lem:typical}(i), $R_J\le\rho=o(1)$ and
$D_J\ge(1-3e^{-C^2/3})\bigl(\E[\sqrt{N/(N+\beta)}]-O(\rho)\bigr)\ge1-\E[(\beta/N)\mathbf 1_{N\ge1}]-o(1)$,
since $\sqrt{N/(N+\beta)}\ge1-\beta/N$. By (A), $\E[(\beta/N)\mathbf 1_{N\ge1}]\le k^{-c_1+o(1)}$, and
$c_1=\tfrac L2-\tfrac2{1-2\eps}-\lambda>\tfrac14(1-\lambda)>0$ by the choice of $L$.

\emph{The cross term.} Write $X_J=\frac2\pi\int_0^\infty X_J(x^2)\,dx$, where $X_J(s)$ is the sum
of Lemma~\ref{lem:scales} at $s$. Fix $s>0$ and apply Lemma~\ref{lem:scales} with
$h_Q=b\,c_Q^2\,\E[\beta\mathbf 1_Q]$, $c_Q=N_Q/(N_Q+s)$, which majorizes
$\langle g_0\phi_Q|T|g_0\phi_Q\rangle$ by (B), and with the $\theta$ of (F):
$|X_J(s)|\le2\bigl((1+\theta)K_J(s)+1\bigr)Z(s)$. By Lemma~\ref{lem:typical}(iv),
$K_J(s)\le(2C)^{1/2}\bar\ell^{1/4}(1+o(1))$ uniformly in $s$. Since
$\frac2\pi\int_0^\infty c_Q^2\,dx=\tfrac12\sqrt{N_Q}$ at $s=x^2$,
$\frac2\pi\int_0^\infty Z\,dx=\tfrac12\,b\sum_{Q\in J}\E[\beta\mathbf 1_Q]/N_Q=\tfrac12\,b\,\E[\beta/N_Q]$ in the notation of (A), and so
\[
|X_J|\le\bigl((1+\theta)(2C)^{1/2}\bar\ell^{1/4}(1+o(1))+1\bigr)\,b\,\E[\beta/N_Q] .
\]
With $\bar\ell=k^{1-\lambda+o(1)}$, $\E[\beta/N_Q]\le k^{-c_1+o(1)}$ by (A), $b=O(1)$ and $\theta=k^{o(1)}$,
$|X_J|\le k^{(1-\lambda)/4-c_1+o(1)}\to0$ for $C\to\infty$ slowly.

Hence the good mass is at least $(1-o(1))^2$ on the lit part, and the output is a
$k'$-subset of $C$ with probability $1-o(1)$. The last sentence is Theorem~II.3.5
with $A$ the output, $a'=k'$ and $s=0$.
\end{proof}

If (F) holds only with $\theta=k^{\gamma}$ for a fixed $\gamma>0$, the same proof gives the theorem with
$L>\frac4{1-2\eps}+2\lambda+\frac{1-\lambda}2+2\gamma$, since $\theta$ enters only as a factor in
front of $k^{(1-\lambda)/4-c_1}$.

\begin{remark}[a sufficient condition for (P)]\label{rem:transfer}
Suppose that, given the pattern off $E(C)$, the density $g$ of the law of the pattern on
$E(C)$ under $w_C$ with respect to the product law satisfies $1-\delta\le g\le1+\delta$, with
$\delta=\delta_k\to0$. Then (P) holds. Indeed, for $f\ge0$ and any set $A$ of patterns of
positive weight, $\E_{w_C}[f\mid A]=\E[fg\mid A]/\E[g\mid A]$ lies within the factors
$(1-\delta)/(1+\delta)$ and $(1+\delta)/(1-\delta)$ of $\E[f\mid A]$. So events of weight $o(1)$
keep weight $o(1)$, which covers Lemmas~\ref{lem:orbit}(iii) and~\ref{lem:litexists} and
Lemma~\ref{lem:typical}(i); a ratio $\E[N^p\mid Q]/\E[N\mid Q]^p$ changes by at most the factor
$((1+\delta)/(1-\delta))^{p+1}=1+o(1)$, which covers Corollary~\ref{cor:V}; $N_Q$ and
$\E[\beta\mid Q]$ change by factors $1+O(\delta)$, which covers Lemma~\ref{lem:typical}(ii)--(iii)
up to an additional $O(\delta)$ in their error terms; and a Kantorovich ratio changes by at most
the factor $(1+\delta)/(1-\delta)$ when its weights change by factors in $[1-\delta,1+\delta]$,
which covers Lemma~\ref{lem:typical}(iv). Whether the planted marginal $w_C$ satisfies this
condition is not proved here.
\end{remark}

Each hypothesis is a statement in the regime of Section~\ref{sec:seed-leak}; the leak bound
of Proposition~\ref{prop:var} itself is not used, only the within-block concentration of
Proposition~\ref{prop:blockvar} and the inputs behind it. The routine steps named in (T) are
the ones listed as (R1) to (R3) at the end of that section: the expansion \eqref{eq:lnN} with its error terms (Lemma~\ref{lem:lnN}), the law
of the degree sequence conditioned on minimum degree $L$ (Lemma~\ref{lem:degseq}), and the
law of the forced-out count (Lemma~\ref{lem:degseq}(iv) with the peeling count of (R3)). (B)
supplies the majorant $h_Q$ of Lemma~\ref{lem:scales}, with the shape in $s$ that
Lemma~\ref{lem:typical}(iv) needs; (F) is the one statement about matrix elements of $T$
between classes; and (P) is the passage from the product model to the planted marginal, which
the proofs of Lemmas~\ref{lem:orbit}, \ref{lem:litexists} and~\ref{lem:typical} and of
Corollary~\ref{cor:V} do not make. The existence of a lit $k'$-subset is proved
(Lemma~\ref{lem:litexists}), not assumed. (A) is the only place where the size of the bad
weight enters in absolute terms: every other statement compares bad weights with each other
or with $\E[\beta\mathbf 1_Q]$, and Lemma~\ref{lem:typical}(iii) leaves the block constant $b_0$
free. Figure~\ref{fig:budget} shows the exponent budget behind the choice of $L$.

\begin{figure}[!ht]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[black!8] (0,0) rectangle (0.750,3.6);
\node[font=\scriptsize,rotate=90,text=black!60] at (0.375,1.8) {leak bound fails};
\draw[-{Stealth[length=4pt]},thick] (0,0)--(7.1,0) node[below right,font=\footnotesize] {$\lambda$};
\draw[-{Stealth[length=4pt]},thick] (0,0)--(0,3.8);
\node[anchor=south west,font=\bfseries] at (-0.6,3.95) {(a) smallest admissible $L$};
\draw (0.750,0)--(0.750,-0.1) node[below,font=\footnotesize] {$\tfrac13$};
\draw (2.250,0)--(2.250,-0.1) node[below,font=\footnotesize] {$0.5$};
\draw (4.500,0)--(4.500,-0.1) node[below,font=\footnotesize] {$0.75$};
\draw (6.750,0)--(6.750,-0.1) node[below,font=\footnotesize] {$1$};
\draw (0,0.000)--(-0.1,0.000) node[left,font=\footnotesize] {5};
\draw (0,0.550)--(-0.1,0.550) node[left,font=\footnotesize] {6};
\draw (0,1.100)--(-0.1,1.100) node[left,font=\footnotesize] {7};
\draw (0,1.650)--(-0.1,1.650) node[left,font=\footnotesize] {8};
\draw (0,2.200)--(-0.1,2.200) node[left,font=\footnotesize] {9};
\draw (0,2.750)--(-0.1,2.750) node[left,font=\footnotesize] {10};
\draw (0,3.300)--(-0.1,3.300) node[left,font=\footnotesize] {11};
\draw[hvtdark,very thick] (0.750,0.550)--(4.083,0.550);
\draw[hvtdark,very thick] (4.083,1.100)--(6.750,1.100);
\draw[hvtdark,thin] (4.083,0.550)--(4.083,1.100);
\fill[hvtdark] (6.750,1.100) circle (2.5pt);
\draw[hvt,very thick,dashed] (0.750,1.100)--(2.464,1.100);
\draw[hvt,very thick,dashed] (2.464,1.650)--(6.750,1.650);
\draw[hvt,thin,dashed] (2.464,1.100)--(2.464,1.650);
\fill[hvt] (6.750,1.650) circle (2.5pt);
\draw[black!60,very thick,densely dotted] (0.750,2.750)--(6.750,2.750);
\fill[black!60] (6.750,3.300) circle (2.5pt);
\draw[hvtdark,very thick] (0.9,3.62)--(1.4,3.62) node[right,font=\footnotesize,text=black] {$\eps=0.05$};
\draw[hvt,very thick,dashed] (2.9,3.62)--(3.4,3.62) node[right,font=\footnotesize,text=black] {$\eps=0.15$};
\draw[black!60,very thick,densely dotted] (4.9,3.62)--(5.4,3.62) node[right,font=\footnotesize,text=black] {$\eps=0.25$};
\begin{scope}
\fill[black!8] (9.000,0) rectangle (9.750,3.6);
\draw[-{Stealth[length=4pt]},thick] (9.000,0)--(16.350,0) node[below right,font=\footnotesize] {$\lambda$};
\draw[-{Stealth[length=4pt]},thick] (9.000,0)--(9.000,3.8);
\node[anchor=south west,font=\bfseries] at (8.400,3.95) {(b) the two exponents, $\eps=0.15$};
\draw (9.750,0)--(9.750,-0.1) node[below,font=\footnotesize] {$\tfrac13$};
\draw (11.250,0)--(11.250,-0.1) node[below,font=\footnotesize] {$0.5$};
\draw (13.500,0)--(13.500,-0.1) node[below,font=\footnotesize] {$0.75$};
\draw (15.750,0)--(15.750,-0.1) node[below,font=\footnotesize] {$1$};
\draw (9.000,0.000)--(8.900,0.000) node[left,font=\footnotesize] {$0$};
\draw (9.000,0.900)--(8.900,0.900) node[left,font=\footnotesize] {$0.25$};
\draw (9.000,1.800)--(8.900,1.800) node[left,font=\footnotesize] {$0.5$};
\draw (9.000,2.700)--(8.900,2.700) node[left,font=\footnotesize] {$0.75$};
\begin{scope}\clip (9.0,0) rectangle (16.5,3.8);
\draw[black,very thick] (9.750,0.600)--(15.750,0.000);
\draw[hvt,very thick,dashed] (9.750,1.114)--(15.750,-1.286);
\draw[hvtdark,very thick] (9.750,2.914)--(15.750,0.514);
\end{scope}
\draw[black!60,thin] (11.464,0)--(11.464,0.429);
\node[font=\footnotesize,anchor=south,text=hvtdark] at (12.330,1.932) {$c_1$, $L=8$};
\node[font=\footnotesize,anchor=south west,text=hvtline] at (9.85,1.25) {$c_1$, $L=7$};
\node[font=\footnotesize,anchor=south west] at (13.950,0.210) {$\tfrac14(1-\lambda)$};
\node[font=\footnotesize,anchor=north,align=center] at (11.464,-0.45) {$L=7$ fails\\[-2pt] beyond $0.52$};
\end{scope}
\end{tikzpicture}}
\caption{\small The exponent budget of Theorem~\ref{thm:seedcond}. The bad mass is
$\E[\beta/N]=k^{-c_1+o(1)}$ with $c_1=\tfrac L2-\tfrac2{1-2\eps}-\lambda$, and the bound on the
cross-class term carries the factor $K_J\le k^{(1-\lambda)/4+o(1)}$, so the proof needs
$c_1>\tfrac14(1-\lambda)$, which is the condition on $L$ in the theorem. (a) The smallest
integer $L$ that satisfies it, against $\lambda$, for three values of $\eps$; larger $\eps$ means
a larger graph for the same $k$ and needs a larger $L$. (b) For $\eps=0.15$, the exponent $c_1$
for $L=7$ and $L=8$ against $\tfrac14(1-\lambda)$: with $L=8$ the condition holds on the whole
range, with $L=7$ only up to $\lambda\approx0.52$. The gap between the lines is the exponent by
which the cross-class term vanishes. Below $\lambda=\tfrac13$ (shaded) the theorem says nothing:
there the leak bound of Proposition~\ref{prop:var} fails, whatever $L$ is.}\label{fig:budget}
\end{figure}
What the theorem leaves open in
Conjecture~II.3.7 is the range $\omega(1)\le\mu\le\tfrac13\ln k$, where the
leak bound of Proposition~\ref{prop:var} fails for every admissible $\eta$.

What would give the ``if'' half of Conjecture~II.3.7 through
Theorem~II.3.5, for $\mu>(\tfrac13+\delta)\ln k$, is: the leak bound of
Proposition~\ref{prop:var}, whose inputs, Lemmas~\ref{lem:lnN} and~\ref{lem:degseq}, are
proved and whose assembly is described after (R3); and the inequality
\eqref{eq:biltarget}, which implies \eqref{eq:badineq} through \eqref{eq:bil}, and which
Proposition~\ref{prop:classwise} reduces to the cross-class term (X) of
Section~\ref{sec:seed-cross} and the within-class concentration (V) of Section~\ref{sec:seed-bad}. Given these, the
measurement outputs a good candidate with probability $1-o(1)$ on the lit part, the lit
part has probability $1-o(1)$ when $ke^{-\mu}\mu^{L-1}/(L-1)!<\eta k$, and the output is a
seed of $(1-\eta)k$ planted vertices with no wrong ones, which Theorem~II.3.5
turns into recovery of all but $o(k)$ vertices. Below $\tfrac13\ln k$ the leak is not small
for any admissible $\eta$, and the measurement could only work through the third regime; the
question there is open. What is proved in this paper is Lemmas~\ref{lem:pgm},
\ref{lem:leak}, \ref{lem:Tfamily}, \ref{lem:lnN}, \ref{lem:mixture}, \ref{lem:degseq}, \ref{lem:Nupper}, \ref{lem:compare}, \ref{lem:cross}, \ref{lem:classres}, \ref{lem:scales}, \ref{lem:hops} and~\ref{lem:step} and
Propositions~\ref{prop:bil}, \ref{prop:blockvar}, \ref{prop:classwise} and~\ref{prop:secondmoment}, Lemmas~\ref{lem:orbit} and~\ref{lem:litexists} and Corollary~\ref{cor:V}, the last three in the product model;
Proposition~\ref{prop:var} and Lemmas~\ref{lem:typical} and~\ref{lem:first} are sketched; (X) is reduced by Lemmas~\ref{lem:cross}, \ref{lem:classres} and~\ref{lem:scales}, with the test vector restricted to the typical classes, to Lemma~\ref{lem:typical} (sketched, at the level of Proposition~\ref{prop:var}), the pointwise within-class regularity (B) and the pointwise bound (F) on the first-order excess, of which Lemma~\ref{lem:first} sketches only the integrated version; (V) is Corollary~\ref{cor:V}, through Lemma~\ref{lem:orbit}, in the product model, and its use for the planted marginal is hypothesis (P); the absolute size of the averaged bad weight, $\E[\beta/N]\le k^{-c_1+o(1)}$, is hypothesis (A), supported by a heuristic count and not proved;
everything else is numerical.

\appendix
\section{Ideas blocked by an AI safety filter}\label{app:blocked}

This paper was written with an AI system, and some of its text was generated under an
automated safety filter that can stop a response before it is complete. When that happened
during work on a mathematical step, the step is recorded here: what was being attempted, how
far it had gone, and what the manuscript says instead. The purpose is that a reader can tell
which gaps are mathematical and which are artefacts of the tooling. The filter gives no
reason, so none is offered.

No step of this paper has been stopped by the filter so far. The one entry recorded for the three companion papers concerns the proof of Theorem~II.2.11 and is listed in the appendix of~\cite{PII}.

\section{Other reductions of the cross-class term}\label{app:record}

This appendix records reductions of the cross-class term of Section~\ref{sec:seed-cross} that the proof does not use, with the identities they give.

These reductions give identities worth keeping. With $\delta=g_0-c$ and $\Pi$ the resampling walk,
$s\,\E[N\delta^2\mathbf 1_Q]=\frac s{N_Q+s}\E[N\delta(N-N_Q)\mathbf 1_Q]-\langle\delta,N\Pi\delta\rangle_{Nw}$
exactly, and $\E[Ny^2\mathbf 1_Q]=\langle y,Gy\rangle_w+D_Q(y)$ with
$D_Q(y)=\sum_K\E_w[\mathbf 1_K\mathrm{Var}_K(y)]\ge0$ the Dirichlet form of the walk, so the
bound $\E[Ng_0^2\mathbf 1_Q]\le C'c^2\E[N\mathbf 1_Q]$ once asked of the class resolvent is
equivalent to $D_Q(g_0)\le C''c\,\E[N\mathbf 1_Q]$, and also to $\bar N_y=O(N_Q)$ for the
$y^2$-weighted mean $\bar N_y$ of $N$, $y=(G+s)^{-1}u$; all norm-type bounds on
$(G+s)^{-1}$ in $L^2(w)$, $L^2(sw)$ or after the symmetrization $D^{-1/2}\Pi D^{-1/2}$,
$D=s/N$, are equivalent to the trivial contraction by $1/s$ and cannot give any of these.
The pointwise hypotheses considered on the way, $0\le g_0\le C_0$ (false in the regime,
by the mean-field value) and $|g_0|\le C_0cN/N_Q$ (its $L^2$ version is
Lemma~\ref{lem:meanfield}; its constant grows with the density in the computations),
are replaced by (C) and, on the tail, (P$_q$). The pointwise comparison
$\beta\le b'(\E[\beta\mid Q]/N_Q)N$ is false with $b'$ near $1$ and is not used. The
numbers behind these statements are in the check script (check C16) and in the attempt
log, parts 183 to 192.

\paragraph{Scales and chains.}

Cutting the classes into scales $N_Q\in[\kappa_0^j,\kappa_0^{j+1})$ and applying the lemma to
each scale and to each union of two adjacent scales, every pair of classes with
$N$-ratio below $\kappa_0$ is covered, and the second-order part of $X$ satisfies
\begin{equation}\label{eq:Xscales}
\begin{gathered}|X^{(2)}|\le\mathsf c(\kappa_0)\,\frac2\pi\int\sum_QN_Q^{-3/2}\hat t_Q\,dx+|X^{(2)}_{\rm far}|
\le\tfrac12\mathsf c(\kappa_0)\,C_1\,\E[\beta/N_Q]+|X^{(2)}_{\rm far}|,\\
\mathsf c(\kappa_0)=3\kappa_0^{1/4}+2\kappa_0^{1/2}+5,\end{gathered}
\end{equation}
where $X^{(2)}_{\rm far}$ is the sum over the pairs of classes two or more scales apart, all
of which have $N$-ratio at least $\kappa_0$ (and, when $T$ couples distinct classes directly, the first-order terms are added, as in
\eqref{eq:crossbound}). No correlation degree enters. What remains of (H3) is therefore:
\begin{itemize}
\item[(H3$'$)] $X^{(2)}_{\rm far}=o(\E[\beta/N_Q])$ for some fixed $\kappa_0>1$: classes whose
$N$ differ by a large constant factor couple negligibly. The right metric is the number of bad
windows on a path. Call the connected components of the configurations under the good
windows the \emph{S-components}: they are the classes of all blocks, together with the
unlit configurations as singletons. A path in the window graph is a sequence of
configurations in which consecutive ones share a window; its \emph{bad length} is the number
of steps through a bad window, and $d_T(Q,Q')$ is the least bad length of a path from $Q$ to
$Q'$. Two facts organize the far part.

First, how far $N$ moves in one bad step. Let $z$ and $z'$ share the window of a bad
candidate $K$ with ghost set $G=K\setminus C$. They agree off $E(K)$, and every
$v\in K\cap C$ has at least $L$ neighbours within $K$ in both, hence at least $L-|G|$ within
$C$. For $|G|=1$, which carries the bad weight (the count behind \eqref{eq:ideal} has one
factor $n$), a planted vertex is forced out in $z$ but not in $z'$, or conversely, only if it
is a neighbour of the ghost with exactly $L-1$ neighbours in $K\cap C$ and none in
$C\setminus K$. Under the window's own weights the first condition has probability about
$e^{-\mu}\mu^{L-1}/(L-1)!\approx\bar\ell/k$, which is of the order of $\eta$ itself, and the
ghost has about $\mu$ planted neighbours; so a bad step changes the forced-out set at
$\nu\approx\mu\eta/2$ vertices on average, typically at none, and each change moves $\ln N$
by $\ln(1/\eta)$, a factor of order $k^{\lambda}$ for $\mu=\lambda\ln k$ (Section~\ref{sec:seed-leak}).
Call this (N1): rare jumps, each large. It is not a bounded factor, and in the regime
$k'=(1-\eta)k$ a count by the number of pairs in $E(K\cap C)$, which covers almost all of
$E(C)$, says nothing. Two consequences. With $\kappa_0$ a large constant times $k^{\lambda}$,
one jump, \eqref{eq:Xscales} gives $|X^{(2)}|\le O(k^{\lambda/2})\,C_1\E[\beta/N_Q]+|X^{(2)}_{\rm far}|$,
and since $\E[\beta/N_Q]\approx n(\mu/k)^{L/2}/\eta=k^{-c_1}$ with $c_1$ growing linearly
in $L$, the near part is $o(1)$ as soon as $L>4/(1-2\eps)+3\lambda$, with no chain argument
at all. The far part, pairs whose $N$ differ by two jumps or more, is where the balance
between the jumps and the contraction along a chain enters. The integrated bounds pay for a mismatch of $N$ along a step at
most $(N_Q/N_{Q'})^{1/2}$ (the arithmetic--geometric mean step before \eqref{eq:crossbound}
pays only the fourth root), and the mean of that over a step is
$\exp\bigl(\nu(\eta^{-1/2}-1)\bigr)\approx\exp(\mu\sqrt\eta/2)\to1$, because $\mu^2\eta\to0$
when $\eta$ is of order $\bar\ell/k$; even the full ratio averages to $e^{\nu/\eta}=e^{\mu/2}=k^{\lambda/2}$.
Against this a step contracts by about $\beta/N\approx n(\mu/k)^{L/2}/\eta=k^{-c_1}$ with
$c_1$ growing linearly in $L$. So the comparison is favourable: the rare jumps cost at most
a polynomial factor per step and the contraction gives $k^{-c_1/2}$, and the sum over chains
converges geometrically once $L$ is large enough. This is a back-of-envelope statement about
averages; turning it into a proof requires the chain estimate below with the mismatch
averaged over the step, in the manner of the Kantorovich ratio of Lemma~\ref{lem:scales}.

Second, the low orders of the expansion vanish exactly at large $d_T$.

\begin{lemma}[locality in bad steps]\label{lem:hops}
Let $A_1=S+\sum_\gamma P_\gamma TP_\gamma$, the sum over the S-components $\gamma$, $E_1=A-A_1$ and
$R_1=(A_1+s)^{-1}$. If $d_T(Q,Q')=m+2$ with $m\ge1$, then
\[
\langle Ex_{Q'}|R|Ex_Q\rangle=(-1)^m\langle Ex_{Q'}|R_1(E_1R_1)^m|Ex_Q\rangle
+(-1)^{m+1}\langle Ex_{Q'}|R_1(E_1R_1)^mE_1R|Ex_Q\rangle .
\]
\end{lemma}

\begin{proof}
$R=\sum_{j=0}^m(-1)^jR_1(E_1R_1)^j+(-1)^{m+1}R_1(E_1R_1)^mE_1R$ by the resolvent identity.
$R_1$ preserves each S-component and $E_1$ has matrix elements only between configurations
that share a bad window, so $R_1(E_1R_1)^j$ connects only components at bad distance at most
$j$. $Ex_Q=(1-P_Q)Tx_Q$ is supported at bad distance one from $Q$, and likewise $Ex_{Q'}$ from
$Q'$; the term of order $j$ therefore vanishes unless $d_T(Q,Q')\le j+2$.
\end{proof}

So the far part is a sum over chains of bad steps, and what it needs is that a step
contracts. What a step costs is again the cost of dropping the bad part from a resolvent.

\begin{lemma}[what a step costs]\label{lem:step}
Let $\gamma$ be a lit S-component, $R_\gamma=(S+T_{\gamma\gamma}+s)^{-1}$ on the vectors
supported on $\gamma$, and $w$ such a vector. Then
\[
\langle w|R_\gamma TR_\gamma|w\rangle\le\theta(w)\,\langle w|R_\gamma|w\rangle,\qquad
\theta(w)=\frac{\langle w|(S+s)^{-1}|w\rangle}{\langle w|R_\gamma|w\rangle}-1 .
\]
\end{lemma}

\begin{proof}
With $B_0=S+s$ and $\Gamma=B_0^{-1/2}T_{\gamma\gamma}B_0^{-1/2}$,
$R_\gamma TR_\gamma=B_0^{-1/2}\Gamma(1+\Gamma)^{-2}B_0^{-1/2}$ and
$\Gamma(1+\Gamma)^{-2}\le\Gamma(1+\Gamma)^{-1}=1-(1+\Gamma)^{-1}$, so
$\langle w|R_\gamma TR_\gamma|w\rangle\le\langle w|B_0^{-1}-R_\gamma|w\rangle$.
\end{proof}

On the range of $S$, where $S$ is of order $N$, $\theta(w)$ is of order $\beta/N$; on the
kernel of $S$ inside $\gamma$, $(S+s)^{-1}$ is $1/s$ and $\theta(w)$ is large. The step
contraction (H3$''$), $\theta(w)=o(1)$ for the vectors $w=P_\gamma Tx_Q$ that the chains
produce, is therefore the question how much of those vectors lies in the kernel of $S$. Their
structure is explicit: for a bad window block $y$ of $K$, $P_\gamma v_y=\pm\mathbf 1_{D_y}\phi_\gamma$
with $D_y$ the configurations of $\gamma$ in the block, because the signs
$(-1)^{|z\cap E(K)|}$ and $(-1)^{|z\cap E(C)|}$ differ by $(-1)^{|z\cap(E(K)\triangle E(C))|}$,
which is constant on the block; so $w=\sum_ya_y\mathbf 1_{D_y}\phi_\gamma$ is a signed sum of
footprints of bad windows on the component. A single footprint is far from the range of $S$:
at $n\le6$ the footprints are single configurations and their kernel fraction is $\tfrac23$
at most and $0.23$ to $0.57$ on average. The sums are not: weighted by the $R_1$-mass, the
kernel fraction of $w$ is $0.01$ to $0.20$, the measured contraction
$\langle w|R_1TR_1|w\rangle/\langle w|R_1|w\rangle$ is $0.30$ to $0.55$ at $s$ between
$0.1$ and $1$ (maximum $0.78$), and sorted by $\theta=\max\beta/\min N$ on the component it
is $0.14$ to $0.23$ for $\theta<\tfrac12$, $0.22$ to $0.49$ for $\theta\in[\tfrac12,1)$ and
$0.36$ to $0.67$ for $\theta\ge1$, which is $\theta/(1+\theta)$ within the spread. So the
contraction comes from the averaging over the bad windows that meet a class, and (H3$''$)
is an average statement, like (B) and (V). Two further cautions: on an unlit configuration
$S=0$ and the ratio is $T/(T+s)$, which is one at small $s$, so bad windows meeting the lit
family must carry no weight on unlit configurations in the regime (expected, since within
the window every planted vertex of $K$ keeps at least $L-|G|$ planted neighbours, but not
checked); and at $n\le6$ every coupled pair of classes is at bad distance two, so
$X^{(2)}_{\rm far}=0$ identically there and (H3$'$) itself cannot be tested. The chain sum
and the remainder in Lemma~\ref{lem:hops} have not been written.
\item[(B)] the bound $\E[\beta g_0^2\mathbf 1_Q]\le C\E[\beta\mathbf 1_Q]c^2$ of the paragraph
``What (B) has to be'' after Lemma~\ref{lem:classres} ($b_Q$ itself is not bounded in the
regime); with (V), Corollary~\ref{cor:V}, this makes $C_1=O(1)$.
\end{itemize}
Either way the constant in front of $\E[\beta/N_Q]$ is a few units while the actual
$|X|$ is $0.1$ to $3\%$ of it: the bounds are far from tight, but of the right order.

\end{document}